\documentclass[11pt,a4paper,oneside]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\DeclareFontFamily{U}{msb}{}
\DeclareFontShape{U}{msb}{m}{n}{<-> msbm10}{}
\DeclareFontFamily{U}{msa}{}
\DeclareFontShape{U}{msa}{m}{n}{<-> msam10}{}
\DeclareMathSizes{10.95}{10.95}{8}{6}
\DeclareMathSizes{10}{10}{8}{6}
\DeclareMathSizes{9}{9}{8}{6}
\DeclareMathSizes{8}{8}{6}{6}
\calclayout
\usepackage[hidelinks,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Hypertranscendence of the Feigenbaum fixed point}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}[lemma]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[lemma]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[lemma]{Remark}
\numberwithin{equation}{section}
\allowdisplaybreaks[1]

\title[Hypertranscendence of the Feigenbaum fixed point]{Hypertranscendence of the\\ Feigenbaum fixed point}

\author{Sean Litsey}
\email{sean.litsey.math@gmail.com}

\date{December 20, 2026}

\begin{document}
\begin{abstract}
Let \(g(x)=f(x^2)\) be the quadratic Feigenbaum fixed point of
period-doubling renormalization, and let \(h\) be the branch of
\(f^{-1}\) with \(h(1)=0\). We prove that \(f\), \(g\) and \(h\)
satisfy no algebraic differential equation over the rational
functions: they are hypertranscendental. We prove more.
Let \(\dot f\) be the first variation of \(f\) along the unique
unstable direction of renormalization, and \(H\) the corresponding
variation of \(h\). All derivatives of \(f(Q^jz)\), \(\dot f(Q^jz)\),
\(h(q^jz)\) and \(H(q^jz)\), for \(j\in\mathbb Z\) and \(Q=q^2\),
are algebraically independent over \(\mathbb C(z)\), where \(q=g(1)\)
is the spatial scaling constant. For distinct nonzero complex numbers
\(c_1,\dots,c_n\), all derivatives of \(f(c_1z),\dots,f(c_nz)\) are also
algebraically independent over \(\mathbb C(z)\), and for every complex
\(c\ne0,1\) so are all derivatives of \(\dot f(z)\) and \(\dot f(cz)\). Let \(V\) be the slit plane on which \(h\) is
univalent. On a branch of an irreducible algebraic curve in
\(\mathbb C^n\) through a point of \(V^n\), the argument derivatives of \(h\) at the
distinct nonconstant coordinates are algebraically independent over the
function field of the curve. The proof produces local
self-correspondences of \(g\) from rescaled inverse branches of
iterates. It then shows that these correspondences move when \(g\) is
varied along the unstable direction. For arbitrary dilations we show
that no homothety other than \(\pm1\) preserves the domain of \(g\), and
we carry long words in inverse branches to a boundary point of that
domain. For several dilations, a rigidity property of the basin near a
repelling cycle forces two inverse charts to coincide. For curves the same words produce a Zariski dense set of continuation jets
for one class of inputs, and the square-root points of \(h\) separate the classes.
We also treat the free-scale
family of Collet, Eckmann and Lanford, with free scale \(a\) and
critical order \(d\), whose equations \(f\) solves at \(d=2\). For
every real \(d>1\) the scale and the profile, with all their
derivatives in \(a\), are algebraically independent over
\(\mathbb C(a,t)\), and all mixed partial derivatives of the scale in
\(a\) and \(d\) are algebraically independent over \(\mathbb C(a,d)\).
At rational \(d\ge2\) the profile jets are independent even over
\(\mathbb C((a))(t)\), and at \(d=2\) a computer-assisted argument
continues the family from \(a=0\) to the fixed point.
\end{abstract}
\maketitle

\section{Introduction}\label{se:intro}

Feigenbaum's function governs the universal geometry of the
accumulation of period doublings.
It is defined by a functional equation that involves both a composition
and a change of scale. In this paper we ask whether it satisfies an
algebraic differential equation. We prove that it does not.
We also study a normalized family in which scale and critical order
are independent variables.

\subsection{The results}

Let \(g\) be the real analytic fixed point of period-doubling
renormalization with a quadratic critical point at zero. Thus
\begin{equation}\label{eq:feig}
       g(0)=1,\qquad -1<q=g(1)<0,\qquad
       g(g(qx))=qg(x).
\end{equation}
Write \(g(x)=f(x^2)\), \(Q=q^2\) and \(a=-q\).
Let \(h\) be the branch of \(f^{-1}\) with \(h(1)=0\),
continued along \([0,1]\) to a germ at zero.
A function is \emph{hypertranscendental} if its derivatives of all
orders are algebraically independent over the field of rational
functions in its variable.

\begin{theorem}\label{th:hyper}
The functions \(f\) and \(g\) and their regular local inverses,
including \(h\), are hypertranscendental.
\end{theorem}

We prove a stronger statement that involves the unstable direction
of renormalization.
The normalized return on profiles is
\[
 \mathcal N(F)(t)=\frac{F\bigl(F(F(1)^2t)^2\bigr)}{F(1)},
                       \qquad F(0)=1 .
\]
Its derivative at \(f\) has a unique expanding eigenvalue \(\delta>1\)
(Proposition~\ref{pr:spectral}). Let \(\dot f\) be a nonzero real
eigenvector for \(\delta\). It is the first variation of \(f\) along the
unstable manifold. Put
\[
 H=-h'\,(\dot f\circ h),
\]
which is the corresponding first variation of the inverse \(h\).
Here the variation is taken at a fixed argument, before any dilation is
applied. For instance \(\dot f(Q^jz)\) denotes the function \(\dot f\)
evaluated at \(Q^jz\). The scale \(q\) is not varied in any of the
dilations in the theorem below.

\begin{theorem}\label{th:four}
All the distinct entries of the following array are algebraically
independent over \(\mathbb C(z)\):
\begin{equation}\label{eq:array}
 \frac{d^i}{dz^i}f(Q^jz),\quad
 \frac{d^i}{dz^i}\dot f(Q^jz),\quad
 \frac{d^i}{dz^i}h(q^jz),\quad
 \frac{d^i}{dz^i}H(q^jz)
 \qquad (j\in\mathbb Z,\ i\ge0).
\end{equation}
Choosing \(n\) distinct indices \(j\) in each family and
\(0\le i\le\ell\) gives transcendence degree \(4n(\ell+1)\).
The sets of indices can differ between families.
\end{theorem}

Independence of an infinite array means independence of each
finite collection of entries with distinct indices, including the
family index.
The case of a single family and a single index in
Theorem~\ref{th:four} contains Theorem~\ref{th:hyper}.
We prove Theorem~\ref{th:hyper} first, in Section~\ref{sp:one},
because its proof is shorter and carries the main idea.
Theorem~\ref{th:dilation} in Section~\ref{su:dilations} allows arbitrary
dilations of \(f\): for distinct nonzero complex \(c_1,\dots,c_n\) the
functions \(f(c_1z),\dots,f(c_nz)\) are jointly differentially independent,
and so are \(\dot f(z)\) and \(\dot f(cz)\) for every \(c\ne0,1\).
Theorem~\ref{th:curves} there evaluates \(h\) along an arbitrary
algebraic curve.

\subsection{The free-scale family}

The second group of results concerns the dependence on the scale and
on the critical order. Collet, Eckmann and Lanford \cite{CEL} treat the
scale as a free parameter. For \(d\in\mathbb C\setminus\{0\}\) and a
complex parameter \(a\) consider the system
\[
 f(0)=1,\qquad f(1)=-a,\qquad f\bigl(f(aEt)^d\bigr)=-af(t),
\]
for a function \(f(t)=f(t;d,a)\) and a number \(E=E(d,a)\). Near
\(a=0\) it has a unique holomorphic solution with \(f(t;d,0)=1-t\) and
\(E(d,0)=1/d\) (Proposition~\ref{fs:germ}). At \(d=2\) and \(a=-q\) the
pair \((f,-q)\), with the profile \(f\) of this paper, is a solution,
with \(aE=Q\) and \(E=a\) (Section~\ref{fs:def}). We write
\(\partial_a\) and \(\partial_d\) for partial derivatives.

\begin{theorem}\label{th:freejoint}
Let \(d\) be a real number with \(d>1\), or a complex number that is
transcendental, or algebraic and irrational, or algebraic and nonzero
and mapped into \(p\mathbb Z_p\) by some embedding of \(\mathbb Q(d)\)
into \(\mathbb Q_p\) for some prime \(p\).
\begin{enumerate}
\item[(a)] The functions \(\partial_a^iE(d,a)\) and
\(\partial_a^if(t;d,a)\), \(i\ge0\), are algebraically independent over
\(\mathbb C(a,t)\).
\item[(b)] For every \(t_0\in\mathbb C\) transcendental over
\(\mathbb Q(d)\), the functions \(\partial_a^iE(d,a)\) and
\(\partial_a^if(t_0;d,a)\), \(i\ge0\), are algebraically independent
over \(\mathbb C(a)\).
\end{enumerate}
With \(d\) as a variable, the functions \(\partial_a^iE\) and
\(\partial_a^if(t)\), \(i\ge0\), are algebraically independent over the
field generated over \(\mathbb C(a,t)\) by the meromorphic functions of
\(d\) on any connected open subset of \(\mathbb C\setminus\{0\}\).
\end{theorem}

In particular, for every real \(d>1\) the scale \(E(d,a)\) satisfies no
algebraic differential equation in \(a\) over \(\mathbb C(a)\). The
hypothesis excludes only \(d=0\) and \(d=\pm1/n\), \(n\ge1\). At \(d=1\)
the solution is affine and (a) fails (Remark~\ref{fs:endpoint}).

For orders with a local prime the proof yields a statement about
orbit sums at the boundary of the \(p\)-adic domain of the family. Let
\(p\) be a prime and let \(d\) be algebraic, with an embedding of
\(\mathbb Q(d)\) into \(\mathbb Q_p\) that maps \(d\) into
\(p\mathbb Z_p\). Section~\ref{fs:local} continues the family over
\(\mathbb C_p\) through infinitely many weighted tori, and forms at
their limit a valued field \(\mathbb L\). It contains a field \(K\)
generated over \(\mathbb Q_p(\pi)\), \(\pi^{p-1}=p\), by the rescaled
parameter and the dilation \(aE\), which are independent, with the
Gauss valuation. It also contains the values of the rescaled profile
along the orbit of \(t=1\) under the dilation. For each nonzero integer
\(m\) we form the sum of these values weighted by the \(m\)-th powers
of the dilation, with Taylor terms subtracted when \(m<0\). These are
the orbit sums \(T_m\) of Definition~\ref{fs:Tdef}.

\begin{theorem}\label{th:orbit}
For distinct nonzero integers \(m\) prime to \(p\), and elements
\(\epsilon_m\in\mathbb L\) of nonnegative valuation, the elements
\(T_m+\epsilon_m\) are algebraically independent over \(K\).
\end{theorem}

The next result treats the scale as a function of both variables.
By Proposition~\ref{fs:germ}, \(E\) is holomorphic on a connected
neighborhood of \((\mathbb C\setminus\{0\})\times\{0\}\).

\begin{theorem}\label{th:mixed}
The partial derivatives \(\partial_a^i\partial_d^jE(d,a)\),
\(i,j\ge0\), are algebraically independent over \(\mathbb C(a,d)\).
\end{theorem}

Thus the scale satisfies no algebraic partial differential equation in
\(a\) and \(d\), of any order. Three consequences are proved in
Section~\ref{fs:moving}.

\begin{corollary}\label{co:mixed}
\begin{enumerate}
\item The functions \(\partial_a^i\partial_d^jE\), \(i,j\ge0\), are
algebraically independent over the field generated over
\(\mathbb C(a)\) by the meromorphic functions of \(d\) on any connected
open subset of \(\mathbb C\setminus\{0\}\).
\item For every transcendental \(d_0\), the functions
\(\partial_a^i\partial_d^jE(d_0,a)\), \(i,j\ge0\), are algebraically
independent over \(\mathbb C(a)\).
\item Let \(V=P\partial_a+R\partial_d\) with \(P,R\in\mathbb C(a,d)\)
and \(P\ne0\). Then the functions \(V^jE\), \(j\ge0\), are
algebraically independent over \(\mathbb C(a,d)\).
\end{enumerate}
\end{corollary}

For example, with \(h=d-1\), any finite selection of one of
\(\partial_a^jE\) and \(\partial_a^j\partial_hE\) for each \(j\) is
independent over the field generated by \(a\) and the meromorphic germs
in \(h\) at \(0\). At a transcendental order the first transverse
response \(\partial_dE\) and all its derivatives in \(a\) are
independent over \(\mathbb C(a)\). Part (3) applies in particular to
the fields \(P\partial_a+hQ\partial_h\) tangent to \(h=0\) with
\(P(a,1)\not\equiv0\).

At rational orders \(d\ge2\) the profile alone satisfies a stronger
statement. By Proposition~\ref{fs:germ} the profile and its derivatives
in \(a\) lie in \(\mathbb C[t][[a]]\), and the field
\(\mathbb C((a))(t)\) of rational functions in \(t\) over the formal
Laurent series in \(a\) lies in its field of fractions.

\begin{theorem}\label{th:relative}
Let \(d\ge2\) be rational. Then the functions \(\partial_a^if(t;d,a)\),
\(i\ge0\), are algebraically independent over \(\mathbb C((a))(t)\).
\end{theorem}

The coefficient field now contains every formal power series in \(a\),
in particular the scale and its derivatives. So Theorem~\ref{th:relative}
excludes every algebraic differential equation in \(a\) for the profile
whose coefficients are rational functions of \(a\), \(t\), the
scale and its derivatives.

Theorems~\ref{th:freejoint}--\ref{th:relative} complement
Theorem~\ref{th:hyper}. That theorem concerns \(f\) as a function of
\(t\) at the single parameter value \((d,a)=(2,-q)\). The new theorems
concern the dependence on \(a\) and \(d\) near \(a=0\), and neither kind
of statement implies the other. The spatial proof uses rescaled inverse
branches. The parameter proofs use orbit sums, poles of linearized
responses, or the semi-invariance of spatial jet relations under the
reduced substitution. None of the
six theorems says anything about the arithmetic nature of \(\delta\)
or of \(\alpha=1/q\). They concern functions, and every complex number
is a constant for them. The same holds for Theorems~\ref{th:dilation}
and~\ref{th:curves} below.

The germ at \(a=0\) does reach the fixed point. At \(d=2\) it continues
holomorphically to \(|a|<2/5\), and at \(a=-q\) it equals \((f,-q)\)
(Proposition~\ref{fs:real}). The value \(-q\) is a simple zero of
\(E(2,a)-a\), and the only one in \([0.399535,0.399536]\). This proof is
computer-assisted, and none of our theorems depends on it.

\subsection{Why the variation, and why these dilations}\label{su:dilations}

The families \(\dot f\) and \(H\) have a clear meaning.
Renormalization has a single unstable direction at its fixed point,
and \(\dot f\) spans it. A relation between \(f\) and \(\dot f\)
would be a relation, valid to first order, along the only direction in
which the fixed point is not attracting. Theorem~\ref{th:four}
shows that renormalization creates no hidden algebraic constraint
between the fixed point, its unstable deformation, and the inverses
of both. The variation is also where the proof needs a new idea.
The correspondences used for \(g\) must be deformed together with \(g\),
and some of them must move (Section~\ref{sp:moving}).

Only the dilations \(Q^j\) and \(q^j\) occur in Theorem~\ref{th:four}.
These are the dilations that the equation \eqref{eq:feig} itself produces.
Iterating the equation gives \(g^{\circ 2^k}(u)=q^kg(q^{-k}u)\).
It converts compositions of \(g\) into rescalings of \(g\) by powers
of \(q\). Our correspondences are built from this identity.
The tower identity supplies these correspondences at the tower scales.
A different argument treats arbitrary dilations.

\begin{theorem}\label{th:dilation}
\begin{enumerate}
\item[(a)] Let \(c_1,\dots,c_n\) be distinct nonzero complex numbers. Then the
functions
\[
 \frac{d^i}{dz^i}f(c_mz)\qquad(1\le m\le n,\ i\ge0)
\]
are algebraically independent over \(\mathbb C(z)\). For each
\(\ell\ge0\), those with \(i\le\ell\) generate a field of transcendence
degree \(n(\ell+1)\) over \(\mathbb C(z)\). In particular, for every
\(c\in\mathbb C\setminus\{0,1\}\) the functions \(d^if(z)/dz^i\) and
\(d^if(cz)/dz^i\), \(i\ge0\), are algebraically independent over
\(\mathbb C(z)\).
\item[(b)] For every \(c\in\mathbb C\setminus\{0,1\}\) the functions
\(d^i\dot f(z)/dz^i\) and \(d^i\dot f(cz)/dz^i\), \(i\ge0\), are
algebraically independent over \(\mathbb C(z)\).
\end{enumerate}
\end{theorem}

The case \(n=2\), \(c_1=1\), \(c_2=c\) of part (a) is the statement on one
arbitrary dilation \(f(cz)\). When all \(c_m\) lie in \(Q^{\mathbb Z}\), part
(a) is contained in Theorem~\ref{th:four}, and so is part (b) for
\(c\in Q^{\mathbb Z}\). The excluded values are genuine exceptions. For
\(c=1\) the two functions coincide, and for \(c=0\) the second one is
constant. The theorem includes all negative and nonreal scales, and finite
sets of scales in different cosets of \(Q^{\mathbb Z}\).

The proof compares domains. Write \(c=\kappa^2\). Then \(f(x^2)=g(x)\)
and \(f(cx^2)=g(\kappa x)\) are holomorphic on \(\Omega\) and on
\(\kappa^{-1}\Omega\), where \(\Omega\) is the maximal domain of \(g\).
We show that \(\kappa\Omega=\Omega\) only for \(\kappa=\pm1\). The case
\(c=-1\), where \(\kappa=i\), needs an explicit real estimate. After
exchanging the two functions if necessary, a relation continues along a path
from zero to a boundary point of \(\Omega\) at which the other function is
holomorphic. There it gives a differential equation for \(g\) on the
component reached by the path. We exclude the equation using long words in
two inverse branches of \(G(x)=g(qx)\). Their jets determine any holomorphic
test germ at the limiting jet. Here \(\kappa\) is replaced by its inverse if
the columns are exchanged, as in the proof. The equation is known only on
that component, so one inverse branch of an iterate of \(G\), chosen along
the path, carries the words into it.

For several scales we take the component of the intersection of the domains
\(\kappa_m^{-1}\Omega\) that contains zero. We choose a boundary point of it
that lies outside as few of these domains as possible. If it lies outside only
one of them, the argument above applies. If it lies outside two of them, we
normalize these to \(\Omega\) and \(\kappa^{-1}\Omega\). A periodic inverse
branch of an iterate of \(G\) then has its fixed point on the boundary of both.
We compare inverse charts from the two domains near the tip of the
quadratic-like restriction. A rigidity property of the basin forces two of
these charts to coincide. Properness of \(g\) then gives
\(g(\kappa x)=c_0g(x)^t\) for a constant \(c_0\) and an integer \(t\ge1\),
which the case of two scales excludes. For the variation, the inverse branches
of \(G\) act by affine maps on the pairs \((y,\Psi(y))\), where \(\Psi\) is the
normalized variation of Section~\ref{sp:inverse}. The expanding eigenvalue
excludes a common invariant graph of these maps. The resulting words with continuous scales have full jet rank.
Interpolation transfers an identity for the discrete inverse words to
those continuous parameters.

The same words give a result for the inverse \(h\) along arbitrary algebraic
curves. By Section~\ref{sp:geometry}, \(h\) is univalent on the slit plane
\[
 V=\mathbb C\setminus\bigl((-\infty,q^{-1}]\cup[q^{-2},\infty)\bigr).
\]

\begin{theorem}\label{th:curves}
Let \(\mathsf C\subset\mathbb C^n\) be an irreducible complex algebraic curve
with coordinate functions \(z_1,\dots,z_n\), and let \(\mathsf X\) be its
smooth projective model. Take germs at a point of \(\mathsf X\) at which every
\(z_i\) is finite with value in \(V\). Let \(s\) be the number of distinct
nonconstant functions among the \(z_i\), and keep one representative of each.
Then, for every \(\ell\ge0\), the \(s(\ell+1)\) germs \(h^{(j)}(z_i)\),
\(0\le j\le\ell\), are algebraically independent over \(\mathbb C(\mathsf X)\).
In particular
\[
 \operatorname{trdeg}_{\mathbb C}\mathbb C\bigl(z_i,h(z_i):1\le i\le n\bigr)=1+s,\qquad
 \operatorname{trdeg}_{\mathbb C}\mathbb C\bigl(h(z_i):1\le i\le n\bigr)=s,
\]
and the Zariski closure of the image of the germ under \((h,\dots,h)\) is the
affine subspace defined by the constant outputs and the equalities between
repeated coordinates. It is a curve exactly when \(s=1\).
\end{theorem}

For plane curves the only exceptions are the diagonal and the horizontal and
vertical lines (Corollary~\ref{cv:plane}). For \(c\in\mathbb C^\times\) and
\(b\in V\), the germs of \(h(z)\) and \(h(cz+b)\) at \(z=0\) are
algebraically independent unless \((c,b)=(1,0)\). Theorem~\ref{th:curves} has
the shape of an Ax--Schanuel theorem. Ax's theorem \cite{Ax} bounds from below
the transcendence degree of the exponential function at arbitrary inputs. For a nonexceptional polynomial, the author proved an inverse B\"ottcher-coordinate result for meromorphic inputs on a connected surface, with nonspecial outputs, a common point in the chart domain, and each input attaining modulus greater than one somewhere on the surface \cite[Theorem~1.1]{AxSchanuel}. In
Theorem~\ref{th:curves} every nonconstant coordinate has a pole on the compact
curve, and its continuations pass around the square-root points \(q^{-m}\) of
\(h\), which accumulate at infinity. The proof must exclude a relation among
many outputs that no pair of outputs sees. The continuation jets of a single class of inputs \(z,qz,q^2z,\dots\)
must form a Zariski dense set, and the other classes must be moved out of
the way without disturbing that class.

The analogous problem for uniformizers of genus zero Fuchsian groups is
treated by Casale, Freitag and Nagloo \cite{CFN}.
Independence of dilates of a different class of functions, with
countably many exceptional scales, is proved by Helminen
\cite{Helminen}.
Those objects have no functional equation of the present kind.

\subsection{Earlier work}

Feigenbaum \cite{clFeigenbaum78,clFeigenbaum79} and
Coullet and Tresser \cite{clCoulletTresser} introduced renormalization
to study the accumulation of period doublings.
Feigenbaum credits Cvitanovi\'c for the exact functional equation
\cite[p.~46]{clFeigenbaum78}.
Lanford \cite{clLanford} gave a computer-assisted proof of existence
and hyperbolicity in a normalized space.
Collet, Eckmann and Lanford \cite{CEL} proved existence and
hyperbolicity for critical orders close to one. Their construction
treats the scale as an auxiliary free parameter, and the family of
Sections~\ref{fs:family}--\ref{fs:moving} is built on this device. Epstein \cite{clEpstein} gave an
analytic construction.
Epstein and Lascoux \cite{EpsteinLascoux} studied the analytic
continuation of the fixed point through its inverse, which is
a Herglotz function.
Sullivan \cite[Theorem 2 and Corollary 1]{clSullivan} proved convergence
and uniqueness for the limiting map. McMullen
\cite[Theorems 7.16 and 9.21]{clMcMullen} proved rigidity and
exponential convergence in the stationary setting. Lyubich
\cite[Theorems 6.3 and 6.6]{clLyubich} established hyperbolicity,
with one expanding direction for quadratic-like germs modulo
rescaling. Buff \cite{Buff} described the analytic continuation of
the fixed point through its interpretation as a linearizing map.
Eaton \cite{EatonSpectrum} reports a formal proof in Lean of existence
and hyperbolicity in a weighted Taylor space. He distinguishes the
spectrum on the normalized tangent space from that on the full
coefficient space. The same distinction enters Section~\ref{se:normal}.

Differential algebraicity of solutions of functional equations has a
long history. Ritt \cite{Ritt26} proved that a Poincar\'e function
\(\mathcal P\) of a rational map \(R\), defined by
\(R(\mathcal P(t))=\mathcal P(qt)\) with \(|q|>1\),
is differentially algebraic only in a short list of exceptional
cases. In all other cases it is hypertranscendental.
Di Vizio and Fernandes \cite{DiVizioFernandes} give a Galoisian proof.
Becker and Bergweiler \cite{BeckerBergweiler} classify the
differentially algebraic Schr\"oder, Poincar\'e and B\"ottcher
conjugacies of rational maps. Fernandes \cite{Fernandes} surveys this
line. Aschenbrenner and Bergweiler \cite{AschenbrennerBergweiler}
prove that the iterative logarithm of a nonlinear entire function is
not differentially algebraic over the entire functions. Adamczewski, Dreyfus and Hardouin
\cite[Theorem 1.2]{ADH} prove a dichotomy for solutions of linear
difference equations, including equations with a dilation.
Pakovich \cite{Pakovich} describes algebraic, not differential,
dependences between Poincar\'e functions of different rational maps.

None of these results applies to \(f\). Put
\(\varphi(y)=\sqrt{h(qy)}\). Near \(y=1\) the equation \eqref{eq:feig} is equivalent to
\[
   h(\varphi(y))=Q\,h(y),
\]
with the branch of the square root equal to \(1\) at \(y=1\).
Thus \(h\) is the Koenigs linearizer of \(\varphi\) at its fixed point
\(y=1\), where \(\varphi'(1)=Q\).
Equivalently, \(f(Qt)=\varphi(f(t))\), so \(f\) is the Poincar\'e function
of the local inverse of \(\varphi\). The map \(\varphi\) is defined from
\(h\) itself, and it is not rational: \(h\) has a square root branch
point at each \(q^{-j}\), \(j\ge1\) (Section~\ref{sp:geometry}).
The theorems for rational maps do not apply.
The equation is nonlinear and not autonomous, since the unknown is both
the outer map and the inner argument. A linear difference equation
\cite{ADH} is not available either.

There is a conceptual framework for results of this kind.
The local self-correspondences of a differentially algebraic
function are constrained by one differential equation. This is the
principle behind the Galois groupoids of Malgrange \cite{Malgrange} and
Casale \cite{Casale}. Lemma~\ref{sp:coherent}
is an elementary form of it, and we do not use that theory. The new point is to
produce enough self-correspondences of \(g\) to exhaust the jet space.
In this respect the argument is close to the proof of Ax--Lindemann--Weierstrass
theorems with derivatives \cite{CFN}.

We found no earlier claim that the Feigenbaum function, or the fixed
point of any renormalization operator, is hypertranscendental.

\subsection{Ideas of the proof}

The equation gives exact coincidences between branches of iterates.
To exclude a differential relation we must produce enough branches
to vary an arbitrary finite jet, and, for Theorem~\ref{th:four},
we must separate the motion of these branches along the unstable
direction. We use three ideas.
\begin{enumerate}
\item A critical point of a correspondence gives a nonzero
Jacobian for a sequence of rescaled inverse branches.
Section~\ref{sp:one} uses this to prove Theorem~\ref{th:hyper}.
The same Jacobian enters the proof of Theorem~\ref{th:four}.
\item A change of coordinate fixes the dilation to first order.
One inverse branch must then move (Lemma~\ref{sp:motion}).
Interlacing it with the ramified correspondence, and averaging
over roots of unity in the scaling ratios, separates the jets of the
variation from those of the fixed map (Proposition~\ref{sp:density}).
\item The inverse and the forward families are handled in turn.
We peel off one composition factor at a time. The forward jets are
placed in the coefficient field for the inverse family, so that
the two families are independent jointly.
\end{enumerate}
For the free-scale family we use three further ideas.
\begin{enumerate}
\setcounter{enumi}{3}
\item Over \(\mathbb C_p\), with \(d\in p\mathbb Z_p\), the family
continues through infinitely many weighted tori, along which
differential identities persist. At the end, translating the parameter
makes the Taylor coefficients of the scale congruent to orbit sums of
the profile. Frobenius multiplies the weights of these sums by \(p\) in a pattern
that no polynomial relation can follow (Theorem~\ref{th:orbit} and
Proposition~\ref{fs:extract}).
\item At primes where \(d^p\) reduces to a conjugate \(e\ne d\), the
complete blocks of \(p\) factors in \(\binom dn\) turn the scale into a
free parameter. After exchanging this parameter with the dilation, the
same device produces a linearized equation with infinitely many
poles, one for each \(n\ge2\), with explicitly nonzero residues
(Propositions~\ref{fs:firstop} and \ref{fs:secondop}).
\item At a rational order \(d=m/n\ge2\), write \(a=\varpi^{m-n}\) and
\(z=\varpi^mt\). The substitution \(t\mapsto f(xt)^d\) maps
\(\partial_a\) to a second, independent derivation, so a relation among
parameter jets gives one among spatial jets. Modulo \(\varpi\) the
substitution becomes the polynomial \((-z/2+z^2/16)^2\) if \(d=2\), whose
B\"ottcher coordinate is hypertranscendental by Becker and Bergweiler
\cite{BeckerBergweiler}, and a monomial if \(d>2\), whose first
correction has a simple pole. Either fact excludes the spatial relation
(Theorem~\ref{th:relative}).
\end{enumerate}
For Theorem~\ref{th:dilation} we use two more ideas.
\begin{enumerate}
\setcounter{enumi}{6}
\item No homothety other than \(\pm1\) preserves \(\Omega\)
(Lemmas~\ref{dl:rotation}--\ref{dl:quarter}). After exchanging the two
functions and replacing \(\kappa\) by \(\kappa^{-1}\) if needed, a relation
continues to a boundary point where the second function is holomorphic. Near that point it is a differential equation for
\(g\), known on one component of the domain. An inverse branch of an iterate
of \(G\), selected where a path in that component crosses a fixed contour,
carries a connected set containing all long inverse words into the component
(Lemmas~\ref{dl:access} and \ref{dl:connected}). The jet uniqueness test for these words
excludes the equation (Lemmas~\ref{dl:jettest} and \ref{dl:noeq}).
\item A boundary point of the common domain of several dilates may lie outside
two of them at once. Then inverse charts from the two domains are compared near
the tip of the quadratic-like restriction. Maps that preserve membership in the
basin along every path from a fixed point near the tip, and tend to the
identity, are eventually the identity (Lemma~\ref{dl:discrete} below). Hence two
charts coincide, and properness of \(g\) turns this into a power relation
between \(g(x)\) and \(g(\kappa x)\). For the variation, the full rank of the
affine action of the words rests on the absence of an invariant graph, which
the expanding eigenvalue provides (Lemmas~\ref{dl:nograph} and
\ref{dl:affrank} below).
\end{enumerate}
For Theorem~\ref{th:curves} we use a last idea.
\begin{enumerate}
\setcounter{enumi}{8}
\item The words, shifted by a power of \(q\), make the discrete continuation
jets of a single class of inputs \(z,qz,\dots\) Zariski dense
(Lemma~\ref{cv:class}). Different classes are separated by the square-root
points \(q^{-m}\) of \(h\). A class whose set of such points on the curve is
minimal can be held fixed while meridians around these points move the others
onto large disks (Lemmas~\ref{cv:meridian} and \ref{cv:marks}).
\end{enumerate}

\subsection{Organization and notation}

Section~\ref{se:normal} gives the real estimates and the spectral
facts that we need.
The proof of Lemma~\ref{le:real} uses only the functional equation and the
Herglotz representation of the inverse. No numerical value of
\(q\) or \(\delta\) is imported. The inequalities used later are
\(a<11/25\) (Lemma~\ref{le:real}), and \(1/a<\delta<1/Q\)
(Proposition~\ref{pr:spectral}), both proved there.
Sections~\ref{sp:geometry} and \ref{sp:one} give the continuation
domains and the proof of Theorem~\ref{th:hyper}.
Sections~\ref{sp:moving}--\ref{sp:forward} prove
Theorem~\ref{th:four}. Section~\ref{fs:family} defines the free-scale
family and gives the descent and specialization steps for
Theorem~\ref{th:freejoint}. Its last subsection proves
Proposition~\ref{fs:real}, the continuation to the fixed point, with
computer-assisted inequalities that are listed there. Its local-prime
and algebraic irrational cases are proved in Sections~\ref{fs:local}
and \ref{fs:moving}. These sections also prove
Theorems~\ref{th:orbit} and \ref{th:mixed} and
Corollary~\ref{co:mixed}. Section~\ref{fs:relative} proves
Theorem~\ref{th:relative}. Section~\ref{dl:sec} proves
Theorem~\ref{th:dilation}, and Section~\ref{cv:sec} proves
Theorem~\ref{th:curves}. Section~\ref{se:end} collects remarks.

The following symbols keep one meaning throughout
Sections~\ref{se:intro}--\ref{sp:forward}, except that in
Theorems~\ref{th:freejoint}--\ref{th:relative} the letter \(a\) is a
variable. At \(d=2,\ a=-q\) the system has the physical fixed point
as a solution. The local
letters of the proof of Lemma~\ref{le:real} are not listed.
Sections~\ref{fs:family}--\ref{fs:relative} use their own notation,
introduced there. Sections~\ref{dl:sec} and~\ref{cv:sec} use the notation of
Sections~\ref{se:intro}--\ref{sp:forward} together with letters
introduced there.
\begin{center}
\small
\begin{tabular}{ll}
\(q,\ a=-q,\ Q=q^2\) & scale, its modulus, and its square\\
\(\alpha=1/q\) & Feigenbaum's constant, \(-2.5029\ldots\)\\
\(\delta,\ r=\delta^{-1}\) & unstable eigenvalue and its inverse\\
\(\theta=\log r/\log|q|\) & ratio of exponents in Proposition~\ref{sp:density}\\
\(\lambda(t)=Qt,\ \sigma(t)=f(Qt)^2\) & the two argument maps of the linearized equation\\
\(\mathcal L,\ \mathcal R\) & derivatives of the return at fixed scale and normalized\\
\(\beta=-h'(1)\) & a derivative of the inverse\\
\(\nu\) & Herglotz measure of \(h\)\\
\(\gamma\) & contraction rate in \eqref{eq:test}\\
\(\eta=v(1)\) & variation of the scale \(q\)\\
\(V,\ U_m,\ K,\ \Omega,\ \mathcal J\) & domains of Section~\ref{sp:geometry}\\
\(S\) & a self-correspondence \(g\circ S=g\) (or \(G_s\circ S_s=G_s\))\\
\(A\) & a map used as a link in a chain of correspondences\\
\(\chi,\ P_s=P+s\dot P\) & ramified and moving correspondences\\
\(\Lambda_m\) & the restriction of \(g^{\circ m}\) (or \(p_s^{\circ m}\)) to \(U_m\)\\
\(\mathcal M_0,\ \mathcal M_{\mathbb R}\) & coefficient fields\\
\(\operatorname{jet}_\ell\) & derivatives through order \(\ell\), including order zero
\end{tabular}
\end{center}
Our maps \(\lambda(t)=Qt\) and \(\sigma(t)=f(Qt)^2\) are the maps \(A\) and \(S\), respectively, in the resolvent paper \cite[Section~2]{Resolvent}; the inverse paper writes \(S_*=\sigma\) at the physical solution \cite{Inverse}. The letters \(S\) and \(A\) in the table above denote correspondences.
\section{The real fixed point and the expanding direction}\label{se:normal}

The proofs below use the real solution through two kinds of fact.
We need the continuation domains of Section~\ref{sp:geometry}, and we
need the unstable eigenvector \(\dot f\) of the renormalization
derivative, together with two inequalities on its eigenvalue.
Both argument maps in the linearized equation take a common complex
neighborhood strictly inside itself. The two contraction factors used
in Section~\ref{sp:moving} satisfy
\begin{equation}\label{eq:scales}
                    Q<r<a,\qquad r=\delta^{-1},\qquad a=-q .
\end{equation}
The space on which the derivative acts matters for the spectrum, so we
record the estimates. Every bound that we use is derived here from
\eqref{eq:feig} and the Herglotz representation of the inverse
(Lemma~\ref{le:real} and Proposition~\ref{pr:spectral}).
No external numerical enclosure of \(q\) or \(\delta\) is imported.

\subsection{Real bounds}

We take the real period-doubling fixed point of quadratic type
\cite[Theorem 6.6]{clLyubich}. Its inverse is described in
\cite[Definition 7 and Theorems 3 and 4]{Buff}.
Section~\ref{sp:geometry} describes the continuation domains.
Here we need only that \(h\) is univalent off the two real rays
ending at \(-1/a,1/a^2\) and maps the upper half-plane into the lower
half-plane. The real branch is decreasing, with
\[
        h(1)=0,\qquad h(-a)=1,\qquad h'(-a)=-2a .
\]
The last equality follows by differentiating \(f(\sigma(t))=qf(t)\)
at zero, where \(\sigma(t)=f(Qt)^2\) as in \eqref{eq:T} below.
Also \(g(qx)\) cannot vanish on \([-1,1]\), since
\(|qg(x)|<1=g(0)\) there. Thus \(g(a)>0\).
By the Herglotz representation of Epstein and Lascoux
\cite{EpsteinLascoux} there is a finite positive measure
\(\nu\) such that
\begin{equation}\label{eq:pick}
        h(y)=h(0)-\int_{-a}^{a^2}\frac{y}{1-ty}\,d\nu(t).
\end{equation}
For a direct derivation apply Cauchy's formula to
\((h(y)-h(0))/y\) on the cut plane. The large circle contributes
nothing in the limit since \(h\) is bounded. The boundary difference
is \(2i\operatorname{Im}h(x+i0)/x\). Thus \(\nu\) is the image under
\(x\mapsto1/x\) of \(-\operatorname{Im}h(x+i0)\,dx/(\pi x^2)\)
on the two rays.

The next lemma contains the only place where the size of \(a\) enters.
Its idea is as follows. The representation \eqref{eq:pick} gives an
upper and a lower bound for \(h\) in terms of \(a\) alone. The
fixed point equation at \(x=1\) gives \(h(\sqrt{h(a^2)})=a^2\).
Inserting the two bounds produces an inequality in \(a\). This
inequality fails for \(a\ge 11/25\), by the sign of an explicit
polynomial of degree 11.

\begin{lemma}\label{le:real}
We have \(a<11/25\). On \([0,1]\) the function \(\sigma\) is strictly
convex, \(\sigma(1)>Q\), and \(Q<|\sigma'(t)|<1\).
\end{lemma}

\begin{proof}
Subtract the value of \(h\) at 1. Weight \(\nu\) by
\((1+a)/((1-t)(1+at))\) to obtain a probability measure.
For \(s=t/(1+at)\) this gives
\[
 h(y)=\frac{1-y}{1+a}\,\mathbb E\frac1{1-s(y+a)},\qquad
 l=-\frac a{1-a^2}\le s\le u=\frac{a^2}{1+a^3}.
\]
Differentiation at \(-a\) gives \(\bar s=\mathbb E s=(1+a)^{-1}-2a\).
For \(0\le y\le 1\) the integrand is convex in \(s\).
Evaluating at \(\bar s\) gives a lower bound. Interpolation between \(l,u\)
gives an upper bound. In particular, with
\[
 \Theta=1-a+2a^2+2a^3,\quad
 \Xi=(\bar s-l-u)(1-a)(1+a^3),\quad \Pi=(1-a)(1+a^3)+a\Xi,
\]
we have
\[
 h(a^2)\ge (1-a)/\Theta,\qquad
 h(y)\le U(y)=\frac{(1-y)(\Pi+\Xi y)}{(1+ay)(1-a^2y)}.
\]
The equation at \(x=1\) gives \(g(g(a))=a^2\), and \(g(a)=f(a^2)>0\).
Hence \(g(a)=\sqrt{h(a^2)}\) and
\(h(\sqrt{h(a^2)})=h(f(a^2))=a^2\). Since \(h\) decreases,
\begin{equation}\label{eq:chord}
                  a^2\le U\bigl(\sqrt{(1-a)/\Theta}\bigr).
\end{equation}

We now show that \eqref{eq:chord} fails for \(11/25\le a<1\).
Put
\[
 E=(a^2-\Pi)\Theta+(\Xi-a^5)(1-a),\qquad F=a^2(a-a^2)+\Pi-\Xi .
\]
Clearing the positive denominators, the left side of \eqref{eq:chord}
minus the right side has the sign of
\[
 \Phi(a)=E+F\sqrt{\Theta(1-a)} .
\]
We must show \(\Phi>0\) on \([11/25,1)\).
Let \(\widetilde\Phi=E-F\sqrt{\Theta(1-a)}\). Then
\(\Phi\widetilde\Phi=E^2-F^2\Theta(1-a)\).
Substitute \(a=(11+x)/(25+x)\), so that \(x\) increases from \(0\) to
\(\infty\) as \(a\) increases from \(11/25\) to \(1\).
Expansion gives
\[
 E^2-F^2\Theta(1-a)=\frac{a^3(1-a^2)^2}{(25+x)^{11}}\,\Gamma(x),
\]
where
\begin{align*}
 \Gamma(x)={}&36x^{11}+4468x^{10}+211132x^9+2888428x^8\\
        &-154819528x^7-9442272616x^6-252702095800x^5\\
        &-4055930112664x^4-40526939220956x^3\\
        &-236809217502348x^2-646383370549124x-204784794912724 .
\end{align*}
The prefactor is positive. The coefficients of \(\Gamma\) have exactly one
sign change. By Descartes' rule \(\Gamma\) has exactly one positive zero
counted with multiplicity, so this zero is simple and \(\Gamma\) changes
sign there.

We check the two ends. At \(x=0\), that is \(a=11/25\), we have
\(F=144916772/244140625>0\) and \(\Gamma(0)<0\). Thus
\(E^2<F^2\Theta(1-a)\), so \(|E|<F\sqrt{\Theta(1-a)}\) and
\(\Phi>0\). As \(a\to1\) we have \(E=12(1-a)+O((1-a)^2)\)
and \(F=O(1-a)\), so \(\Phi=12(1-a)+O((1-a)^{3/2})>0\).
Suppose \(\Phi\) vanished somewhere in between. Every zero of
\(\Phi\) is a zero of \(\Gamma\), so the only possible zero is the
simple zero \(a_0\) of \(\Gamma\). At \(a_0\) the functions \(\Phi\) and
\(\widetilde\Phi\) cannot both vanish, for then \(E=F=0\) and
\(\Gamma\) would vanish to order two. Hence \(\widetilde\Phi\) has constant sign near
\(a_0\), and \(\Phi\) changes sign at \(a_0\), because
\(\Phi\widetilde\Phi\) does. But \(\Phi\) is positive at both ends of the interval and
has no other zero. A continuous function with a single zero where
it changes sign cannot have equal signs at both ends. Therefore \(\Phi>0\) throughout.
This contradicts \eqref{eq:chord} for \(a\ge11/25\), and proves
\(a<11/25\).

Now \(\sigma(1)=h(a^2)\ge (1-a)/\Theta>Q\).
Put \(\beta=-h'(1)\). The endpoint bounds on \(s\) yield
\[
       2Q<\frac{1-a}{1+a}\le \beta\le\frac{1-a+a^2}{1-a^2}<1 .
\]
The derivative kernels in \eqref{eq:pick} give
\[
 |h'(Q)|\ge 2a\left(\frac{1-a^2}{1+a^3}\right)^2>2Q,\qquad
 \frac{h''(y)}{h'(y)}\le\frac{2Q}{1-Q}<1\quad (0\le y\le1).
\]
For the first inequality minimize \((1+at)/(1-Qt)\) at \(-a\).
For the second take the weighted mean of \(2t/(1-ty)\).
The inverse of \(\sigma\) is \(h(\sqrt{x})/Q\) on its range.
It decreases and has strictly positive second derivative by the
last bound. The same holds for \(\sigma\). Thus
\[
 Q<|h'(Q)|/2=|\sigma'(1)|\le |\sigma'(t)|\le |\sigma'(0)|=2Q/\beta<1 .
\]
\end{proof}

\subsection{The derivative in two coordinates}

The renormalization derivative acts on functions of \(t\).
We use it in two forms. The first, \(\mathcal L\), holds the scale
\(q\) fixed. The second, \(\mathcal R\), is the true derivative of the
normalized return \(\mathcal N\). The second has the unstable eigenvector, and
the first is convenient for estimates.

Take a sufficiently thin open neighborhood \(\Delta_0\) of \([0,1]\)
of constant Euclidean width. Put
\begin{equation}\label{eq:T}
  \lambda(t)=Qt,\qquad \sigma(t)=f(Qt)^2,\qquad
  (Tw)(t)=\frac{w(\lambda(t))}{Q}+\frac{w(\sigma(t))}{\sigma'(t)} .
\end{equation}
Both \(\lambda\) and \(\sigma\) carry \(\overline{\Delta_0}\)
into \(\Delta_0\). Indeed their derivatives have modulus less than one
there, by Lemma~\ref{le:real}.
Compare each point with a nearest point of the interval.
We can also require \(f'\) and \(\sigma'\) to have no zero on
\(\overline{\Delta_0}\). Use the space \(\mathcal X\) of continuous
functions on \(\overline{\Delta_0}\) holomorphic in \(\Delta_0\),
with the uniform norm.
The two summands of \(T\) are compact by the normal family theorem.

Let \(\mathcal L\) be the derivative of the profile return with
\(q,Q\) held fixed. Write \(\mathcal R\) for the derivative on the
normalized space \(\mathcal X_0=\{w\in\mathcal X:w(0)=0\}\), allowing
\(q=f(1)\) to vary. Then
\begin{align}
  \mathcal Lw(t)&=q^{-1} w(\sigma(t))+
       \frac{f'(t)}{Q f'(Qt)}w(Qt),&
  \mathcal L(f' w)&=f'Tw, \label{eq:frozen}\\
  \omega(t)&=f(t)-2t f'(t),&
  \mathrm{Pr}\,w&=w-w(0)\omega,\qquad
  \mathcal R=\mathrm{Pr}\,\mathcal L|_{\mathcal X_0}. \label{eq:project}
\end{align}
Indeed \(f'(\sigma)\sigma'=qf'\). This gives \eqref{eq:frozen} by the chain rule.
The family \(c f(t/c^2)\) solves the equation at fixed \(q\).
Thus \(\mathcal L\omega=\omega\), with \(\omega(0)=1\).
The variation of the scale contributes \(-w(1)\omega/q\).
This is precisely the correction in \eqref{eq:project}.
Hence \(\mathcal L\) has diagonal blocks \(1,\mathcal R\) for
\(\mathcal X=\mathbb C\omega\oplus\mathcal X_0\).

\begin{proposition}\label{pr:spectral}
The only eigenvalue of \(\mathcal R\) of modulus at least one is the
simple positive expanding multiplier \(\delta\) of renormalization.
Consequently \(T\) has this same simple multiplier and an additional
simple eigenvalue \(1\) on the line spanned by \(\omega/f'\).
The bounds \eqref{eq:scales} hold.
The eigenfunction of \(T\) for \(\delta\) can be taken positive on
\([0,1]\), lying in the cone of nonnegative decreasing functions, and the
spectral projection of the constant function \(1\) at \(\delta\) is
nonzero.
\end{proposition}

\begin{proof}
\emph{Comparison of normalizations.}
Lyubich's hyperbolicity theorem concerns the renormalization operator on
quadratic-like germs modulo affine conjugacy
\cite[\S5.3, Theorems 6.3 and 6.6]{clLyubich}.
We use the following dictionary.
A germ \(G\) with a simple critical point at zero is conjugated
to a germ with critical value one by \(G\mapsto c^{-1}G(c\,\cdot)\)
with \(c=G(0)\), and by no other dilation.
Hence the slice of even germs with \(G(0)=1\) is an analytic section of
the quotient of the even germs near the fixed map, and its tangent space is the set of
even germs vanishing at zero. Lyubich normalizes the quadratic
coefficient instead. The two normalizations differ by
\(G(x)\mapsto cG(x/c)\), which divides the quadratic coefficient
by \(c\) and multiplies the critical value by \(c\).
Both normalizations are analytic near the fixed map.
On the slice the renormalization of \(G\) is the restriction of
\(G^{\circ2}\) rescaled by \(G(1)\), because the second critical value is
\(G(1)\). For \(G(x)=F(x^2)\) this is \(\mathcal N(F)\).
Thus the derivative of Lyubich's operator, restricted to even germs, is
conjugate to the derivative of \(\mathcal N\) on germs near the filled
Julia set,
and they have the same spectrum.
There are two distinct function spaces. Lyubich's germs live on a
neighborhood of the filled Julia set, which contains \([-1,1]\).
Our space \(\mathcal X_0\) consists of functions of \(t=x^2\) on the
neighborhood \(\Delta_0\) of \([0,1]\). We compare them below by testing on
polynomials. Eaton's formal development \cite{EatonSpectrum} also
separates the normalized tangent space from the full coefficient space.

Everything here concerns even perturbations. The expanding vector
is even. Indeed the renormalization of a map with a simple critical
point at zero has zero linear term. For an arbitrary perturbation
\(u\) of the even map \(g\), the odd part of the derivative of
the return is
\[
      q^{-1}g'(g(qx))u_{\rm odd}(qx).
\]
If the odd part of an expanding eigenvector starts in degree \(m\),
then \(m\ge3\), and \(g'(1)=1/q\) gives the multiplier \(q^{m-2}\),
which has modulus less than one. This is impossible.
Restriction of the expanding vector therefore
gives the eigenvalue \(\delta\) on \(\mathcal X_0\) after decreasing the
width of \(\Delta_0\).

\smallskip
\emph{The converse comparison.}
A polynomial
\(w(t)\) vanishing at zero gives the perturbation \(w(x^2)\)
on a neighborhood of the filled set. On such a neighborhood an iterate
of renormalization acts analytically on a Banach space and has compact
derivative \cite[pp.~373--374]{clLyubich}. Its stable part contracts
exponentially. For each fixed \(t\in[0,1]\) this gives
\begin{equation}\label{eq:test}
    (\mathcal R^j w)(t)=\delta^j c(w)\dot f(t)+O_{w,t}(\gamma^j),
                 \qquad 0<\gamma<1 .
\end{equation}
Indeed take the derivative of that iterate on its expanding line and
its stable complement. For the finitely many remaining steps use
analyticity on a smaller neighborhood, then evaluate at \(\sqrt t\).
This also justifies the two changes of normalization. On the real
interval the iterates agree with \eqref{eq:project} by the chain rule.

Polynomials vanishing at zero are dense in \(\mathcal X_0\).
One can first shrink the argument toward the center of the interval,
then approximate on the convex closure by polynomials and subtract the
value at zero. Evaluations on the interval separate vectors.
For a compact operator every nonzero spectral point yields a pole of
the resolvent. Test the principal parts of \((I-z\mathcal R)^{-1}\)
first on these polynomials and then by such evaluations. By
\eqref{eq:test} all principal parts in \(|z|\le1\) vanish except a
simple one at \(1/\delta\), with image in \(\mathbb C\dot f\).
Density and separation give the same statement for the operator.
This proves the spectral assertion, including algebraic simplicity.

\smallskip
\emph{Bounds on \(\delta\).}
Use the cone of nonnegative decreasing real
functions on the interval, as in
\cite[Lemmas 3.2, 3.4 and 4.1]{EckmannEpstein}.
For \(w\) in this cone, \(Tw\ge0\) since \(\sigma(t)>Qt\) and
\(|\sigma'(t)|>Q\). Moreover
\[
 (Tw)'(t)=w'(Qt)+w'(\sigma(t))-
                 \frac{\sigma''(t)w(\sigma(t))}{\sigma'(t)^2}\le0 .
\]
Thus
\[
 \frac{1-\beta/2}{Q}\,w(0)\le
         (Tw)(0)=\frac{w(0)-(\beta/2)w(1)}{Q}\le\frac{w(0)}{Q},
       \qquad \beta=-h'(1).
\]
Iterating the lower bound on the constant function \(1\) gives
\(\delta\ge(1-\beta/2)/Q>1/(2Q)>1/a\).
The last inequality is \(a>2Q=2a^2\), that is \(a<1/2\), which holds
by Lemma~\ref{le:real}.
The spectral projection of \(1\) at \(\delta\) is nonzero since
the other spectral points have modulus at most one. It belongs to the
cone as the limit of \(\delta^{-j}T^j1\). Denote it by \(w_*\).
Then \(w_*(1)>0\). Otherwise \((Tw_*)(1)=0\) forces \(w_*(Q)=0\)
by the strict inequality \(|\sigma'(1)|>Q\). The eigenfunction would vanish
on \([Q,1]\), contrary to analyticity. Evaluation at zero now gives
\(\delta<1/Q\).
\end{proof}

Fix a nonzero real vector \(\dot f\) on this expanding line of \(\mathcal R\).
We shall use
\[
    v(x)=\dot f(x^2),\qquad \eta=v(1),\qquad
    H(y)=-\dot f(h(y))h'(y).
\]
The last equality is the first variation of the inverse.
Writing \(g_s=g+sv,\ q_s=q+s\eta\), the eigenvector equation is
\begin{equation}\label{eq:vary}
             g_s^{\circ2}(q_s x)=q_s g_{\delta s}(x)\pmod {s^2}.
\end{equation}
In particular \(v(0)=0\). Only the internal normalization in
\eqref{eq:vary} varies. All arguments of the four families in
Theorem~\ref{th:four} remain fixed.
\newcommand{\spjet}{\operatorname{jet}}
\newcommand{\spM}{\mathcal M}
\newcommand{\spJ}{\mathcal J}

\section{The domains of the fixed point}\label{sp:geometry}

The equation for \(g\) gives access to inverse branches far from
the origin. We describe the domains on which we use this equation.
We need a connected set on which arbitrarily many iterates
can be formed.

\subsection{The inverse and the proper restrictions}

We use Epstein's description of the inverse, as given by
Buff~\cite[Theorems 3 and 4, Corollary 1]{Buff}.
In our notation the branch \(h=f^{-1}\) with \(h(1)=0\)
is univalent on
\[
 V=\mathbb C\setminus
 \bigl((-\infty,q^{-1}]\cup[q^{-2},\infty)\bigr).
\]
Its germ at zero is obtained by continuation from \(1\) along
the real interval. On the upper half-plane it has an injective
continuous extension to the real axis. At each \(q^{-j}\),
\(j\ge1\), this extension has a square root branch point.
The values of \(h\) tend to a finite nonreal limit at infinity
in the upper half-plane.

Set \(U_0=V\) and \(U_1=\{x:x^2\in h(V)\}\).
On \(U_1\) the map \(g\) is proper of degree two onto \(V\).
Its only critical point is zero, of local degree two.
We have \(U_1\subset V\).
The interval \(I=[-1,1]\) lies in \(U_1\) and \(g(I)=[q,1]\).
Take all further preimages in this restriction, writing
\[
 U_{m+1}=(g|_{U_1})^{-1}(U_m),\qquad
 K=\bigcap_{m\ge1}U_m .
\]
The filled Julia set \(K\) is connected and completely invariant
in the restriction. It contains \(I\).
Each \(U_m\) is a topological disk, since the preimage of a disk
containing \(1\) by the proper restriction is a disk, by the square map
description.
Thus \(\Lambda_m=g^{\circ m}|_{U_m}:U_m\to V\) is proper of degree \(2^m\).

\subsection{Rescaling}

We use the exhaustion in the proof of
\cite[Proposition 1]{Buff} and the inclusion \(qK\subset K\)
of \cite[Proposition 2]{Buff}. The sign of the latter inclusion
is immaterial since \(K=-K\). To check the signs in the exhaustion,
first apply the fixed point equation near \(I\).
Pairing successive iterates gives
\[
 g^{\circ 2^k}(q^k x)=q^k g(x)
\]
near zero. The passage from \(k\) to \(k+1\) uses
the formula at \(qx\) and at \(g(qx)\). Both belong to \(I\)
for \(x\in I\), so induction gives the identity near \(I\).

Put \(\Omega_k=q^{-k}U_{2^k}\).
The functions \(q^{-k}g^{\circ 2^k}(q^k x)\) are proper on
\(\Omega_k\) onto \(q^{-k}V\) and agree near zero.
The image domains are nested since \(V\subset q^{-1}V\).
The component of \(\Omega_k\cap\Omega_{k+1}\) containing zero
is closed relative to \(\Omega_k\).
Along a sequence in this component converging inside
\(\Omega_k\), the common values stay in a compact subset of
\(q^{-k-1}V\). Properness on \(\Omega_{k+1}\) puts the limit
in the intersection. Thus \(\Omega_k\subset\Omega_{k+1}\).
We obtain a single even extension \(g\) to the simply connected
domain \(\Omega=\bigcup_{k\ge0}\Omega_k\), with
\begin{equation}\label{sp:tower}
 g^{\circ 2^k}(u)=q^k g(q^{-k}u)\qquad(u\in U_{2^k}).
\end{equation}
This domain is a proper subset of the plane.
Otherwise \(g\) would remain bounded along a sequence of square
roots of \(h(iy)\) as \(y\to+\infty\), whereas its value there is \(iy\).

The maps \(x\mapsto qx\) and \(G(x)=g(qx)\) preserve \(\Omega\).
For \(x\in\Omega_{k+1}\) we have \(qx\in\Omega_k\) and
\[
 G(x)=q^{-k}g^{\circ 2^k}(q^{k+1}x)\in\Omega_k .
\]
It follows that \(g\circ G=qg\) on \(\Omega\).
We also use
\[
 \spJ=\bigcup_{k\ge0}q^{-k}K\subset\Omega .
\]
This is a connected increasing union with \(q\spJ=\spJ\).
By \eqref{sp:tower}, \(g(\spJ)\subset\spJ\).
Finally \(g^{\circ 2^k}(0)=q^k\), so the critical orbit never
repeats. An orbit in a proper restriction can visit zero at most once.

\section{Hypertranscendence of one function}\label{sp:one}

Consider a nonconstant holomorphic germ \(S\) at zero with
\(S(0)\in\Omega\) and \(g\circ S=g\).
If \(g\) satisfied a differential equation, one equation would hold for all
these germs. We will vary their derivatives independently.
The same construction will later allow a first variation of \(g\).

Write \(\spM_0\) for the field of meromorphic germs in \(x\)
at zero and \(\spjet_\ell Y=(Y,Y',\ldots,Y^{(\ell)})\).

\begin{lemma}\label{sp:coherent}
If \(g\) is differentially algebraic over \(\mathbb C(x)\),
some nonzero polynomial over \(\spM_0\) vanishes on
\(\spjet_N S\) for every such \(S\), with \(N\) fixed.
\end{lemma}

This is the elementary form of the principle that the self-maps of a
differentially algebraic function lie in a proper algebraic D-groupoid
\cite{Malgrange,Casale}. We prove it directly.

\begin{proof}
Take a polynomial differential equation of least order \(m\),
then of least degree in the last derivative.
Its partial derivative in that variable does not vanish identically
after evaluation. Differentiating gives a rational expression
\[
 g^{(m+1)}=\rho(x,g,\ldots,g^{(m)})
\]
valid meromorphically on \(\Omega\).
Put \(u_i=g^{(i)}\circ S\). The rules
\[
 S'=g'/u_1,\qquad u_i'=u_{i+1}S',\qquad
 u_{m+1}=\rho(S,u_0,\ldots,u_m)
\]
express every derivative of \(S\) rationally in \(S,u_0,\ldots,u_m\)
over \(\spM_0\). For \(m=0\) use the last rule also in the first.
The same formal expressions work with \(m+2\) independent variables.
In that rational function field the expressions of orders \(0\)
through \(m+2\) satisfy a nonzero polynomial over \(\spM_0\).
We can specialize the identity at every \(S\).
Only \(u_1\) and the denominator of \(\rho\) need to be inverted.
They are nonzero as meromorphic germs by the open mapping theorem
and the choice of the equation.
\end{proof}

\subsection{A ramified correspondence}

By a correspondence for \(g^{\circ m}\) we mean a holomorphic
germ \(A\) at zero with \(A(0)\in U_m\) and
\(g^{\circ m}\circ A=g^{\circ m}\).
It takes nearby points of \(K\) into \(K\) by complete invariance.
One such germ has a critical point away from zero after continuation.

\begin{lemma}\label{sp:ramified}
There is a correspondence \(\chi\) for \(g^{\circ3}\) which
continues without vanishing along a path from zero to \(x_*\ne0\),
with \(\chi'(x_*)=0\) and \(\chi''(x_*)\ne0\).
Also \((g^{\circ3})'(\chi(0))\ne0\).
\end{lemma}

\begin{proof}
Choose \(x_*,x_\dagger\in K\) with \(g(x_*)=0\) and
\(g^{\circ2}(x_\dagger)=-1\). These preimages exist by properness
and complete invariance. Both points map to \(q\) by \(\Lambda_3\).
The local degree is two at \(x_*\) and one at \(x_\dagger\).
We have \(x_\dagger\ne0\) since \(g^{\circ2}(0)=q\ne-1\), and
\(g(x_\dagger)\ne0\) since \(g(0)=1\).
Invert \(\Lambda_3\) at \(x_\dagger\) and compose with \(\Lambda_3\) at \(x_*\).

Join \(x_*\) to zero in \(U_3\) by a path avoiding the finite
preimage of the critical values except at the endpoints.
Use straight segments near the endpoints.
The chosen germ continues along the interior by the covering
property away from the critical values. Properness and local
power coordinates give a limit in the fiber over \(\Lambda_3(0)\).
The source degree at zero is two.
Every target degree is one or two, so the local equation
\(v^e=u^2\) in these coordinates gives a holomorphic germ at zero.
A limit at zero would give the germ \(x\) or \(-x\), by evenness
and the local degree. Neither can continue to a critical point.
The other points over \(\Lambda_3(0)\) are regular, since a later visit
to zero would repeat the critical orbit. The continuation never
vanishes in the interior because \(\Lambda_3(0)\) was avoided.
Reverse the path to obtain \(\chi\).
\end{proof}

\subsection{Independent changes of scale}

Here is the rank computation used twice below.
Suppose \(A\) has the continuation and the simple critical point
of Lemma~\ref{sp:ramified}. For \(L\ge2\) put
\begin{equation}\label{sp:chain}
 Z_1=A(X),\qquad Z_{i+1}=A(t_i Z_i),\qquad
 \tau=\prod_{i=1}^{L-1} t_i .
\end{equation}
The \(Z_i\) are holomorphic for \(X,t_1,\ldots,t_{L-1}\) near zero.
All jets in the next lemma are taken in \(X\), with the ratios \(t_i\)
held fixed.

\begin{lemma}\label{sp:wronskian}
If \(L\ge\ell+2\), the Jacobian of
\(\spjet_\ell(Z_L/\tau)\) in the first \(\ell+1\) ratios
has nonzero determinant as a meromorphic germ.
\end{lemma}

\begin{proof}
Clear the monomial denominators.
Continue the determinant as \(X\) follows the given path, setting
all \(t_i=X/A(X)\) at the successive centers of continuation.
Each input to \(A\) then equals \(X\).
Hence the same continuation of \(A\) defines \eqref{sp:chain}
on open neighborhoods of these centers in all the variables.

At the endpoint hold all ratios fixed at
\(t_*=x_*/A(x_*)\ne0\). The order of \(Z_i-A(x_*)\) at
\(X=x_*\) is \(2^i\). Thus \(A'(t_*Z_i)\) has order \(2^i\).
In the derivative
\[
 \partial_{t_j} Z_L
 = Z_j A'(t_*Z_j)\prod_{i=j+1}^{L-1} t_* A'(t_*Z_i)
\]
the orders add to \(2^L-2^j\).
After multiplication by \(\tau\) the Jacobian columns are
the jets of
\[
 \partial_{t_j}Z_L-Z_L/t_* .
\]
The first function has order zero. Subtract it from the others.
The resulting functions have distinct positive orders \(2^L-2^j\)
for \(2\le j\le\ell+1\).
Their Wronskian together with the first function is nonzero.
For distinct orders the first coefficient of the Wronskian
is the product of the leading coefficients times the Vandermonde
determinant of the orders. This follows by differentiating
the initial powers in each column.
The determinant therefore cannot vanish identically at the start
of the continuation.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:hyper}]
Use \(A=\chi\) in \eqref{sp:chain}.
Choose independently large positive integers \(n_i\) and set
\[
 t_i=q^{n_i},\quad j_i=\sum_{u=i}^{L-1} n_u,\quad
 k=2+j_1,\quad X=q^3x,\quad
 S(x)=q^{-k-1} Z_L(X).
\]
We show that \(G\circ S=G\), whence \(g\circ S=g\)
by \(g\circ G=qg\).

Start at \(q^{k+1}x=q^{j_1}X\).
At step \(i\) divide the current point by \(q^{j_i}\),
apply \(\chi\), and multiply back.
The unscaled inputs are \(X,t_1 Z_1,\ldots,t_{L-1}Z_{L-1}\).
At \(x=0\) they lie in \(K\) by \(qK\subset K\) and
complete invariance. They stay in the chosen germ of \(\chi\)
since the ratios are small. By \eqref{sp:tower} the change at
step \(i\) preserves the output of \(g^{\circ(3\cdot 2^{j_i})}\).
One applies \eqref{sp:tower} three times along each
unscaled orbit. The identities hold as germs around the
indicated points of \(K\). Since \(3\cdot 2^{j_i}\le 2^k\),
further iteration gives the same output at time \(2^k\) for
each change. The final point is \(Z_L\). Thus
\[
 g^{\circ 2^k}(Z_L)=g^{\circ 2^k}(q^{k+1}x).
\]
Rescaling by \eqref{sp:tower} proves the assertion, with
\(S(0)\in q^{-k-1}K\subset\spJ\).

Suppose \(g\) were differentially algebraic.
Take \(N\) from Lemma~\ref{sp:coherent} and \(L=N+2\).
Since \(S=q^{-3}Z_L/\tau\), the common equation becomes
holomorphic near the origin in \(x,t\) after multiplication
by powers of \(x\) and \(\tau\).
For every allowed tuple it vanishes as a germ in \(x\),
hence on a common small disk. The identity theorem in each
\(t_i\) gives the equation for all small nonzero complex ratios.
By Lemma~\ref{sp:wronskian} the \(N\)-jets fill an open set
for \(x\) in a nonempty open set near zero.
Every coefficient must vanish there, a contradiction.

The change \(z=x^2\) is triangular on derivatives away from zero
with nonzero diagonal. Thus an equation for \(f\) would give
one for \(g\). Inversion at a regular point exchanges the two
coordinates and transforms derivatives birationally by implicit
differentiation. A differential equation for a regular local inverse
would therefore give one for the original function, first locally
and then by continuation.
\end{proof}

\section{Moving inverse branches}\label{sp:moving}

To distinguish derivatives of the profile from those of its
variation, we need correspondences which move with the map.
We first show that some inverse branch must move.
We then alternate this branch with the ramified correspondence
of Lemma~\ref{sp:ramified}.

\subsection{A fixed dilation}

Work modulo \(s^2\) throughout.
The dilation in the linearized equation depends on \(s\).
We remove its variation by a homothety. Write
\[
 b=-\frac{\eta}{q(\delta-1)},\qquad c_s=1+bs,\qquad
 p_s(x)=c_s^{-1}g_s(c_s x)=g(x)+sW(x).
\]
Then \(W=v+b(xg'-g)\). It is nonzero, since \(W(0)=-b\)
and \(v\ne0\). The identity \(q_s c_{\delta s}=q c_s\)
gives \(p_s^{\circ2}(qx)=q p_{\delta s}(x)\), or
\begin{equation}\label{sp:variation}
 W(G(x))+g'(G(x))W(qx)=q\delta W(x).
\end{equation}

The function \(W\) extends holomorphically to \(\Omega\).
The maps \(G\) and \(x\mapsto qx\) map \(I\) into itself.
Neither is an automorphism of \(\Omega\).
The first has a critical point and the second fixes zero with
derivative of modulus less than one.
On every closed hyperbolic neighborhood of \(I\) of finite radius,
both hyperbolic derivatives have a common bound strictly below one,
by compactness and the Schwarz--Pick lemma.
Integrate along a shortest segment to \(I\), which stays in
that neighborhood. Each map contracts the distance to \(I\)
by this bound. Thus all sufficiently long compositions send
the neighborhood into a smaller invariant neighborhood where
\eqref{sp:variation} already holds.
Iterate \eqref{sp:variation} to that depth to define \(W\).
Further iteration gives the same function by the equation on
the smaller neighborhood. These extensions agree on overlaps.
Evenness persists by continuation.

Pairing successive iterates as for \eqref{sp:tower} now gives
\begin{equation}\label{sp:ptower}
 p_s^{\circ 2^k}(u)=q^k p_{\delta^k s}(q^{-k}u)
 \qquad (u\in U_{2^k}).
\end{equation}
The induction first gives the formula near \(q^k I\).
All intermediate arguments at \(s=0\) are in \(I\).
Both sides extend to \(U_{2^k}\), which is connected.

\subsection{Nontrivial motion}

\begin{lemma}\label{sp:motion}
For some \(M=2^k\) there is a germ \(P_s=P+s\dot P\) at zero with
\[
 p_s^{\circ M}\circ P_s=p_s^{\circ M},\qquad
 P(0)\in U_M\setminus\{0\},\qquad \dot P\not\equiv0 .
\]
\end{lemma}

\begin{proof}
Fix \(M\) and write \(p_s^{\circ M}=\Lambda_M+sZ\) on \(U_M\).
Each point of \(\Lambda_M^{-1}(\Lambda_M(0))\) other than zero is regular.
A visit to zero at a positive time before \(M\)
would repeat the critical orbit. At every such point invert
\(\Lambda_M\) and compose with \(\Lambda_M\) near zero. This gives a germ \(P\),
and the unique variation is
\[
 \dot P=\frac{Z-Z\circ P}{\Lambda_M'\circ P}.
\]
If all these variations vanish, \(Z\) factors through \(\Lambda_M\).
To see this, take a regular value near \(\Lambda_M(0)\).
The two preimages near zero give the same value of \(Z\)
by evenness and the local degree two. Every other preimage
gives this value by \(Z\circ P=Z\).
Continuing the full fiber along paths in \(V\) outside the finite
set of critical values preserves these equalities.
The resulting function on the complement is bounded near each
deleted point by properness. Thus \(Z=\psi_k\circ \Lambda_M\) for
a holomorphic function \(\psi_k\) on \(V\).

Suppose this happens for every \(k\).
By \eqref{sp:ptower} we obtain \(W=u_k\circ g\) on \(\Omega_k\),
where
\[
 u_k(z)=q^{-k}\delta^{-k}\psi_k(q^k z)
 \qquad(z\in q^{-k}V).
\]
These functions agree near \(1\) by openness of \(g\) at zero.
Since the nested domains exhaust the plane they give an entire
function \(u\) with \(W=u\circ g\). Substitution into
\eqref{sp:variation} yields
\[
 g'(t)u(t)=\mathcal B(g(t)),\qquad \mathcal B(z)=q\delta u(z/q)-u(z),
\]
first for \(t=G(x)\), then on \(\Omega\) by continuation.

Choose a square root \(t(z)=\sqrt{h(z)}\) in the upper half-plane.
This is possible since the only zero of \(h\) is \(1\).
Then \(t(z)\in U_1\), \(g(t(z))=z\) and
\[
 u(t(z))=\mathcal B(z)t'(z).
\]
At \(z_j=q^{-j}\), \(j\ge3\), the function \(t\) has a square
root expansion with finite nonzero constant term \(t_j\).
The derivative has a nonzero term of order \(-1/2\).
The left side is bounded, forcing \(\mathcal B(z_j)=0\).
The right side now tends to zero, so \(u(t_j)=0\).
By the boundary properties of \(h\) the points \(t_j\)
are distinct and bounded. Thus \(u=0\), contrary to \(W\ne0\).
\end{proof}

\subsection{Correspondences in one fiber}

Put \(G_s(x)=p_{rs}(qx)\).
Then \(p_{rs}\circ G_s=q p_s\).
The following statement concerns a polynomial common to a family
of germs. Its coefficients may be arbitrary fixed meromorphic
germs at zero.

\begin{proposition}\label{sp:density}
Consider all germs \(S_s=S+s\dot S\) at zero with
\(S(0)\in\spJ\) and \(G_s\circ S_s=G_s\).
For each \(\ell\ge0\), the pairs
\[
 (\spjet_\ell S,\spjet_\ell\dot S)
\]
are Zariski dense in affine space over \(\spM_0\).
Every one of these correspondences also satisfies \(p_s\circ S_s=p_s\).
\end{proposition}

\begin{proof}
The last assertion follows by composition with \(p_{rs}\).
For density we construct an explicit subfamily.

\smallskip
\noindent\emph{The construction.}
Lift \(\chi\) to \(\chi_s\) for \(p_s^{\circ3}\) by
the regularity at \(\chi(0)\), as in Lemma~\ref{sp:motion}.
Take \(2L\) maps \(A_{i,s}\), alternately \(\chi_s\) and \(P_s\)
in order of application. Fix \(k_0\) with \(2^{k_0}\ge\max(3,M)\).
Choose independently large positive even integers \(n_i\)
for \(1\le i<2L\). Write
\[
 \begin{aligned}
 t_i&=q^{n_i}, & \mu_i&=r^{n_i}, & R_i&=\prod_{u<i} \mu_u,\\
 \tau&=\prod_{i<2L}t_i, & k&=k_0+\sum_{i<2L}n_i,
 & X&=q^{k_0+1}x .
 \end{aligned}
\]
In particular \(R_1=1\). Form
\begin{equation}\label{sp:word}
 \begin{aligned}
 Y_1&=A_{1,r^{k_0+1}s}(X),\\
 Y_{i+1}&=A_{i+1,r^{k_0+1}R_{i+1}s}(t_iY_i),\\
 S_s(x)&=q^{-k_0-1}Y_{2L}/\tau .
 \end{aligned}
\end{equation}

To verify the fiber identity, start at \(q^{k+1}x\)
and use \(p_\varsigma^{\circ 2^k}\) with \(\varsigma=r^{k+1}s\).
As in the proof of Theorem~\ref{th:hyper}, divide by \(q^{j_i}\)
before applying the \(i\)-th map and multiply back afterwards,
where \(j_i=\sum_{u=i}^{2L-1}n_u\).
By \eqref{sp:ptower} the parameter after division is
\[
 \delta^{j_i}\varsigma=r^{k_0+1}R_i s .
\]
If the map preserves the output at time \(m_i\), with
\(m_i=3\) or \(M\), the rescaled map preserves the output
at time \(m_i 2^{j_i}\le 2^k\).
All these comparisons and further iterates are defined as germs.
At \(x=s=0\) the successive unscaled inputs are small points of
\(K\), since the correspondences preserve \(K\) locally and
\(qK\subset K\). Thus
\(p_\varsigma^{\circ 2^k}(Y_{2L})=p_\varsigma^{\circ 2^k}(q^{k+1}x)\).
By \eqref{sp:ptower} this says \(G_s\circ S_s=G_s\), since
\(q^{-k}Y_{2L}=qS_s\).
Also \(S(0)\in q^{-k-1}K\).

\smallskip
\noindent\emph{Interpolation in the ratios.}
For fixed \(L\) let the \(t_i\) be small complex variables.
The dependence on the \(\mu_i\) takes a simple form,
\begin{equation}\label{sp:sum}
 \dot S=r^{k_0+1}\sum_{i=1}^{2L}R_i \Sigma_i .
\end{equation}
Here \(\Sigma_i\) is the variation of the last expression
in \eqref{sp:word} when only the \(i\)-th map varies, with
unit speed in its own parameter. Both \(\tau S\) and
\(\tau \Sigma_i\) are holomorphic in \(x,t\) near zero.

Suppose a nonzero polynomial in the proposition vanishes,
of total degree \(\varkappa\) in the moving derivatives including order zero.
After substitution clear powers of \(x\) and \(\tau\).
The resulting identity is holomorphic in \(x,t\) and polynomial
in the \(\mu_i\). For each allowed tuple it holds on a common small
disk in \(x\) by the identity theorem.
Set
\[
 \theta=\frac{\log r}{\log |q|}.
\]
The inequalities \(q^2<r<|q|\) of \eqref{eq:scales} give \(1<\theta<2\).
The even integers give the substitutions \(\mu_i=t_i^\theta\)
with \(t_i>0\).

If \(\theta\) is irrational, the identity holds with all
\(t_i,\mu_i\) independent. In one pair of variables the
monomials \(t^a b^c\) have distinct exponents \(a+\theta c\)
after substitution. The exponents are locally finite.
The least exponent with nonzero coefficient dominates as
\(t\to0^+\), since the expansion is polynomial in \(b\)
and convergent in \(t\). This contradicts vanishing along the
allowed sequence. Apply the argument in each pair in turn.

If \(\theta=\varrho/e\) in lowest terms, then \(e\ge2\).
Substitute \(t_i=\epsilon_i^e\), \(\mu_i=\epsilon_i^\varrho\).
The ordinary identity theorem in each variable gives an identity
for all small \(\epsilon_i\). At fixed small positive \(t_i\) we may
therefore multiply each \(\mu_i\) independently by any \(e\)-th
root of unity, since \(\gcd(\varrho,e)=1\).
In the irrational case we may use the same conclusion with \(e=2\).
By successive quotients these choices allow independent factors
in the same group for \(R_2,\ldots,R_{2L}\).

\smallskip
\noindent\emph{The top degree in the variation.}
Choose
\[
 L\ge\max\{\ell+2,\varkappa(\ell+1)\}.
\]
Let \(\Phi\) be the symmetric \(\varkappa\)-linear form associated
with the homogeneous part of degree \(\varkappa\) in the moving variables.
Its coefficients are polynomials in the fixed jet.
Choose \(\varkappa\) distinct even positions \(i_1,\ldots,i_\varkappa\).
Multiply \(R_i\) by \(\zeta_i\) for \(i\ge2\), weight the
identity by \(\prod_{c=1}^\varkappa\zeta_{i_c}^{-1}\), and average
over all the roots of unity just described.
Each surviving monomial must contain every selected \(R_i\)
with exponent \(1\) modulo \(e\).
By the degree bound all these exponents equal one.
There is no room for another factor from \eqref{sp:sum}.
Dividing out the nonzero constants and weights yields
\begin{equation}\label{sp:polar}
 \Phi_{\spjet_\ell S}
 \bigl(\spjet_\ell \Sigma_{i_1},\ldots,\spjet_\ell \Sigma_{i_\varkappa}\bigr)=0 .
\end{equation}
The subscript indicates evaluation of the fixed jet variables.
For \(\varkappa=0\) this is just the original identity.
By holomorphic continuation it holds for small complex ratios
off the coordinate hyperplanes.

\smallskip
\noindent\emph{The two Jacobians.}
We claim that the fixed jet of \(S\) has rank \(\ell+1\)
in the even ratios. We also claim that any \(\ell+1\) of
the jets \(\spjet_\ell \Sigma_{2i}\) are linearly independent
at generic small \(x,t\).
To prove these nonvanishing statements, choose \(y_0\ne0\)
arbitrarily small with \(P(y_0)P'(y_0)\dot P(y_0)\ne0\).
Such points exist by Lemma~\ref{sp:motion} and the nonconstancy of \(P\).
Give all odd ratios the value \(\varpi=y_0/\chi(x_*)\) and put
\[
 A(X)=P(\varpi\chi(X)).
\]
The odd ratios are the ones that feed the maps \(P_s\) in
\eqref{sp:word}. The value \(\varpi\) is nonzero and small, because
\(y_0\) can be taken arbitrarily small. It therefore lies in the region
of small complex ratios off the coordinate hyperplanes, to which
\eqref{sp:polar} has been continued, and the identity \eqref{sp:polar}
holds with the odd ratios frozen at \(\varpi\).
By compactness of the continuation path for \(\chi\), we can
make all \(\varpi\chi(X)\) stay in the original domains of \(P,\dot P\).
The function \(A\) is nonzero on this path since \(P(0)\ne0\)
and \(\varpi\) is small. It has a simple critical point at \(x_*\).
The fixed part of \eqref{sp:word} now consists of \(L\)
successive copies of \(A\) with ratios \(t_{2i}\).
Up to constant input and output factors it is the normalized
function in Lemma~\ref{sp:wronskian}. This proves the first claim.

For the second claim continue the required determinants along
the path of that lemma with \(t_{2i}=X/A(X)\), after clearing
monomial denominators. Only the fixed \(\chi\) is continued.
Freeze the even ratios at \(t_*=x_*/A(x_*)\).
Write \(Z_i\) for the output after \(i\) copies of \(A\)
before the final normalization. In the \(i\)-th copy, varying
\(P\) inserts a factor with value \(\dot P(y_0)\ne0\) at \(x_*\).
The remaining factors from the chain rule are
\(t_* A'(t_* Z_j)\) for \(i\le j<L\).
Their orders are \(2^j\), so \(\Sigma_{2i}\) has order \(2^L-2^i\),
including order zero for \(i=L\).
The Wronskian of each selected list is nonzero by the same
Vandermonde computation. This proves the second claim.
In these continuations we used only the determinants formed
from the maps, with no continuation of the coefficients of \(\Phi\).

At a common point of nonvanishing take \(\varkappa\) disjoint sets of
\(\ell+1\) even positions. Each gives a basis of the jet space.
Equation~\eqref{sp:polar} tests every tuple with one vector
from each basis, hence the whole form vanishes.
This holds on an open set in \(x,t\), since only finitely many
nonzero determinants are required. By the first rank assertion
the map to \((x,\spjet_\ell S)\) has open image there.
Thus all coefficients of the highest homogeneous part vanish
identically, a contradiction. The open image alone suffices
when \(\varkappa=0\).
\end{proof}

\section{The two inverse families}\label{sp:inverse}

The inverse functions admit a larger field of coefficients than
we need in Theorem~\ref{th:four}. This will let us include both
forward families among the coefficients.

Let \(\spM_{\mathbb R}\) be the field of single-valued functions
meromorphic on some open neighborhood of the whole real line,
identified as germs along the line. For any finite list use the
component of the intersection of the domains containing the line.
No common width is prescribed. This field is closed under
differentiation and invariant under every nonzero real dilation.

\begin{proposition}\label{sp:inversepair}
All finite lists of distinct derivatives of
\(h(q^jz)\) and \(H(q^jz)\), \(j\in\mathbb Z\),
are algebraically independent over \(\spM_{\mathbb R}\).
\end{proposition}

\begin{proof}
We first use \(z=g(x)\).
On \(\Omega\) introduce the meromorphic derivation and function
\[
 \partial_g=\frac{1}{g'(x)}\frac{d}{dx},\qquad
 \Psi(x)=-\frac{W(x)}{g'(x)} .
\]
Consider the list
\begin{equation}\label{sp:inversejet}
 \bigl(\partial_g^i G^{\circ j},\ \partial_g^i(\Psi\circ G^{\circ j})\bigr)
 \qquad(0\le i\le\ell,\ 0\le j\le N).
\end{equation}
We claim it is algebraically independent at zero over
\(\{\Upsilon\circ g:\Upsilon\in\spM_{\mathbb R}\}\).
The coefficient map is injective by openness of \(g\) at zero
and the identity theorem.

\smallskip
\noindent\emph{The component of continuation.}
Suppose we have a polynomial relation, and let \(\mathcal U\) be a common
connected neighborhood of the real line for its coefficients \(\Upsilon\).
The relation holds meromorphically on
\[
 \Omega_{\mathcal U}^0=\text{the component of }
     \{x\in\Omega:g(x)\in \mathcal U\}\text{ containing }0 .
\]
We show that \(S(0)\) lies in this component for every
correspondence of Proposition~\ref{sp:density}.
We have \(g(S(0))=1\). Choose \(k\) with \(u=q^k S(0)\in K\).
By \eqref{sp:tower}, \(g^{\circ 2^k}(u)=q^k\in I\).

For every \(w\in K\) with \(g^{\circ m}(w)\in I\) there is
a path in \(K\) from \(w\) to zero whose \(g^{\circ m}\)-image
lies in \(I\). For \(m=0\) use the segment.
For \(m>0\) apply induction to \(g(w)\) and \(m-1\).
Append the segment from zero to \(1\), whose iterates lie in \(I\).
Lift the resulting path starting at \(w\) by the proper restriction
of \(g\). This is possible by its description as a square map
followed by a univalent map. A continuous square root along a path
can be chosen on each interval between zeros, with value zero
at the zeros. The lift stays in \(K\) by complete invariance
and ends at zero, the only preimage of \(1\) in \(U_1\).
This proves the assertion. Apply it with \(w=u\), \(m=2^k\)
and multiply the path by \(q^{-k}\). The new path lies in
\(\Omega\) and its \(g\)-image lies in \(q^{-k}I\subset \mathcal U\).
It joins \(S(0)\) to zero as required.

\smallskip
\noindent\emph{Removal of the first pair.}
We may now substitute \(S(x)\) in the relation.
Composition by \(S\) fixes the coefficients and commutes with
\(\partial_g\), since \(g\circ S=g\).
Every pair with \(j\ge1\) is unchanged by \(G\circ S=G\).
For \(j=0\) the two functions become
\[
 S,\qquad \Psi\circ S=\dot S+S' \Psi .
\]
Indeed \(W(S)+g'(S)\dot S=W(x)\) by Proposition~\ref{sp:density},
and \(g'(S)S'=g'(x)\).
Retain fixed derivatives through order \(\ell+1\) and moving
derivatives through order \(\ell\).
The change from ordinary jets of \(S,\dot S\) to \(\partial_g\)-jets
of the displayed pair is triangular and invertible over
\(\spM_0\). Recover the fixed derivatives first, then the moving
ones. In either case the diagonal factors are \(g'(x)^{-i}\).
The extra fixed derivative accounts for \(S'\Psi\).
Thus Proposition~\ref{sp:density} forces every coefficient
of the polynomial in the first pair of jets to vanish after
the remaining pairs are evaluated.

In each such identity put \(y=G(x)\).
For \(j\ge1\) we have \(G^{\circ j}(x)=G^{\circ (j-1)}(y)\).
On pullbacks \(\partial_g=q\partial_{g,y}\) because \(g(y)=qg(x)\),
where \(\partial_{g,y}\) is the derivation in the variable \(y\).
The coefficients become \(\Upsilon(g(y)/q)\).
Consequently a nonzero coefficient polynomial would give a nonzero
polynomial relation of the same type on the shorter list.
Both the changes of scale in the jets and \(\Upsilon(z)\mapsto \Upsilon(z/q)\)
are invertible. By openness of \(G\) the new identity holds
as a germ at \(y=G(0)=1\).
It continues to zero in \(\Omega_{q\mathcal U}^0\), since the segment
\([0,1]\) lies in \(\Omega\) and has real \(g\)-image.
We may repeat the argument in this new component.
Induction ends with the injectivity of \(\Upsilon\mapsto \Upsilon\circ g\).
This proves the claim for \eqref{sp:inversejet}.

\smallskip
\noindent\emph{Return to the inverse of the profile.}
The inverse in the squared coordinate for \(p_s\) is
\[
 \widehat h_s(z)=c_s^{-2} h_s(c_s z)
               =h(z)+s\widehat H(z),\qquad
 \widehat H=H+bzh'-2bh .
\]
Here \(h_s=h+sH\) is the inverse of \(f+s\dot f\) to first order.
Near \(x=0\),
\begin{equation}\label{sp:square}
 h(q^j g(x))=(G^{\circ j})^2,\qquad
 \widehat H(q^j g(x))=2G^{\circ j}\,\Psi(G^{\circ j}).
\end{equation}
Indeed \(g(G^{\circ j})=q^jg(x)\), and \(G^{\circ j}(0)\in I\).
The inverse identity holds along \(I\) with this choice of \(h\).
Varying the inverse at a fixed argument gives the second formula
at regular points. At zero the product \(x\Psi(x)\) is regular
by simple criticality.

From the two entries on the right of \eqref{sp:square}
we recover \(G^{\circ j}\) algebraically and then \(\Psi(G^{\circ j})\)
by division. The same holds for their \(\partial_g\)-jets by triangular
differentiation, with diagonal \(2G^{\circ j}\ne0\) in the germ field.
Hence the equal number of entries on the left, with derivatives,
has full transcendence degree. These \(\partial_g\)-derivatives are
precisely the \(z\)-derivatives of the dilated functions
evaluated at \(z=g(x)\).

A relation in \(z\) near zero for nonnegative shifts would
continue to \(1\) along \([0,1]\), since all shifted inputs lie
in \([q,1]\) there. The inverse and its variation are holomorphic
near that interval by univalence of the profile on \(h(V)\)
and analyticity of the variation near \(I\) in the \(x\)-coordinate.
Substitution gives the excluded relation in \(x\).
To replace \(\widehat H\) by \(H\), retain the fixed derivatives
through order \(\ell+1\). The displayed change of variation
is then invertible, and we may discard the extra derivatives.
Finally a dilation by a power of \(q\) moves any finite set
of indices into the nonnegative integers and preserves the
coefficient field.
\end{proof}

\section{The forward families and the joint rank}\label{sp:forward}

For the forward functions the useful change of variable is
in the opposite direction. With \(F=g/q\), the fixed point
equation gives
\[
 g(q^{-j}x)=F^{\circ j}(g(x))\qquad(j\ge0)
\]
as germs at zero. We will remove the innermost map at each
step by using its inverse as a coordinate.

\begin{lemma}\label{sp:forwardjet}
Take maps \(A_{i,s}=a_i p_{\kappa_i s}\), \(1\le i\le n\),
where \(a_i\in\{1,q^{-1}\}\) and \(\kappa_i\ne0\).
Write
\[
 A_{i,s}\circ\cdots\circ A_{1,s}=Y_i+s\dot Y_i .
\]
Then \(x\) and the entries of
\[
 \bigl(\spjet_{\ell+1}Y_i,\spjet_\ell\dot Y_i\bigr)
 \qquad(1\le i\le n)
\]
are algebraically independent over \(\mathbb C\) as germs at zero.
\end{lemma}

\begin{proof}
Each \(A_{i,0}\) preserves \(\spJ\).
The common open domain of the compositions at \(s=0\)
therefore contains \(\spJ\) in one component, by connectedness.
All the jets are defined there. We argue by induction on \(n\).
The assertion for \(n=0\) concerns only \(x\).

Put \(A_s=A_{1,s}\), \(y=A_0(x)\).
At a regular point use the local inverse
\(\xi_s(y)=\xi(y)+s\dot\xi(y)\) of \(A_s\).
Replace \(x\) and the first pair of jets by
\[
 y,\qquad\spjet_{\ell+1}\xi,\qquad\spjet_\ell\dot\xi ,
\]
with derivatives now taken in \(y\).
Replace all remaining compositions by their compositions on
the right with \(\xi_s\). These are just the shorter list in \(y\)
starting with \(A_{2,s}\).
The coordinate change is birational where \(A_0'(x)\ne0\).
We have \(\xi(y)=x\), \(\xi'(y)=1/A_0'(x)\) and
\[
 \dot\xi(y)=-\frac{[s]A_s(x)}{A_0'(x)},
\]
where \([s]\) takes the linear coefficient.
Implicit differentiation and the chain rule require fixed
derivatives through order \(i+1\) for a variation of order \(i\).
The reverse change uses the same operations, inverting \(\xi_s\)
and composing back with \(A_s\).
These formulas give meromorphic identities in \(x\) even at
critical points.

A nonzero polynomial relation would therefore give a nonzero
polynomial in the new variables after clearing denominators.
Continue the relation in \(x\) to each \(S(0)\) from
Proposition~\ref{sp:density}, which lies in \(\spJ\).
On substituting \(S(x)\), both \(y\) and the shorter list are
unchanged. The inverse at the new point is \(S_{\kappa_1s}\circ\xi_s\),
since \(A_s\circ S_{\kappa_1s}=A_s\). This calculation is valid first off
the isolated critical points and then meromorphically.
The fixed jets of this inverse are triangular in those of \(S\).
Its variation is
\[
 \kappa_1\dot S\circ\xi+(S'\circ\xi)\dot\xi .
\]
After recovering the fixed jets, we thus have a triangular change
in the moving jets too. The two diagonal entries at order \(i\) are
\(1/A_0'(x)^i\) and \(\kappa_1/A_0'(x)^i\).
Both are nonzero in \(\spM_0\).
The order \(\ell+1\) in the fixed list suffices for the second term.

By Proposition~\ref{sp:density}, every coefficient in the inverse
variables must vanish after evaluation of the shorter list.
At least one coefficient is a nonzero polynomial in \(y\) and
that list. Its identity holds near \(y=A_0(0)\) by openness.
As \(A_0(0)\in\spJ\), it continues to zero in the component
for the shorter list. This contradicts induction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:four}]
Start with \(p_s(x)\) and apply successively the maps
\[
 p_s/q,\quad p_{\delta s}/q,\quad p_{\delta^2 s}/q,\ \ldots .
\]
The output after \(j\) of these additional maps is
\(p_{\delta^j s}(q^{-j}x)\), since
\[
 q^{-1}p_{\delta^j s}^{\circ2}(q^{-j}x)
     =p_{\delta^{j+1}s}(q^{-j-1}x).
\]
The factors \(\delta^j\) in the variations are nonzero.
Lemma~\ref{sp:forwardjet} thus gives independence for the
fixed and moving jets of \(g(q^{-j}x)\) and \(W(q^{-j}x)\)
over \(\mathbb C(x)\).
Use the extra fixed derivative to undo \(W=v+b(xg'-g)\).
A common rescaling of \(x\) gives all finite sets of integral
shifts. Under \(z=x^2\) the derivatives of \(f(Q^jz)\)
and \(\dot f(Q^jz)\) become triangular expressions in the jets
of \(g(q^jx)\) and \(v(q^jx)\), with diagonal \((2x)^{-i}\)
at order \(i\). This proves forward independence over \(\mathbb C(z)\).

It remains to place these forward jets in the coefficient field
of Proposition~\ref{sp:inversepair}. We have
\begin{equation}\label{sp:axes}
 \mathbb R\cup i\mathbb R\subset\spJ\subset\Omega .
\end{equation}
Indeed \(I\subset K\). For small imaginary \(x\),
\(g(x)\) is real near \(1\) by evenness and real symmetry.
Then \(g^{\circ2}(x)\) is real near \(q\), hence belongs to \(I\).
The first two inputs are in \(U_1\), so \(x\in K\)
by complete invariance. Scaling proves \eqref{sp:axes}.
Now \(g\) and \(v=W-b(xg'-g)\) are even and holomorphic on
\(\Omega\). They descend under squaring to holomorphic functions
on its open image, including at zero by their Taylor expansions.
This image contains the whole real line.
Thus all forward jets belong to \(\spM_{\mathbb R}\).

Write a proposed relation as a polynomial in the inverse jets
with coefficients polynomial in the forward jets over \(\mathbb C(z)\).
At least one coefficient stays nonzero by forward independence.
All evaluated coefficients lie in \(\spM_{\mathbb R}\),
contrary to Proposition~\ref{sp:inversepair}.
This proves the joint assertion.
\end{proof}
\section{The free-scale family}\label{fs:family}

This section and the next two study a family of functional equations
in which the scale is a free parameter \(a\) and the critical order is
a second parameter \(d\). The device of treating the scale as a free
parameter is due to Collet, Eckmann and Lanford \cite{CEL}, who used it
for critical orders near one. At \(d=2\) the equations are solved by
the fixed point of Section~\ref{se:intro}. Theorems~\ref{th:freejoint},
\ref{th:orbit} and \ref{th:mixed} concern the dependence of the
solution on \(a\) and \(d\).

Sections~\ref{fs:family}--\ref{fs:moving} use their own notation.
Only the letters \(f\) and \(a\) recall objects of
Section~\ref{se:intro}, in the way explained in
Section~\ref{fs:def}. The table at the end of Section~\ref{se:intro}
refers to Sections~\ref{se:normal}--\ref{sp:forward}.

\subsection{The equations and the germ}\label{fs:def}

Fix \(d\in\mathbb C\setminus\{0\}\). For small \(u\) put
\((1+u)^d=\sum_{n\ge0}\binom dn u^n\). We consider a function \(f\)
holomorphic on a disk \(|t|<R\) with \(R>1\), a complex number \(E\)
and the parameter \(a\), subject to
\begin{equation}\label{fs:eq}
 f(0)=1,\qquad f(1)=-a,\qquad f\bigl(f(xt)^d\bigr)=-a f(t),\qquad x=aE .
\end{equation}
At \(a=0\) both sides of the functional equation vanish, and the system
does not determine \(f\). We select the branch through
\(f=1-t\), \(E=1/d\) at \(a=0\).

The relation with Section~\ref{se:intro} is as follows.
Let \(d=2\) and let \(f\) and \(q\) be as there. Then \(f(0)=1\) and
\(f(1)=g(1)=q\). Writing \(t=x^2\) in \(g(g(qx))=qg(x)\) gives
\(f(f(q^2t)^2)=qf(t)\). Thus \((f,E)=(f,-q)\) solves \eqref{fs:eq} at
\(d=2\) and \(a=-q\), with \(x=q^2\) and \(E=a\). The fixed point of this
paper is therefore a solution of the system at the parameter value
where \(E=a\). The same computation shows that for real \(d>1\) and
\(a>0\) an even
solution \(g(x)=f(|x|^d)\) of \(g(g(-ax))=-ag(x)\) with \(g(0)=1\),
\(g(1)=-a\) and \(f>0\) near zero solves \eqref{fs:eq} with \(E=a^{d-1}\).
This is the normalization of \cite[Section~5, equation~(5.2)]{CEL}.
For an integer \(d\ge2\) and \(E=a^{d-1}\) we have \(x=a^d\), and
\eqref{fs:eq} reads \(f(f(a^dt)^d)=-af(t)\). This is the \(p\)-adic
Cvitanovi\'c--Feigenbaum equation whose fixed points over \(\mathbb C_p\)
are studied in \cite{PAdic}.
Proposition~\ref{fs:real} in Section~\ref{fs:cont} shows that at \(d=2\)
the germ at \(a=0\) constructed below continues throughout \(|a|<2/5\)
and reaches this solution: \(f(t;2,-q)=f(t)\) for \(|t-1|<3\) and
\(E(2,-q)=-q\). Its proof is computer-assisted. The theorems on the
germs at \(a=0\) do not use it.

\begin{proposition}\label{fs:germ}
Let \(R>1\) and \(d_0\in\mathbb C\setminus\{0\}\). There are a
neighborhood \(\mathcal U\) of \((d_0,0)\) in \(\mathbb C^2\) and
holomorphic functions \(E(d,a)\) on \(\mathcal U\) and \(f(t;d,a)\) on
\(\{|t|<R\}\times\mathcal U\) such that \eqref{fs:eq} holds,
\(f(t;d,0)=1-t\) and \(E(d,0)=1/d\). The coefficient of \(a^k\) in
\(E\) lies in \(\mathbb Q[d,d^{-1}]\). The coefficient of \(a^k\) in
\(f\) is a polynomial in \(t\) of degree at most \(k+1\) with
coefficients in \(\mathbb Q[d,d^{-1}]\). The solution is unique among
formal power series in \(a\) whose coefficients are holomorphic on
\(|t|<R\) and which reduce to \((1-t,1/d)\) at \(a=0\).
\end{proposition}

Since the Taylor coefficients are Laurent polynomials in \(d\), the
local solutions agree on overlaps. They define holomorphic functions
\(E\) and \(f\) on a connected neighborhood of
\((\mathbb C\setminus\{0\})\times\{0\}\), and of
\(\{|t|<R\}\times(\mathbb C\setminus\{0\})\times\{0\}\).

\begin{proof}
Put \(F=1-f\). Then \(F(0)=0\), \(F(1)=1+a\), and the functional equation
reads \(F(t)=(F(1)-F(w))/a\) with \(w=(1-F(xt))^d\).
Write \(w=1-dW\), where
\[
 W(t)=\frac{1-(1-F(xt))^d}{d}.
\]
Expanding \(F\) about \(1\) in divided derivatives
\(F^{[l]}(1)=F^{(l)}(1)/l!\) gives
\begin{equation}\label{fs:divided}
 F(t)=\frac{dF'(1)}{a}W(t)
 +\sum_{l\ge2}(-1)^{l+1}d^l F^{[l]}(1)\frac{W(t)^l}{a}.
\end{equation}
Since \(W(0)=0\) and \(W'(0)=xF'(0)\), comparison of the linear
coefficients gives \(a=dxF'(1)\) whenever \(F'(0)\ne0\).
Conversely we eliminate \(x\) by \(x=a/(dF'(1))\).
The right side of \eqref{fs:divided} then defines an operator
\(\Phi(F;d,a)\).

Put \(R_1=R\) and let \(\mathcal B\) be the Banach space of
functions holomorphic on \(|t|<R_1\), continuous on its closure and
vanishing at zero, with the supremum norm. Near \(F=t\) the number
\(F'(1)\) is close to \(1\) by the Cauchy estimate on a disk about
\(1\). Put \(u=a/(dF'(1))\). The function
\(\Omega(u)=(1-(1-F(ut))^d)/d\) is holomorphic in \(u\) near zero,
uniformly for \(|t|\le R_1\), and vanishes at \(u=0\). The first term of
\eqref{fs:divided} equals \(\Omega(u)/u\), a divided difference that is
holomorphic across \(u=0\) with value \(F'(0)t\) there.
The point \(w=1-dW\) lies in a small disk about \(1\), where the Taylor
series of \(F\) converges with the Cauchy bounds
\(|F^{[l]}(1)|\le\|F\|(R_1-1)^{-l}\). Since \(W=O(u)\), the \(l\)-th
feedback term is \(O(a^{l-1})\) and the series converges for small
\(a\). Hence \(\Phi\) is holomorphic in \((F,d,a)\) near
\((t,d_0,0)\), with values in \(\mathcal B\), and
\(\Phi(F;d,0)=F'(0)t\).

The linear coefficient of \(\Phi(F)\) equals \(F'(0)\) for every \(F\),
by the choice of \(x\). Split \(F=st+N\) with \(N(0)=N'(0)=0\). The
equation \(F=\Phi(F)\) becomes \(N=\Pi\Phi(st+N)\), where \(\Pi\) removes
the linear term, together with the value condition \(s+N(1)=1+a\).
At \(a=0\) the solution is \(N=0\), \(s=1\). There the derivative of the
first equation in \(N\) is the identity, since \(\Pi\Phi(F;d,0)=0\). The
derivative of the value condition in \(s\) equals \(1\). The implicit
function theorem gives a holomorphic solution \((s,N)\) for
\((d,a)\) near \((d_0,0)\). Then \(f=1-F\), restricted to the open disk
\(|t|<R\), and \(E=1/(dF'(1))\) solve \eqref{fs:eq}.

For the formal statements write \(F=\sum_k F_ka^k\). In
\eqref{fs:divided} the coefficient of \(t^n\) in \(F(ut)\) carries the
factor \(u^n\), and \(u\) is a multiple of \(a\). Hence the part of
\(\Phi(F)\) of spatial degree \(n\ge2\) carries at least \(a^{n-1}\),
and each feedback term carries at least \(a^{l-1}\). The coefficient of
\(a^k\) in \(\Pi\Phi(F)\) therefore depends only on
\(F_0,\ldots,F_{k-1}\). This determines \(\Pi F_k\), and the value
condition determines the slope of \(F_k\). The operations involved are
products, the binomial coefficients \(\binom dn\), powers of \(d\) and
\(1/d\), and inversion of \(F'(1)=1+O(a)\). By induction \(F_k\) is a
polynomial of degree at most \(k+1\) with coefficients in
\(\mathbb Q[d,d^{-1}]\), and so is the coefficient of \(a^k\) in
\(E=1/(dF'(1))\). The same recursion proves formal uniqueness, since a
formal solution with \(F_0=t\) has \(F'(0)\ne0\) and so satisfies
\(x=a/(dF'(1))\).
\end{proof}

For example, at \(d=2\) the recursion gives
\(E(2,a)=1/2-3a/8+7a^2/16-31a^3/64+O(a^4)\).
At \(d=1\) the solution is explicit.

\begin{remark}\label{fs:endpoint}
At \(d=1\) we have \(E=1/(1+a)\) and \(f(t)=1-(1+a)t\). Indeed then
\(x=a/(1+a)\), \(f(xt)=1-at\) and
\(f(1-at)=-a+a(1+a)t=-af(t)\). By the uniqueness in
Proposition~\ref{fs:germ} this is the germ. The relations
\((1+a)E-1=0\) and \(f(t)-1+(1+a)t=0\) show that conclusion (a) of
Theorem~\ref{th:freejoint} fails at \(d=1\). For every \(d\) the
normalizations \(f(0)=1\) and \(f(1)=-a\) show that some restriction on
\(t_0\) is needed in conclusion (b).
\end{remark}

The hypothesis of Theorem~\ref{th:freejoint} holds for every complex
\(d\) other than \(0\) and \(\pm1/n\), \(n\ge1\). Indeed a rational
\(d=m/n\) in lowest terms with \(|m|\ge2\) lies in \(p\mathbb Z_p\) for
every prime \(p\) dividing \(m\). Every irrational complex order is
included by Theorem~\ref{th:freejoint}. The orders \(d=1/n\) with \(n\ge2\) and \(d=-1/n\) are
not treated here.

The independence assertions of Theorems~\ref{th:freejoint} and
\ref{th:mixed} are statements about germs. A polynomial identity among derivatives continues along any
path along which all the functions involved continue, by the identity
theorem. These independence assertions therefore hold on every
connected analytic continuation of the germs. These assertions do not give arithmetic
information about individual complex values of the parameter jets, for
example at \((d,a)=(2,-q)\).

\subsection{Descent and specialization}

Two elementary lemmas reduce the coefficient fields in the theorems to
fields of rational coefficients, and pass from one order to others.
For a field \(k\subset\mathbb C\) let \(k[t]\{a\}\) denote the power
series in \(a\) whose coefficients are polynomials in \(t\) over \(k\).

\begin{lemma}\label{fs:descent}
Let \(k\subset\mathbb C\) be a subfield and let
\(\phi_1,\ldots,\phi_N\in k[t]\{a\}\). If the \(\phi_n\) are linearly
dependent over \(\mathbb C(a,t)\), then they are linearly dependent over
\(k(a,t)\). The same holds with \(t\) absent.
\end{lemma}

\begin{proof}
Clear denominators. A dependence over \(\mathbb C[a,t]\) is a
dependence over \(\mathbb C\) of finitely many series
\(a^\alpha t^\beta\phi_n\). Their coefficients, indexed by the
monomials \(a^it^j\), lie in \(k\). A finite family of vectors with
entries in \(k\) has the same rank over \(k\) and over \(\mathbb C\),
since the rank is detected by finitely many minors.
\end{proof}

Let \(d\) be fixed. By Proposition~\ref{fs:germ} the functions
\(\partial_a^iE\) and \(\partial_a^if(t)\) lie in
\(\mathbb Q(d)[t]\{a\}\). A polynomial relation among finitely many of
them over \(\mathbb C(a,t)\) is a linear dependence among monomials in
them. By Lemma~\ref{fs:descent} it may be taken with coefficients in
\(\mathbb Q(d)[a,t]\). The same applies with \(d\) as a variable, using
\(\mathbb Q[d,d^{-1}][t]\{a\}\).
Since \(x=aE\), the derivatives of \(E\) and of \(x\) are related by an
invertible triangular change over \(\mathbb Q(a)\). We use \(x\) in
place of \(E\) whenever convenient.

\begin{lemma}\label{fs:minors}
Let \(\mathcal D_0\) be the set of complex \(d\ne0\) for which
conclusion (a) of Theorem~\ref{th:freejoint} holds.
\begin{enumerate}
\item If \(d\in\mathcal D_0\), then conclusion (b) holds at \(d\).
\item If \(\mathcal D_0\) contains one rational number, then it contains
every transcendental number, and the last assertion of
Theorem~\ref{th:freejoint} holds.
\end{enumerate}
\end{lemma}

\begin{proof}
Fix finitely many distinct monomials \(\mu_1,\ldots,\mu_N\) in the
functions \(\partial_a^iE\), \(\partial_a^if(t)\), \(i\le r\). Consider
the family \(a^\alpha\mu_n\), \(\alpha\le A_0\). The coefficient of
\(a^k\) in each member is a polynomial in \(t\) with coefficients in
\(\mathbb Q[d,d^{-1}]\).

For (1), linear independence of the family over \(\mathbb C(t)\) means
that some maximal minor of its coefficient matrix, indexed by finitely
many powers of \(a\), is a nonzero polynomial \(\Delta(t)\) over
\(\mathbb Q(d)\). It does not vanish at \(t_0\) transcendental over
\(\mathbb Q(d)\). Then the family at \(t=t_0\) is linearly independent
over \(\mathbb C\). Every relation over \(\mathbb C(a)\) at \(t=t_0\)
among the \(\mu_n\) is such a dependence for suitable \(A_0\).

For (2), expand also in \(t\). Independence of the family
\(a^\alpha t^\beta\mu_n\) over \(\mathbb C\) at a rational \(d_1\) gives
a maximal minor \(\Delta(d)\in\mathbb Q[d,d^{-1}]\) with
\(\Delta(d_1)\ne0\). Then \(\Delta\) is a nonzero Laurent polynomial. It
does not vanish at a transcendental \(d\), and it is a nonzero element
of every field of meromorphic functions of \(d\). In the first case the
family is independent over \(\mathbb C\) at that \(d\). In the second it
is independent over the field \(\mathbf M\) of meromorphic functions on
a connected open set, since its coefficient vectors have entries in
\(\mathbb Q[d,d^{-1}]\subset\mathbf M\). Letting the monomials and the
exponents vary proves both assertions.
\end{proof}

\subsection{Plan of the proofs}

Theorem~\ref{th:freejoint}(a) is proved in three cases.
If \(d\) is algebraic and some embedding of \(\mathbb Q(d)\) into
\(\mathbb Q_p\) maps \(d\) into \(p\mathbb Z_p\), it is proved in
Section~\ref{fs:local} (Proposition~\ref{fs:localjoint}). This covers every
rational \(d>1\), and also \(d=2\). If \(d\) is algebraic and
irrational, it is proved in Section~\ref{fs:moving}
(Proposition~\ref{fs:irrjoint}). If \(d\) is transcendental, it follows
from the case \(d=2\) by Lemma~\ref{fs:minors}(2). Every real \(d>1\)
falls into one of the three cases. Conclusion (b) and the last
assertion then follow from Lemma~\ref{fs:minors}.
Theorem~\ref{th:orbit} is proved in Section~\ref{fs:sums}, and
Theorem~\ref{th:mixed} and Corollary~\ref{co:mixed} in
Section~\ref{fs:moving}. Theorem~\ref{th:relative} is proved in
Section~\ref{fs:relative} by a third method, a reduction of the
functional equation modulo a root of \(a\).

The two methods are different. In Section~\ref{fs:local} the family is
continued \(p\)-adically to the boundary of its domain, where the
Taylor coefficients of the scale become congruent to orbit sums of the
profile. In Section~\ref{fs:moving} coefficients of the expansion at
primes where \(d^p\) reduces to a conjugate of \(d\) produce first a
free parameter, and then a linearized equation with infinitely many
poles.

\subsection{Continuation to the physical fixed point}\label{fs:cont}

In this subsection \(d=2\), and we write \(E(a)=E(2,a)\) and
\(f(t;a)=f(t;2,a)\). By Section~\ref{fs:def} the pair \((f,-q)\) solves
\eqref{fs:eq} at \(a=-q\). We show that the germ of
Proposition~\ref{fs:germ} continues to this solution. The proof is
computer-assisted. Nothing else in the paper depends on it.

\begin{proposition}\label{fs:real}
Let \(a_*=-q\) and \(J=[0.399535,\,0.399536]\).
\begin{enumerate}
\item The germs \(E(a)\) and \(f(t;a)\) continue holomorphically to
\(|a|<2/5\) and to \(\{|a|<2/5\}\times\{|t-1|<3\}\), respectively.
The Taylor series \(E(a)=\sum_nE_na^n\) satisfies
\(\sum_n|E_n|(2/5)^n<0.778\).
\item We have \(0.39953528<a_*<0.39953529\). The profile \(f\) of
Section~\ref{se:intro} is holomorphic on \(|t|<8\), and
\(f(t;a_*)=f(t)\) for \(|t-1|<3\). Moreover \(E(a_*)=a_*\).
\item The function \(E(a)-a\) has a simple zero at \(a_*\) and no other
zero in \(J\). For every \(N\ge15000\) the function
\(\sum_{n\le N}E_na^n-a\) has exactly one zero \(a_N\) in \(J\), and
\[
 |a_N-a_*|\le\frac{0.778}{0.99}\Bigl(\frac{a_*}{0.4}\Bigr)^{N+1}.
\]
\end{enumerate}
\end{proposition}

The proof is a contraction argument in an algebra of absolutely
convergent double series, near an explicit polynomial approximation of
the germ. The approximation is the Taylor polynomial of degree \(28\)
of Proposition~\ref{fs:germ}. Four groups of inequalities, (C1)--(C4)
below, are verified by a computer in exact integer and rational
arithmetic. The ancillary files include \texttt{continuation.py} and
its saved output. They are in the folder \texttt{paper-hypertranscendence/anc} of
\url{https://github.com/slitsey/catalan-irrationality-measure}. The only numerical input is Lanford's enclosure of the fixed point
\cite[Theorem~1 and Section~4, Remark~2 and Table~1]{clLanford}.

\subsubsection*{The spaces}
Put \(w=5a/2\) and \(v=(t-1)/3\), so that \(|a|\le2/5\) and
\(|t-1|\le3\) become \(|w|\le1\) and \(|v|\le1\). Let \(\mathcal W\) be
the Banach algebra of double series
\(\sum_{n,j\ge0}c_{nj}w^nv^j\) with norm \(\sum|c_{nj}|<\infty\). Its
elements are continuous on the closed bidisk and holomorphic inside,
and the norm is submultiplicative. Let \(\mathcal W_a\subset\mathcal W\)
be the subalgebra of series in \(w\) alone. Let \(\mathcal H\subset\mathcal W\)
be the closed subspace of series of degree at least two in \(v\), and
let \(\Pi\) be the projection of \(\mathcal W\) onto \(\mathcal H\). If
\(u=\sum_ju_jv^j\in\mathcal W\) with \(u_j\in\mathcal W_a\), and
\(G\in\mathcal W\) has \(\|G\|<1\), then the composition
\(u(G)=\sum_ju_jG^j\) converges in \(\mathcal W\).

For \(H\in\mathcal H\) put
\[
 k=-(1+a)+H(-1/3)\in\mathcal W_a,\qquad
 u(v)=-a+3kv+H(v).
\]
The function \(t\mapsto u((t-1)/3)\) takes the value \(1\) at \(t=0\),
the value \(-a\) at \(t=1\), and has derivative \(k\) at \(t=1\). When
\(k\) is invertible in \(\mathcal W_a\) put \(x=-a/(2k)\) and
\[
 y=\frac{x(1+3v)-1}3,\qquad \beta=u(y),\qquad \zeta=\frac{\beta^2-1}3 .
\]
Here \(x(1+3v)=xt\), \(\beta\) is the profile at \(xt\), and
\(\beta^2=1+3\zeta\). If \(\|y\|<1\) and \(\|\zeta\|<1\), define
\[
 \mathcal G(H)=-\Pi\,u(\zeta)/a .
\]
The division is possible. At \(w=0\) we have \(a=x=0\), \(y=-1/3\),
\(\beta=u(-1/3)=1\) and \(\zeta=0\), so \(u(\zeta)\) vanishes at
\(w=0\). Division by \(a=2w/5\) of a series divisible by \(w\) has norm
\(5/2\).

The constant term in \(w\) of \(\mathcal G(H)\) vanishes for every
\(H\). Indeed \(H(\zeta)\) is divisible by \(w^2\), since \(\zeta\) is
divisible by \(w\). Next \(\beta=1+u'(-1/3)\,x(1+3v)/3+O(w^2)\), so the
coefficient of \(w\) in \(\zeta=(\beta^2-1)/3\), and hence in
\(u(\zeta)=-a+3k\zeta+H(\zeta)\), is affine in \(v\). The projection
\(\Pi\) removes it.

\begin{lemma}\label{fs:fixedeq}
Let \(H\in\mathcal H\) with \(\mathcal G(H)=H\), and let \(|w|<1\). Then
\(f_H(t)=u((t-1)/3)\) and \(E_H=-1/(2k)\) satisfy \eqref{fs:eq} for
\(|t-1|<3\), with \(x=aE_H\). Conversely, if a function \(f\) holomorphic
on \(|t-1|\le3\), a number \(a\ne0\) and \(x=-a/(2f'(1))\) satisfy
\eqref{fs:eq}, and the quantities above formed with the spatial part of
\(f(1+3v)\) have norms below one, then that spatial part is a fixed
point of \(\mathcal G\) evaluated at \(w=5a/2\).
\end{lemma}

\begin{proof}
Put \(\mathcal E(t)=f_H(f_H(xt)^2)+af_H(t)=u(\zeta)+au(v)\). Then
\(\Pi\mathcal E=-a\mathcal G(H)+aH=0\), so \(\mathcal E\) is affine in
\(t\). At \(t=0\) we get \(f_H(1)+af_H(0)=-a+a=0\). The derivative at
\(t=0\) is \(2xf_H'(1)f_H'(0)+af_H'(0)=0\), since \(2xk=-a\). Hence
\(\mathcal E=0\). The converse is the same computation read
backwards.
\end{proof}

\subsubsection*{The approximate solution and the inequalities}
Let \(H_0\in\mathcal H\) consist of the terms of degree \(2\) to \(32\)
in \(v\) of the Taylor polynomial of degree \(28\) in \(a\) of
\(f(1+3v;a)\), with each coefficient rounded down to a multiple of
\(2^{-90}\). The Taylor coefficients are computed exactly by the
recursion of Proposition~\ref{fs:germ}. In the variable \(a/4\) they are
integers. We write \(k_0,x_0,u_0,y_0,\beta_0,\zeta_0\) for the
quantities formed with \(H_0\), and \(u_0=\sum_ju_{0,j}v^j\). Let
\(\Lambda\) be the derivative of \(\mathcal G\) at \(H_0\). For
\(h\in\mathcal H\) put \(\eta=h(-1/3)\in\mathcal W_a\). Then
\(\|\eta\|\le\|h\|/9\), since \(h\) has degree at least two in \(v\). Differentiating the definitions
gives
\[
 \dot x=-\frac{x_0\eta}{k_0},\quad
 \dot y=\frac{(1+3v)\dot x}3,\quad
 \dot\beta=h(y_0)+3\eta y_0+u_0'(y_0)\dot y,\quad
 \dot\zeta=\frac{2\beta_0\dot\beta}3,
\]
and
\[
 \Lambda h=-\Pi\{h(\zeta_0)+3\eta\zeta_0+u_0'(\zeta_0)\dot\zeta\}/a .
\]
The operator \(\Lambda\) commutes with multiplication by elements of
\(\mathcal W_a\). Its norm on \(\mathcal H\) is therefore the supremum of
\(\|\Lambda v^j\|\) over \(j\ge2\). Let \(\Lambda_{24}\) be the finite
polynomial operator obtained by taking, for \(2\le j\le24\), the
polynomial center of the enclosure of \(\Lambda v^j\) computed below and
retaining only output degrees \(2\) to \(24\) in \(v\). On \(v^j\) for
\(j>24\) it is zero, and it extends by linearity over \(\mathcal W_a\).
The column enclosure errors and discarded rows or columns are counted
in \(\Lambda-\Lambda_{24}\).

The computation represents every element of \(\mathcal W\) by a
polynomial of degree at most \(39\) in \(w\) and \(32\) in \(v\), with
coefficients in \(2^{-90}\mathbb Z\), together with a bound for the
norm of the difference. Products are formed exactly and then rounded.
The norm of every omitted or rounded term is added to the bound, and
products of bounds are estimated by submultiplicativity. The inverse of
\(k_0\) is a polynomial \(\kappa\) together with the bound
\(\|\kappa\|\epsilon/(1-\epsilon)\), where \(\epsilon=\|1-\kappa k_0\|<1\).
The constant terms \(\beta_0=1\) and \(\zeta_0=0\) at \(w=0\) are imposed
exactly. For the columns \(v^j\) with \(j\ge25\) the computation uses
\(\|h(y_0)\|\le\|y_0\|^j\), \(\|h(\zeta_0)\|\le\|\zeta_0\|^j\) and
\(|\eta|=3^{-j}\). The resulting bound for \(\|\Lambda v^j\|\) decreases
in \(j\), since \(\|y_0\|,\|\zeta_0\|<1\), so its value at \(j=25\) bounds
all of these columns. The script verifies:
\begin{itemize}
\item[(C1)] \(\|\mathcal G(H_0)-H_0\|<1.292\cdot10^{-5}\).
\item[(C2)] \(\|\Lambda_{24}\|<2.230\), \(\|\Lambda_{24}^2\|<0.4824\) and
\(\|\Lambda-\Lambda_{24}\|<0.0349\).
\item[(C3)] \(\|k_0^{-1}\|<1.554683\), \(\|y_0\|<0.747916\),
\(\|\beta_0\|<2.028056\) and \(\|\zeta_0\|<0.824100\). At \(s=0.749\)
and \(s=0.826\) the sums \(\sum_jj\|u_{0,j}\|s^{j-1}\) are below
\(7.504\) and \(8.071\), and the sums
\(\sum_jj(j-1)\|u_{0,j}\|s^{j-2}\) are below \(6.985\) and \(7.757\).
\item[(C4)] Let \(p(t)=1+\sum_{m=1}^{40}p_mt^m\) be the polynomial of
Lanford's Table~1, in \(t=z^2\). Every number within
\(1.5\cdot10^{-23}\) of \(p(1)\) lies in the interval
\((-0.39953529,-0.39953528)\). The bounds (C4a) and (C4b) stated in the
proof below hold.
\end{itemize}
In (C4) the script uses \(p_1,\ldots,p_{20}\) rounded to twelve
significant digits, with the bound \(10^{-10}|p_m|\) for the rounding,
and explicit upper bounds for \(|p_{21}|,\ldots,|p_{40}|\).
From (C2), \(\|\Lambda\|<2.265\) and
\[
 \|\Lambda^2\|\le\|\Lambda_{24}^2\|+2\|\Lambda_{24}\|\,\|\Lambda-\Lambda_{24}\|
 +\|\Lambda-\Lambda_{24}\|^2<0.640 .
\]

\subsubsection*{The ball}
Let \(r=1/5000\) and let \(\mathcal B\) be the closed ball of radius
\(r\) about \(H_0\) in \(\mathcal H\). For \(H\in\mathcal B\) we have
\(\|H(-1/3)-H_0(-1/3)\|\le r/9\), and (C3) gives
\(\|k^{-1}\|\le1.554683/(1-1.554683\,r/9)<1.555\). Hence
\(\|x\|\le\frac25\cdot\frac{1.555}2=0.311\). We bound derivatives with
respect to \(H\) on \(\mathcal B\), in operator norm. Since \(\dot x=-x\eta/k\) and
\(\ddot x=-a\eta^2/k^3\), the first and second derivatives of \(y\) are
below \(\frac43\cdot0.311\cdot\frac{1.555}9<0.072\) and
\(\frac43\cdot\frac25\cdot\frac{1.555^3}{81}<0.025\). Thus
\(\|y\|<0.747916+0.072r<0.749\). A variation \(h\) of \(H\) changes
\(u\) by \(h(v)+3\eta v\). For \(\|\xi\|\le s<1\) its value at \(\xi\)
has norm at most \((s^2+s/3)\|h\|\), and its derivative at \(\xi\) has
norm at most \((\max_{j\ge2}js^{j-1}+1/3)\|h\|\). This factor is below
\(2.1\) at \(s=0.749\) and below \(2.7\) at \(s=0.826\). The two sums in
(C3) change on \(\mathcal B\) by at most \(r((1-s)^{-2}+1/3)\) and
\(2r(1-s)^{-3}\). So they stay below \(7.52\), \(8.09\), \(7.1\) and
\(7.9\). It follows that the first and second derivatives of \(\beta\)
are below
\[
 0.749^2+\tfrac{0.749}3+7.52\cdot0.072<1.36,\qquad
 2\cdot2.1\cdot0.072+7.1\cdot0.072^2+7.52\cdot0.025<0.53,
\]
and that \(\|\beta\|<2.028056+1.36r<2.030\). For
\(\zeta=(\beta^2-1)/3\) the first and second derivatives are below
\(\frac23\cdot2.030\cdot1.36<1.85\) and
\(\frac23(1.36^2+2.030\cdot0.53)<1.96\), and
\(\|\zeta\|<0.824100+1.85r<0.826\). Since \(u\) depends linearly on
\(H\),
\[
 \|D^2\mathcal G(H)\|\le\tfrac52\bigl(2\cdot2.7\cdot1.85+7.9\cdot1.85^2
 +8.09\cdot1.96\bigr)<133\qquad(H\in\mathcal B).
\]
Each of these scalar inequalities is also checked by the script, in
exact rational arithmetic.

\begin{proof}[Proof of Proposition~\ref{fs:real}]
Step 1: \emph{a fixed point in \(\mathcal W\).} Define
\(\mathcal G^\sharp(H)=H-(I+\Lambda)(H-\mathcal G(H))\) on \(\mathcal B\).
Its derivative is
\(D\mathcal G^\sharp(H)=\Lambda^2+(I+\Lambda)(D\mathcal G(H)-\Lambda)\).
By the bounds above,
\(\|D\mathcal G^\sharp(H)\|<0.640+3.265\cdot133\,r<0.727\) on
\(\mathcal B\). By (C1),
\(\|\mathcal G^\sharp(H_0)-H_0\|<3.265\cdot1.292\cdot10^{-5}
<(1-0.727)r\). For \(H\in\mathcal B\) the mean value inequality gives
\(\|\mathcal G^\sharp(H)-H_0\|<0.727r+(1-0.727)r=r\). Hence
\(\mathcal G^\sharp\) maps \(\mathcal B\) into itself and is a
contraction there. It has a unique fixed point \(H_*\)
in \(\mathcal B\). Since \(\|\Lambda^2\|<1\), the operator
\(I-\Lambda^2=(I+\Lambda)(I-\Lambda)\) is invertible, so \(I+\Lambda\)
is injective. Therefore the fixed points of \(\mathcal G^\sharp\) and of
\(\mathcal G\) in \(\mathcal B\) coincide.

Step 2: \emph{continuation, part (1).} The coefficient of \(w^0\) in
\(H_*\) vanishes, since that of \(\mathcal G(H_*)\) vanishes. By Lemma~\ref{fs:fixedeq}, the function
\(f_*(t)=u_*((t-1)/3)\) and \(E_*=-1/(2k_*)\) solve \eqref{fs:eq} for
\(|w|<1\) and \(|t-1|<3\), and \(f_*=1-t\), \(E_*=1/2\) at \(a=0\). The
coefficients of \(f_*\) in powers of \(a\) are holomorphic on
\(|t-1|<3\), which contains \(|t|<2\). By the uniqueness assertion of
Proposition~\ref{fs:germ}, with any \(R\in(1,2)\), the Taylor
coefficients of \(f_*\) and \(E_*\) are those of the germ. This proves
the continuation. Since \(\|k_*^{-1}\|<1.555\) in \(\mathcal W_a\), the
Taylor series of \(E\) satisfies
\(\sum_n|E_n|(2/5)^n=\|E_*\|<0.778\).

Step 3: \emph{uniqueness at a fixed parameter.} Fix \(w_1\) with
\(|w_1|\le1\) and \(w_1\ne0\). Let \(\mathcal H_1\) be the space of series in \(v\) alone
of degree at least two with absolutely summable coefficients, and let
\(\mathcal G_1\) be defined on it by the same formulas with \(a=2w_1/5\).
Evaluation at \(w=w_1\) does not increase norms, and it commutes with
products, compositions and the division by \(a\). So it carries
\(\mathcal G\), \(\Lambda\) and \(D^2\mathcal G\) to \(\mathcal G_1\),
to the derivative \(\Lambda_1\) of \(\mathcal G_1\) at \(H_0(w_1)\), and
to \(D^2\mathcal G_1\). An element of \(\mathcal H_1\), regarded as a
series constant in \(w\), keeps its norm and evaluates to itself. Hence
\(\|\Lambda_1\|\le\|\Lambda\|\) and \(\|\Lambda_1^2\|\le\|\Lambda^2\|\).
Let \(\mathcal B_1\) be the ball of radius \(r\) about \(H_0(w_1)\) in
\(\mathcal H_1\). For \(h_1\in\mathcal B_1\) the series
\(H=H_0+(h_1-H_0(w_1))\) lies in \(\mathcal B\) and evaluates to
\(h_1\). So all bounds of the ball hold on \(\mathcal B_1\), and the
argument of Step 1 applies to
\(\mathcal G_1^\sharp(h)=h-(I+\Lambda_1)(h-\mathcal G_1(h))\). Thus
\(\mathcal G_1\) has exactly one fixed point in \(\mathcal B_1\). It is
\(H_*(w_1)\).

Step 4: \emph{Lanford's fixed point, part (2).} By
\cite[Theorem~1]{clLanford} there is an even function \(g_L\),
holomorphic on \(|z|<\sqrt8\) and real on the real axis, with
\(g_L(0)=1\), whose restriction to \([-1,1]\) is a fixed point of the
period-doubling operator \(\psi\mapsto-\psi(\psi(-a_\psi z))/a_\psi\),
\(a_\psi=-\psi(1)\).

We identify \(g_L\) with the fixed point \(g\) of \eqref{eq:feig} by
uniqueness of the nondegenerate real period-doubling fixed point
\cite[Section~1, Theorem~1.4]{clCMMT}. For \(g_L\) the critical point
is nondegenerate by Cauchy's estimate on the error in Lanford's
Remark~2 \cite[Section~4, Remark~2]{clLanford}, since the coefficient
of \(z^2\) in Table~1 is \(-1.5276\ldots\). For either map \(u\), put
\(q_u=u(1)\) and take its core interval \([q_u,1]\). The period-two
interval \([u^2(0),u^4(0)]\) is \(q_u[q_u,1]=[q_u,q_u^2]\), and its
image is \([u^3(0),1]\), disjoint from it by the period-doubling
combinatorics. For \(g_L\) disjointness follows from Lanford's condition
D2 \cite{clLanford}. Multiplication by \(q_u\) conjugates \(u\) on its
core interval to \(u^2\) on the smaller interval by the fixed point
equation. Affinely rescaling each core interval to \([0,1]\) gives an
analytic unimodal map with critical value \(1\), value \(0\) at the
right endpoint, a quadratic tip, and exactly the return rescaling in the
cited theorem. As both normalized maps are fixed by this
renormalization, Theorem~1.4 of \cite{clCMMT} identifies them. The
affine conjugacy in the original coordinates takes \(0\) to \(0\) and
\(1\) to \(1\) by the critical point and critical value normalizations,
so it is the identity.

Write \(g(z)=f(z^2)\). Then \(f\) is holomorphic on \(|t|<8\), and
\(a_*=-f(1)\). By (C4) the bound \(1.5\cdot10^{-23}\) at \(t=1\) gives
\(0.39953528<a_*<0.39953529\). With \(t=z^2\) the fixed point equation
reads \(f(f(a_*^2t)^2)=-a_*f(t)\), so \eqref{fs:eq} holds with
\(x=a_*^2\). Differentiating at \(t=0\) gives
\(2xf'(1)f'(0)=-a_*f'(0)\), so \(x=-a_*/(2f'(1))\). Let \(H_L\) be the
part of degree at least two in \(v\) of \(f(1+3v)\), and let
\(w_*=5a_*/2\). Then:
\begin{itemize}
\item[(C4a)] \(\|H_L-H_0(w_*)\|<1.66\cdot10^{-5}\).
\end{itemize}
This bound is the sum of four terms. The first is the norm of the
spatial part of \((f-p)(1+3v)\). Lanford's bound \(5\cdot10^{-7}\) on
\(|t|\le6\) contains the disk \(|t-1|\le5\), so by Cauchy's estimate
this norm is at most
\(5\cdot10^{-7}\sum_{j\ge2}(3/5)^j=4.5\cdot10^{-7}\). The second is the
effect of rounding \(p_1,\ldots,p_{20}\) and omitting
\(p_{21},\ldots,p_{40}\). Since \(\|(1+3v)^m\|=4^m\), this is at most
the sum of the corresponding coefficient errors times \(4^m\). The third
is the exact distance from the rounded polynomial to \(H_0(w)\) at
\(a=0.3995355\). The fourth is the change of \(H_0\) between this value
and \(a_*\), which is at most \(5\cdot10^{-7}\) times the sum of
\(n|c|/(2/5)\) over the coefficients \(c\) of \(w^nv^j\) in \(H_0\).
By (C4a), \(H_L\in\mathcal B_1\) for \(w_1=w_*\). The bounds of Step 1
give \(\|y\|,\|\zeta\|<1\) for \(H_L\), so Lemma~\ref{fs:fixedeq}
shows that \(H_L\) is a fixed point of \(\mathcal G_1\). By Step 3,
\(H_L=H_*(w_*)\). Hence \(f(t;a_*)=f(t)\) for \(|t-1|<3\), and
\(E(a_*)=x/a_*=a_*\).

Step 5: \emph{the zero, part (3).} The Taylor coefficients of \(E\) are
rational, so \(E\) and \(k=-1/(2E)\) are real on \(J\). By the second
part of (C4):
\begin{itemize}
\item[(C4b)] On \(J\) the polynomial \(k_0\) satisfies
\(-1.252<k_0<-1.251\) and \(-0.60<k_0'<-0.1\), where the prime is the
derivative in \(a\).
\end{itemize}
In \(\mathcal W_a\) we have \(\|k_*-k_0\|\le r/9\), so
\(|k-k_0|\le r/9\) on \(|a|\le2/5\). By Cauchy's estimate,
\(|k'-k_0'|\le(r/9)/(0.4-0.399536)<0.049\) on \(J\). Hence \(k'<0\) and
\(E'=k'/(2k^2)<0\) on \(J\), so \((E(a)-a)'<-1\) there. Since
\(E(a_*)=a_*\) and \(a_*\) lies at distance more than \(2.8\cdot10^{-7}\)
from both ends of \(J\), the function \(E(a)-a\) has the simple zero
\(a_*\), no other zero in \(J\), and values of modulus above
\(2.8\cdot10^{-7}\) and opposite signs at the two ends.

Let \(N\ge15000\) and \(\varrho=0.399536/0.4\). For \(a\in J\) the tail
\(\sum_{n>N}|E_n|a^n\) is at most \(0.778\varrho^{N+1}<2\cdot10^{-7}\),
by part (1). The derivative of the tail is at most
\(0.778(N+1)\varrho^N/0.4<0.01\), because \(n\varrho^{n-1}\) decreases
for \(n\ge N+1\). So \(\sum_{n\le N}E_na^n-a\) has opposite signs at the
ends of \(J\) and derivative below \(-0.99\) on \(J\). It has exactly one
zero \(a_N\) there. The mean value theorem between \(a_N\) and \(a_*\),
together with the tail bound \(0.778(a_*/0.4)^{N+1}\) at \(a_*\), gives
the stated estimate.
\end{proof}
\section{Orders with a local prime}\label{fs:local}

In this section \(p\) is a prime and \(d\) is a nonzero algebraic
number with an embedding of \(\mathbb Q(d)\) into \(\mathbb Q_p\) that
maps \(d\) into \(p\mathbb Z_p\). We identify \(d\) with its image. We
prove the following case of Theorem~\ref{th:freejoint}, and
Theorem~\ref{th:orbit}.

\begin{proposition}\label{fs:localjoint}
For such \(d\) the functions \(\partial_a^iE(d,a)\) and
\(\partial_a^if(t;d,a)\), \(i\ge0\), are algebraically independent over
\(\mathbb C(a,t)\).
\end{proposition}

The idea is as follows. Over \(\mathbb C_p\) the family can be
continued in the scale through an infinite sequence of weighted tori,
on which the profile is dominated by the iterates of a Frobenius-like
map. Differential identities survive this continuation. At the end of
the sequence the Taylor coefficients of the scale, translated in the
parameter, become congruent to sums of the profile along the orbit of
\(t=1\) under the dilation. These orbit sums are independent, because
Frobenius multiplies their weights by \(p\) in a way that a polynomial relation
cannot follow. For \(p=d=2\) the inner map is the logistic polynomial
\(Y-Y^2\). The relative profile at \(d=2\) can also be compared with
B\"ottcher functions, whose differential algebraicity Becker and
Bergweiler classified \cite{BeckerBergweiler}. The argument below does
not use that classification.

\subsection{Coordinates}\label{fs:coords}
Let \(\mathbb C_p\) be the completion of an algebraic closure of
\(\mathbb Q_p\), with the valuation \(v\) normalized by
\(v(p)=p-1\) (this is \(p-1\) times the usual valuation with
\(v_p(p)=1\)). Fix \(\pi\in\mathbb C_p\) with \(\pi^{p-1}=p\), so
\(v(\pi)=1\). The Taylor coefficients of \(E\) and \(f\) lie in
\(\mathbb Q[d,d^{-1}]\subset\mathbb Q_p\).

In the proof of Proposition~\ref{fs:germ} put \(F=\pi Z\) and
\(a=d\pi A\). The relations \(a=dxF'(1)\) and \(F(1)=1+a\) become
\begin{equation}\label{fs:scalar}
 A=xZ'(1),\qquad G:=\pi Z(1)-1-d\pi A=0 .
\end{equation}
Put
\[
 H(Y)=\frac{1-(1-\pi Y)^d}{d\pi}=\sum_{n\ge1}h_nY^n,\qquad
 \Psi(w)=\frac wx+\sum_{l\ge2}(-1)^{l+1}(d\pi)^{l-1}Z^{[l]}(1)\frac{w^l}{A}.
\]
Dividing \eqref{fs:divided} by \(\pi\) gives
\begin{equation}\label{fs:Zeq}
 Z(t)=\Psi\bigl(H(Z(xt))\bigr).
\end{equation}
We call the terms of \(\Psi\) with \(l\ge2\) the feedback. Write
\(s=Z'(0)\).

\begin{lemma}\label{fs:inner}
We have
\(h_n=(-1)^{n-1}\pi^{n-1}\binom{d-1}{n-1}/n\), so \(h_1=1\) and
\(v(h_n)\ge n-1-(p-1)v_p(n)\). The coefficient \(c=h_p\) satisfies
\(c\equiv1\pmod p\). The divided derivatives are
\(H^{[n]}(Y)=h_n(1-\pi Y)^{d-n}\). Let \(v(Y)=b\ge-1/p\).
\begin{enumerate}
\item If \(b>-1/p\), then \(v(h_nY^n)>\min(b,pb)\) for all
\(n\notin\{1,p\}\).
\item If \(b=-1/p\), the same holds except for \(p=2\), \(n=4\). In that
case \(v(h_4)=v(d-2)\), which equals \(1\) exactly when \(4\mid d\).
\item \(v(H'(Y)-1)\ge1-1/p\).
\end{enumerate}
\end{lemma}

\begin{proof}
The formula for \(h_n\) follows from
\(\binom dn/d=\binom{d-1}{n-1}/n\). Since \(d\in\mathbb Z_p\), the
binomial coefficient is integral, which gives the bound. Also
\(h_p=(-1)^{p-1}\binom{d-1}{p-1}\), and
\(\binom{d-1}{p-1}\equiv\binom{-1}{p-1}=(-1)^{p-1}\pmod p\) because
\(d\equiv0\) and \((p-1)!\) is a unit.
The formula for \(H^{[n]}\) is direct.

Let \(b<0\), so \(\min(b,pb)=pb\). For \(2\le n<p\) we have
\(n-1+(n-p)b\ge n-1>0\). For \(n>p\),
\[
 n-1-(p-1)v_p(n)+(n-p)b=n(1-1/p)-(p-1)v_p(n)+(n-p)(b+1/p) .
\]
Now \(n\ge p^{v_p(n)}\ge p\,v_p(n)\), with equality only for \(n=p\)
or \(p=2\), \(n=4\). Hence \(n(1-1/p)\ge(p-1)v_p(n)\), with equality
only in those cases, and the last term is positive when \(b>-1/p\).
For \(b\ge0\) the comparison with \(b\) is immediate.
This proves (1) and (2) except the value of \(v(h_4)\). For \(p=2\),
\(h_4=-2\binom{d-1}3\) since \(\pi=2\), and
\(v(\binom{d-1}{3})=v(d-2)-1\) because \(d-1\) and \(d-3\) are odd.
For (3), \((1-\pi Y)^{d-1}-1\) is a binomial series with integral
coefficients in \(\pi Y\), and \(v(\pi Y)\ge1-1/p\).
\end{proof}

\subsection{Solutions on weighted tori}\label{fs:tori}

We solve \eqref{fs:Zeq} with \(s\) and \(x\) as independent variables
of prescribed valuations, and impose \(G=0\) afterwards.
For \(j\ge0\) put
\[
 k_j=jp^j-\frac{p^j-1}{p-1}.
\]
Thus \(k_0=0\), \(k_{j+1}=pk_j+p^{j+1}-1\), and \(k_j\equiv-1\pmod p\)
for \(j\ge1\). For \(h>0\) put
\[
 \sigma(h)=\max_{j\ge0}\frac{-1-k_jh}{p^j},\qquad
 b_m=\min_{j\ge0}\bigl(p^j(\sigma+mh)+k_jh\bigr)\quad(m\ge0),
\]
with \(\sigma=\sigma(h)\). These numbers describe the valuations of the
iterates of the map \(Z\mapsto(Z(xt)+cZ(xt)^p)/x\) applied to \(st\):
its \(j\)-th iterate has the leading term
\(c^{(p^j-1)/(p-1)}s^{p^j}x^{k_j}t^{p^j}\), whose valuation at
\(x^mt\) is the \(j\)-th entry in the minimum.

\begin{lemma}\label{fs:weights}
\begin{enumerate}
\item \(-1\le\sigma<0\) and \(b_0=-1\).
\item The maximum defining \(\sigma\) is attained at the single index
\(j\) on the open interval
\(I_j=\bigl((p-1)/(p^{j+1}-1),(p-1)/(p^j-1)\bigr)\), where
\(I_0=(1,\infty)\). At the common endpoint of \(I_j\) and \(I_{j+1}\)
it is attained at \(j\) and \(j+1\).
\item \(b_m=\min(\sigma+mh,\ pb_{m+1}-h)\), \(b_{m+1}\ge b_m+h\),
\(b_1\ge(h-1)/p\), and \(b_m=\sigma+mh\) for all large \(m\).
\item Let \(h\in I_j\) and \(m\le j\). Then
\(b_m=h/(p-1)-p^{-m}\bigl(1+h/(p-1)\bigr)\), and the minimum defining
\(b_m\) is attained only at the index \(j-m\).
\end{enumerate}
\end{lemma}

\begin{proof}
Put \(\beta_k(m)=p^k(\sigma+mh)+k_kh\). The index \(0\) gives
\(\sigma\ge-1\), and every entry of the maximum is negative. By
construction \(\min_k\beta_k(0)=-1\), attained exactly at the maximizing
indices. Two consecutive lines \((-1-k_jh)/p^j\) and
\((-1-k_{j+1}h)/p^{j+1}\) meet where
\((k_{j+1}-pk_j)h=p-1\), that is, at \(h=(p-1)/(p^{j+1}-1)\). Their
slopes \(-k_j/p^j\) decrease strictly in \(j\), which gives (2).
The recursion for \(k_j\) gives
\(p\beta_k(m+1)-h=\beta_{k+1}(m)\), and (3) follows: the second
entry in the minimum collects the indices \(k\ge1\), each
\(\beta_k\) increases by at least \(h\) with \(m\), the bound for
\(b_1\) follows from \(b_0=-1\le pb_1-h\), and the terms with \(k\ge1\)
grow faster in \(m\) than \(\beta_0\).
For (4), a direct computation gives
\[
 \beta_k(m)=p^{-m}\beta_{k+m}(0)+(1-p^{-m})\frac h{p-1}.
\]
Hence \(b_m\) is attained at \(k\) exactly when \(k+m\) minimizes
\(\beta(0)\) among indices at least \(m\). For \(h\in I_j\) and
\(m\le j\) this is \(k=j-m\), with \(\beta_j(0)=-1\).
\end{proof}

Let \(h>0\) be rational and \(\sigma=\sigma(h)\). Fix
\(s_0,x_0\in\mathbb C_p\) with \(v(s_0)=\sigma\), \(v(x_0)=h\), and put
\(s=s_0S\), \(x=x_0X\). For a small closed interval of radii around
\(1\) let \(\mathcal A\) be the algebra of Laurent series in \(S,X\)
converging on the corresponding closed polyannulus. Its norm is the
maximum of the four corner Gauss norms. On \(\mathcal A\langle t\rangle\),
the restricted power series in \(t\), we use the Gauss norm in \(t\)
over \(\mathcal A\). Valuations of elements of these algebras mean
minus the logarithm, to base \(p^{1/(p-1)}\), of these norms. For the
central torus \(|S|=|X|=1\) the norm is the Gauss norm in \(S,X\).

\begin{proposition}\label{fs:torus}
Let \(0<\gamma\le\min(h-\sigma,1-1/p)\). On the set of
\(Z\in\mathcal A\langle t\rangle\) with \(Z(0)=0\), \(Z'(0)=s\),
\[
 v\bigl(Z(x^mt)\bigr)\ge b_m,\qquad v\bigl(Z'(x^mt)-s\bigr)\ge\sigma+\gamma
 \qquad(m\ge0),
\]
the map \(\mathcal T(Z)=\Psi(H(Z(xt)))\), with \(A=xZ'(1)\) in
\(\Psi\), has a unique fixed point, provided the polyannulus is thin
enough. The fixed points for overlapping polyannuli agree. In
particular \(Z\), \(A\) and \(G\) are analytic on a neighborhood of
every torus \(\{v(s)=\sigma(h),\ v(x)=h\}\), \(h>0\), including
irrational \(h\).
\end{proposition}

\begin{proof}
We first work on the central torus. Let \(Z\) lie in the set. Put
\(Y=Z(x^{m+1}t)\) and \(w=H(Y)\). By Lemma~\ref{fs:weights}(3),
\(b_{m+1}\ge b_1>-1/p\), so Lemma~\ref{fs:inner} gives
\(v(w)\ge w_m:=\min(b_{m+1},pb_{m+1})\). Lemma~\ref{fs:weights}(3)
gives \(w_m\ge b_m+h\), so \(v(w/x)\ge b_m\).
The coefficients \(Z^{[l]}(1)\) have valuation at least \(-1\), by the
bound at \(m=0\), and \(v(A)=h+\sigma\). The \(l\)-th feedback term
has valuation at least \((l-1)p-1+lw_m-h-\sigma\), since
\(v(d\pi)\ge p\). Relative to \(w_m-h\) this is a gain of at least
\[
 (l-1)(p+w_m)-1-\sigma\ge h-\sigma>0,
\]
because \(w_m\ge h-1\). Hence \(v(\mathcal T(Z)(x^mt))\ge b_m\).
Differentiation gives
\[
 \mathcal T(Z)'(x^mt)=x\Psi'(w)\,H'(Y)\,Z'(x^{m+1}t).
\]
The same estimate gives \(v(x\Psi'(w)-1)\ge h-\sigma\), and
Lemma~\ref{fs:inner}(3) gives \(v(H'(Y)-1)\ge1-1/p\). Hence the
derivative condition is preserved. The constant and linear
coefficients are preserved since \(H(0)=0\), \(H'(0)=1\) and
\(\Psi'(0)=1/x\).

For two elements of the set, suppose that their difference satisfies
\(v(\Delta Z(x^mt))\ge b_m+\eta\) and \(v(\Delta Z'(x^mt))\ge\sigma+\eta\)
for all \(m\), with \(\eta\ge0\). Then \(v(\Delta w)\ge w_m+\eta\), by
the same comparison of the terms of \(H\), and \(v(\Delta A/A)\ge\eta\).
The feedback differences gain \(h-\sigma\) beyond \(\eta\), by
telescoping products. The difference of the derivative multipliers
gains \(\min(h-\sigma,1-1/p)\) beyond \(\eta\). Thus \(\mathcal T\) does
not increase the distance. Moreover, if the differences at \(m+1\)
satisfy the bounds with \(\eta+\gamma\), then the outputs at \(m\)
satisfy them with \(\eta+\gamma\). For large \(m\) this extra precision
is automatic, since the difference has no constant or linear term:
\(-1+\eta+2mh\ge b_m+\eta+\gamma\) and \(-1+\eta+mh\ge\sigma+\eta+\gamma\)
once \(m\) is large. Hence a fixed iterate of \(\mathcal T\) contracts
distances by the factor corresponding to \(\gamma\). The set is closed
and complete, since for large \(m\) the conditions follow from those at
\(m=0\). This gives a unique fixed point.

The same estimates hold for weights near \((\sigma(h),h)\), with
\(b_m\) defined by the same minima, \(\sigma\) replaced by the nearby
value and \(-1\) by the nearby \(b_0\). Only finitely many indices
enter the minima before the linear regime, uniformly on a small
neighborhood, so all strict gains persist. Taking the four corner Gauss
norms of a thin polyannulus gives the fixed point in \(\mathcal A\).
Iteration from \(st\) gives the same fixed point on overlaps.
Irrational \(h\) are covered by the same estimates at nearby rational
centers.
\end{proof}

\begin{lemma}\label{fs:initial}
Modulo terms of valuation greater than \(-1\), the fixed point is
\[
 Z(t)\equiv\sum_{j}c^{(p^j-1)/(p-1)}s^{p^j}x^{k_j}t^{p^j},
\]
the sum running over the indices \(j\) that attain \(\sigma(h)\).
More generally \(Z(x^mt)\) modulo valuation greater than \(b_m\) is the
sum of the corresponding terms at the indices attaining \(b_m\).
Consequently, modulo valuation greater than zero,
\[
 G\equiv-1+\pi\sum_j c^{(p^j-1)/(p-1)}s^{p^j}x^{k_j}.
\]
\end{lemma}

\begin{proof}
We describe the part of \(Z(x^mt)\) of valuation \(b_m\) by downward
induction on \(m\). For large \(m\) it is the linear term
\(sx^mt\). In \eqref{fs:Zeq} at \(x^mt\), the feedback lies strictly
above \(b_m\), and so do the terms \(h_nY^n\) with \(n\notin\{1,p\}\).
The term \(Y/x\) contributes the linear term \(sx^mt\), and its terms
of spatial degree \(n\ge2\) gain \((n-1)h\) over the same coefficient in
\(Z(x^mt)\), so they lie above \(b_m\). The term \(cY^p/x\) contributes
\(c\) times the \(p\)-th power of the part of \(Y\) of valuation
\(b_{m+1}\), divided by \(x\), when \(pb_{m+1}-h=b_m\). Its cross terms
carry binomial coefficients divisible by \(p\) and lie strictly above
\(b_m\). This gives the formula by Lemma~\ref{fs:weights}(3) and the
recursion for \(k_j\). For \(G\) note that \(v(d\pi A)\ge p+h+\sigma>0\).
\end{proof}

\subsection{The scalar curve}\label{fs:curve}

On the torus at a rational weight \(h\) we write the initial form of
\(G\) in the units \(S,X\). If \(h\in I_j\), then
\(G\equiv-1+uS^nX^k\) with \(n=p^j\), \(k=k_j\) and \(|u|=1\). At the
endpoint between \(I_j\) and \(I_{j+1}\),
\(G\equiv-1+uS^nX^k+u'S^{pn}X^{pk+pn-1}\) with \(|u|=|u'|=1\). Let
\(\kappa\) be the residue field of \(\mathbb C_p\), an algebraic closure
of \(\mathbb F_p\), and let \(\bar G\) be the reduction of \(G\) in
\(\kappa[S^{\pm1},X^{\pm1}]\).

\begin{lemma}\label{fs:irred}
\(\bar G\) is irreducible in \(\kappa[S^{\pm1},X^{\pm1}]\).
\end{lemma}

\begin{proof}
On an open interval \(\bar G\) is a binomial with exponent vector
\((p^j,k_j)\). This vector is primitive, since \(k_j\) is prime to
\(p\) for \(j\ge1\). A monomial change of coordinates makes \(\bar G\)
linear in one variable, so it is irreducible.

At an endpoint put \(y=uS^nX^k\). Up to a constant factor and the sign
of \(y\), the equation becomes \(1+y+v_0y^pX^{pn-1}=0\) with
\(v_0\ne0\). As a polynomial in \(X\) over \(\kappa(y)\) it is
\(X^{pn-1}+(1+y)/(v_0y^p)\), which is Eisenstein at the prime \(y+1\).
So the curve in the coordinates \(y,X\) is irreducible, and the
function field \(\kappa(y,X)\) has degree \(p\) over \(\kappa(X)\). At \((y,X)=(-1,0)\), the derivative in \(y\) is \(1\),
so \(X\) is a uniformizer. For \(n>1\), recovering \(S\) means adjoining
an \(n\)-th root of \(y/(uX^k)\), whose order is \(-k\), prime to
\(p\). This gives degree \(n\) by valuation. For \(n=1\), \(S\) is
already in the field. Thus
\(\kappa(X)[S]/(\bar G)\) is a field of degree \(pn\) over
\(\kappa(X)\), which is the \(S\)-degree of \(\bar G\). Since the
extreme coefficients of \(\bar G\) in \(S\) are monomials, \(\bar G\)
is primitive, and it is irreducible.
\end{proof}

Let \(N\) be the largest \(S\)-degree in the initial form, and let
\(\mathcal X\) be the algebra of Laurent series in \(X\) on a closed
annulus. We call an annulus thin if its radii are close to \(1\).

\begin{lemma}\label{fs:division}
There are a thin closed annulus in \(X\) and a slightly wider one in
\(S\), both around the unit circles, such that the following holds on
the polyannulus they define. Every analytic function \(\Phi\) has a
unique expression \(\Phi=QG+\sum_{i<N}\phi_iS^i\) with
\(\phi_i\in\mathcal X\). On the central torus the quotient by \(G\) is
an integral domain whose residue norm is multiplicative.
\end{lemma}

\begin{proof}
On the central torus \(G\) differs from a Laurent polynomial whose
extreme terms in \(S\) are unit monomials by an error of norm less than
\(1\). Divide positive powers of \(S\) by the top term and negative
powers by the constant term. This is a division with quotient and
remainder of norm at most \(1\). Iterating on the strictly smaller
error converges. Uniqueness follows by reduction, since a nonzero
Laurent multiple of the initial form has \(S\)-span at least \(N\).
On a thin polyannulus choose the inner and outer \(S\)-radii so that
the extreme terms dominate strictly on their sides, and then narrow
the \(X\)-annulus. Positive reductions are bounded at the outer radius
and negative ones at the inner radius. The remainder transfers between
the radii at a cost tending to \(1\) with the widths. So the error
iteration still contracts. On the central torus the reduction of the
quotient is \(\kappa[S^{\pm1},X^{\pm1}]/(\bar G)\), a domain by
Lemma~\ref{fs:irred}. Norm-preserving remainders then show that the
residue norm is multiplicative, and in particular the quotient is a
domain.
\end{proof}

\begin{proposition}\label{fs:transport}
Let \(\Phi\) be analytic on a neighborhood of the tori
\(\{v(s)=\sigma(h),v(x)=h\}\) for \(h\) in a compact interval
\([h_1,h_2]\subset(0,\infty)\). If \(\Phi\) lies in the ideal generated by
\(G\) on one of these tori, then it does so on all of them.
\end{proposition}

\begin{proof}
Let \(h_0\) be rational and take the polyannulus of
Lemma~\ref{fs:division} around its torus. It contains the tori of all
nearby weights on the path. Suppose \(\Phi\) lies in \((G)\) on a
nearby torus. Restrict the finite free algebra
\(\bigoplus_{i<N}\mathcal X S^i\) to the \(X\)-circle of that torus.
It surjects onto the quotient by \(G\) on the nearby torus, which is
spanned by at most \(N\) powers of \(S\) by the same division. That
quotient is free of positive rank over the circle algebra. After
extending scalars to the fraction field of the circle algebra,
multiplication by \(\Phi\) is zero on a nonzero quotient algebra.
Hence \(\Phi\) is not a unit there, and the determinant of
multiplication by \(\Phi\) on the free algebra vanishes on the circle.
This determinant is a Laurent series in \(X\), so it vanishes on the
whole annulus. On the central torus the quotient is a domain, finite
and free over \(\mathcal X\). An element with zero determinant is a
zero divisor there, hence zero. So \(\Phi\in(G)\) on the central torus.
Conversely, if \(\Phi\in(G)\) on the central torus, every \(\phi_i\)
vanishes on the central \(X\)-circle and hence identically, so
\(\Phi\in(G)\) on the whole polyannulus. These neighborhoods cover
\([h_1,h_2]\), with irrational centers handled by nearby rational
ones, and a finite chain of overlapping neighborhoods transports the
property.
\end{proof}

Now we connect the curve \(G=0\) with the germ of
Proposition~\ref{fs:germ}. For \(h>1\) we have \(\sigma=-1\) and
\(N=1\), and \(G\equiv-1+\pi s\). So on these tori the quotient by
\(G\) is the algebra of Laurent series in \(X\), and the curve is a
graph \(s=s(x)\).

\begin{lemma}\label{fs:start}
For large \(h\) the solution on the curve \(G=0\) is the germ of
Proposition~\ref{fs:germ}. Precisely, \(a=d\pi A\) is an analytic
function of \(x\) near zero with \(a=dx(1+O(x))\), and the
functions \(f=1-\pi Z\), \(E=x/a\) have the Taylor expansions in \(a\) of
Proposition~\ref{fs:germ}.
\end{lemma}

\begin{proof}
The proof of Proposition~\ref{fs:germ} works over \(\mathbb C_p\) with
the restricted power series on the closed unit disk in place of
\(\mathcal B\), since evaluation at \(1\) and Taylor expansion about
\(1\) are bounded there. It gives a solution analytic in \(x\) on a
small disk, with \(F=t+O(x)\). Its rescaling \(Z=F/\pi\) satisfies the
bounds of Proposition~\ref{fs:torus} at \(v(s)=-1\) for large \(h\), so
it coincides with the fixed point there. Since \(a=dxF'(1)\), the
function \(a\) is invertible in \(x\), and the solution is a formal
solution of \eqref{fs:eq} in \(a\) reducing to \(1-t\). By the formal
uniqueness in Proposition~\ref{fs:germ} its coefficients are those of
the germ.
\end{proof}

Next we transport differential relations. On the curve the parameter
\(a=d\pi A\) is a function. The vector field
\(\mathbf v=G_x\partial_s-G_s\partial_x\) annihilates \(G\). On a
torus where \(\mathbf v(A)\) is not a zero divisor modulo \(G\), the
derivation \(\partial_A=\mathbf v/\mathbf v(A)\) is defined on the
fraction field of the quotient. Let \(h\in I_j\) with \(j\ge1\). In
reduction \(\bar G=-1+uS^nX^k\) with \(n=p^j\equiv0\), and
\(uS^nX^k\equiv1\) on the curve. So \(S\partial_S\bar G\equiv0\) and
\(X\partial_X\bar G\equiv k\), a unit. Also \(A/(xs)\) reduces to
\(1\). The Jacobian of \((G,\log A)\) with respect to
\((\log s,\log x)\) therefore reduces to
\(\bigl(\begin{smallmatrix}0&k\\1&1\end{smallmatrix}\bigr)\), with unit
determinant \(-k\). Hence \(A\partial_A\) is defined on these
quotients and does not decrease valuations, by Lemma~\ref{fs:division}
and the quotient rule.

\begin{proposition}\label{fs:transportde}
Let \(\mathcal P\) be a polynomial with coefficients in
\(\mathbb Q(d)(a,t)\) in finitely many of the functions
\(\partial_a^ix\) and \(\partial_a^if(t)\). If \(\mathcal P\) vanishes
on the germ, then it vanishes in the fraction field of the quotient by
\(G\) on every torus with \(h\in I_j\), \(j\ge1\), when \(x\) and \(f\)
are interpreted as the functions on the curve, \(a=d\pi A\), and
\(\partial_a=(d\pi)^{-1}\partial_A\). The coefficients in \(t\) are
taken separately.
\end{proposition}

\begin{proof}
Multiply \(\mathcal P\) by a power of \(\mathbf v(A)\) and by the
denominators of its coefficients. The result is an analytic function
of \(s,x\) on a neighborhood of the path, built from \(Z\), \(A\), \(G\)
and their partial derivatives, for each coefficient in \(t\). On the
tori with large \(h\) it vanishes on the curve by
Lemma~\ref{fs:start}, since there the curve is the graph of the germ.
Proposition~\ref{fs:transport} transports this to every later torus.
On the tori with \(j\ge1\) we may divide by \(\mathbf v(A)\), which
is not a zero divisor there.
\end{proof}

\subsection{The boundary field}\label{fs:boundary}

For each large \(j\) choose a rational \(h_j\in I_j\), and let
\(\mathbf F_j\) be the fraction field of the quotient by \(G\) on
the torus at \(h_j\), with its valuation \(v_j\) from
Lemma~\ref{fs:division}. Note \(h_j\to0\) and
\(\sigma(h_j)\to0\). Fix a nonprincipal ultrafilter \(\mathbf U\) on
the set of these \(j\). Let \(\mathbf O\) be the ring of sequences
\((\alpha_j)\), \(\alpha_j\in\mathbf F_j\), whose valuations are
bounded below on a set in \(\mathbf U\), and let \(\mathbf m\) be
the ideal of sequences whose valuations \(v_j(\alpha_j)\) tend to infinity along \(\mathbf U\).
Put \(\mathbb L=\mathbf O/\mathbf m\) and
let \(v(\alpha)\) be the limit of \(v_j(\alpha_j)\) along \(\mathbf U\). An element outside
\(\mathbf m\) has finite limiting valuation, so its entries are
nonzero on a set in \(\mathbf U\) and it can be inverted termwise.
Thus \(\mathbb L\) is a field with the valuation \(v\).

We say that a bound for a family \(\alpha_{j,i}\), indexed also by
\(i\), holds uniformly in \(i\) if it holds for the limiting valuation
of \((\alpha_{j,i_j})\) for every choice of indices \(i_j\). Since every
such choice is either constant or tends to infinity along
\(\mathbf U\), it suffices to treat fixed indices and indices tending
to infinity. A uniform bound passes to sums that converge at each stage,
by the ultrametric inequality.

\begin{lemma}\label{fs:K}
The elements \(A\) and \(x\) generate in \(\mathbb L\) a field
\(K=\mathbb Q_p(\pi)(A,x)\), purely transcendental of degree two over
\(\mathbb Q_p(\pi)\), on which \(v\) is the Gauss valuation with
\(v(A)=v(x)=0\). Its value group is \(\mathbb Z\) and its residue field
is \(\mathbb F_p(\bar A,\bar x)\). The derivation \(A\partial_A\) acts
on \(\mathbb L\) without decreasing valuations.
\end{lemma}

\begin{proof}
Let \(\phi=\sum c_{\alpha\beta}A^\alpha x^\beta\) be a polynomial over
\(\mathbb Q_p(\pi)\). In \(\mathbf F_j\) the monomial
\(A^\alpha x^\beta\) has valuation \(\alpha(h_j+\sigma_j)+\beta h_j\to0\),
and its reduction is a unit multiple of \(S^\alpha X^{\alpha+\beta}\),
since \(A/(xs)\) reduces to \(1\). Two distinct exponent vectors give
proportional reductions only if their difference is a multiple of
\((p^j,k_j)\), which is impossible for large \(j\). Hence the minimal
terms of \(\phi\) do not cancel, and \(v(\phi)\) is the minimum of the
\(v(c_{\alpha\beta})\). Since \(v(\pi)=1\) and the residue field of
\(\mathbb Q_p(\pi)\) is \(\mathbb F_p\), this gives the value group and
the residue field. The derivation acts at each stage without
decreasing valuations, as shown before
Proposition~\ref{fs:transportde}, so it preserves \(\mathbf O\) and
\(\mathbf m\).
\end{proof}

By Proposition~\ref{fs:transportde}, every algebraic differential
relation over \(\mathbb Q(d)(a)\) satisfied by \(x\) as a function of
\(a\) is satisfied by the image of \(x\) in \(\mathbb L\), with
\(\partial_a=(d\pi)^{-1}\partial_A\).

\subsection{The orbit of one}\label{fs:orbitvalues}

At each stage put
\[
 y_i=Z(x^i),\quad L_i=Z'(x^i),\quad M_i=Z^{[2]}(x^i),\quad
 w_i=H(y_{i+1}),\quad \rho_i=x\Psi'(w_i)H'(y_{i+1}).
\]
These define elements of \(\mathbb L\) for each \(i\), and families
indexed by \(i\). By Lemma~\ref{fs:weights}(4) and the monotonicity
\(b_{i+1}-b_i\ge h\), the bound \(v(Z(x^it))\ge b_i\) gives, in the
limit,
\begin{equation}\label{fs:ybound}
 v(y_i/x^i)\ge-p^{-i}\ \text{for fixed } i,\qquad
 v(y_i/x^i)\ge0\ \text{for } i\to\infty,
\end{equation}
and the same for the spatial Gauss norms of \(Z(x^it)/x^i\) and of
\(w_i/x^i\). For the second bound choose \(i'\le\min(i,j)\) tending to
infinity with \(i'h_j\to0\), and use \(b_i-ih\ge b_{i'}-i'h\).

\begin{lemma}\label{fs:improved}
In the limit, the spatial Gauss norms satisfy
\(v(Z^{[2]}(t))\ge0\) and \(v(Z'(t))\ge0\), uniformly at the arguments
\(x^it\). Moreover \(v(x\Psi'(w_i)-1)\ge1\), \(y_i-w_i/x\) is integral,
and \(v(y_i)=-p^{-i}\) for every fixed \(i\).
\end{lemma}

\begin{proof}
Differentiating \eqref{fs:Zeq} twice in divided form gives the spatial
identity
\[
 Z^{[2]}(t)=x\,\rho(t)\,Z^{[2]}(xt)+x^2\bigl\{\Psi'(W)H^{[2]}(Y)
 +\Psi^{[2]}(W)H'(Y)^2\bigr\}Z'(xt)^2,
\]
with \(Y=Z(xt)\), \(W=H(Y)\) and \(\rho=x\Psi'(W)H'(Y)\). By the
estimates of Proposition~\ref{fs:torus}, \(v(\rho-1)>0\), and the
inhomogeneous term has valuation at least \(-o(1)\): the factor
\(H^{[2]}=-(d-1)\pi(1-\pi Y)^{d-2}/2\) is integral, and \(x^2\Psi^{[2]}\)
has valuation at least \(p-1+h-\sigma\ge1\) using only
\(v(Z^{[l]}(1))\ge-1\). At each stage the multiplier \(x\rho\) has norm
\(|x|<1\). Taking the Gauss norm of the identity gives the bound for
\(Z^{[2]}\) at each stage, and hence in the limit. The identity
\(Z'(t)=\rho(t)Z'(xt)\) and the contraction of substitution on series
without constant term give the bound for \(Z'\).

With \(v(Z^{[2]}(1))\ge0\), the quadratic feedback term in
\(x\Psi'(w)\) has valuation at least \(p-1-o(1)\ge1-o(1)\), and the
terms with \(l\ge3\) have valuation at least \((l-1)(p-1)-1\ge1\) in
the limit. In \(\Psi(w_i)\) the quadratic feedback has valuation at
least \(p-2\ge0\) and the higher terms at least \((l-1)p-1-l\ge0\),
since \(v(w_i)\ge-1\). So \(y_i-w_i/x\) is integral.

Finally \(y_0=1/\pi+dA\) has valuation \(-1\). Suppose
\(v(y_i)=-p^{-i}\). Then \(v(w_i)=-p^{-i}\), since \(y_i-w_i/x\) is
integral and \(v(x)\to0\). If \(v(y_{i+1})>-p^{-i-1}\), then by
Lemma~\ref{fs:inner} every term of \(H(y_{i+1})\) would have valuation
greater than \(-p^{-i}\), including the term \(h_4y_1^4\) when
\(p=2\) and \(i=0\). This contradicts \eqref{fs:ybound} and proves
\(v(y_{i+1})=-p^{-i-1}\).
\end{proof}

Write \(\alpha\sim\beta\) if \(v(\alpha-\beta)\ge0\).

\begin{lemma}\label{fs:frob}
For \(i\ge2\), \(cy_i^p\sim xy_{i-1}-y_i\). There is a finite extension
\(K'\) of \(K\) inside a complete valued extension \(\mathbb L'\) of
\(\mathbb L\), with value group \(\mathbb Z\) and with \(\bar x\)
transcendental over \(\mathbb F_p\) in its residue field, and an element
\(\omega\in K'\), such that \(cy_1^p\sim xy_0-y_1-\omega\). One may take
\(K'=K\) and \(\omega=0\) unless \(p=2\) and \(4\mid d\).
\end{lemma}

\begin{proof}
By Lemma~\ref{fs:improved}, \(xy_{i-1}\sim w_{i-1}=H(y_i)\). The terms
\(h_ny_i^n\) with \(n\notin\{1,p\}\) are integral when
\(v(y_i)=-p^{-i}\), \(i\ge1\): for \(2\le n<p\) since
\(n-1-n/p\ge0\), and for \(n>p\) by the estimate in the proof of
Lemma~\ref{fs:inner}, except for \(p=2\), \(n=4\), \(i=1\). This proves
the first assertion, and the second when \(h_4y_1^4\) is integral.

Let \(p=2\) and \(4\mid d\), so \(\pi=2\) and \(\epsilon=h_4/2\) is a
unit by Lemma~\ref{fs:inner}. Put \(V=2y_1^2\), a unit. Multiplying the
congruence for \(i=1\) by \(2\) gives
\(cV+\epsilon V^2\equiv2xy_0\) modulo valuation at least \(1/2\). The
polynomial \(\epsilon X^2+cX-2xy_0\) has coefficients in \(K\), and
\(2xy_0=x(1+2dA)\). Its reduction
\(\bar\epsilon X^2+\bar cX-\bar x\) becomes
\(W^2+W=\bar\epsilon\bar x/\bar c^2\) after \(X=(\bar c/\bar\epsilon)W\).
The right side has a simple pole at \(\bar x=\infty\), so this
Artin--Schreier equation is irreducible over \(\mathbb F_2(\bar A,\bar x)\).
Let \(\mathbb L'\) be the completion of an algebraic closure of
\(\mathbb L\). Since the derivative \(c+2\epsilon V\) is a unit, Newton's
method gives a root \(V_0\in\mathbb L'\) with \(v(V-V_0)\ge1/2\). The
field \(K'=K(V_0)\) is unramified of degree two over \(K\), with value
group \(\mathbb Z\). Then \(v(V^2-V_0^2)\ge1\), so
\(h_4y_1^4=\epsilon V^2/2\sim\epsilon V_0^2/2=:\omega\).
\end{proof}

\subsection{Orbit sums}\label{fs:sums}

Write \(Z(t)=\sum_{n\ge1}z_nt^n\). For fixed \(n\) the coefficient
\(z_n\) is integral in the limit. Indeed \(z_1=s\), and the coefficient
of \(t^n\) in \eqref{fs:Zeq} reads \((1-x^{n-1})z_n=\) a polynomial in
\(z_1,\ldots,z_{n-1}\), the coefficients \(h_m\) and the feedback
coefficients, all integral in the limit. The factor \(1-x^{n-1}\) is a
unit.

\begin{definition}\label{fs:Tdef}
For an integer \(m\ne0\) let \(T_m\in\mathbb L\) be the element given at
each stage by
\[
 T_m=\sum_{i\ge1}x^{mi}\Bigl(y_i-\sum_{n=1}^{-m}z_nx^{in}\Bigr),
\]
where the inner sum is empty for \(m>0\).
\end{definition}

The series converges at each stage. Indeed, after the subtraction
its \(i\)-th term is \(\sum_{n>-m}z_nx^{i(n+m)}\).

\begin{lemma}\label{fs:Tlemma}
For every \(N\ge1\),
\(v\bigl(T_m-\sum_{i=1}^Nx^{mi}y_i\bigr)\ge-p^{-N-1}\). Moreover, for
every \(\epsilon\in\mathbb L\) with \(v(\epsilon)\ge0\),
\[
 c\,(T_m+\epsilon)^p\sim(x^{pm+1}-1)T_{pm}+x^{pm}(xy_0-\omega).
\]
\end{lemma}

\begin{proof}
For fixed \(i>N\) the subtracted terms are integral, and
\(v(x^{mi}y_i)\to-p^{-i}\ge-p^{-N-1}\) by \eqref{fs:ybound}. For
\(i\to\infty\) put \(i'=\lfloor i/(1+|m|)\rfloor\). For \(n>-m\) we have
\((n+m)i\ge ni'\), so each term \(z_nx^{i(n+m)}\) has valuation at least
that of \(z_nx^{ni'}\), and hence at least \(b_{i'}\), which is
nonnegative in the limit. This proves the first bound uniformly in the
index.

For the congruence take the partial sums \(\Sigma_N=\sum_{i\le N}x^{mi}y_i\).
In \(\Sigma_N^p\) the cross terms carry multinomial coefficients
divisible by \(p\), so they have valuation at least \(p-1-1\ge0\). By
Lemma~\ref{fs:frob},
\[
 c\sum_{i=1}^Nx^{pmi}y_i^p\sim x^{pm+1}\sum_{i=0}^{N-1}x^{pmi}y_i
 -\sum_{i=1}^Nx^{pmi}y_i-x^{pm}\omega .
\]
Replacing the partial sums by \(T_m\) and \(T_{pm}\) costs at least
\(-p^{-N}\), also after raising to the \(p\)-th power, since the middle
binomial terms are integral. Letting \(N\to\infty\) gives the
congruence for \(\epsilon=0\). The same binomial estimate shows that
\((T_m+\epsilon)^p\sim T_m^p\).
\end{proof}

In this notation Theorem~\ref{th:orbit} states: for every finite set
of distinct nonzero integers \(m\) prime to \(p\), and every choice of
\(\epsilon_m\in\mathbb L\) with \(v(\epsilon_m)\ge0\), the elements
\(T_m+\epsilon_m\) are algebraically independent over the field \(K\) of
Lemma~\ref{fs:K}.

\begin{proof}[Proof of Theorem~\ref{th:orbit}]
Let \(m_1,\ldots,m_r\) be the indices and put
\(W_\mu=T_{m_\mu}+\epsilon_{m_\mu}\). Define corrected powers by
\(W_\mu^{(0)}=W_\mu\) and
\[
 W_\mu^{(l+1)}=\frac{c\,(W_\mu^{(l)})^p-x^{p^{l+1}m_\mu}(xy_0-\omega)}
 {x^{p^{l+1}m_\mu+1}-1}.
\]
The denominator is a unit, since its reduction
\(\bar x^{p^{l+1}m_\mu+1}-1\) is nonzero. By Lemma~\ref{fs:Tlemma} and
induction, \(W_\mu^{(l)}\sim T_{p^lm_\mu}\). Also \(W_\mu^{(l)}\) is a
polynomial of degree \(p^l\) in \(W_\mu\) over \(K'\).

Fix \(q\ge0\) and consider the \(R=r(q+1)\) distinct indices
\(n=p^lm_\mu\), \(0\le l\le q\). The vectors
\((\bar x^{ni})_{1\le i\le R}\) are linearly independent over the
residue field of \(K'\), by the Vandermonde determinant, since the
\(\bar x^n\) are distinct. Gaussian elimination over the residue field
gives an invertible matrix whose rows have distinct first nonzero
positions \(i_1,\ldots,i_R\) in the sequences \((\bar x^{ni})_{i\ge1}\).
Lift it to a matrix over the valuation ring of \(K'\) and apply it to
the elements \(W_\mu^{(l)}\). Let \(\hat W_\nu\) be the results. By the
first part of Lemma~\ref{fs:Tlemma}, for \(N\ge i_\nu\), \(\hat W_\nu\)
differs from \(\sum_{i\le N} e_{\nu i}y_i\) by an integral element and an
element of valuation at least \(-p^{-N-1}\), where
the coefficients \(e_{\nu i}\in K'\) have zero reduction for
\(i<i_\nu\) and unit reduction at \(i_\nu\). Since \(K'\) has value
group \(\mathbb Z\), the coefficients before \(i_\nu\) have valuation at
least \(1\), so those terms are integral. The term at \(i_\nu\) has
valuation \(-p^{-i_\nu}\), and the later terms have valuation at least
\(-p^{-i_\nu-1}\). Hence \(v(\hat W_\nu)=-p^{-i_\nu}\).

The products \(\prod_\nu\hat W_\nu^{e_\nu}\) with
\(0\le e_\nu\le p-1\) have valuations \(-\sum_\nu e_\nu p^{-i_\nu}\),
which are distinct modulo \(\mathbb Z\) by uniqueness of finite base-\(p\)
expansions. Elements whose valuations are distinct modulo the value
group of \(K'\) are linearly independent over \(K'\). We obtain
\(p^{R}\) linearly independent polynomials in \(W_1,\ldots,W_r\) over
\(K'\), each of total degree at most \((p-1)Rp^q\).
If the \(W_\mu\) satisfied a nonzero polynomial relation, the
polynomials of degree at most \(D\) would span a space of dimension
\(O(D^{r-1})\) as \(D\to\infty\), by division by the leading monomial of
the relation. With \(D=(p-1)r(q+1)p^q\) this is
\(O\bigl((qp^q)^{r-1}\bigr)\), which is smaller than \(p^{r(q+1)}\) for
large \(q\). So the \(W_\mu\) are independent over \(K'\), hence over
\(K\).
\end{proof}

\subsection{Translation in the parameter}\label{fs:translation}

We now compute the Taylor coefficients of the scale in \(A\) at the
boundary. Let \(\zeta\) be a formal variable. At each stage, the unit
Jacobian of \((G,\log A)\) gives unique formal series
\(s^\ast=s(1+\varsigma)\), \(x^\ast=x(1+\vartheta)\), with
\(\varsigma,\vartheta\in\zeta\,\mathbf F_j[[\zeta]]\), such that
\(G(s^\ast,x^\ast)=0\) and \(A(s^\ast,x^\ast)=A+\zeta\). For a function
\(\phi\) on the torus write \(\phi^\ast=\phi(s^\ast,x^\ast)\). For
\(\phi\) on the curve the coefficient of \(\zeta^k\) in \(\phi^\ast\)
equals \(\partial_A^k\phi/k!\). All estimates below are coefficientwise
in \(\zeta\), for each fixed power, and uniform in the orbit index.

\begin{lemma}\label{fs:translated}
In the limit the coefficients of \(\varsigma\) are integral, and
\(\vartheta=\pi U\) with \(U\) integral. The quantities
\[
 \eta_i=(y_i^\ast-y_i)/x^i
\]
are integral uniformly in \(i\), with \(\eta_0=d\zeta\). The spatial
change \(Z^\ast-Z\) has integral Gauss norm, and the bounds of
Lemma~\ref{fs:improved} and \eqref{fs:ybound} hold for the translated
quantities.
\end{lemma}

\begin{proof}
Normalize \(A\) and \(G\) by their weights. Then the Jacobian is a unit,
and induction on the degree in \(\zeta\) gives coefficients of
\(\varsigma\) and \(\vartheta\) with valuations at least \(-o(1)\).
For a Laurent monomial in \(s,x\) the relative change is a binomial
series in \(\varsigma,\vartheta\) with integral coefficients. Hence
translation does not decrease the valuation of any torus function, and
all the bounds above hold for translated quantities. Those of
Lemma~\ref{fs:improved} were proved for the torus solution before
imposing \(G=0\), so they apply.

First change \(s\) alone to \(s^\ast\). We claim that the resulting
change of \(Z\) has integral Gauss norm. Argue by induction on the
degree in \(\zeta\). In \eqref{fs:Zeq} the unknown change enters
linearly through \(H(Z(xt))/x\), with multiplier \(H'(Z(xt))/x\) times
the substitution \(t\mapsto xt\). On spatial degrees \(n\ge2\) this
operator has norm at most \(|x|<1\), because \(H'\) has norm one. The
linear coefficient of the change is the change of \(s\), which is
integral. All other contributions are integral, by the translated
bounds for \(Z^{[2]}(1)\) and for the higher feedback coefficients. So
the claim follows from the ultrametric inequality, with no loss as
\(|x|\to1\). Consequently the change of \(G=\pi Z(1)-1-d\pi A\) at
fixed \(x\) has valuation at least \(1\).

Now \(X\partial_XG\) is a unit, and \(G(s^\ast,x^\ast)=0\). By induction on
the degree in \(\zeta\), every coefficient of \(\vartheta\) has
valuation at least \(1\), since the contributions of lower coefficients
of \(\vartheta\) gain at least \(1\) as well. The subsequent change of
\(Z\) costs at most \(1\) from the bound \(v(Z)\ge-1\), and this is
compensated by the gain. So \(Z^\ast-Z\) is integral. Evaluating at
\((x^\ast)^i\) and dividing by \(x^i\) preserves integrality: the change
of the function vanishes at zero, and the change of argument
contributes \(z_nx^{in}((1+\pi U)^{in}-1)/x^i\), with
\(v(z_n)\ge-1\) and an integral binomial factor of valuation at least
\(1\). Finally \(y_0=Z(1)=1/\pi+dA\) gives \(\eta_0=d\zeta\).
\end{proof}

From now on \(\equiv\) denotes congruence modulo valuation at least
\(1\), and \(\beta=1-d\), a unit.

\begin{lemma}\label{fs:feedback}
Uniformly in \(i\), \(\rho_i\equiv1+\pi\beta y_{i+1}\), and
\[
 s\equiv L_0\Bigl(1-\pi\beta\sum_{i\ge1}y_i\Bigr),\qquad
 s^\ast-s\equiv\frac\zeta x\Bigl(1-\pi\beta\sum_{i\ge1}y_i\Bigr),
\]
where \(L_0=Z'(1)=A/x\). For \(i\ge1\) the feedback in
\(\Psi(w_i)/x^i\) is congruent to zero, before and after translation.
For \(i=0\) it is congruent to zero for odd \(p\). For \(p=2\) it is
congruent to \(-(d/\pi)x^2M_0/A\), where
\[
 M_0\equiv\frac{x\beta L_0^2}{1-x}\bigl(1+\pi\beta T_1\bigr),
\]
and its change under translation is congruent to \(\ell\zeta\) for some
\(\ell\in K\).
\end{lemma}

\begin{proof}
Since \(v(x\Psi'(w_i)-1)\ge1\) and
\(H'(y)=(1-\pi y)^{d-1}\equiv1+\pi\beta y\) for \(v(y)\ge-1/p\), the
first congruence holds. Products of two corrections have valuation at
least \(2-2/p\ge1\). Multiply \(L_i=\rho_iL_{i+1}\) over \(i\ge0\), using
\(L_i\to s\) at each stage. This gives the formula for \(s\), and the
same argument applies to the translated quantities. Since
\(y_i^\ast-y_i=x^i\eta_i\) is integral, and \(A^\ast/x^\ast-A/x\equiv\zeta/x\),
the formula for \(s^\ast-s\) follows.

For \(i\ge1\) the quadratic feedback term divided by \(x^i\) has
valuation at least \(p-2/p-o(1)\ge1-o(1)\), because
\(v(w_i/x^i)\ge-1/p\). The higher terms are smaller. For \(i=0\),
\(w_0\equiv x/\pi\) modulo integral elements, so the quadratic term is
\(-d\pi M_0w_0^2/A\), of valuation at least \(p-2\), and it is
congruent to \(-(d/\pi)x^2M_0/A\). For \(p=2\) the cubic term involves
\(Z^{[3]}(1)=(Z')^{[2]}(1)/3\), which is integral, so it has valuation
at least \(1\). The terms with \(l\ge4\) have valuation at least
\(l-3\ge1\).

For \(M_0\) with \(p=2\), divide the recurrence of the proof of
Lemma~\ref{fs:improved} at \(t=x^i\) by \(L_i\):
\[
 \frac{M_i}{L_i}=x\frac{M_{i+1}}{L_{i+1}}
 +\frac{x^2}{L_i}\bigl\{\Psi'(w_i)H^{[2]}(y_{i+1})+\Psi^{[2]}(w_i)H'(y_{i+1})^2\bigr\}L_{i+1}^2 .
\]
The term with \(\Psi^{[2]}\) is congruent to zero. Since \(d-2\) is
even, \((1-2y)^{d-2}\equiv1\) and \(H^{[2]}(y_{i+1})\equiv\beta\). Also
\(L_{i+1}^2\equiv L_0^2\) by the product formula. Summing the geometric
recursion gives \(M_0\equiv x\beta L_0^3\sum_{i\ge0}x^i/L_i\), and
\(L_0/L_i\equiv1+\pi\beta\sum_{j=1}^iy_j\) gives the formula. The same holds after translation, with \(\pi T_1^\ast\equiv\pi T_1\).
Since \(L_0=A/x\), we get \(M_0/A\equiv\beta A(1+\pi\beta T_1)/(x(1-x))\)
modulo valuation \(1-o(1)\). Its change under translation is
\(\beta\zeta/(x(1-x))\) plus terms that become of valuation at least
\(1\) after multiplication by \((d/\pi)x^2\), because \(v(d)\ge1\). So the
change of the feedback is congruent to \(\ell\zeta\) with
\(\ell=-(d\beta/\pi)x/(1-x)\in K\).
\end{proof}

\begin{lemma}\label{fs:recurrence}
For \(i\ge1\),
\begin{equation}\label{fs:etarec}
 \eta_i\equiv\eta_{i+1}+c\,x^{(p-1)(i+1)}\eta_{i+1}^p
 +\pi\beta y_{i+1}\eta_{i+1}-\pi U\,\frac{y_i}{x^i},
\end{equation}
and
\begin{equation}\label{fs:etazero}
 U\equiv\eta_1+c\,x^{p-1}\eta_1^p+\pi\beta y_1\eta_1+\ell'\zeta
\end{equation}
for some \(\ell'\in K\).
\end{lemma}

\begin{proof}
For integral \(u\) and \(v(y)\ge-1/p\),
\[
 H(y+u)-H(y)\equiv(1+\pi\beta y)u+cu^p .
\]
Indeed \(H^{[n]}(y)=h_n(1-\pi y)^{d-n}\), the coefficients \(h_n\) with
\(n\notin\{1,p\}\) have valuation at least \(1\), and
\((1-\pi y)^{d-p}\equiv1\) because \((1-\pi y)^p\equiv1\) and
\((d-p)/p\in\mathbb Z_p\). Apply this with \(y=y_{i+1}\) and
\(u=x^{i+1}\eta_{i+1}\), and divide by \(x^{i+1}\). Each term keeps a
factor \(u\), so the error remains of valuation at least \(1\). Next,
\(w_i^\ast/x^\ast=(w_i^\ast/x)(1+\pi U)^{-1}\), and
\(\pi Uw_i^\ast/x^{i+1}\equiv\pi Uy_i/x^i\), since \(\pi U\eta_i\equiv0\)
and the terms of order two in \(\pi U\) have valuation at least
\(2-1/p\). With Lemma~\ref{fs:feedback} this gives \eqref{fs:etarec}.
For \(i=0\) use \(\eta_0=d\zeta\), \(w_0/x\sim1/\pi\), so
\(\pi Uw_0^\ast/x\equiv U\), and the change of the feedback from
Lemma~\ref{fs:feedback}.
\end{proof}

Define \(\lambda_1=1/x\), and for \(k=p^l>1\)
\[
 \lambda_k=\frac{c\,\lambda_{k/p}^p\,x^{k-1}}{1-x^{k-1}} .
\]
Put \(\lambda_k=0\) for positive integers \(k\) that are not powers of
\(p\). The nonzero \(\lambda_k\) are units of \(K\). Write
\(U_k\) and \(\eta_{i,k}\) for the coefficients of \(\zeta^k\).

\begin{proposition}\label{fs:extract}
Modulo valuation at least \(1-1/p\), uniformly in \(i\ge1\),
\(\eta_{i,k}\equiv\lambda_kx^{(k-1)i}\), and \(U_k\equiv\lambda_k\) for
\(k>1\). For \(k=p^l>1\),
\[
 U_k\equiv\lambda_k+\pi\lambda_k\bigl(\beta T_{k-1}-T_{-1}\bigr).
\]
\end{proposition}

\begin{proof}
Modulo \(1-1/p\) the last two terms of \eqref{fs:etarec} drop out, since
\(v(\pi y_i/x^i)\ge1-1/p\) for \(i\ge1\). At each stage, for a large
index \(N\), the quantity \(\eta_N\) equals
\(s^\ast(1+\pi U)^N-s\) up to a spatial tail that tends to zero with
\(N\). Its \(\zeta\)-linear coefficient is \(1/x\) modulo \(1-1/p\), and
by Lemma~\ref{fs:feedback} it has no coefficient of degree greater than
one modulo \(1\). For the \(p\)-th power,
\([\zeta^k](\eta^p)\equiv(\eta_{\cdot,k/p})^p\) when \(p\mid k\) and
\([\zeta^k](\eta^p)\equiv0\) otherwise, since cross terms carry factors
divisible by \(p\). Summing \eqref{fs:etarec} backwards from \(N\) gives
\(\eta_{i,1}\equiv1/x=\lambda_1\). Induction on \(k\) then gives
\[
 \eta_{i,k}\equiv c\,\lambda_{k/p}^p\sum_{m>i}x^{(k-1)m}
 =\lambda_kx^{(k-1)i}
\]
for \(k=p^l>1\), and \(\eta_{i,k}\equiv0\) for other \(k>1\). Here, for
each fixed \(k\) and stage, \(N\) is chosen so large that all tails
have valuation at least \(2\), also beyond any prescribed starting
index. Backward summation does not lose precision. Then
\eqref{fs:etazero} gives
\(U_k\equiv\lambda_kx^{k-1}+c\lambda_{k/p}^px^{k-1}=\lambda_k\).

Now let \(k=p^l>1\) and work modulo \(1\). The \(p\)-th powers are
still given by the model, since \(p(1-1/p)\ge1\). In the last two terms
of \eqref{fs:etarec} the leading approximations suffice. So
\(e_i=\eta_{i,k}-\lambda_kx^{(k-1)i}\) satisfies
\[
 e_i\equiv e_{i+1}+\pi\beta\lambda_kx^{(k-1)(i+1)}y_{i+1}
 -\pi\lambda_k\Bigl(\frac{y_i}{x^i}-s\Bigr).
\]
Subtracting \(s\) is allowed, because it changes the right side over
\(N\) steps by \(\pi\lambda_kNs\), which has valuation at least
\(1+\sigma\to1\). It makes the sums converge at each stage. The far
endpoint \(e_N\) vanishes modulo \(1\), since \(s^\ast-s\) has no term of
degree \(k\). Summing from \(i=1\) and adding \eqref{fs:etazero} at
order \(k\) gives
\[
 U_k\equiv\lambda_k+\pi\beta\lambda_k\sum_{i\ge1}x^{(k-1)i}y_i
 -\pi\lambda_k\sum_{i\ge1}\Bigl(\frac{y_i}{x^i}-s\Bigr),
\]
which is the assertion, since \(z_1=s\).
\end{proof}

\subsection{Independence of the scale}

\begin{proposition}\label{fs:scale}
The images of \(x,\partial_Ax,\partial_A^2x,\ldots\) in \(\mathbb L\)
are algebraically independent over \(\mathbb Q_p(\pi)(A)\). Hence the
functions \(\partial_a^iE(d,a)\), \(i\ge0\), are algebraically
independent over \(\mathbb C(a)\).
\end{proposition}

\begin{proof}
Let \(\mathbb D\) be the field generated over \(\mathbb Q_p(\pi)(A)\) by
the images of all \(\partial_A^kx\). It contains \(K\), and it contains
every \(U_k\), because \(x^\ast=x(1+\pi U)\) and the coefficient of
\(\zeta^k\) in \(x^\ast\) is \(\partial_A^kx/k!\). By
Proposition~\ref{fs:extract},
\[
 \frac{U_k-\lambda_k}{\pi\beta\lambda_k}+\frac{T_{-1}}\beta
 =T_{k-1}+\epsilon_k,\qquad v(\epsilon_k)\ge0,
\]
for every \(k=p^l\ge p\). The numbers \(k-1\) are distinct positive
integers prime to \(p\), and \(-1\) is prime to \(p\) as well. By
Theorem~\ref{th:orbit} the elements \(T_{-1}\) and \(T_{k-1}+\epsilon_k\)
are algebraically independent over \(K\). They lie in
\(\mathbb D(T_{-1})\). Hence \(\mathbb D\) has infinite transcendence
degree over \(\mathbb Q_p(\pi)(A)\).

Suppose the images of the derivatives were dependent. Choose \(r\)
minimal such that the image of \(\partial_A^rx\) is algebraic over the
field generated by the lower ones, and let \(Q\) be its minimal
polynomial. Its separant is nonzero, since the characteristic is zero.
Differentiating \(Q=0\) with the derivation of Lemma~\ref{fs:K} shows
that \(\partial_A^{r+1}x\), and then every higher derivative, lies in
the field generated by \(x,\ldots,\partial_A^rx\). This contradicts
infinite transcendence degree.

For the second statement, suppose a nonzero polynomial relation among
the \(\partial_a^iE\) over \(\mathbb C(a)\). By Lemma~\ref{fs:descent}
it may be taken over \(\mathbb Q(d)(a)\), and by the triangular change
it becomes a relation among the \(\partial_a^ix\). By
Proposition~\ref{fs:transportde} it holds in \(\mathbb L\), with
\(a=d\pi A\). Its coefficients lie in \(\mathbb Q_p(\pi)(A)\). This
contradicts the first statement.
\end{proof}

\subsection{The profile at a generic point}\label{fs:generic}

Let \(\mathcal S=\mathbb L\). At each stage adjoin to \(\mathbf F_j\)
a variable \(t\) and complete \(\mathbf F_j(t)\) for the Gauss norm in
\(t\). Forming the same ultraproduct gives a valued field
\(\mathcal L\supset\mathcal S\), in which \(t\) has valuation zero and
transcendental residue over the residue field of \(\mathcal S\). The
derivation \(\partial_A\), with \(t\) constant, extends coefficientwise
and does not decrease valuations. The profile \(Z(t)\) and its
dilates \(Y_i=Z(x^it)\) define elements of \(\mathcal L\). By
Proposition~\ref{fs:transportde}, applied to each coefficient in \(t\),
every polynomial identity over \(\mathbb Q(d)(a,t)\) among the
\(\partial_a^ix\) and \(\partial_a^if(t)\) holds in \(\mathcal L\).

The bounds \eqref{fs:ybound} hold for \(Y_i\) by the spatial Gauss
bounds, and \(v(Y_i)=-p^{-i}\) for fixed \(i\) because evaluation at
\(t=1\) gives \(y_i\). Put \(B_i=Y_i/y_i\) for \(i\ge1\). At a stage
\(j\ge i\), Lemma~\ref{fs:initial} and Lemma~\ref{fs:weights}(4) show
that the reduction of \(B_i\) is \(t^{p^{j-i}}\). Let \(\xi\) be the
residue of \(B_1\) in \(\mathcal L\). Then
\(\bar B_i^{\,p^{i-1}}=\xi\).

\begin{lemma}\label{fs:xi}
The residue \(\xi\) is transcendental over \(\bar{\mathcal S}(\bar t)\).
The field \(F_\ast=\mathcal S(t,Y_1)\) has the same value group as
\(\mathcal S\), and residue field \(\bar{\mathcal S}(\bar t,\xi)\).
\end{lemma}

\begin{proof}
Consider \(\sum_{u,w}\gamma_{uw}t^uB_1^w\) with finitely many
coefficients in \(\mathcal S\), normalized so that the least valuation
of a coefficient is zero. At each stage normalize by a coefficient of
least valuation at that stage. Since \(B_1\) reduces to
\(t^{p^{j-1}}\), the exponents \(u+p^{j-1}w\) of distinct pairs are
distinct for large \(j\). Hence the Gauss norm of the sum equals the
largest coefficient norm, and the limiting valuation is zero. This
proves both assertions, since \(Y_1=y_1B_1\) with \(y_1\in\mathcal S\).
\end{proof}

For positive \(m\) put \(V_m=\sum_{i\ge2}x^{mi}Y_i\), and put
\(V_{-1}=\sum_{i\ge2}x^{-i}(Y_i-stx^i)\). The tail estimates of
Lemma~\ref{fs:Tlemma} hold for these sums. For \(i\ge2\) the congruence
\(cY_i^p\sim xY_{i-1}-Y_i\) holds as in Lemma~\ref{fs:frob}, without
correction. Hence, for \(m>0\) and integral \(\epsilon\),
\[
 c\,(V_m+\epsilon)^p\sim(x^{pm+1}-1)V_{pm}+x^{2pm+1}Y_1 .
\]

\begin{proposition}\label{fs:genericorbit}
For distinct positive integers \(m\) prime to \(p\) and integral
\(\epsilon_m\in\mathcal L\), the elements \(V_m+\epsilon_m\) are
algebraically independent over \(F_\ast\).
\end{proposition}

\begin{proof}
Proceed as in the proof of Theorem~\ref{th:orbit}, with rows indexed
by \(i\ge2\), with corrections \(x^{2pm+1}Y_1\in F_\ast\) subtracted
before each new power, and with Gaussian elimination using only
coefficients in the discrete field \(K\). Earlier terms with zero
reduced coefficient then have valuation at least \(1\), so they are
integral. An element \(\hat W\) obtained with first position \(i\) has
\(\hat W/y_i\) of valuation zero and residue a nonzero scalar times
\(\bar B_i=\xi^{1/p^{i-1}}\). The later terms have positive valuation
after division by \(y_i\). For products with exponents between \(0\)
and \(p-1\), divided by the corresponding product of the \(y_i\), the
residues are nonzero scalars times \(\xi^\theta\) with distinct
\(\theta\in[0,1)\cap\mathbb Z[1/p]\). These residues are linearly
independent over \(\bar{\mathcal S}(\bar t,\xi)\): after clearing
denominators, all exponents become distinct elements of
\(\mathbb Z[1/p]\), and distinct powers of the transcendental element
\(\xi^{1/p^M}\) are independent. A linear dependence over \(F_\ast\)
among the products, divided by a coefficient of least valuation, would
reduce to a nontrivial dependence among these residues. So the
products are independent over \(F_\ast\), and the degree count of
Theorem~\ref{th:orbit} applies.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{fs:localjoint}]
By Proposition~\ref{fs:scale} the scalar jets are independent over
\(\mathbb C(a)\), hence over \(\mathbb C(a,t)\). Suppose the joint
family were dependent. Then the jets of \(f(t)\) would be algebraically
dependent over the field generated over \(\mathbb C(a,t)\) by the
scalar jets. By Lemma~\ref{fs:descent} and
Proposition~\ref{fs:transportde}, \(Z(t)\) would satisfy a nonzero
algebraic differential equation in \(\partial_A\) over
\(\mathcal S(t)\). The coefficients remain nonzero in \(\mathcal S(t)\),
since by Proposition~\ref{fs:scale} the scalar jets are independent in
\(\mathbb L\). By the separant argument in the proof of
Proposition~\ref{fs:scale}, the field \(\mathbb G\) generated over
\(\mathcal S(t)\) by the \(\partial_A^kY_0\), \(Y_0=Z(t)\), and by
\(Y_1\) and \(V_{-1}\), has finite transcendence degree over
\(\mathcal S(t)\). It contains \(F_\ast\).

Translate at fixed \(t\) and put \(\tilde\eta_i=(Y_i^\ast-Y_i)/x^i\).
These are integral, by the proof of Lemma~\ref{fs:translated}, and the
scalar \(U\) is unchanged. For \(i\ge1\) the recurrence
\eqref{fs:etarec} holds with \(\tilde\eta_i,Y_i\) in place of
\(\eta_i,y_i\). Its far endpoint has linear term \(t\zeta/x\) modulo
\(1-1/p\). The argument of Proposition~\ref{fs:extract} gives
\([\zeta^k]\tilde\eta_i\equiv\lambda_kt^kx^{(k-1)i}\) modulo \(1-1/p\),
and, for \(k=p^l>1\), modulo \(1\),
\[
 [\zeta^k]\tilde\eta_1\equiv\lambda_kt^kx^{k-1}
 +\pi\beta\lambda_kt^kV_{k-1}
 -\pi\lambda_k\bigl\{x^{-1}(Y_1-stx)+V_{-1}\bigr\}.
\]
Here the first correction starts with \(Y_2\) and the second with
\(Y_1\). At \(i=0\) we keep \(\tilde\eta_0\) instead of the scalar
condition. The same computation gives
\[
 [\zeta^k]\tilde\eta_0\equiv[\zeta^k]\tilde\eta_1
 +c\,x^{p-1}\lambda_{k/p}^pt^kx^{k-p}
 +\pi\beta Y_1\lambda_kt^kx^{k-1}-\pi U_kY_0 .
\]
The feedback at zero contributes only to the linear coefficient. For
\(p=2\), with \(w=H(Y_1)\), the change \(w^\ast-w\) is integral and so is
\((w^\ast)^2-w^2\), since \(v(2w)\ge0\). So the change of the quadratic
feedback is congruent to \(-d\pi w^2\) times the change of \(M_0/A\),
which is linear in \(\zeta\). The full \(U_k\) must be kept in the last
term, because \(v(Y_0)=-1\).

Now \([\zeta^k]\tilde\eta_0=\partial_A^kY_0/k!\in\mathbb G\), and
\(U_k\in\mathcal S\). The two displays show that
\(\pi\beta\lambda_kt^kV_{k-1}\) is congruent modulo \(1\) to an element of
\(\mathbb G\). Dividing by \(\pi\beta\lambda_kt^k\), which has valuation
\(1\), we find integral \(\epsilon_k\) with
\(V_{k-1}+\epsilon_k\in\mathbb G\) for every \(k=p^l\ge p\). The indices
\(k-1\) are distinct, positive and prime to \(p\). This contradicts
Proposition~\ref{fs:genericorbit}, since \(\mathbb G\) has finite
transcendence degree over \(F_\ast\).
\end{proof}
\section{Irrational orders and the two-variable scale}\label{fs:moving}

In this section we prove the remaining case of
Theorem~\ref{th:freejoint}, and Theorem~\ref{th:mixed}.

\begin{proposition}\label{fs:irrjoint}
Let \(d\) be an irrational algebraic number. Then the functions
\(\partial_a^iE(d,a)\) and \(\partial_a^if(t;d,a)\), \(i\ge0\), are
algebraically independent over \(\mathbb C(a,t)\).
\end{proposition}

The argument of Section~\ref{fs:local} needs an embedding with
\(d\in p\mathbb Z_p\), which fails for instance for the golden ratio,
since \(d(d-1)=1\). Here we use instead primes at which \(d^p\) reduces
to a conjugate \(e\ne d\). We take coefficients of the expansion at
such primes twice. The first time, the complete blocks of \(p\)
consecutive factors in the binomial coefficients \(\binom dn\) produce
a new free parameter \(C\). After the roles of \(C\) and the dilation
\(x\) are exchanged, the second time produces a linearized equation
whose solution has poles at the infinitely many points
\(\hat x=x^{1-n}\) in the independent variable \(\hat x\) representing
\(x^p\), \(n\ge2\). A nonzero differential operator cannot
annihilate all these poles. The same argument, with \(d\) as a
variable, proves Theorem~\ref{th:mixed}.

\subsection{Reduction at moving primes}\label{fs:primes}

We treat two cases together. In the \emph{fixed case} \(d\) is an
irrational algebraic number. Let \(\mathcal K\) be a finite normal
extension of \(\mathbb Q\) containing \(d\), and fix
\(\tau\in\operatorname{Gal}(\mathcal K/\mathbb Q)\) with
\(e=\tau(d)\ne d\). In the \emph{variable case} \(d\) is an
indeterminate, and \(e\) is a second indeterminate.

\begin{lemma}\label{fs:cheb}
In the fixed case there are infinitely many rational primes \(p\),
unramified in \(\mathcal K\), with a prime \(\mathbf p\) of
\(\mathcal K\) above \(p\) such that \(d\) and \(e\) are
\(\mathbf p\)-integral and \(d^p\equiv e\pmod{\mathbf p}\).
\end{lemma}

\begin{proof}
By the Chebotarev density theorem
\cite[Chapter~VII, \S13, Theorem~(13.4)]{Neukirch}, infinitely many
rational primes have Frobenius conjugacy class \([\tau]\). Conjugating
the prime above each such rational prime gives one whose Frobenius
element is \(\tau\). For such \(\mathbf p\) and every \(\mathbf p\)-integral
\(\alpha\in\mathcal K\) we have \(\tau(\alpha)\equiv\alpha^p\pmod{\mathbf p}\).
Only finitely many \(\mathbf p\) make \(d\) or \(e\) nonintegral.
\end{proof}

Call such primes admissible. In the variable case every prime is
admissible, and we reduce \(\mathbb Z_{(p)}[d,e]\) modulo \(p\) with \(e\)
standing for \(d^p\). In any fixed calculation we discard the finitely
many admissible primes that divide one of finitely many fixed nonzero
elements, such as \(d\), \(e\), \(d-e\) and fixed denominators.

When a variable \(u\) is reduced modulo \(\mathbf p\), the power
\(u^p\) is replaced by an independent letter \(\hat u\). We use
\(\hat t\), \(\hat x\) and \(\hat J\) for \(t^p\), \(x^p\) and \(J^p\).
Ordinary derivatives in the original variables kill these letters in
reduction, since \(\partial_uu^p=pu^{p-1}\).

\begin{lemma}\label{fs:lift}
Let \(\Phi\) be a polynomial in variables \(u_1,\ldots,u_m\) and letters
\(\hat u_1,\ldots,\hat u_m\), with coefficients in
\(\mathcal O_{\mathcal K}[1/D]\) for a fixed nonzero \(D\), or in
\(\mathbb Z[d,e,1/D]\) in the variable case. If for infinitely many
admissible primes the reduction of \(\Phi(u,u^p)\) modulo
\(\mathbf p\) vanishes, then \(\Phi=0\).
\end{lemma}

\begin{proof}
If \(p\) exceeds the degrees of \(\Phi\) in the \(u_i\), and in \(d\)
in the variable case, then distinct monomials \(u^\alpha\hat u^\beta\)
reduce to distinct monomials \(u^{\alpha+p\beta}\). So every coefficient
of \(\Phi\) lies in \(\mathbf p\). A fixed nonzero coefficient lies in
only finitely many primes.
\end{proof}

\begin{lemma}\label{fs:blocks}
Let \(k,r\ge0\) be fixed and let \(p>\max(k,r)\) be admissible. Then
\(p^k\binom d{kp+r}\) is \(\mathbf p\)-integral and
\[
 p^k\binom d{kp+r}\equiv\frac{(d-e)^k}{k!}\binom dr\pmod{\mathbf p}.
\]
For \(n<p^2\) the \(\mathbf p\)-adic valuation of \(\binom dn\) is at
least \(-\lfloor n/p\rfloor\) for the valuation at \(\mathbf p\) normalized by \(v(p)=1\).
In the variable case the congruence holds in \(\mathbb Z_{(p)}[d]\) with
\(d^p\) replaced by \(e\), also after any number of differentiations in
\(d\).
\end{lemma}

\begin{proof}
Group the numerator \(d(d-1)\cdots(d-kp-r+1)\) into \(k\) complete
blocks of \(p\) consecutive factors and \(r\) remaining factors.
Modulo \(\mathbf p\) each block is \(\prod_{c\in\mathbb F_p}(d-c)=d^p-d\),
and the remaining factors give \(d(d-1)\cdots(d-r+1)\). In the
denominator \((kp+r)!\) the multiples of \(p\) give \(p^kk!\), and the
other factors give \(((p-1)!)^kr!\equiv(-1)^kr!\) by Wilson's theorem.
Combining, \(p^k\binom d{kp+r}\equiv(d-d^p)^k\binom dr/k!\). For
\(n<p^2\) the denominator \(n!\) contains exactly \(\lfloor n/p\rfloor\)
factors \(p\). In the variable case the congruence is an identity of
polynomials modulo \(p\), and differentiation in \(d\) commutes with
reduction because \(\partial_dd^p\equiv0\).
\end{proof}

\subsection{The first operation}\label{fs:first}

Suppose that a nonzero polynomial \(\mathcal P\) in finitely many of
the functions \(\partial_a^ix\) and \(\partial_a^if(t)\) vanishes on the
germ. By Lemma~\ref{fs:descent} we may take its coefficients in
\(\mathbb Q(d)[a,t]\). In the variable case \(\mathcal P\) is a nonzero
polynomial in finitely many \(\partial_a^i\partial_d^jx\), with
coefficients in \(\mathbb Q[d,a]\), and \(f\) does not occur.

Let \(C\) and \(J\) be parameters and consider the system
\begin{equation}\label{fs:sys1}
 g(t)=f_0(xt)^d,\quad f_1(g(t))=-af_0(t),\quad f_1(Cg(t))=-af_1(t),\quad
 f_0(0)=1,\quad f_1(1)=-a,
\end{equation}
together with \(P(t)=-f_1(Jg(t))/a\). At \(C=J=1\) the germ, with
\(f_0=f_1=P=f\), is a solution. We consider solutions as formal power
series in \(C-1\) and \(J-1\) whose coefficients are Laurent series in
\(a\), with coefficients polynomial in \(t\).

\begin{lemma}\label{fs:uniq1}
System \eqref{fs:sys1} has at most one such solution reducing to the
germ at \(C=1\).
\end{lemma}

\begin{proof}
Compare two solutions at the first order in \(C-1\) at which they
differ. The differences \(\delta f_0,\delta f_1,\delta x\) at that
order satisfy the linearizations of the two functional equations at
\(C=1\), which are homogeneous and have the same left side. Subtracting
them gives \(a(\delta f_1-\delta f_0)=0\). The
remaining equation is the linearization of \eqref{fs:eq} at the germ,
with \(\delta f(0)=\delta f(1)=0\). Clearing a common power of \(a\),
the recursion in the proof of Proposition~\ref{fs:germ} shows that its
only solution is zero: the nonlinear spatial degrees are determined by
lower orders, and the value at \(1\) fixes the slope.
\end{proof}

\begin{proposition}\label{fs:firstop}
In the fixed case, \(\mathcal P\) vanishes on \((x,P)\) for the solution
of \eqref{fs:sys1}, with \(C\) and \(J\) free and \(\partial_a\) taken
at fixed \(C\) and \(J\). In the variable case \(\mathcal P\) vanishes
on \(x\) for the solution of \eqref{fs:sys1}, with \(\partial_a\) and
\(\partial_d\) taken at fixed \(C\). In both cases the solution exists.
\end{proposition}

\begin{proof}
\emph{Step 1: costs.} Replace \(\binom dn\), \(n\ge2\), in the inner
power \((1+u)^d\), \(u=f(xt)-1\), by indeterminates \(b_n\). The proof
of Proposition~\ref{fs:germ} gives a unique formal solution. Its
coefficients are polynomials in the \(b_n\) over
\(\mathbb Z[d,d^{-1}][t]\), with denominators dividing powers of \(d\).
A monomial \(\prod_ib_{n_i}\) appears only at orders of \(a\) at least
\(\sum_i(n_i-1)\). Indeed \(u=O(a)\), so \(b_nu^n=O(a^n)\), the first
term of \eqref{fs:divided} divides by \(x\), and a product of \(l\)
inner increments in the feedback divides by \(a\) once. The same holds
for \(\mathcal P\) evaluated on the solution, up to a fixed shift
\(\sigma_0\) of the order.

\emph{Step 2: coefficients at moving primes.} Fix \(k\ge0\) and
\(s\in\mathbb Z\), and take \(p\) sufficiently large. Take
the coefficient of \(a^{kp+s}\) in \(\mathcal P\), which vanishes, times
\(p^k\). Write \(n=jp+r\) with \(0\le r<p\). By Lemma~\ref{fs:blocks},
\(\binom dn=p^{-j}\beta_n\) with \(\beta_n\) integral at \(\mathbf p\).
Call \(j\) the number of blocks of \(b_n\). A monomial with \(J_0\)
blocks in total costs at least \(J_0(p-1)\) orders, so \(J_0\le k\) once
\((k+1)(p-1)>kp+s+\sigma_0\). Monomials with \(J_0<k\) contribute
multiples of \(p\). So only monomials with exactly \(k\) blocks survive
modulo \(\mathbf p\), and for them the order of \(a\) exceeds their
cost by a bounded amount.

These coefficients are computed by a marked recursion. Introduce a
letter \(\mathbf b\) standing for \(a^p/p\), and replace the inner
power by
\[
 \sum_{j\ge0}\sum_{0\le r<p}\beta_{jp+r}\,\mathbf b^ja^{-jp}u^{jp+r},
\]
truncated at \(\mathbf b\)-degree \(k\), with \(\beta_r=\binom dr\).
Solve the same recursion over Laurent series in \(a\) with coefficients
polynomial in \(\mathbf b\). A universal monomial with \(i\) blocks at
order \(N\) becomes a term of \(\mathbf b\)-degree \(i\) at residual
order \(N-ip\), at least \(-i\) up to the fixed shift. The coefficient
of \(a^{kp+s}\) times \(p^k\) equals, modulo \(\mathbf p\), the
coefficient of \(\mathbf b^ka^s\) in \(\mathcal P\) evaluated on the
marked solution. Since \(kp+s\equiv s\), differentiation in \(a\)
corresponds to differentiation at fixed \(\mathbf b\). In the variable
case differentiation in \(d\) commutes with the reduction by
Lemma~\ref{fs:blocks}, and acts at fixed \(\mathbf b\) and \(e\).

\emph{Step 3: reduction of the marked system.} By
Lemma~\ref{fs:blocks}, the block with \(j\ge1\) reduces to
\[
 \frac{(d-e)^j}{j!}\mathbf b^j\Bigl(\frac ua\Bigr)^{jp}\binom dru^r .
\]
At mark zero and leading order \(u/a=-t/d\). Any further part of
\(u/a\), raised to the power \(p\), has residual order at least \(p\) or
mark degree at least \(p\), both outside the window. Hence
\((u/a)^{jp}\equiv(-\hat t/e)^j\), and the marked inner power reduces to
\[
 \exp(\lambda\mathbf b\hat t)\,(1+u)^d,\qquad \lambda=-\frac{d-e}e .
\]
In the marked recursion every spatial monomial is a bounded power of
\(t\) times a power of \(\hat t\). When an argument is substituted,
\(\hat t\) is replaced by the reduction of its \(p\)-th power. For the
inner argument \(xt\) this is \(x^p\hat t\), outside the window, so the
label becomes \(0\). For an outer argument, which is \(1\) at mark zero
and leading order, the label becomes \(1\). Write \(f_0\) and \(f_1\)
for the marked profile with label \(0\) and \(1\), and
\(C=\exp(\lambda\mathbf b)\), \(J=\exp(\lambda\mathbf b\hat t)\). The marked
equation at label \(\hat t\) reads \(f_1(Jg(t))=-a\,P(t)\), where
\(P\) is the marked profile and \(g=f_0(xt)^d\). At labels \(0\) and
\(1\) it gives the two functional equations of \eqref{fs:sys1}, and the
normalizations at \(t=0,1\) give \(f_0(0)=1\), \(f_1(1)=-a\). So the
reduced marked solution solves \eqref{fs:sys1} at these values of
\(C,J\).

\emph{Step 4: lifting.} For fixed \(k,s\) and a fixed spatial degree,
the reduced coefficient is a fixed polynomial in \(d,e,t,\hat t\). By
Lemma~\ref{fs:lift} the corresponding identity holds in characteristic
zero, with \(e\) and \(\hat t\) independent. The lifted marked system is
system \eqref{fs:sys1} at \(C=\exp(\lambda\mathbf b)\),
\(J=\exp(\lambda\mathbf b\hat t)\). Its solution is a series in
\(\mathbf b\) and \(\mathbf b\hat t\), hence a series in \(C-1\) and
\(J-1\). So a solution exists, and \(\mathcal P\) vanishes on it after
the substitution. The substitution is injective: the lowest homogeneous
part, of degree \(m\) in \(\log C,\log J\), of a nonzero series becomes
\(\lambda^m\mathbf b^m\) times a nonzero polynomial in \(\hat t\),
since \(\lambda\ne0\). This proves the fixed case.

In the variable case \(\partial_d\) at fixed \(\mathbf b\) becomes
\[
 \partial_d+\frac{C\log C}{d-e}\,\partial_C
\]
at fixed \(C\), since \(\log C=-(d-e)\mathbf b/e\). The solution of
\eqref{fs:sys1} does not involve \(e\). So the identity is polynomial
in \((d-e)^{-1}\) with coefficients independent of \(e\), and each
coefficient vanishes. The constant coefficient is \(\mathcal P\) with
\(\partial_d\) taken at fixed \(C\).
\end{proof}

\subsection{The common chart}\label{fs:chart}

We now exchange the roles of \(C\) and \(x\). Take \(x\) and \(M\) as
independent variables, put \(a=-dxM\), and write
\[
 f_0=1+MU,\qquad f_1=-a+MV,\qquad g=(1+MU(xt))^d .
\]
Then \eqref{fs:sys1} becomes the system
\begin{equation}\label{fs:sys2}
\begin{split}
 U(t)&=\frac{V(g(t))}{dxM},\\
 V(t)-V(0)&=\frac{V(Cg(t))-V(C)}{dxM},\\
 V(C)&=-dx\bigl(1+a-MV(0)\bigr),\\
 U(0)&=0,\qquad V(1)=0,\qquad V'(1)=1 ,
\end{split}
\end{equation}
in which \(C\) is an unknown. The second line is the difference of the
second functional equation at \(t\) and at \(t=0\), and the third line
is that equation at \(t=0\). The slope condition follows by
differentiating the first functional equation at zero. Also
\(P=1+V(Jg)/(dx)\).

\begin{lemma}\label{fs:chartsol}
System \eqref{fs:sys2} has a unique solution with \(C,U,V\) power
series in \(M\), whose coefficients are rational in \(x\) over
\(\mathbb Q(d)\), regular at \(x=0\), with denominators products of
\(d\), \(C_0=1-dx\) and \(1-x^{n-1}\), \(n\ge2\). At order \(M^j\) the
coefficients of \(U\) and \(V\) are polynomials in \(t\) of degree at
most \(j+1\). At \(M=0\),
\[
 C=C_0=1-dx,\qquad U=t/C_0,\qquad V=t-1 .
\]
The same double series is also a series in \(x\) with coefficients
polynomial in \(M\) over \(\mathbb Q(d)\), and at \(x=0\) it gives
\(C=1\), \(U=t\), \(V=t-1\).
\end{lemma}

\begin{proof}
At \(M=0\), \(g-1=dMU(xt)+O(M^2)\). The first equation gives
\(U(t)=U(xt)/x\), so \(U\) is linear. The second gives
\(V(t)-V(0)=CV'(C)U(xt)/x\) at leading order, so \(V\) is linear, hence
\(V=t-1\). Then \(V'(C)=1\), \(U=t/C_0\) by the slope relation, and the
third equation gives \(C_0-1=-dx\).

At each later order write the unknown changes as \(u,v,c\). The first
equation gives \(u(t)-u(xt)/x\) in terms of known quantities, since
\(v'(1)=0\). Its linear part is automatic, and its spatial degrees
\(n\ge2\) are inverted by \(1-x^{n-1}\). The second equation gives
\(v(t)-v(0)=C_0u(xt)/x\) plus a linear term involving \(c\) and known
terms. So the nonlinear degrees of \(v\) are known, the conditions
\(v(1)=v'(1)=0\) fix \(v\), the third equation gives \(c\), and the
linear part of the second equation then fixes \(u'(0)\), with unit
coefficient \(C_0\). The divisions by
\(x\) in the differences cancel. The degree bound follows by induction,
since a product of \(l\) increments consumes \(l-1\) orders of \(M\)
besides the orders of its factors.

The same recursion in powers of \(x\), with \(M\) free, starts from
\(C=1\), \(U=t\), \(V=t-1\). At each order in \(x\) the scalar equation
determines the change of \(C\), since \(V(1)=0\), and the two
differences involve only the new slope of \(U\) and the change of \(C\).
So the coefficients are polynomials in \(M\), and both recursions
compute the same double series.
\end{proof}

At fixed \(a\) substitute \(x=-a/(dM)\). From the \(x\)-expansion,
\(C-1=-dx(1+M)+O(x^2)\), so
\[
 \frac{C-1}a=1+\frac1M+O(a),
\]
with coefficients polynomial in \(M\) and \(1/M\). Near \(M=-1\) this
is an invertible change of variable between \(M\) and \((C-1)/a\), with
\(M=-1+O(a)\) at \(C=1\). Expressed in \(a\) and \(C-1=a\cdot((C-1)/a)\), the
chart solution becomes a formal solution of \eqref{fs:sys1} in \(C-1\)
with Laurent series in \(a\) as coefficients, equal to the germ at
\(C=1\). By Lemma~\ref{fs:uniq1} it is the solution of
Proposition~\ref{fs:firstop}.

The identity of Proposition~\ref{fs:firstop} involves derivatives at
fixed \(C\). In the coordinates \(a,x,d\) these are
\[
 L_a=\partial_a-\frac{C_a}{C_x}\partial_x,\qquad
 L_d=\partial_d-\frac{C_d}{C_x}\partial_x,
\]
where \(C_x=-d+O(a)\). Multiplying by a power of \(C_x\) turns
\(\mathcal P\) into a polynomial \(\mathcal Q\) in finitely many partial
jets of \(C\) as a function of \((a,x)\), and of \(P\) in the fixed case,
or of \((a,x,d)\) in the variable case. The polynomial \(\mathcal Q\) is
nonzero. Indeed, at a generic point the formal jets of the inverse
function \(x=X(a,C,d)\), and of the composed profile, can be prescribed
arbitrarily and transformed back by the implicit function theorem. The
value \(X=x\) is itself a free coordinate. So the change of jets is
injective. The change from \((a,x)\) to \((M,x)\) is invertible as
well.

The identity \(\mathcal Q=0\) holds near \(M=-1\) at each order in
\(x\). The coefficients at each order are polynomials in \(M\) and
\(1/M\), so it holds identically, and hence also in the \(M\)-expansion
of Lemma~\ref{fs:chartsol}. We have shown:

\begin{corollary}\label{fs:Qrel}
In the fixed case there is a nonzero polynomial \(\mathcal Q\), with
coefficients rational in \(M,x,t,J\) over \(\mathbb Q(d)\), in finitely
many partial derivatives in \(M\) and \(x\) of \(C\) and \(P\), which
vanishes on the solution of \eqref{fs:sys2}. In the variable case there
is a nonzero polynomial \(\mathcal Q\) over \(\mathbb Q(M,x,d)\) in
finitely many partial derivatives in \(M\), \(x\) and \(d\) of \(C\),
which vanishes on the solution.
\end{corollary}

\subsection{The second operation}\label{fs:second}

Choose \(\mathcal Q\) of least total degree in the jet variables. Its
linearization \(\mathcal L\) at the solution is a linear differential
operator acting on variations \((\dot C,\dot P)\), or on \(\dot C\) in
the variable case. It is nonzero, since a nonzero partial derivative of
\(\mathcal Q\) has smaller degree and so does not vanish on the
solution. Its coefficients are Laurent series in \(M\) with
coefficients rational in the remaining variables. We write
\(\mathcal L=\mathcal L_C+\mathcal L_P\) for its parts acting on
\(\dot C\) and on \(\dot P\), in powers of \(\partial_x\),
\(\theta=M\partial_M\) and, in the variable case, \(\partial_d\), with
coefficients on the left.

We apply the prime convention again, now with \(x\), \(t\) and \(J\)
as variables. The letters \(\hat x,\hat t,\hat J\) and \(e\) replace
\(x^p,t^p,J^p\) and \(d^p\). Since \(C=C_0+O(M)\), the reduction of
\(C^p\) at residual orders below \(p\) is
\[
 \hat C=1-e\hat x .
\]

\begin{proposition}\label{fs:secondop}
Let \((\dot C,\dot P)\) be the variation of the solution of
\eqref{fs:sys2} produced by replacing \(g\) with \((1+\epsilon\kappa\hat t)g\),
to first order in \(\epsilon\), where
\begin{equation}\label{fs:forcing}
 \kappa=\frac{(d-e)\hat x}{\hat C},
\end{equation}
and where the arguments \(xt\), \(g\), \(Cg\), \(Jg\), \(C\) and \(0\)
carry the labels \(\hat x\hat t\), \(1\), \(\hat C\), \(\hat J\),
\(\hat C\) and \(0\) in place of \(\hat t\). Then
\(\mathcal L(\dot C,\dot P)=0\) identically in \(\hat x,\hat t,\hat J\)
and, in the variable case, \(e\).
\end{proposition}

\begin{proof}
Replace \(\binom dn\), \(n\ge2\), in \(g\) by indeterminates \(b_n\).
The recursion of Lemma~\ref{fs:chartsol} works with arbitrary \(b_n\),
since its diagonal at order zero is unchanged. Its coefficients are
integral for the Gauss valuation extending \(\mathbf p\) to
\(\mathcal K(x,t,J)\), since \(d\), \(C_0\) and \(1-x^m\) are units for
it. As in Step~1 of Proposition~\ref{fs:firstop}, \(b_n\) costs at
least \(n-1\) orders of \(M\).

First clear the rational coefficient denominators of \(\mathcal Q\).
Take the coefficient of \(M^{p+s}\) in \(\mathcal Q\) evaluated on the
solution, which vanishes, times \(p\). For any fixed \(s\in\mathbb Z\),
the coefficient at order \(p+s\) only uses inputs up to order
\(p+s+\sigma_1\), where \(\sigma_1\) accounts for the fixed losses from
differentiation and Laurent shifts. For large \(p\), two blocks cost
\(2(p-1)>p+s+\sigma_1\), and terms without a block are integral. These
terms disappear modulo \(\mathbf p\). Evaluation commutes with the
one-block coefficient extraction under differentiation. For the
ordinary \(M\)-derivative this uses \(p+s\equiv s\pmod p\), and the
replacement letters are held fixed. So only
terms linear in the \(b_n\) with \(p\le n<2p\) remain, and they give
the derivative of \(\mathcal Q\) in the direction of the variation
caused by these coefficients, that is, \(\mathcal L\) applied to it.
By Lemma~\ref{fs:blocks}, with the mark \(\epsilon\) standing for
\(M^p/p\), the block terms of \(g\) are
\[
 \sum_{r\ge0}(d-e)\binom dr\,\epsilon\,U(xt)^p(MU(xt))^r .
\]
At bounded residual orders \(U(xt)^p\) reduces to
\((xt/C_0)^p\equiv\hat x\hat t/\hat C\). The sum is therefore
\(\epsilon\kappa\hat tg\), which is the forcing in the statement. The
labels arise as in Step~3 of Proposition~\ref{fs:firstop}: the
\(p\)-th power of each argument reduces to the stated label.

It remains to check that the lifting lemma applies. At a fixed residual
order the variation has a bounded description. Spatial monomials are
bounded powers of \(t\), possibly times \(\hat t\). Dilation multiplies
the labelled part by \(\hat x\). On spatial degree \(p+n\) the diagonal
of the first equation becomes \(1-\hat xx^{n-1}\), including
\(n=0,1\). These statements hold in increasing residual order, by
\eqref{fs:sys2} and the explicit formulas \eqref{fs:Hrec} and
\eqref{fs:unlab} below. At each fixed order of \(M\) only finitely many
\(n\) occur. So each coefficient is a fixed rational function, and
Lemma~\ref{fs:lift} applies after clearing denominators. The same holds
after the finitely many differentiations in \(\mathcal L\).
\end{proof}

\subsection{The pole response}\label{fs:poles}

We now compute the variation explicitly. Primes denote derivatives in
\(t\). Write the variations of \(U\) and \(V\) as
\[
 u(t)+\hat t\,U'(t)H(t),\qquad v(t)+\hat t\,V'(t)H(t).
\]
In the first equation of \eqref{fs:sys2} the label of \(V\) at \(g\)
is \(1\). The labelled part of the variation of \(g\) is
\(\hat t\,(\hat x\,g'H(xt)/x+\kappa g)\), from the inner change and
the forcing. Differentiating the unperturbed equation in \(t\) gives
\(U'=V'(g)g'/(dxM)\). Comparing labelled parts gives
\begin{equation}\label{fs:Hrec}
 H(t)=\frac{\hat x}xH(xt)+\kappa\frac g{g'},\qquad
 H_n=[t^n]H=\frac{\kappa\,[t^n](g/g')}{1-\hat xx^{n-1}} .
\end{equation}
The same differentiation shows that the labelled part of the second
equation is consistent with the coefficient \(V'H\). For the profile,
\(P=1+V(Jg)/(dx)\), the label at \(Jg\) is \(\hat J\), and
\begin{equation}\label{fs:Pdot}
 \dot P=(\text{a term independent of }\hat t)+\hat t\,P'(t)H(t).
\end{equation}
Since \(g'=O(M)\) and \(V'(Jg)=1+O(M)\), we have
\(P'=MJ/C_0+O(M^2)\).

For the unlabelled part put \(W=v+V'H\) and \(c=\dot C\). Then
\(W(1)=W'(1)=0\) and \(u(0)=0\). Put
\[
 R(t)=W(t)+(\hat C-1)V'(t)H(t),\qquad
 b(t)=dM(1+MU(xt))^{d-1}u(xt).
\]
Taking the parts without \(\hat t\), and using the labels of the
arguments, gives
\begin{equation}\label{fs:unlab}
\begin{split}
 dxM\,u(t)&=W(g)+V'(g)b(t),\\
 dxM\,(v(t)-v(0))&=R(Cg)-R(C)+V'(Cg)\bigl(cg+Cb(t)\bigr)-V'(C)c,\\
 R(C)+V'(C)c&=dxM\,v(0).
\end{split}
\end{equation}
In the second equation each difference on the right is divisible by
\(M\) for integral inputs. The unknowns \(u,W,c\) satisfy the triangular
recursion of Lemma~\ref{fs:chartsol}, with known forcing from \(H\).
So the unlabelled response is linear in \(H\), preserves the order in
\(M\), and introduces no denominators in \(\hat x\). In particular the
scale variation \(c\) is independent of \(\hat t\).

Let \(H=t^n\) with \(n\ge2\), and write \(c_n\) for the resulting
scale response. At order zero in \(M\), the first equation shows that
\(u\) is linear, since \(W(g)=O(M^2)\) by the two zeros of \(W\) at
\(1\). In the second equation the right side divided by \(dxM\) is then
linear in \(t\) at order zero, so \(v\) is affine there. With
\(V'=1\) at \(M=0\) and \(W(1)=W'(1)=0\) this gives
\(v=-1-n(t-1)\). The third equation then gives
\begin{equation}\label{fs:cn}
 W\big|_{M=0}=t^n-1-n(t-1),\qquad
 c_n\big|_{M=0}=1+n(C_0-1)-\hat CC_0^n .
\end{equation}

For \(n\ge2\) put \(q_n=x^{1-n}\). By \eqref{fs:Hrec}, \(H_n\) has a simple
pole at \(\hat x=q_n\), and the other \(H_m\) and \(\kappa\) are regular
there. Let \(c_{[n]}\) be the coefficient of \((1-\hat xx^{n-1})^{-1}\) in
\(\dot C=\sum_mH_mc_m\). This is legitimate, since at each order in
\(M\) only finitely many \(m\) occur. Let \(F\) be the solution of
\[
 F(z)=1+\frac{F(xz)^d-1}{dx},\qquad F(0)=F'(0)=1,
\]
and put \(b_n^\ast=[z^n](F/F')\). At order \(M^j\) the spatial degree of
\(1+MU\) is at most \(j+1\). Its top coefficients form the series
\(F(z/C_0)\) under \(t=z/M\) at \(M=0\): they satisfy the same equation,
by the first line of \eqref{fs:sys2} with \(V=t-1\), and have slope
\(1/C_0\). Since \(g/g'=f_0(xt)/(dxf_0'(xt))\), it follows that
\[
 [t^n](g/g')=M^{n-1}\frac{x^{n-1}C_0^{1-n}}d\,b_n^\ast+O(M^n).
\]
With \eqref{fs:cn} we obtain \(c_{[n]}=M^{n-1}A_n+O(M^n)\), where
\begin{equation}\label{fs:An}
 A_n=\frac{(d-e)q_n}{1-eq_n}\,\frac{x^{n-1}C_0^{1-n}}d\,b_n^\ast
 \bigl[1+n(C_0-1)-(1-eq_n)C_0^n\bigr].
\end{equation}

To see that \(A_n\ne0\) we expand in \(x\). In the recursion for \(F\)
the spatial degree \(m\) carries \(x^{m-1}\) before inversion of the
diagonal, so \(F(z)=1+z+O(x)\) coefficientwise. Differentiating the
equation gives \(F'(z)=F(xz)^{d-1}F'(xz)\), so
\[
 \frac F{F'}=\frac{(1-1/(dx))F(xz)^{1-d}+F(xz)/(dx)}{F'(xz)} .
\]
Extract the coefficient of degree \(n\ge2\) in the argument \(xz\), and
then multiply by \(x^n\). Only the terms with \(1/(dx)\) contribute at
the lowest order, and they give
\(b_n^\ast=-x^{n-1}\binom{1-d}n/d+O(x^n)\). In \eqref{fs:An} the first
factor is \(-(d-e)/e+O(x^{n-1})\) and the bracket is
\(ex^{1-n}C_0^n+O(1)\). Hence
\begin{equation}\label{fs:Anlead}
 A_n=\frac{d-e}{d^2}\binom{1-d}n\,x^{n-1}+O(x^n).
\end{equation}
The binomial coefficient is nonzero for every \(n\) when \(d\) is
irrational or a variable, so \(A_n\ne0\).

\subsection{The linearized identity cannot hold}

Let a nonzero operator have largest \(\partial_x\)-order \(l\), and let
it act on \(\phi/(1-\hat xx^{n-1})\) with \(\phi\) regular at
\(\hat x=q_n\). The coefficient of \((1-\hat xx^{n-1})^{-l-1}\) comes only
from the terms of order \(l\) in \(\partial_x\). It equals the part of
those terms in \(\theta\) and \(\partial_d\), applied to \(\phi\), times
\(l!\,((n-1)/x)^l\). Indeed \(\hat x\) is constant, the pole location
depends only on \(x\), and \(\partial_x(1-\hat xx^{n-1})=-(n-1)/x\) at
\(\hat x=q_n\). This holds also for \(l=0\).

\begin{proof}[Proof of Proposition~\ref{fs:irrjoint}]
Suppose a nonzero relation among the jets. Corollary~\ref{fs:Qrel} and
Proposition~\ref{fs:secondop} give \(\mathcal L(\dot C,\dot P)=0\).
Take the coefficient of \(\hat t\). Since \(\dot C\) does not involve
\(\hat t\), \eqref{fs:Pdot} gives \(\mathcal L_P(P'H)=0\). Suppose
\(\mathcal L_P\ne0\). By \eqref{fs:Hrec}, the simple-pole coefficient of
\(P'H\) at \(q_n\) is \(\kappa(q_n)[t^n](g/g')\,t^nP'\), which equals
\(M^n\phi_n+O(M^{n+1})\) with \(\phi_n\ne0\), by \(P'=MJ/C_0+O(M^2)\)
and the expansion of \(b_n^\ast\) above. Let \(l\) be the largest \(\partial_x\)-order
of \(\mathcal L_P\), write its top part as
\(\sum_j\gamma_j\partial_x^l\theta^j\), and let \(\mu\) be the least order
in \(M\) of the \(\gamma_j\), with leading coefficients
\(\bar\gamma_j\), not all zero. Since \(\theta^jM^n=n^jM^n\), the
coefficient of \(M^{\mu+n}(1-\hat xx^{n-1})^{-l-1}\) at \(q_n\) is
\(l!((n-1)/x)^l\phi_n\sum_j\bar\gamma_jn^j\). It vanishes for every
\(n\ge2\), so \(\sum_j\bar\gamma_jX^j\) has infinitely many zeros, which
is impossible. Hence \(\mathcal L_P=0\), and \(\mathcal L_C\ne0\). The
part without \(\hat t\) now gives \(\mathcal L_C(\dot C)=0\). The same
argument applied to \(c_{[n]}=M^{n-1}A_n+O(M^n)\), with \(n-1\) in place
of \(n\) and \(A_n\ne0\), gives a contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:mixed}]
Suppose a nonzero polynomial relation over \(\mathbb C(a,d)\) among
finitely many \(\partial_a^i\partial_d^jE\). The Taylor coefficients in
\(a\) lie in \(\mathbb Q[d,d^{-1}]\). Clearing denominators and arguing
as in Lemma~\ref{fs:descent}, with the monomials \(a^id^j\) as indices,
we may take the coefficients in \(\mathbb Q[a,d]\). The triangular
change from \(E\) to \(x=aE\) gives a relation among the
\(\partial_a^i\partial_d^jx\). Corollary~\ref{fs:Qrel} and
Proposition~\ref{fs:secondop} in the variable case give
\(\mathcal L_C(\dot C)=0\) with \(\mathcal L_C\ne0\), an operator in
\(\partial_x\), \(\theta\) and \(\partial_d\) whose coefficients do not
involve \(e\).

Take the largest \(\partial_x\)-order \(l\), then the least \(M\)-order
of the coefficients of the top part. Since \(\partial_d\) preserves the
order in \(M\), and \(\theta^jM^{n-1}=(n-1)^jM^{n-1}\), the
coefficient of \(M^{\mu+n-1}(1-\hat xx^{n-1})^{-l-1}\) at \(q_n\) gives
\[
 \sum_iR_i(n-1,x,d)\,\partial_d^iA_n=0\qquad(n\ge2),
\]
where the \(R_i\) are polynomials in the first variable with
coefficients in \(\mathbb Q(x,d)\), not all zero. Take the least order in
\(x\) among the coefficients of the \(R_i\). Since \(\partial_d\) acts
coefficientwise in \(x\), \eqref{fs:Anlead} gives
\[
 \sum_iS_i(n)\,\partial_d^i\Bigl(\frac{d-e}{d^2}\binom{1-d}n\Bigr)=0
 \qquad(n\ge2),
\]
with polynomials \(S_i\) over \(\mathbb Q(d)\), not all zero.
Specialize \(d\) to a real number \(d_0>1\) that avoids the
denominators of the \(S_i\) and the zeros of one nonzero coefficient,
and \(e\) to a real \(e_0\notin\{0,d_0\}\). Put
\(\phi(d)=(d-e_0)d^{-2}\binom{1-d}n\). Since
\[
 \binom{1-d}n=\frac{(-1)^n}{n!}\prod_{i=0}^{n-1}(d-1+i),
\]
the logarithmic derivative of \(\phi\) at \(d_0\) is
\(\sum_{i<n}(d_0-1+i)^{-1}+O(1)=\log n+O(1)\). The higher logarithmic
derivatives are bounded in \(n\), since the series
\(\sum_i(d_0-1+i)^{-m}\) converge for \(m\ge2\). Hence
\(\phi^{(i)}/\phi=(\log n)^i+O((\log n)^{i-1})\) for each fixed \(i\).
Divide the identity by \(\phi\). Among the terms, take the largest degree
in \(n\) of the \(S_i\), and at that degree the largest \(i\). This term
dominates all others as \(n\to\infty\), so the identity fails for large
\(n\). This contradiction proves the theorem.
\end{proof}

At \(d=2\) the forcing \eqref{fs:forcing} vanishes at almost all primes,
since then \(e=2=d\). That case is covered by Section~\ref{fs:local}.
The proof of Theorem~\ref{th:mixed} uses an indeterminate order
throughout. Specialization to a fixed order is possible when the order
is transcendental, by Corollary~\ref{co:mixed}(2). At algebraic orders
neither the theorem nor the corollary says anything about derivatives
in \(d\).

\subsection{Consequences of Theorem~\ref{th:mixed}}

Corollary~\ref{co:mixed} follows from Theorem~\ref{th:mixed} by the
finite-minor argument of Lemma~\ref{fs:minors} and by a triangular
change of variables.

\begin{proof}[Proof of Corollary~\ref{co:mixed}]
Fix finitely many distinct monomials \(\mu_1,\ldots,\mu_N\) in the
functions \(\partial_a^i\partial_d^jE\), and an integer \(A_0\ge0\).
Consider the family \(a^\alpha\mu_\nu\), \(\alpha\le A_0\). By
Proposition~\ref{fs:germ} the Taylor coefficients of \(E\) in \(a\) lie
in \(\mathbb Q[d,d^{-1}]\), and differentiation in \(a\) and \(d\)
preserves this. So the coefficient of \(a^k\) in each member of the
family lies in \(\mathbb Q[d,d^{-1}]\). By Theorem~\ref{th:mixed} the
family is linearly independent over \(\mathbb C(d)\), hence over
\(\mathbb Q(d)\). Some maximal minor \(\Delta(d)\) of its coefficient
matrix, indexed by finitely many powers of \(a\), is therefore a nonzero
element of \(\mathbb Q[d,d^{-1}]\).

(1) Let \(\mathbf M\) be the field of meromorphic functions on a
connected open subset of \(\mathbb C\setminus\{0\}\). The minor
\(\Delta\) is a nonzero element of \(\mathbf M\), so the family is
linearly independent over \(\mathbf M\). A polynomial relation among
the \(\partial_a^i\partial_d^jE\) with coefficients in the field
generated by \(\mathbf M\) and \(a\) becomes, after clearing
denominators in \(a\), a linear relation over \(\mathbf M\) in such a
family. Letting the monomials and \(A_0\) vary proves (1).

(2) Let \(d_0\) be transcendental. Then \(\Delta(d_0)\ne0\), so the
family evaluated at \(d=d_0\) is linearly independent over
\(\mathbb C\). A polynomial relation over \(\mathbb C(a)\) among the
functions \(\partial_a^i\partial_d^jE(d_0,a)\) is such a linear relation
for suitable monomials and \(A_0\). This proves (2).

(3) By induction on \(j\),
\[
 V^jE=P^j\,\partial_a^jE+\sum c_{j,il}\,\partial_a^i\partial_d^lE,
 \qquad c_{j,il}\in\mathbb C(a,d),
\]
where the sum runs over \(i+l\le j\) with \(i<j\). Indeed \(V\) maps
\(c\,\partial_a^i\partial_d^lE\) to
\(V(c)\,\partial_a^i\partial_d^lE+cP\,\partial_a^{i+1}\partial_d^lE+
cR\,\partial_a^i\partial_d^{l+1}E\), and the order in \(a\) rises to
\(j+1\) only in the term coming from \(P^j\partial_a^jE\). Replace each
\(\partial_a^i\partial_d^lE\) by an indeterminate \(Z_{il}\). The linear
forms obtained from \(V^0E,\ldots,V^JE\) are linearly independent over
\(\mathbb C(a,d)\), because the form from \(V^jE\) contains \(Z_{j0}\)
with coefficient \(P^j\ne0\) and the earlier forms do not contain
\(Z_{j0}\). Linearly independent linear forms are algebraically
independent. By Theorem~\ref{th:mixed} the substitution
\(Z_{il}\mapsto\partial_a^i\partial_d^lE\) is injective on polynomials
over \(\mathbb C(a,d)\). Hence the \(V^jE\) are algebraically
independent.
\end{proof}
\section{Relative independence of the profile}\label{fs:relative}

In this section we prove Theorem~\ref{th:relative}. Fix a rational
number \(d\ge2\) and write \(d=m/n\) in lowest terms. The method is
different from those of Sections~\ref{fs:local} and \ref{fs:moving}.
After a change of variables that depends on a root of \(a\), the
substitution \(t\mapsto f(xt)^d\) reduces to an explicit map of one
variable. A relation among the parameter jets of the profile then forces
a relation among its spatial jets, and the spatial jets satisfy a
semi-invariance under this map. For \(d=2\) the reduced map is the
polynomial \((-z/2+z^2/16)^2\), and its B\"ottcher coordinate is
hypertranscendental by the theorem of Becker and Bergweiler
\cite{BeckerBergweiler}. For \(d>2\) the reduced map is a monomial, and
the first correction to it has a simple pole that no semi-invariant can
absorb.

\subsection{Fields and the substitution}\label{fs:relfields}

Let \(\varpi\) be a formal variable with \(\varpi^{m-n}=a\), and put
\(z=\varpi^mt\). Let \(\mathbf K_t\) be the field of fractions of
\(\mathbb C[t][[\varpi]]\) and \(\mathbf K_z\subset\mathbf K_t\) that of
\(\mathbb C[z][[\varpi]]\). The inclusion is injective, since distinct
monomials \(z^j\varpi^k=t^j\varpi^{k+mj}\) stay distinct. The field
\(\mathbb C((a))(t)\) lies in \(\mathbf K_z\), because \(t=z/\varpi^m\).
By Proposition~\ref{fs:germ} the profile \(f=f(t;d,a)\) and all its
derivatives in \(a\) lie in \(\mathbb C[t][[a]]\subset\mathbb C[t][[\varpi]]\).
So Theorem~\ref{th:relative} is a statement about elements of
\(\mathbf K_t\).

On \(\mathbf K_t\) we use the commuting derivations \(X=\partial_a\) at
fixed \(t\) and \(\theta=t\partial_t\). In terms of \(z\) we have
\(\theta=z\partial_z\) and
\[
 X=\frac{\varpi^{1-m+n}}{m-n}\Bigl(\partial_\varpi+\frac m\varpi\,
 z\partial_z\Bigr),
\]
where \(\partial_\varpi\) is taken at fixed \(z\). Hence both
derivations preserve \(\mathbf K_z\). We embed \(\mathbf K_z\) in the
field \(\mathbb C(z)((\varpi))\) of Laurent series in \(\varpi\) over
\(\mathbb C(z)\). For a nonzero element \(\phi\) we write
\(\operatorname{ord}\phi\) for its order in \(\varpi\) and
\(\operatorname{lc}\phi\in\mathbb C(z)\) for its leading coefficient.

Write \(f=\sum_kf_kt^k\) with \(f_k\in\mathbb C[[a]]\).

\begin{lemma}\label{fs:relcoef}
For \(k\ge1\) the coefficient \(f_k\) has order at least \(k-1\) in
\(a\). Moreover \(f_1=-1+O(a)\) and \(f_2=(d-1)a/(2d)+O(a^2)\). If
\(d=2\), then \(f_k\) has order at least \(k+\lceil k/2\rceil-2\).
\end{lemma}

\begin{proof}
The first assertion restates the degree bound of
Proposition~\ref{fs:germ}, and \(f_1=-1+O(a)\) holds because
\(f=1-t\) at \(a=0\). In the functional equation
\(-af(t)=\sum_jf_jf(xt)^{dj}\) the coefficient of \(t^2\) in
\(f(xt)^{dj}\) is \(dj\,f_2x^2+\binom{dj}2f_1^2x^2\). Since
\(x=a/d+O(a^2)\) and \(f_j=O(a)\) for \(j\ge2\), only \(j=1\)
contributes to the coefficient of \(a^2\), and it contributes
\(-\binom d2/d^2=-(d-1)/(2d)\). This gives \(f_2\).

Let \(d=2\). A product of \(2j\) factors \(f_lx^lt^l\) with total degree
\(i\) in \(t\) has order at least \(\sum(2l-1)\) over its factors with
\(l\ge1\), hence at least \(2i-\min(2j,i)\). Together with the order
\(j-1\) of \(f_j\) this gives order at least \(i+\lceil i/2\rceil-1\)
for every \(j\ge1\), as one checks separately for \(2j\ge i\) and
\(2j<i\). Dividing by \(a\) gives the bound for \(f_i\).
\end{proof}

Let \(g=f(xt)^d\in\mathbb C[t][[\varpi]]\). Then
\(g=1-at+O(a^2)\), and for \(\phi\in\mathbb C[t][[\varpi]]\) we define
\(\sigma\phi=\phi(g)\). The series converges, since \(g-1\) is
divisible by \(\varpi\).

\begin{lemma}\label{fs:relsigma}
\begin{enumerate}
\item The map \(\sigma\) is an injective endomorphism of
\(\mathbb C[t][[\varpi]]\). It extends to \(\mathbf K_t\), and
\(\sigma f=-af\).
\item Put \(\Delta=\theta g/g\) and \(Y=X-c\,\theta\) with
\(c=Xg/\theta g\). Then \(c\ne0\), \(\sigma X=Y\sigma\) and
\(\sigma\theta=\Delta^{-1}\theta\sigma\).
\item Put \(G=\varpi^mg\). If \(n=1\), then \(G\in\mathbb C[z][[\varpi]]\)
and \(\sigma\) maps \(\mathbf K_z\) into itself, by
\(\phi(z)\mapsto\phi(G)\). In general \(G^n\in\mathbb C[z][[\varpi]]\)
and \(\sigma\mathbf K_z\subset\mathbf K_z(G)\). To see the inclusion,
group the powers of \(G\) in each substituted series modulo \(n\). Each
of the \(n\) coefficient series is in \(\mathbb C[z][[\varpi]]\),
because \(G^n\) belongs to that ring and the sum converges
\(\varpi\)-adically.
\item If \(d=2\), then \(G\equiv P(z)\) modulo \(\varpi\), where
\(P(z)=(-z/2+z^2/16)^2\). Thus \(\operatorname{ord}\sigma\phi=
\operatorname{ord}\phi\) and \(\operatorname{lc}\sigma\phi=
(\operatorname{lc}\phi)\circ P\) for \(\phi\in\mathbf K_z^\times\), and
\(\Delta\in\mathbf K_z\) has order zero and leading coefficient
\(\Delta_0=zP'/P=4(z-4)/(z-8)\).
\item If \(d>2\), put \(e=\min(n,m-2n)\). Then
\(\varpi^nf(Ez/\varpi^n)=-(z/d)(1+\varepsilon)\), where \(\varepsilon\)
is a series in \(\varpi\) with coefficients in \(z^{-1}\mathbb C[z]\),
divisible by \(\varpi^e\). Moreover \(\Delta\in\mathbf K_z\) and
\(\Delta=d+\varpi^e\delta+O(\varpi^{e+1})\), where \(\delta\) has a
simple pole at \(q=0\), in the variable \(q=z\) if \(d\ge3\) and
\(q=1/z\) if \(2<d<3\). Explicitly, \(\delta=d^2/z\) if \(d>3\),
\(\delta=9/z-z/3\) if \(d=3\), and \(\delta=-(d-1)z/(2d)\) if \(2<d<3\).
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Expand \(\phi\in\mathbb C[t][[\varpi]]\) in powers of \(\varpi\) and
\(t-1\), and give \(\varpi^k(t-1)^l\) the weight \(k+(m-n)l\). Each
weight occurs for finitely many pairs \((k,l)\). Since
\(g-1=\varpi^{m-n}(-t+O(\varpi))\), the image of a term of weight \(W\)
is \(\varpi^W((-t)^l+O(\varpi))\). The terms of least weight in a
nonzero \(\phi\) have distinct \(l\), so the coefficient of the least
power of \(\varpi\) in \(\sigma\phi\) is a nonzero polynomial in \(t\).
Hence \(\sigma\) is injective and extends to the field of fractions. The
identity \(\sigma f=f(f(xt)^d)=-af\) is the functional equation, read as
an identity of power series in \(a\).

(2) By the chain rule,
\(X(\phi(g))=(X\phi)(g)+\phi'(g)Xg\) and
\(\theta(\phi(g))=\phi'(g)\theta g\). Eliminating \(\phi'(g)\) gives
\(\sigma X\phi=Y\sigma\phi\), and \(\sigma\theta\phi=g\phi'(g)=
\Delta^{-1}\theta\sigma\phi\). Since \(Xg=-t+O(a)\) and
\(\theta g=-at+O(a^2)\), we have \(c=a^{-1}(1+O(a))\ne0\).

(3) We have \(xt=aEz/\varpi^m=Ez/\varpi^n\), so
\(G^n=\varpi^{mn}f(xt)^m=(\varpi^nf(Ez/\varpi^n))^m\), and
\[
 \varpi^nf(Ez/\varpi^n)=\sum_kf_kE^kz^k\varpi^{n(1-k)} .
\]
By Lemma~\ref{fs:relcoef} the term with index \(k\ge2\) has order at
least \((m-n)(k-1)-n(k-1)=(m-2n)(k-1)\ge0\) in \(\varpi\). So the sum is
a series in \(\varpi\) with polynomial coefficients in \(z\). For
\(n=1\) we get \(G=(\varpi f(Ez/\varpi))^d\in\mathbb C[z][[\varpi]]\).
The two expansions of \(\sigma\phi\), in \(t\) and in \(z\), agree for
polynomials and hence for all \(\phi\in\mathbb C[z][[\varpi]]\) by
\(\varpi\)-adic continuity.

(4) Let \(d=2\), so \(\varpi=a\) and \(m=2\). By
Lemma~\ref{fs:relcoef}, modulo \(a\) only \(k=1\) and \(k=2\) survive
in the sum of (3), and they give \(-z/2\) and \(z^2/16\), since
\(E=1/2+O(a)\). The statements about \(\operatorname{ord}\) and
\(\operatorname{lc}\) follow because \(P\) is not constant, and
\(\Delta=\theta G/G\equiv\theta P/P\).

(5) Let \(d>2\), so \(m>2n\). In the sum of (3) the constant term in
\(\varpi\) is \(-z/d\). The term \(k=0\) is \(\varpi^n\). The term
\(k=1\) differs from \(-z/d\) by \(O(\varpi^{m-n})\). The term \(k=2\)
equals \(\frac{d-1}{2d^3}z^2\varpi^{m-2n}+O(\varpi^{m-2n+1})\) by
Lemma~\ref{fs:relcoef}, and the terms \(k\ge3\) have order at least
\(2(m-2n)>e\). Since \(m-n>e\), dividing by \(-z/d\) gives
\(\varepsilon\equiv\varpi^e\rho\) modulo \(\varpi^{e+1}\), where
\(\rho=-d/z\) if \(e=n<m-2n\), \(\rho=-(d-1)z/(2d^2)\) if
\(e=m-2n<n\), and \(\rho=-3/z-z/9\) if \(n=m-2n\), that is \(d=3\).
Then \(\Delta=\theta G^n/(nG^n)=d\bigl(1+\theta\varepsilon/(1+\varepsilon)
\bigr)\in\mathbf K_z\), and \(\delta=d\,\theta\rho\). The case \(e=n\)
is \(d\ge3\).
\end{proof}

Write \(J_j=\theta^jf\) for the Euler jets of \(f\). By
Lemma~\ref{fs:relsigma}(2),
\(\sigma J_j=(\Delta^{-1}\theta)^j\sigma f=-a(\Delta^{-1}\theta)^jf\),
since \(\theta a=0\). Expanding,
\begin{equation}\label{fs:jetmap}
 \sigma J_j=-a\,\mathcal C(J)_j,\qquad
 \mathcal C(J)_j=\Delta^{-j}J_j+\sum_{1\le i<j}\gamma_{ji}J_i
 \quad(j\ge1),\qquad \mathcal C(J)_0=J_0,
\end{equation}
where the \(\gamma_{ji}\) are polynomials in \(\Delta^{-1}\) and the
\(\theta\)-derivatives of \(\Delta\). No \(J_0\) occurs for \(j\ge1\),
because \(\theta\) is applied to \(f\) at least once. In particular
\(\mathcal C(J)_1=\Delta^{-1}J_1\). We regard \(\mathcal C\) as a
linear substitution in indeterminates \(J_0,J_1,\ldots\). The weight of
a monomial \(J^e=\prod J_j^{e_j}\) is \(\sum je_j\). The substitution
sends \(J^e\) to \(\Delta^{-\mathrm{wt}(e)}J^e\) plus monomials of
smaller weight, and it sends \(J_0^\alpha J_1^\beta\) exactly to
\(\Delta^{-\beta}J_0^\alpha J_1^\beta\).

\subsection{Two directions}

The first step converts a relation among parameter jets into a relation
among spatial jets. It uses only that \(\sigma\) maps the derivation
\(X\) to a second, independent derivation.

\begin{lemma}\label{fs:twodir}
Let \(\Omega\) be a field containing \(\mathbf K_t\), with commuting
derivations extending \(X\) and \(\theta\) and an embedding extending
\(\sigma\) for which the identities of Lemma~\ref{fs:relsigma}(2) hold.
Let \(F\subset\Omega\) be a subfield that contains \(\mathbf K_z\) and
\(g\), is stable under \(X\) and \(\theta\), and satisfies
\(\sigma F\subset F\). If the functions \(X^if\), \(i\ge0\), are
algebraically dependent over \(F\), then so are the \(J_j\),
\(j\ge0\).
\end{lemma}

\begin{proof}
Let \(N\) be the least integer such that \(f,Xf,\ldots,X^Nf\) are
algebraically dependent over \(F\). If \(N=0\), then \(f\) is algebraic
over \(F\) and there is nothing to prove. Let \(N\ge1\), and let
\(\Phi\) be an irreducible polynomial over \(F\) with
\(\Phi(f,\ldots,X^Nf)=0\) and minimal degree in the last variable. Its
derivative \(S\) in the last variable does not vanish at the jets.
Apply \(\sigma\). Since \(Ya=1\) and \(Y^2a=0\), we have
\(\sigma X^kf=Y^k(-af)=-aY^kf-kY^{k-1}f\). This gives a polynomial
\(\Psi\) over \(F\) with \(\Psi(f,Yf,\ldots,Y^Nf)=0\), whose derivative
in the last variable equals \(-a\,\sigma(S)\ne0\) at the jets. Here we
use \(c\in F\), which holds since \(g\in F\).

For \(k\ge0\) let \(F_k\) be the field generated over \(F\) by all
\(X^i\theta^jf\) with \(i+j\le k\). If \(N=1\), then \(Xf\) and \(Yf\)
are algebraic over \(F(f)\), and so is \(\theta f=(Xf-Yf)/c\). Thus
\(f\) and \(\theta f\) are dependent over \(F\). Let \(N\ge2\). Apply to
\(\Phi=0\) and to \(\Psi=0\) every monomial \(X^\alpha\theta^\beta\) with
\(\alpha+\beta=N-1\). The results are linear in the jets of order
\(2N-1\), modulo \(F_{2N-2}\). Writing a jet \(X^i\theta^jf\) as the
monomial \(\xi^i\tau^j\) in two symbols, the equations from \(\Phi\)
have the symbols \(S\,\xi^N\xi^\alpha\tau^\beta\), and those from
\(\Psi\) have the symbols \(-a\sigma(S)(\xi-c\tau)^N\xi^\alpha\tau^\beta\).
Since \(c\ne0\), we may use \(\xi\) and \(\xi-c\tau\) as coordinates.
Every monomial of degree \(2N-1\) in them is divisible by the \(N\)-th
power of one of them. So the symbols span all forms of degree \(2N-1\),
and every jet of order \(2N-1\) lies in \(F_{2N-2}\). The field
\(F_{2N-2}\) is then stable under \(X\) and \(\theta\), since these
derivations raise the order by one. It is finitely generated over \(F\)
and contains all \(J_j\). Hence the \(J_j\) are dependent over \(F\).
\end{proof}

We shall show that the \(J_j\) are algebraically independent over a
suitable field \(F\). Suppose they are not. Let \(s\) be the least index
such that \(J_0,\ldots,J_s\) are dependent over \(F\). The polynomials
over \(F\) that vanish at \(J_0,\ldots,J_s\) form a principal ideal. It
is generated by an irreducible polynomial \(Q\), obtained from the
minimal polynomial of \(J_s\) over \(F(J_0,\ldots,J_{s-1})\) by clearing
denominators and Gauss's lemma. Apply \(\sigma\) to \(Q(J)=0\), using
\eqref{fs:jetmap}. Since \(\mathcal C\) is an invertible linear
substitution, \(Q^\sigma(-a\,\mathcal C(J))\) has the same total degree
as \(Q\), and it vanishes at the jets. Here \(Q^\sigma\) denotes \(Q\)
with \(\sigma\) applied to its coefficients. Hence
\begin{equation}\label{fs:semiinv}
 Q^\sigma(-a\,\mathcal C(J))=\lambda\,Q(J),\qquad\lambda\in F^\times,
\end{equation}
as polynomials in indeterminates \(J_0,\ldots,J_s\).

\subsection{The quadratic case}

Let \(d=2\), so \(\varpi=a\), and take \(F=\mathbf K_z\). By
Lemma~\ref{fs:relsigma}(3) the hypotheses of Lemma~\ref{fs:twodir} hold
with \(\Omega=\mathbf K_t\), since \(g=G/a^2\in\mathbf K_z\). The
coefficients \(\gamma_{ji}\) in \eqref{fs:jetmap} have order at least
zero. Their reductions modulo \(\varpi\) define the substitution \(\mathcal C_0\) built
in the same way from \(\Delta_0=zP'/P\). Equivalently, for every
function \(y\) we have \((\theta^jy)\circ P=\mathcal C_0(\theta^\bullet
(y\circ P))_j\), where \(\theta^\bullet u\) denotes the sequence of
Euler jets of \(u\).

\begin{lemma}\label{fs:bottcher}
Let \(\bar Q\in\mathbb C(z)[J_0,\ldots,J_s]\) be nonzero and
homogeneous of degree \(h\), and let \(\mu\in\mathbb C(z)^\times\). If
\(\bar Q^P(\mathcal C_0(J))=\mu\bar Q(J)\), where \(\bar Q^P\) has its
coefficients composed with \(P\), then
\(\bar Q=\kappa J_0^{h-j}J_1^j\) for some \(\kappa\in\mathbb C(z)^\times\)
and some \(j\).
\end{lemma}

\begin{proof}
The polynomial \(P\) has a superattracting fixed point at \(0\) of local
degree two, since \(P(z)=z^2/4+O(z^3)\). Let \(\psi\) be its
B\"ottcher coordinate, the power series with
\(\psi(P(z))=\psi(z)^2\) and \(\psi(z)=z/4+O(z^2)\). Its inverse
\(\phi\) satisfies \(\phi(z^2)=P(\phi(z))\) and is a B\"ottcher function
of \(P\) at \(0\) in the sense of \cite[Section~1]{BeckerBergweiler}.
By \cite[p.~466, Theorem~(ii)]{BeckerBergweiler}, if \(\phi\) were
differentially algebraic, then \(P\) would be conjugate by a M\"obius
transformation to \(z^4\) or to \(\pm T_4\), where \(T_4\) is the
Chebyshev polynomial. These maps have finite forward orbits of all
critical points. The critical point \(4\) of \(P\) maps to \(1\), and
\(0<P(z)\le z^2/4<z\) for \(0<z\le1\). So its orbit is infinite, and
\(\phi\) is hypertranscendental. The derivatives of an inverse function
are rational in those of the function, so \(\psi\) is
hypertranscendental. Put \(\eta=\psi/(z\psi')\in\mathbb C[[z]]\), so
\(\eta(0)=1\). If the derivatives of \(\eta\) were dependent over
\(\mathbb C(z)\), those of \(\psi'/\psi=1/(z\eta)\) would be, and then
those of \(\psi\), since \(\psi'=\psi\cdot(\psi'/\psi)\). So the
functions \(\eta_k=\theta^k\eta\), \(k\ge0\), are algebraically
independent over \(\mathbb C(z)\).

Put \(\vartheta=\eta\theta\). Differentiating \(\psi(P)=\psi^2\) gives
\(\eta\,\Delta_0=2\,\eta\circ P\). Hence
\(\vartheta(y\circ P)=\eta\Delta_0\,(\theta y)\circ P=
2(\vartheta y)\circ P\) for every \(y\). Let \(\mathbf B\) be the lower
triangular matrix with \(\vartheta^jy=\sum_i\mathbf B_{ji}\theta^iy\).
Then \(\mathbf B_{jj}=\eta^j\), \(\mathbf B_{j0}=0\) for \(j\ge1\), and
\(\mathbf B_{ji}=\eta\,\theta\mathbf B_{j-1,i}+\eta\mathbf B_{j-1,i-1}\).
By induction the entries of row \(j\) are polynomials in
\(\eta_0,\ldots,\eta_{j-1}\), and \(\eta_{j-1}\) occurs only in
\(\mathbf B_{j1}\), linearly with coefficient \(\eta^{j-1}\). The
identity \((\vartheta^jy)\circ P=2^{-j}\vartheta^j(y\circ P)\) gives
\(\mathbf B^P\mathcal C_0=D_2\mathbf B\) with
\(D_2=\operatorname{diag}(2^{-j})\). Indeed the difference of the two
sides defines linear differential operators of bounded order that
annihilate the linearly independent functions \(P^k\), \(k\ge0\).

Put \(U=\mathbf BJ\) and \(S(U)=\bar Q(\mathbf B^{-1}U)\), a polynomial
with coefficients in \(\mathbb C((z))\). The hypothesis becomes
\(S^P(D_2U)=\mu S(U)\). For two monomials of \(S\) with coefficients
\(s_1,s_2\) and weights \(w_1,w_2\) we get
\(s_i\circ P=2^{w_i}\mu s_i\). The quotient \(\varrho=s_1/s_2\) satisfies
\(\varrho\circ P=2^{w_1-w_2}\varrho\). Comparing orders at \(0\) gives
\(\operatorname{ord}_0\varrho=2\operatorname{ord}_0\varrho\), so the
order is zero. Comparing constant terms gives \(w_1=w_2\), and then
\(\varrho-\varrho(0)\) satisfies the same equation and has positive
order, so it vanishes. Hence \(S=s\,S_0(U)\) with \(s\in\mathbb C((z))\)
and \(S_0\in\mathbb C[U]\) of a single weight.

Suppose \(S_0\) involves \(U_r\) for some \(r\ge2\), and let \(r\) be
the largest such index. Replace each \(\eta_k\) in \(\mathbf B\) by an
indeterminate \(\Theta_k\), obtaining \(\tilde{\mathbf B}\). Evaluation
\(\Theta_k\mapsto\eta_k\) is injective on \(\mathbb C(z)(\Theta_0,\Theta_1,
\ldots)\) by the independence just proved. Write
\(S_0=\sum_{l\le\nu}A_lU_r^l\) with \(A_\nu\ne0\), where the \(A_l\)
involve \(U_0,\ldots,U_{r-1}\) only. In \(S_0(\tilde{\mathbf B}J)\) the
terms of degree \(\nu\) in \(J_r\) are
\(A_\nu(\tilde{\mathbf B}J)\,\Theta_0^{r\nu}J_r^\nu\). Their coefficients
lie in \(\mathbb C[\Theta_0,\ldots,\Theta_{r-2}]\), and one of them,
\(\beta\), is nonzero. The corresponding coefficient of
\(\bar Q=s\,S_0(\mathbf BJ)\) lies in \(\mathbb C(z)\). Hence
\(s\in\mathbb C(z)(\eta_0,\ldots,\eta_{r-2})\), and all coefficients of
\(S_0(\mathbf BJ)=\bar Q/s\) lie in this field. By injectivity of the
evaluation, \(S_0(\tilde{\mathbf B}J)\) has coefficients in
\(\mathbb C(z)(\Theta_0,\ldots,\Theta_{r-2})\). But its derivative with
respect to \(\Theta_{r-1}\) is
\((\partial S_0/\partial U_r)(\tilde{\mathbf B}J)\,\Theta_0^{r-1}J_1\ne0\),
because \(\Theta_{r-1}\) occurs only in \(\tilde{\mathbf B}_{r1}\) and
\(\tilde{\mathbf B}\) is invertible. This contradiction shows that
\(S_0\) involves only \(U_0=J_0\) and \(U_1=\eta J_1\). Being
homogeneous of degree \(h\) and of a single weight \(j\), it is a
multiple of \(U_0^{h-j}U_1^j\). Hence
\(\bar Q=\kappa J_0^{h-j}J_1^j\), and \(\kappa\in\mathbb C(z)\) because
\(\bar Q\) has rational coefficients.
\end{proof}

\begin{proposition}\label{fs:reltwo}
For \(d=2\) the Euler jets \(J_j\), \(j\ge0\), are algebraically
independent over \(\mathbf K_z\).
\end{proposition}

\begin{proof}
Suppose not, and let \(Q\) and \(\lambda\) be as in \eqref{fs:semiinv}.
For each homogeneous part \(Q_h\) of \(Q\), of degree \(h\), the
identity \eqref{fs:semiinv} holds separately. Write
\(Q_h=a^v(\bar Q_h+O(a))\) with \(v\) the least order of its
coefficients and \(\bar Q_h\ne0\). By Lemma~\ref{fs:relsigma}(4) the
left side of \eqref{fs:semiinv} for \(Q_h\) equals
\((-a)^ha^v(\bar Q_h^P(\mathcal C_0(J))+O(a))\), and
\(\bar Q_h^P(\mathcal C_0(J))\ne0\). So
\(\operatorname{ord}\lambda=h\). Thus \(Q\) is homogeneous, of degree
\(h\). Put \(\mu=\lambda/(-a)^h\), so that
\(Q^\sigma(\mathcal C(J))=\mu Q(J)\) and \(\operatorname{ord}\mu=0\).

Reduce at the least order of the coefficients of \(Q\). The reduction
\(\bar Q\) satisfies \(\bar Q^P(\mathcal C_0(J))=\mu_0\bar Q(J)\) with
\(\mu_0=\operatorname{lc}\mu\). By Lemma~\ref{fs:bottcher},
\(\bar Q=\kappa J_0^{h-j}J_1^j\), and then
\(\mu_0=(\kappa\circ P)\Delta_0^{-j}/\kappa\).

Let \(w\) be the largest weight of a monomial of \(Q\). Since
\(\mathcal C\) lowers weights apart from its diagonal part, every
coefficient \(q\) of a monomial of weight \(w\) satisfies
\(\sigma(q)\Delta^{-w}=\mu q\). With \(\gamma=\operatorname{lc}q\) and
\(R=\gamma/\kappa\) this gives \(R\circ P=\Delta_0^{w-j}R\). Here
\(\Delta_0(0)=2\). Comparing orders at \(z=0\) gives
\(\operatorname{ord}_0R=0\), and comparing constant terms gives
\(w=j\). So the coefficient \(q_*\) of \(J_0^{h-w}J_1^w\) in \(Q\) has
top weight. Since \(\mathcal C\) maps \(J_0^{h-w}J_1^w\) exactly to
\(\Delta^{-w}J_0^{h-w}J_1^w\), the polynomial
\(Q'=Q-q_*J_0^{h-w}J_1^w\) satisfies
\(Q'^\sigma(\mathcal C(J))=\mu Q'(J)\). If \(Q'\ne0\), the same
argument shows that its reduction is
\(\kappa'J_0^{h-j'}J_1^{j'}\), with
\(\mu_0=(\kappa'\circ P)\Delta_0^{-j'}/\kappa'\). Comparing the two
expressions for \(\mu_0\) as before gives \(j'=w\). But \(Q'\) has no
monomial \(J_0^{h-w}J_1^w\). Hence \(Q'=0\) and
\(Q=q_*J_0^{h-w}J_1^w\). This is impossible, since
\(f^{h-w}(\theta f)^w\ne0\).
\end{proof}

\subsection{Orders above two}

Let \(d>2\). Now \(\sigma\) need not map \(\mathbf K_z\) into itself,
because only \(G^n\) lies in \(\mathbf K_z\). Let \(\Omega\) be an
algebraic closure of \(\mathbf K_t\). The derivations \(X\) and
\(\theta\) extend uniquely to \(\Omega\) and still commute, and
\(\sigma\) extends to an embedding of \(\Omega\) into itself. The
identities of Lemma~\ref{fs:relsigma}(2) persist. Indeed both sides of
each identity are additive maps \(D\) with
\(D(\alpha\beta)=D(\alpha)\sigma(\beta)+\sigma(\alpha)D(\beta)\) that
agree on \(\mathbf K_t\). For \(\alpha\) algebraic over \(\mathbf K_t\)
with minimal polynomial \(p\), applying \(D\) to \(p(\alpha)=0\)
determines \(D(\alpha)\), since \(p^\sigma{}'(\sigma\alpha)\ne0\). Let
\(F\) be the algebraic closure of \(\mathbf K_z\) in \(\Omega\). It is
stable under \(X\) and \(\theta\). It contains \(g\), since
\(g^n=G^n/\varpi^{mn}\in\mathbf K_z\). It satisfies \(\sigma F\subset F\),
because \(\sigma\mathbf K_z\subset\mathbf K_z(G)\subset F\) by
Lemma~\ref{fs:relsigma}(3), and \(F\) is algebraically closed in
\(\Omega\). So Lemma~\ref{fs:twodir} applies.

To compare leading terms we use Puiseux series. Let \(\mathbf k\) be
the field of Puiseux series \(\bigcup_N\mathbb C((q^{1/N}))\) in the
variable \(q\) of Lemma~\ref{fs:relsigma}(5). It is algebraically closed
and contains \(\mathbb C(z)\). Let \(\mathbf P=\bigcup_N\mathbf k((
\varpi^{1/N}))\), an algebraically closed field that contains
\(\mathbb C(z)((\varpi))\supset\mathbf K_z\). On \(\mathbf P\) we use the
order \(\operatorname{ord}\) in \(\varpi\), now with rational values, and
the leading coefficient \(\operatorname{lc}\in\mathbf k\). On
\(\mathbf k\) we use the order \(\operatorname{ord}_q\).

Let \(u\in\mathbb C^\times\) and choose a compatible system of roots
\(u^{1/N}\). The substitution \(z\mapsto uz^d\) becomes
\(q\mapsto u^{\pm1}q^d\), and it defines an injective endomorphism
\(\pi_u\) of \(\mathbf k\) by \(q^r\mapsto u^{\pm r}q^{dr}\). It fixes
\(\mathbb C\), multiplies \(\operatorname{ord}_q\) by \(d\), and maps a
term \(c\,q^r\) to a term of order \(dr\). The roots of \(Y^n=G^n\) in
\(\mathbf P\) are \(G_u=uz^d(1+\varepsilon)^d\), where \(u\) runs over
the \(n\)-th roots of \((-1/d)^m\) and \(z^d\) is read in \(\mathbf k\).
For such a root define \(S_u:\mathbf P\to\mathbf P\) by
\[
 S_u(c)=\sum_{k\ge0}\frac{\pi_u(\partial_z^kc)}{k!}(G_u-uz^d)^k
 \quad(c\in\mathbf k),\qquad
 S_u\Bigl(\sum_rc_r\varpi^r\Bigr)=\sum_rS_u(c_r)\varpi^r .
\]
Since \(G_u-uz^d\) is divisible by \(\varpi^e\), the series converge.
The Taylor map \(c\mapsto\sum_k\partial_z^kc\,T^k/k!\) is a ring
homomorphism, so \(S_u\) is an injective field endomorphism of
\(\mathbf P\). It preserves \(\operatorname{ord}\), satisfies
\(\operatorname{lc}S_u\phi=\pi_u(\operatorname{lc}\phi)\), fixes
\(\bigcup_N\mathbb C((\varpi^{1/N}))\), and \(S_u(c)-\pi_u(c)\) has order
at least \(e\) for \(c\in\mathbf k\). On \(\mathbf K_z\) it is the
substitution \(z\mapsto G_u\).

\begin{proposition}\label{fs:relbig}
For rational \(d>2\) the Euler jets \(J_j\), \(j\ge0\), are
algebraically independent over \(F\).
\end{proposition}

\begin{proof}
Suppose not, and let \(Q\) be as in \eqref{fs:semiinv}. Let \(w\) be
the largest weight of its monomials and fix one monomial of weight
\(w\). Normalize \(Q\) so that this monomial has coefficient \(1\). Let
\(F_0\subset F\) be a finite extension of \(\mathbf K_z\) that contains
the coefficients of \(Q\) and \(\lambda\).

\emph{Step 1: a cycle of embeddings.} Let \(\iota\) be an embedding of
\(F_0\) into \(\mathbf P\) over \(\mathbf K_z\). There are finitely many
such embeddings, and at least one. Extend \(\iota\) to an embedding
\(\tilde\iota\) of \(F_1=F_0(\sigma F_0,g)\), which is finite over
\(\mathbf K_z\). Then \(\tilde\iota(G)\) is a root \(G_u\) of
\(Y^n=G^n\). Grouping the powers of \(G\) modulo \(n\) shows that
\(\sigma\phi\in\mathbf K_z[G]\) for \(\phi\in\mathbb C[z][[\varpi]]\),
with coefficients that are series in \(G^n\). Hence
\(\tilde\iota\circ\sigma=S_u\) on \(\mathbf K_z\). The field
\(S_u(\mathbf P)\) is algebraically closed and contains
\(\tilde\iota\sigma(\mathbf K_z)\), so it contains
\(\tilde\iota\sigma(F_0)\). Thus \(\iota'=S_u^{-1}\circ\tilde\iota\circ
\sigma\) is again an embedding of \(F_0\) over \(\mathbf K_z\). Iterating
\(\iota\mapsto\iota'\) we reach a cycle
\(\iota_1,\ldots,\iota_c\), with indices modulo \(c\), with
substitutions \(S_i\) and maps \(\pi_i\). Put \(Q_i=\iota_i(Q)\) and
\(\lambda_i=\iota_i(\lambda)\), applied to coefficients. Applying
\(\tilde\iota_i\) to \eqref{fs:semiinv}, and using
\(\tilde\iota_i\circ\sigma=S_i\circ\iota_{i+1}\) on \(F_0\) and
\(\Delta\in\mathbf K_z\), we obtain
\begin{equation}\label{fs:cycle}
 (S_iQ_{i+1})(-a\,\mathcal C(J))=\lambda_iQ_i(J),\qquad
 i\in\mathbb Z/c .
\end{equation}
By Lemma~\ref{fs:relsigma}(5) the coefficients of \(\mathcal C\) have
nonnegative order, and \(\mathcal C\equiv\mathcal C_d\) modulo terms of
order at least \(e\), where \(\mathcal C_d(J)_j=d^{-j}J_j\). The
coefficient of \(J_1\) in \(\mathcal C(J)_r\), for \(r\ge2\), is
\((\Delta^{-1}\theta)^{r-1}\Delta^{-1}\), which equals
\(-d^{-r-1}\varpi^e\theta^{r-1}\delta\) modulo terms of order above
\(e\). By Lemma~\ref{fs:relsigma}(5),
\(\theta^{r-1}\delta=c_r/q+O(q)\) with \(c_r\ne0\), where \(O(q)\)
denotes terms of positive order in \(q\).

\emph{Step 2: homogeneity and normalization.} Each homogeneous part of
\(Q\) satisfies \eqref{fs:cycle} separately. Let \(v_i\) be the least
order of the coefficients of the part of degree \(h\) in \(Q_i\). Since
\(S_i\) preserves orders and \(\mathcal C_d\) is invertible, comparing
orders in \eqref{fs:cycle} gives
\(v_{i+1}+h(m-n)=\operatorname{ord}\lambda_i+v_i\). Summing over the
cycle gives \(\sum_i\operatorname{ord}\lambda_i=ch(m-n)\). Hence only one
degree \(h\) occurs. Dividing by \((-a)^h\) and comparing the
coefficients of the normalized monomial gives
\((S_iQ_{i+1})(\mathcal C(J))=\Delta^{-w}Q_i(J)\). For every monomial
of weight \(w\) the coefficients \(\kappa_i\) in \(Q_i\) therefore
satisfy \(S_i(\kappa_{i+1})=\kappa_i\).

\emph{Step 3: the coefficients of top weight are constants.} Let
\(\kappa_i\) be as at the end of Step 2, not all zero. Then all are
nonzero, and \(\operatorname{ord}\kappa_i\) is independent of \(i\).
Their leading coefficients \(r_i\in\mathbf k\) satisfy
\(\pi_i(r_{i+1})=r_i\). So \(\operatorname{ord}_qr_i=
d\operatorname{ord}_qr_{i+1}\), and going around the cycle shows that
these orders vanish. The constant terms of all \(r_i\) agree, since
\(\pi_i\) fixes constants. Subtracting this constant leaves elements
satisfying the same relations, with positive \(q\)-order or zero. So
they vanish, and \(r_i\) is a common constant. Subtracting the common
leading term from all \(\kappa_i\) and repeating, we find that the
\(\kappa_i\) are equal and lie in \(\bigcup_N\mathbb C((\varpi^{1/N}))\).
Dividing all \(Q_i\) by such a common constant series preserves
\eqref{fs:cycle}, because \(S_i\) fixes it. We divide by one of least
order. Then the coefficients of top weight have order at least zero,
and one of them is \(1\).

\emph{Step 4: the terms of order below \(e\).} Let \(v\) be the least
order of all coefficients of all \(Q_i\). Comparing orders in
\eqref{fs:cycle}, the least orders agree for all \(i\). At order \(v\)
the coefficients \(r_i\in\mathbf k\) of a monomial of weight \(u\)
satisfy \(d^{-u}\pi_i(r_{i+1})=d^{-w}r_i\). As in Step 3 their
\(q\)-orders vanish, and comparing constant terms around the cycle gives
\(d^{c(w-u)}=1\), so \(u=w\). Then they are equal constants. Hence the
part of order \(v\) has top weight, and \(v=0\) by the normalization.
The same argument applies at every order below \(e\), because there
\(S_i\) fixes the constant coefficients found so far, and
\(\mathcal C\) acts as \(\mathcal C_d\). Thus every \(Q_i\) equals a
common polynomial \(\bar Q\) of weight \(w\) with constant coefficients,
plus terms of order at least \(e\) whose monomials of weight \(w\) also
have constant coefficients.

\emph{Step 5: the first correction.} Suppose \(\bar Q\) involves
\(J_r\) for some \(r\ge2\), with \(r\) largest, and let \(\kappa J^\epsilon\) be
a monomial of \(\bar Q\) with \(\epsilon_r\ge1\). Let \(J^{\epsilon'}=J^\epsilon
J_1/J_r\), of weight \(u=w-r+1<w\), and let \(r_i\in\mathbf k\) be its
coefficient of order exactly \(e\) in \(Q_i\). Compare the coefficients
of \(\varpi^eJ^{\epsilon'}\) in \eqref{fs:cycle}. On the left the term of
order \(e\) of \(Q_{i+1}\) contributes \(d^{-u}\pi_i(r_{i+1})\). The
polynomial \(\bar Q\) contributes through the correction of order \(e\)
in \(\mathcal C\). A single factor must lose weight \(r-1\), and the
only such change is \(J_r\mapsto J_1\), because no \(J_0\) occurs in
\(\mathcal C(J)_j\) for \(j\ge1\). Only the monomial \(J^\epsilon\) produces
\(J^{\epsilon'}\) in this way, and its contribution is
\(-\kappa\epsilon_rd^{-w-1}\theta^{r-1}\delta\). Terms of positive order
below \(e\) cannot contribute, because the corrections have order at
least \(e\). On the right the factor \(\Delta^{-w}\) contributes
\(d^{-w}r_i\). With \(D=d^{r-1}\) we obtain
\[
 D\,\pi_i(r_{i+1})-r_i=\frac{c_0}q+O(q),\qquad
 c_0=\kappa\epsilon_rc_r/d\ne0,
\]
for all \(i\). If all \(r_i\) had nonnegative \(q\)-order, the left
side would too, which is impossible. Let \(H>0\) be the largest pole
order among the \(r_i\). The term of order \(-dH\) in
\(\pi_i(r_{i+1})\), for \(r_{i+1}\) attaining it, can only be cancelled
by \(c_0/q\). So \(dH=1\). Now every \(r_i\) has pole order at most
\(1/d<1\). So the term \(c_0/q\) forces \(r_{i+1}\) to contain a term of
order \(-1/d\), for every \(i\). In the equation with index \(i+1\)
this term must be matched by \(\pi_{i+1}(r_{i+2})\), because the right
side has no term of order \(-1/d\). So \(r_{i+2}\) contains a term of
order \(-1/d^2\). Continuing in the same way, each \(r_i\) contains
terms of order \(-1/d^k\) for infinitely many \(k\).
Since \(1/d^k=n^k/m^k\) with \(\gcd(m,n)=1\), these exponents have
unbounded denominators. No Puiseux series has such exponents. This
contradiction shows that \(\bar Q=\kappa_*J_0^{h-w}J_1^w\) with a
constant \(\kappa_*\ne0\).

\emph{Step 6: conclusion.} The coefficients of \(J_0^{h-w}J_1^w\) in
the \(Q_i\) are a common constant series by Step 3, and
\(\mathcal C\) maps this monomial exactly to
\(\Delta^{-w}J_0^{h-w}J_1^w\). So the polynomials \(Q_i'\) obtained by
removing this monomial from the \(Q_i\) again satisfy
\eqref{fs:cycle} with multiplier \(\Delta^{-w}\). Suppose they are
nonzero, and let \(w'\) be their largest weight. The leading
coefficients of their top coefficients satisfy
\(d^{w-w'}\pi_i(r_{i+1})=r_i\). As in Step 4 this gives \(w'=w\), and
then Steps 3 to 5 apply to the \(Q_i'\). They show that the reduction
of \(Q_i'\) is a nonzero multiple of \(J_0^{h-w}J_1^w\), which is
impossible. So \(Q=q_*J_0^{h-w}J_1^w\) with \(q_*\ne0\). This
contradicts \(Q(J)=0\), since \(f^{h-w}(\theta f)^w\ne0\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:relative}]
Let \(F=\mathbf K_z\) if \(d=2\), and let \(F\) be the field of
Proposition~\ref{fs:relbig} if \(d>2\). The field
\(\mathbb C((a))(t)\) is contained in \(\mathbf K_z\subset F\). If the
functions \(\partial_a^if=X^if\) were algebraically dependent over
\(\mathbb C((a))(t)\), they would be dependent over \(F\). By
Lemma~\ref{fs:twodir} the Euler jets of \(f\) would be dependent over
\(F\). This contradicts Proposition~\ref{fs:reltwo} or
Proposition~\ref{fs:relbig}.
\end{proof}
\section{Dilations of the profile}\label{dl:sec}

In this section we prove Theorem~\ref{th:dilation}. We first treat two
scales, \(1\) and \(c\). Write \(c=\kappa^2\).
Under \(z=x^2\) the two functions \(f(z)\) and \(f(cz)\) become \(g(x)\)
and \(g(\kappa x)\). These are holomorphic on \(\Omega\) and on
\(\kappa^{-1}\Omega\), respectively. We show that the two domains differ
when \(\kappa\ne\pm1\). After exchanging the two functions if necessary, a
relation continues along a path from zero to a boundary point of the domain
of the first function, where the second remains holomorphic. It gives a
differential equation for the first function with coefficients holomorphic
across the boundary point. We exclude such equations with long words in two
inverse branches of \(G\).

Two points need care. The first is the symmetry of \(\Omega\). Only the
homotheties \(\pm1\) preserve it, and the quarter-turn is excluded by a real
estimate (Lemmas~\ref{dl:rotation}--\ref{dl:quarter}). The second is that the
equation is known only on the component of the domain that the path reaches.
One inverse branch of an iterate of \(G\), selected along the path, carries a
connected set containing all long words into that component
(Lemmas~\ref{dl:access} and \ref{dl:connected}).

For finitely many scales the same argument applies at a boundary point of the
common domain that lies outside only one of the dilated domains. A boundary
point outside two of them needs a new argument
(Section~\ref{dl:several} below). The variation \(\dot f\) is treated in
Section~\ref{dl:variation} below, through the affine action of the inverse branches
on the variation.

The words, the Koenigs coordinate and the jet test of
Lemmas~\ref{dl:Zext}--\ref{dl:jettest} are used again in Section~\ref{cv:sec},
for the inverse \(h\) along algebraic curves.

\subsection{The maximal domain}\label{dl:domain}

We use the notation of Sections~\ref{se:normal} and \ref{sp:geometry}.
Put \(\psi=h(0)\). The positive number \(\sqrt\psi\) is the zero of \(g\) in
\((0,1)\), since \(g(\sqrt\psi)=f(h(0))=0\). Write
\(\mathbb H_\pm=\{\pm\operatorname{Im}z>0\}\) and
\(\Omega^+=\Omega\cap\mathbb H_+\).
We use the following facts.

\smallskip
\noindent\emph{The domain.} The exhaustion of Section~\ref{sp:geometry} is
the one in the proof of \cite[Proposition~1]{Buff}. So \(\Omega\) is the
maximal domain of analyticity of \(g\). It is simply connected, a proper
subset of the plane, even, and invariant under conjugation. It contains
\(\mathbb R\cup i\mathbb R\) by \eqref{sp:axes}, and \(a\Omega\subset\Omega\).
The set \(\Omega^+\) is connected. Indeed a Riemann map from the disk onto
\(\Omega\) fixing zero with positive derivative commutes with conjugation. By
injectivity the preimage of the real axis is the real diameter. So the map
sends the upper half-disk onto \(\Omega^+\).

\smallskip
\noindent\emph{The basin.} By \cite[Theorems~3 and A]{Buff} the map \(G\),
defined on \(\Omega/a\), maps \(\Omega\) into itself, and \(\Omega\) is the
basin of attraction of its fixed point \(\sqrt\psi\). The relation
\(g\circ G=qg\) holds on \(\Omega\). Hence a point \(x\in\Omega/a\) with
\(G(x)\in\Omega\) lies in \(\Omega\). Since \(G(x/a)=g(x)\) by evenness,
a point \(x\in\Omega\) with \(g(x)\in\Omega\) satisfies \(x/a\in\Omega\).
By \cite[Theorem~B]{Buff} all critical values of \(g\) are real, and over
every bounded disk each component of the preimage under \(g\) is proper.

\smallskip
\noindent\emph{The inverse.} By \cite[Theorems~3 and 4]{Buff} the extension
of \(h\) from each half-plane to the real axis is continuous and injective.
Its values on the two open slits \((-\infty,-1/a)\) and \((1/a^2,\infty)\)
are nonreal. The function \(h\) is bounded on
\(V\). It decreases on \((-1/a,1/a^2)\), and
\begin{equation}\label{dl:ends}
 g(\sqrt\psi/a)=-1/a,\qquad h(-1/a)=\psi/a^2,\qquad h(1/a^2)<0 .
\end{equation}
The first identity is \cite[Theorem~3]{Buff}, and \(\sqrt\psi/a\) is the
first positive critical point of \(g\). The second follows, and the third
holds since \(h\) decreases from \(h(1)=0\).
Let \(u=\sqrt h\) be the root with positive real part. It is holomorphic
off \((-\infty,-1/a]\cup[1,\infty)\). By \eqref{eq:pick}, \(h\) maps each
half-plane \(\mathbb H_\pm\) into the other one. So \(u\) maps \(\mathbb H_\pm\)
into the right half of \(\mathbb H_\mp\), and \(g(u(y))=y\).
The set \(U_1\) is bounded and \(g:U_1\to V\) is proper.
Its part in the open first quadrant is \(u(\mathbb H_-)\).

\smallskip
\noindent\emph{Real points.} We have \(a<11/25\) by Lemma~\ref{le:real}.
Also \(g(a)>a\), since \(g(a)>0\) and \(g(a)^2=\sigma(1)>Q\) by
Lemma~\ref{le:real}. On \([0,1]\) the map \(G\) decreases strictly and
fixes \(\sqrt\psi\). Thus \(g(a)=G(1)<\sqrt\psi<1\), and
\begin{equation}\label{dl:order}
 a<g(a)<\sqrt\psi<1 .
\end{equation}

\subsection{Homotheties of the domain}\label{dl:homothety}

We first show that a homothety preserving \(\Omega\) is a rotation of
order dividing four. The proof uses the real values of \(g\) on the
boundary of \(U_1\).

\begin{lemma}\label{dl:rotation}
If \(\lambda\in\mathbb C^\times\) and \(\lambda\Omega=\Omega\), then
\(\lambda^4=1\).
\end{lemma}

\begin{proof}
If \(|\lambda|\ne1\), the images of a disk about zero under the powers of
\(\lambda\) exhaust the plane. This contradicts \(\Omega\ne\mathbb C\).
Suppose \(|\lambda|=1\). For every \(x_0>0\) the set \(\Omega\) contains
\(x_0\) and an open arc of the circle \(|z|=x_0\) about it. If \(\lambda\) had
infinite order, the rotations of this arc by the powers of \(\lambda\) would
cover the circle, and again \(\Omega=\mathbb C\). So the group generated by
\(\lambda\) and \(-1\) is finite, of even order \(2m\), and generated by
\(e^{i\pi/m}\). It suffices to show \(m\le2\). Suppose \(m\ge3\).

Consider
\[
 \mathcal E=\bigcap_{n\ge0}a^n\Omega .
\]
The sets \(a^n\Omega\) decrease, so \(a\mathcal E=\mathcal E\). The set
\(\mathcal E\) contains both axes, and it is invariant under the group,
under conjugation and under \(z\mapsto-z\). It contains the interior of
every Jordan curve in \(\mathcal E\), since every \(a^n\Omega\) is simply
connected. We claim that
\begin{equation}\label{dl:realcore}
 x\in\Omega,\quad g(x)\in\mathbb R\qquad\Longrightarrow\qquad x\in\mathcal E .
\end{equation}
Indeed \(g(x)\in\Omega\), so \(x/a\in\Omega\). By \(g\circ G=qg\) at
\(x/a\) we have \(g(x/a)=q^{-1}g(g(x))\), which is real. Repeating the
argument gives \(x/a^n\in\Omega\) for all \(n\).

The ray \(e^{i\pi/m}\mathbb R_+\) lies in \(\mathcal E\) and in the open first
quadrant. Let \(\xi\) be its first exit point from the bounded set \(U_1\).
Then \(\xi\in\Omega\). On the open segment from \(0\) to \(\xi\) the values of
\(g\) lie in \(\mathbb H_-\), because that segment lies in
\(u(\mathbb H_-)\). Their limit \(y=g(\xi)\) is not in \(V\), by properness
of \(g\) on \(U_1\). So \(y\) lies on a slit, approached from below, and
\(\xi=u(y-i0)\). It is not an endpoint of a slit. Indeed
\(u(-1/a)=\sqrt\psi/a\) is real and \(u(1/a^2)\) is purely imaginary by
\eqref{dl:ends}, while \(\xi\) is not on an axis.

Let \(y_1\) be the finite endpoint of the slit containing \(y\). Let
\(\mathcal A\) be the arc of the values \(u(t-i0)\), with \(t\) running from
\(y\) to \(y_1\). It is a simple arc from \(\xi\) to a point \(\xi_1\ne0\) on an
axis. Its other points lie in the open first quadrant, since \(h(t-i0)\) is
nonreal there. They lie outside \(U_1\). Indeed \(h(t-i0)\) is a nonreal
boundary value from \(\mathbb H_-\), the extension of \(h\) from
\(\mathbb H_-\) is injective, and \(h\) maps \(\mathbb H_+\) into
\(\mathbb H_-\). So \(h(t-i0)\notin h(V)\). Every point of \(\mathcal A\) lies
in \(\Omega\). To see this, take a bounded disk \(\Delta_1\) containing a closed
rectangle \(R_1\) whose upper side is the interval between \(y\) and \(y_1\).
The lifts \(u(t-i\epsilon)\) for \(t\) in that interval and
\(0<\epsilon\le\epsilon_0\) form a connected subset of \(U_1\). They lie in
one component of the preimage of \(\Delta_1\), which is proper over
\(\Delta_1\). The preimage of \(R_1\) in it is compact in \(\Omega\) and
contains \(\mathcal A\). On \(\mathcal A\) the function \(g\) is real.
By \eqref{dl:realcore}, \(\mathcal A\subset\mathcal E\).

The arc \(\mathcal A\), the segment from \(0\) to \(\xi\) and the segment from
\(0\) to \(\xi_1\) form a Jordan curve in \(\mathcal E\). The arc meets the open
segment \((0,\xi)\) nowhere, since that segment lies in \(U_1\). It meets the
axis only at \(\xi_1\). The curve lies in the closed first quadrant, so the
open third quadrant is in its exterior. Near zero the curve consists of the
two segments. Hence its interior contains a small open sector at zero between
them, together with its sides. By \(a^{\pm1}\mathcal E=\mathcal E\),
\(\mathcal E\) contains the whole closed sector. Its angle is \(\pi/m\) or
\(\pi/2-\pi/m\), and both are at least \(\pi/(2m)\) because \(m\ge3\).
Reflection in the axis bounding the sector preserves \(\mathcal E\) and gives
a closed sector of angle at least \(\pi/m\). Its rotations by the multiples of
\(\pi/m\) cover the plane. Thus \(\mathcal E=\mathbb C\), contrary to
\(\mathcal E\subset\Omega\).
\end{proof}

The quarter-turn needs a real estimate. Put
\begin{equation}\label{dl:three}
 e_0=\sqrt\psi/a,\qquad e_1=u(-e_0),\qquad e_2=u(-e_1).
\end{equation}

\begin{lemma}\label{dl:real}
We have \(1<e_2<e_1<e_0<1/a\) and \(-1<h(e_2)<0\).
\end{lemma}

\begin{proof}
By \eqref{dl:order}, \(a<e_0<1/a\) and \(e_0>1\). On \([a,1/a)\) the
function \(x\mapsto u(-x)\) increases, takes the value \(u(-a)=1\) at \(a\),
and tends to \(u(-1/a)=e_0\) at \(1/a\) by \eqref{dl:ends}. This gives
\(1<e_1<e_0\), then \(1<e_2<e_1\). Since \(1<e_2<1/a^2\), \(h(e_2)<0\).

\smallskip
\noindent\emph{Bounds for \(h\).} The proof of Lemma~\ref{le:real} writes
\[
 h(y)=\frac{1-y}{1+a}\int\frac{d\mu(\varsigma)}{1-\varsigma(y+a)}
\]
for a probability measure \(\mu\) on
\([-a/(1-a^2),a^2/(1+a^3)]\) with mean \((1-2a-2a^2)/(1+a)\).
For \(-a<y<1/a^2\) all denominators are positive, and the integrand is convex
in \(\varsigma\). Jensen's inequality and the chord between the endpoints of
the support give, with \(U\) as in that proof,
\[
 J(y)\le h(y)\le U(y)\quad(0\le y\le1),\qquad
 U(y)\le h(y)\le J(y)\quad(1<y<1/a^2).
\]
The inequalities reverse past \(1\) because the prefactor changes sign. Here
\[
 J(y)=\frac{1-y}{1+2a^2+2a^3-(1-2a-2a^2)y},\qquad
 U(y)=\frac{(1-y)(\Pi+\Xi y)}{(1+ay)(1-Qy)},
\]
with \(\Pi=1-3a^2+3a^3-2a^5+2a^6\) and
\(\Xi=1-3a+2a^2+a^3-2a^4+2a^5\), as in the proof of Lemma~\ref{le:real}.

\smallskip
\noindent\emph{A lower bound for \(a\).} We show \(a>3/8\). Suppose
\(a\le3/8\). Put \(v=g(a)\in(0,1)\). Then \(h(v)=Q\) and \(v^2=h(Q)\), as in
the proof of Lemma~\ref{le:real}. Write
\[
 N_0=1-Q(1+2a^2+2a^3),\qquad N_1=1-Q(1-2a-2a^2).
\]
Both are positive. Indeed \(N_0\) decreases in \(a\) and equals
\(13189/16384\) at \(3/8\), and \(Q(1-2a-2a^2)<1\). The lower bound \(J(v)\le Q\) gives
\(v\ge N_0/N_1\). The upper bound gives \(v^2\le U(Q)\). Hence
\(N_0^2(1+aQ)(1-Q^2)\le N_1^2(1-Q)(\Pi+\Xi Q)\). But expansion gives
\[
 N_0^2(1+aQ)(1-Q^2)-N_1^2(1-Q)(\Pi+\Xi Q)=a^2(1-a)(1+a)^6P(a),
\]
\[
 P(a)=3-18a+44a^2-62a^3+50a^4-16a^5-8a^6+12a^7-4a^8 .
\]
For \(x=3/8-a\in[0,3/8]\),
\[
 P(a)=\tfrac{112359}{4194304}+\tfrac{76911}{32768}x
 +\tfrac{117707}{16384}x^2+\tfrac{2891}{256}x^3
 +\tfrac{10105}{512}x^4+\tfrac{83}{8}x^5+x^6\bigl(\tfrac{31}{4}-4x^2\bigr)>0 .
\]
This is a contradiction, so \(3/8<a<11/25\).

\smallskip
\noindent\emph{Bounds for \(\psi\).} At \(y=0\) the bounds give
\[
 \frac1{1+2a^2+2a^3}\le\psi\le\Pi(a)<\Pi(3/8)=\frac{95297}{131072}
 <\Bigl(\frac67\Bigr)^2 .
\]
The middle inequality holds because \(\Pi=1-(1-a)(3a^2+2a^5)\) and
\((1-a)a^j\) increases for \(a<j/(j+1)\). The function
\(1/(1+2a^2+2a^3)\) decreases and \(Q(3-2Q)\) increases. At \(a=11/25\) they
equal \(15625/24337\) and \(197593/390625\). Hence
\begin{equation}\label{dl:psilow}
 \psi>Q(3-2Q).
\end{equation}

\smallskip
\noindent\emph{Two inverse steps.} For \(a<x<1/a\) the representation
\eqref{eq:pick} gives
\[
 C(x)=\frac{h(-x)-1}{x-a}=\int\frac{d\nu(t)}{(1+at)(1+xt)} .
\]
The integrand is convex in \(x\), so \(C\) is convex. By continuity of \(h\)
at \(-1/a\) it is bounded by the larger of its endpoint values
\(C(a)=-h'(-a)=2a\) and \(C(1/a)=(\psi/a^2-1)/(1/a-a)\). The second is the
larger one, by \eqref{dl:psilow}. Hence
\(h(-x)\le1+(x-a)(\psi-Q)/(a(1-Q))\). At \(x=e_0\) and \(x=e_1\) this gives
\[
 e_1^2\le1+\frac{(\sqrt\psi-Q)(\psi-Q)}{Q(1-Q)},\qquad
 e_2^2\le1+\frac{(e_1-a)(\psi-Q)}{a(1-Q)} .
\]
The first right side increases with \(\psi\) and decreases with \(a\). Put
\(\sqrt\psi=6/7\) and \(a=3/8\) in it. This gives
\(e_1^2<(11/5)^2-29973/94325\). The second right side increases with \(e_1\)
and \(\psi\) and decreases with \(a\). Put \(e_1=11/5\) as well. This gives
\(e_2^2<(21/10)^2-2467/53900\). So \(e_2<21/10\).

\smallskip
\noindent\emph{Conclusion.} Since \(21/10<1/a^2\) and \(h\) decreases,
\(h(e_2)>h(21/10)\ge U(21/10)\). The denominator of \(U(21/10)\) is positive,
and
\[
 100\bigl((1+ay)(1-Qy)+(1-y)(\Pi+\Xi y)\bigr)\big|_{y=21/10}=(1+a)W(a),
\]
\[
 W(a)=-241+1144a-1486a^2+484a^3-22a^4-220a^5 .
\]
On \([3/8,11/25]\) we have \(W''(a)\le-2972+2904a<0\), while
\(W(3/8)=20383/8192\) and \(W(11/25)=22356871/1953125\). So \(W>0\) there,
\(U(21/10)>-1\) and \(h(e_2)>-1\).
\end{proof}

\begin{lemma}\label{dl:quarter}
\(i\Omega\ne\Omega\).
\end{lemma}

\begin{proof}
Suppose \(i\Omega=\Omega\). Then \(Y(z)=G(iz)\) is a holomorphic self-map of
\(\Omega\). It is even, real on the real axis, and \(Y(0)=1\). We find
\(X>0\) with \(Y(X)<-X\). Then \(Y(z)-z\) changes sign on \((0,X)\), and by
evenness also on \((-X,0)\). So \(Y\) has two fixed points in \(\Omega\). By
the Schwarz lemma in a Riemann chart, a holomorphic self-map of a simply
connected proper domain with two fixed points is the identity. This
contradicts \(Y(0)=1\).

Put \(\tau=\sqrt{-h(e_2)}\in(0,1)\), by Lemma~\ref{dl:real}. Then
\((i\tau)^2=h(e_2)\), so \(i\tau\in U_1\) and \(g(i\tau)=e_2\). On the axes
\(g(z/a)=q^{-1}g(g(z))\), by \(g\circ G=qg\) at \(z/a\) and evenness.
By \eqref{dl:three}, \(g(e_2)=-e_1\), \(g(e_1)=-e_0\), and
\(g(e_0)=-1/a\) by \eqref{dl:ends}. Hence
\[
 g(i\tau/a)=q^{-1}g(e_2)=e_1/a,\qquad
 g(i\tau/a^2)=q^{-1}g(e_1/a)=q^{-2}g(g(e_1))=q^{-2}g(-e_0)=-a^{-3}.
\]
With \(X=\tau/a^3\) we get \(Y(X)=g(i\tau/a^2)=-a^{-3}<-X\).
\end{proof}

Together, Lemmas~\ref{dl:rotation} and \ref{dl:quarter} give
\begin{equation}\label{dl:sym}
 \lambda\Omega=\Omega\quad\Longleftrightarrow\quad\lambda=\pm1
 \qquad(\lambda\in\mathbb C^\times).
\end{equation}

\subsection{Inverse branches along an access}\label{dl:branches}

Let \(\Gamma:[0,1)\to\Omega\) be a path tending to a finite point
\(\zeta\in\partial\Omega\). We construct inverse branches of iterates of \(G\)
on a fixed half-plane. They take values near \(\Gamma\) and converge to
\(\zeta\).

\begin{lemma}\label{dl:access}
There are integers \(n\to\infty\) along a subsequence, times \(t_n\to1\)
with \(y_n=G^{\circ n}(\Gamma(t_n))\to y_*\in\Omega\), an open disk
\(B_*\Subset\Omega\) about \(y_*\), and a half-plane
\(\mathbb H_0\in\{\mathbb H_+,\mathbb H_-\}\), with the following property.
There are univalent maps
\[
 \phi_n:B_*\cup\mathbb H_0\to\Omega/a,\qquad
 G^{\circ n}\circ\phi_n=\mathrm{id},\qquad \phi_n(y_n)=\Gamma(t_n),
\]
which converge to the constant \(\zeta\) locally uniformly. On
\((B_*\cup\mathbb H_0)\cap\Omega\) they satisfy
\begin{equation}\label{dl:pull}
 \phi_n(y)\in\Omega,\qquad g(\phi_n(y))=q^{-n}g(y).
\end{equation}
\end{lemma}

\begin{proof}
Put \(p_j=g^{\circ j}(0)\). The critical values of \(g\) on
\(\Omega_k=q^{-k}U_{2^k}\) are those of
\(q^{-k}g^{\circ2^k}(q^kx)\), by \eqref{sp:tower}. A critical point of
\(\Lambda_{2^k}\) has an orbit through zero before time \(2^k\). So every
critical value of \(g\), and hence of \(G\), lies in
\[
 \mathcal O=\{q^{-k}p_j:\ k\ge0,\ j\ge1\}.
\]
This set satisfies \(G(\mathcal O)\subset\mathcal O\). Indeed, by
\eqref{sp:tower} at \(p_j\in K\),
\[
 G(q^{-k}p_j)=g(q^{-(k-1)}p_j)=q^{-(k-1)}p_{j+2^{k-1}}\qquad(k\ge1).
\]
For \(k=0\) we use \(p_{2j}=qp_j\), which follows from
\(g^{\circ2j}(qx)=qg^{\circ j}(x)\) at \(x=0\). It gives
\(G(p_j)=g(p_{2j})=p_{2j+1}\). Every odd-index point \(p_{2j+1}=G(p_j)\) lies in
\(G([-1,1])=[g(a),1]\). Removing the powers of two from \(j\) therefore shows
\(\mathcal O\subset\mathcal B\), where
\[
 \mathcal B=\{0\}\cup\bigcup_{k\in\mathbb Z}\pm a^k[g(a),1] .
\]
This set is closed and real. Since \(g(a)>a\), the intervals \((a,g(a))\)
and \((1,g(a)/a)\) do not meet it.

Choose \(\xi_-\in(a,g(a))\) and \(\xi_+\in(1,g(a)/a)\). Let \(B\) be a thin
open rectangle, symmetric about the real axis, with vertical sides through
\(\xi_\pm\). Then \(\overline B\subset\Omega\), \(\sqrt\psi\in B\) by
\eqref{dl:order}, and \(\partial B\cap\mathcal B=\varnothing\). The iterates
\(G^{\circ n}\) converge to \(\sqrt\psi\) uniformly on compact subsets of
\(\Omega\). For large \(n\), \(G^{\circ n}(\Gamma(0))\in B\).

The path \(G^{\circ n}\circ\Gamma\) leaves \(\overline B\). To see this, let
\(\Gamma'\subset\Omega\) be connected with \(G(\Gamma')\) in a compact set
\(K'\subset\Omega\). Then \(q\Gamma'\) lies in one component of the preimage
under \(g\) of a bounded disk containing \(K'\), which is proper. So
\(\Gamma'\) lies in a compact subset of \(\Omega/a\). The points of that
compact set mapped by \(G\) into \(K'\) form a compact subset of \(\Omega\), by
the basin property. Applying this \(n\) times, \(G^{\circ n}\circ\Gamma\subset
\overline B\) would confine \(\Gamma\) to a compact subset of \(\Omega\). This
is impossible since \(\Gamma(t)\to\zeta\). Let \(t_n\) be the first time with
\(G^{\circ n}(\Gamma(t_n))\in\partial B\). Uniform convergence on
\(\Gamma([0,T])\) for each \(T<1\) gives \(t_n\to1\).

Pass to a subsequence with \(y_n\to y_*\in\partial B\). Take an open disk
\(B_*\) about \(y_*\) with \(\overline{B_*}\subset\Omega\setminus\mathcal B\).
Let \(\mathbb H_0\) be the half-plane containing \(y_*\), either one if
\(y_*\) is real. If \(y_*\) is not real we take \(B_*\subset\mathbb H_0\).
In either case \(B_*\cup\mathbb H_0\) is simply connected and misses
\(\mathcal B\).

Continue the inverse element of \(G^{\circ n}\) at \(y_n\) with value
\(\Gamma(t_n)\) along a path in \(B_*\cup\mathbb H_0\) starting at \(y_n\). Lift the path through \(G\) one
step at a time. At each step the path is compact and misses \(\mathcal O\),
hence the critical values. The component of the preimage of a disk containing
it is proper, so the path lifts. The lift again misses \(\mathcal O\), since
\(G(\mathcal O)\subset\mathcal O\). By the monodromy theorem we obtain a
holomorphic \(\phi_n\) on \(B_*\cup\mathbb H_0\) with
\(G^{\circ n}\circ\phi_n=\mathrm{id}\). It is univalent and takes values in
\(\Omega/a\). For \(y\) in \(\Omega\), every intermediate lift lies in
\(\Omega\) by the basin property. Iterating \(g\circ G=qg\) gives
\eqref{dl:pull}.

The maps \(\phi_n\) omit the complement of \(\Omega/a\). This set contains
two finite points, since it is nonempty and even and does not contain zero.
By Montel's theorem the family is normal as a family of maps to the sphere.
Let \(\phi\) be a limit along a subsequence. Then
\(\phi(y_*)=\lim\phi_n(y_n)=\lim\Gamma(t_n)=\zeta\). On \(B_*\) the maps take
values in \(\Omega\) and omit \(\zeta\). By Hurwitz's theorem near \(y_*\) the
limit is the constant \(\zeta\) there, hence on the connected set
\(B_*\cup\mathbb H_0\). So the whole sequence converges to \(\zeta\).
\end{proof}

\subsection{Words in two inverse branches}\label{dl:words}

Put \(\tilde u=u/a\). Then \(G\circ\tilde u=\mathrm{id}\), and both
\(\tilde u\) and \(-\tilde u\) are inverse branches of \(G\), since \(g\) is
even. The map \(\tilde u\) sends \(\mathbb H_+\) into the open fourth quadrant
and \(\mathbb H_-\) into the open first quadrant. Hence \(\tilde u^{\circ2}\)
and \(-\tilde u\) are univalent self-maps of \(\mathbb H_+\). For nonreal
\(y\in\Omega\) the points \(\pm\tilde u(y)\) lie in \(\Omega/a\) and are
mapped by \(G\) to \(y\), so they lie in \(\Omega\). By \(g\circ G=qg\) and
evenness,
\begin{equation}\label{dl:step}
 g\circ\tilde u^{\circ2}=Q^{-1}g,\qquad g\circ(-\tilde u)=q^{-1}g
 \qquad\text{on }\Omega^+,
\end{equation}
and both maps send \(\Omega^+\) into itself.
On the real axis, \(\tilde u(\sqrt\psi)=\sqrt\psi\), because \(g\) is
injective on \((0,\sqrt\psi/a)\) and \(g(a\sqrt\psi)=G(\sqrt\psi)=\sqrt\psi\).
The function \(\tilde u\) decreases on \((-1/a,1)\), so
\eqref{dl:ends} and \eqref{dl:order} give
\begin{equation}\label{dl:twovalues}
 1<\sqrt\psi/a=\tilde u(0)<\tilde u(-\sqrt\psi)<\sqrt\psi/a^2<1/a^2 .
\end{equation}
On \((1,1/a^2)\) the function \(h\) is negative, so \(u\) has holomorphic
one-sided determinations there with nonzero purely imaginary values.

By \cite[Lemma~1]{Buff}, \(G\) maps the two pieces of the domain of the
quadratic-like restriction in the open right quadrants isomorphically onto each
other. The map \(\tilde u\) inverts these isomorphisms, since both invert
\(G\) near the common boundary point \(\sqrt\psi\). By
\cite[Definition~12 and the proof of Theorem~C]{Buff} the nonreal tips of
these pieces form a repelling cycle of \(G\) of period two, whose points are
complex conjugate and lie on \(\partial\Omega\). Let \(x_\star\) be the point of
this cycle in \(\mathbb H_+\). Limits from the pieces give
\(\tilde u(x_\star)=\bar x_\star\) and \(\tilde u^{\circ2}(x_\star)=x_\star\).
Since \(\tilde u^{\circ2}\) maps \(\mathbb H_+\) injectively into a quadrant,
the Schwarz lemma shows that its multiplier \(\mathbf m\) at \(x_\star\)
satisfies \(0<|\mathbf m|<1\), and that its iterates converge to \(x_\star\)
locally uniformly on \(\mathbb H_+\). Let \(\mathcal Z\) be the Koenigs
coordinate, with \(\mathcal Z(x_\star)=0\), \(\mathcal Z'(x_\star)=1\) and
\(\mathcal Z\circ\tilde u^{\circ2}=\mathbf m\mathcal Z\). By this equation it
extends to an injective holomorphic function on \(\mathbb H_+\).

\begin{lemma}\label{dl:Zext}
The function \(\mathcal Z\) extends holomorphically, with nonzero derivative,
to a neighborhood of \(-\sqrt\psi\). It also extends from \(\mathbb H_+\) in
the same way to a neighborhood of \(\tilde u(0)\). Moreover
\(\mathcal Z(-\sqrt\psi)\ne0\).
\end{lemma}

\begin{proof}
The function \(\tilde u\) is holomorphic near \(-\sqrt\psi\), real on the real
axis, and maps the upper side into \(\mathbb H_-\). Its value
\(\tilde u(-\sqrt\psi)\) lies in \((1,1/a^2)\) by \eqref{dl:twovalues}. There
the determination of \(\tilde u\) from \(\mathbb H_-\) is holomorphic, with a
nonzero purely imaginary value in \(\mathbb H_+\). So \(\tilde u^{\circ2}\)
extends from \(\mathbb H_+\) to a neighborhood of \(-\sqrt\psi\), with nonzero
derivative and values in \(\mathbb H_+\). Then
\(\mathcal Z=\mathbf m^{-1}\mathcal Z\circ\tilde u^{\circ2}\) extends there.
At \(\tilde u(0)\in(1,1/a^2)\) the determination of \(\tilde u\) from
\(\mathbb H_+\) is holomorphic with a nonreal value, and the next
\(\tilde u\) is holomorphic at that value. The same formula extends
\(\mathcal Z\). Finally \(\tilde u^{\circ2}(-\sqrt\psi)\) is purely imaginary,
while \(x_\star\) lies in the open first quadrant. Injectivity gives
\(\mathcal Z(-\sqrt\psi)\ne0\).
\end{proof}

Put \(\mathsf b=\mathcal Z\circ(-\tilde u)\circ\mathcal Z^{-1}\) near \(0\).
Then \(\mathsf b'(0)\ne0\). Also \(\mathsf b(0)\ne0\), because
\(-\tilde u(x_\star)=-\bar x_\star\) lies in the second quadrant.

\begin{lemma}\label{dl:notmobius}
The germ \(\mathsf b\) is not a M\"obius transformation.
\end{lemma}

\begin{proof}
Suppose it is. Then \(\mathcal Z\circ(-\tilde u)=\mathsf b\circ\mathcal Z\) on
\(\mathbb H_+\), meromorphically. The map \(-\tilde u\) is holomorphic near
\(\sqrt\psi\) and sends it to \(-\sqrt\psi\), where \(\mathcal Z\) is
holomorphic by Lemma~\ref{dl:Zext}. So
\(\mathcal Z=\mathsf b^{-1}\circ\mathcal Z\circ(-\tilde u)\) extends
meromorphically to a neighborhood of \(\sqrt\psi\).

As \(x\to1\) in \(\mathbb H_+\), \(\tilde u(x)\) tends to \(0\) with a nonzero
term in \((x-1)^{1/2}\), since \(h\) has a simple zero at \(1\). The next
\(\tilde u\) is holomorphic at \(0\) with nonzero derivative, and
\(\mathcal Z\) is holomorphic and locally univalent at \(\tilde u(0)\) from
\(\mathbb H_+\) by Lemma~\ref{dl:Zext}. Hence
\(\mathcal Z=\mathbf m^{-1}\mathcal Z\circ\tilde u^{\circ2}\) has a nonzero
term in \((x-1)^{1/2}\) at \(1\), from \(\mathbb H_+\).
The map \(G\) sends \([0,1]\) into \([g(a),1]\subset(0,1]\) with \(G'<0\) on
\((0,1]\), and \(\tilde u\) is its inverse there. The points
\(y_k=G^{\circ2k}(1)\) tend to \(\sqrt\psi\), since \([0,1]\subset\Omega\). They
differ from \(\sqrt\psi\) since \(G\) is injective on \([0,1]\), and from \(1\)
since \(0\notin G([0,1])\). Near \(y_k\) the map \(\tilde u^{\circ2k}\) is
holomorphic and increasing on the real axis, and sends \(y_k\) to \(1\). By
\(\mathcal Z=\mathbf m^{-k}\mathcal Z\circ\tilde u^{\circ2k}\), the function
\(\mathcal Z\) has a nonzero square-root term at every \(y_k\), from
\(\mathbb H_+\). This is incompatible with a meromorphic extension near
\(\sqrt\psi\).
\end{proof}

We now define the words. For an odd integer \(k\ge1\) and integers
\(n_1,\dots,n_k\ge1\) put \(|n|=n_1+\dots+n_k\). For \(z\in\mathbb H_+\) let
\begin{equation}\label{dl:word}
 x(z)=\tilde u^{\circ2n_k}\circ(-\tilde u)\circ\tilde u^{\circ2n_{k-1}}\circ
 \cdots\circ(-\tilde u)\circ\tilde u^{\circ2n_1}\bigl(-u(q^{2|n|+k-1}z)\bigr),
\end{equation}
with \(k-1\) factors \(-\tilde u\). The exponent \(2|n|+k-1\) is even. So the
starting point \(-u(q^{2|n|+k-1}z)\) lies in \(\mathbb H_+\) and in
\(-U_1=U_1\subset\Omega\). Its value under \(g\) is \(q^{2|n|+k-1}z\).
By \eqref{dl:step} every step stays in \(\Omega^+\), and
\begin{equation}\label{dl:inverse}
 g(x(z))=z .
\end{equation}
For \(z\) in a compact subset of \(\mathbb H_+\), the values \(x(z)\) tend to
\(x_\star\) as all \(n_i\) tend to infinity.

The next lemma puts all long words of one length in a single connected
subset of \(\Omega^+\) whose closure is compact in \(\mathbb H_+\). The
closure contains \(x_\star\in\partial\Omega\).

\begin{lemma}\label{dl:connected}
Fix an odd \(k\ge1\), a closed disk \(\Delta\subset\mathbb H_+\) with
nonempty interior, and a point \(b_0\in\Omega^+\). There are a connected set
\(\mathcal C\subset\Omega^+\) with closure compact in \(\mathbb H_+\), and an
integer \(n_0\), such that \(b_0\in\mathcal C\) and \(x(z)\in\mathcal C\) for
all \(z\in\Delta\) and all words \eqref{dl:word} of length \(k\) with
\(n_1,\dots,n_k\ge n_0\).
\end{lemma}

\begin{proof}
By the proof of Lemma~\ref{dl:Zext}, \(\tilde u^{\circ2}\) extends from
\(\mathbb H_+\) across \(-\sqrt\psi\), with value \(\tilde u^{\circ2}(-\sqrt\psi)\)
on the positive imaginary axis. That value lies in \(\Omega^+\) by
\eqref{sp:axes}. So for small \(\epsilon_0>0\) the set
\[
 A_0=\{\tilde u^{\circ2}(-u(\epsilon z)):\ 0\le\epsilon\le\epsilon_0,\ z\in\Delta\}
\]
is compact and connected in \(\Omega^+\). Here the value at \(\epsilon=0\) is
given by the extension.

Let \(A\subset\Omega^+\) be connected with closure compact in
\(\mathbb H_+\). Join a point \(w\in A\) to \(\tilde u^{\circ2}(w)\) by a compact
path \(P_0\) in \(\Omega^+\). Then the set
\[
 A^\sharp=\bigcup_{j\ge0}\bigl(\tilde u^{\circ2}\bigr)^{\circ j}(A\cup P_0)
\]
is connected, since consecutive terms share the point
\((\tilde u^{\circ2})^{\circ(j+1)}(w)\). It lies in \(\Omega^+\). Its closure is
compact in \(\mathbb H_+\), because the iterates converge to \(x_\star\)
uniformly on the compact closure of \(A\cup P_0\). Applying \(-\tilde u\)
preserves these properties.

Starting from \(A_0\), apply \(k-1\) times the operation \({}^\sharp\)
followed by \(-\tilde u\). Then apply \({}^\sharp\) once more. Finally join the result to \(b_0\) by a compact path in
\(\Omega^+\). The resulting set \(\mathcal C\) contains every word with
\(q^{2|n|+k-1}\le\epsilon_0\), hence every word with all \(n_i\ge n_0\) for a
suitable \(n_0\).
\end{proof}

\subsection{Jets of the words}\label{dl:jets}

For \(\ell\ge0\) write \(J^\ell=\mathbb C^{\ell+1}\) for the space of the
jets \(\spjet_\ell\phi(z_0)=(\phi(z_0),\phi'(z_0),\dots,\phi^{(\ell)}(z_0))\)
of germs \(\phi\) at a point \(z_0\). Put \(\mathrm M_t(w)=tw\). Choose
\(\rho>0\) such that \(\mathsf b\) is univalent on \(|w|<\rho\). For
\(\mathsf t=(\mathsf t_1,\dots,\mathsf t_k)\) put
\[
 \Phi_{\mathsf t}=\mathrm M_{\mathsf t_k}\circ\mathsf b\circ
 \mathrm M_{\mathsf t_{k-1}}\circ\cdots\circ\mathsf b\circ\mathrm M_{\mathsf t_1}.
\]
Let \(\phi\) be a germ at \(z_0\) with \(\phi(z_0)\ne0\) and
\(\phi'(z_0)\ne0\). The composition \(\Phi_{\mathsf t}\circ\phi\) is defined
when all \(|\mathsf t_i|\) are smaller than a bound depending on
\(|\phi(z_0)|\) and \(\mathsf b\). Then all inputs of \(\mathsf b\) at \(z_0\)
lie in \(|w|<\rho/2\). We call such \(\mathsf t\) admissible. They form a
polydisk. Consider
\[
 \mathrm{Ev}_\phi(\mathsf t)=\bigl(\spjet_\ell(\Phi_{\mathsf t}\circ\phi)(z_0),\
 \mathsf t_1\cdots\mathsf t_k\bigr)\in J^\ell\times\mathbb C .
\]

\begin{lemma}\label{dl:rank}
For every \(\ell\ge0\) there is \(k_0\) with the following property. For every
\(k\ge k_0\) and every germ \(\phi\) with \(\phi(z_0)\ne0\) and
\(\phi'(z_0)\ne0\), the map \(\mathrm{Ev}_\phi\) has rank \(\ell+2\) on a
dense open subset of the admissible parameters.
\end{lemma}

\begin{proof}
The minors of the Jacobian are holomorphic on the polydisk of admissible
parameters. So it suffices to find one point of full rank. Fix \(\phi\). Let
\(r_*\) be the largest rank of \(\mathrm{Ev}_\phi\) over all lengths and all
admissible parameters. It is attained on an open set, at a point
\(\mathsf t^*\) with nonzero entries. By the constant rank theorem the image of
a neighborhood of \(\mathsf t^*\) is a complex submanifold \(\mathcal U\) of
dimension \(r_*\).

For a holomorphic vector field \(v=v(w)\,\partial_w\) on \(|w|<\rho\), let
\(v^{[\ell]}\) be its prolongation to jets. Its value at
\(\spjet_\ell\vartheta(z_0)\) is \(\spjet_\ell(v\circ\vartheta)(z_0)\), the
derivative of postcomposition by the flow of \(v\). The map
\(v\mapsto v^{[\ell]}\) is linear and respects brackets. Let
\(E_0=w\,\partial_w\), and let \(\mathcal V=p\,\partial_p\) act on the last
coordinate \(p\). Differentiation in \(\log\mathsf t_k\) shows that
\(E_0^{[\ell]}+\mathcal V\) is tangent to \(\mathcal U\).

Now append to \(\Phi_{\mathsf t}\) a fixed map
\(\omega=\mathsf b\circ\mathrm M_{\mathsf s_\iota}\circ\cdots\circ\mathsf b\circ
\mathrm M_{\mathsf s_1}\circ\mathsf b\circ\mathrm M_{\mathsf s_0}\) with small
nonzero parameters and \(\iota\ge0\), followed by a free scaling
\(\mathrm M_{\mathsf t'}\). Since \(\mathrm M_{\mathsf s_0}\circ\mathrm
M_{\mathsf t_k}=\mathrm M_{\mathsf s_0\mathsf t_k}\), this is again a word of the
same form. For fixed \(\mathsf t'\) the new map is
\(\mathcal X\circ\mathrm{Ev}_\phi\), where
\[
 \mathcal X(j,p)=\bigl(\spjet_\ell(\mathrm M_{\mathsf t'}\circ\omega\circ j),\
 \mathsf t'\mathsf s_0\mathsf s_1\cdots\mathsf s_\iota\,p\bigr)
\]
is a local biholomorphism. The rank of the new map is at most \(r_*\). So its
derivative in \(\log\mathsf t'\), which is \(E_0^{[\ell]}+\mathcal V\) at the
image point, is tangent to \(\mathcal X(\mathcal U)\). The fields \(E_0\) and
\(\mathcal V\) are invariant under scalings. Pulling back by \(\mathcal X\)
shows that
\[
 (\omega^*E_0)^{[\ell]}+\mathcal V,\qquad
 \omega^*E_0=(\omega')^{-1}(E_0\circ\omega)\,\partial_w ,
\]
is tangent to \(\mathcal U\).

Tangent fields are closed under linear combinations, brackets and locally
uniform limits. Write \(\omega=\omega_0\circ\mathrm M_{\mathsf s_0}\) and
\(\omega_0^*E_0=\sum_jc_jw^j\partial_w\). Then
\(\omega^*E_0=\sum_jc_j\mathsf s_0^{\,j-1}w^j\partial_w\). Integrating
\(\mathsf s_0^{-j}\) times the tangent field \((\omega^*E_0)^{[\ell]}+\mathcal V\)
over a small circle shows that \((w^j\partial_w)^{[\ell]}\) is tangent for
every \(j\ne1\) with \(c_j\ne0\). For \(\omega_0=\mathsf b\) the constant
coefficient of \(\mathsf b^*E_0=\mathsf b/\mathsf b'\) is
\(\mathsf b(0)/\mathsf b'(0)\ne0\). So \(\partial_w^{[\ell]}\) is tangent.

Some degree \(j\ge3\) occurs. Otherwise every field \(\omega^*E_0\) is a
polynomial of degree at most two. Let \(\Sigma\) be the span of \(E_0\) and
these fields. It contains \(w\) and, by the extraction just made, \(1\).
Precomposing a word with \(\mathsf b\circ\mathrm M_{\mathsf s}\) gives a word,
so \(\Sigma\) is stable under \(\mathrm M_{\mathsf s}^*\mathsf b^*\). It is
also stable under \(\mathrm M_{\mathsf s}^*\), which acts invertibly on
polynomial fields of degree at most two, and hence under \(\mathsf b^*\).
Thus \(1/\mathsf b'=\mathsf b^*(1)\) and \(\mathsf b/\mathsf b'=\mathsf b^*(w)\)
lie in \(\Sigma\). If \(\Sigma\) is spanned by \(1\) and \(w\), both are affine,
and \(\mathsf b\) is their quotient, a M\"obius map. If \(\dim\Sigma=3\),
also \(\mathsf b^2/\mathsf b'\) is a polynomial of degree at most two. Write
\(\mathsf b=N/D\) in lowest terms, using the first two polynomials. From
\(D^2\cdot(\mathsf b^2/\mathsf b')=N^2\cdot(1/\mathsf b')\) we get
\(D^2\mid1/\mathsf b'\) and \(N^2\mid\mathsf b^2/\mathsf b'\). So \(N\) and
\(D\) have degree at most one, and \(\mathsf b\) is again M\"obius. Both cases
contradict Lemma~\ref{dl:notmobius}.

So some \((w^j\partial_w)^{[\ell]}\) with \(j\ge3\) is tangent. Brackets with
\(\partial_w\) lower the degree, and
\([w^2\partial_w,w^j\partial_w]=(j-2)w^{j+1}\partial_w\) raises it. Hence
\((w^i\partial_w)^{[\ell]}\) is tangent for every \(i\ge0\). At a jet with
nonzero derivative these prolongations span \(J^\ell\). Indeed
\(\spjet_\ell(v\circ\vartheta)(z_0)\) depends on the Taylor coefficients of
\(v\) at \(\vartheta(z_0)\) through order \(\ell\) by a triangular map with
diagonal entries \(\vartheta'(z_0)^i\). The jets in \(\mathcal U\) have
nonzero derivative, since the entries of \(\mathsf t^*\) are nonzero. Then
\(\mathcal V\) is tangent too, and \(r_*=\ell+2\).

Let \(k_0\) be a length at which full rank occurs for \(\phi\). Let \(\phi_1\)
be another germ with nonzero value and derivative at \(z_0\). Then
\(\phi\) is the product of the constant \(\phi(z_0)/\phi_1(z_0)\) and
\(\phi_1\circ\vartheta\), for a local biholomorphism \(\vartheta\) fixing
\(z_0\). Multiplying \(\mathsf t_1\) by that constant and precomposing with
\(\vartheta\) change \(\mathrm{Ev}\) by invertible maps. So
the length \(k_0\) works for \(\phi_1\). Finally a word of length \(k+1\) can
begin with \(\mathsf b\circ\mathrm M_{\mathsf t_0}\) for a fixed small
\(\mathsf t_0\ne0\). This produces a start with nonzero derivative and value
close to \(\mathsf b(0)\ne0\). By induction every length \(k\ge k_0\) works.
\end{proof}

We need a uniqueness statement for sums of exponentials.

\begin{lemma}\label{dl:exp}
Let \(c_\iota\in\mathbb C\) and \(\xi_\iota\in(\mathbb C^\times)^k\) for
\(\iota\) in a countable set. For \(n\in\mathbb N^k\) write
\(\xi_\iota^n=\prod_i\xi_{\iota,i}^{n_i}\). Suppose that the entries of the
\(\xi_\iota\) are bounded, and that for every \(\epsilon>0\) only finitely many
distinct values of each entry have modulus above \(\epsilon\). Suppose also that
\(\sum_\iota|c_\iota\xi_\iota^n|<\infty\) and
\(\sum_\iota c_\iota\xi_\iota^n=0\) for all \(n\ge n^0\) entrywise. Then
\(\sum_{\xi_\iota=\xi}c_\iota=0\) for every \(\xi\).
\end{lemma}

\begin{proof}
Let \(k=1\). Dividing by a power of the bound we may assume all moduli are at
most one. Group equal bases \(\xi\), with sums \(c_\xi\). If some
\(c_\xi\ne0\), let \(\xi_*\) be a base of largest modulus with
\(c_{\xi_*}\ne0\). It exists by the finiteness assumption. Divide the sum by
\(|\xi_*|^n\). The terms of smaller modulus tend to zero, by dominated
convergence. The finitely many terms of modulus \(|\xi_*|\) form a
trigonometric polynomial in \(n\) that tends to zero. Its Ces\`aro means
against each frequency show that all its coefficients vanish. This is a
contradiction. For \(k>1\), fix \(n_2,\dots,n_k\) and apply the case \(k=1\)
in \(n_1\). Each group of equal first entries then gives a vanishing sum in the
remaining variables. We conclude by induction on \(k\).
\end{proof}

The following lemma is the jet test. Its length \(k\) is chosen before the
point \(z_0\) and the test function.

\begin{lemma}\label{dl:jettest}
Fix \(\ell\ge0\) and an odd \(k\ge k_0\), with \(k_0\) from
Lemma~\ref{dl:rank}. Let \(z_0\in\mathbb H_+\), and let \(\mathcal H\) be
holomorphic on a connected neighborhood of \(0\) in \(J^\ell\). If
\(\mathcal H\) vanishes at the jets \(\spjet_\ell(\mathcal Z\circ x)(z_0)\) of all
words \eqref{dl:word} of length \(k\) with \(n_1,\dots,n_k\) sufficiently large,
then \(\mathcal H=0\).
\end{lemma}

\begin{proof}
In the coordinate \(\mathcal Z\) the map \(\tilde u^{\circ2n}\) is
multiplication by \(\mathbf m^n\) and \(-\tilde u\) is \(\mathsf b\). Put
\(\mathsf t_i=\mathbf m^{n_i}\) and \(\epsilon=q^{2|n|+k-1}\), and let
\(\phi_\epsilon\) be the germ of \(z\mapsto\mathcal Z(-u(\epsilon z))\) at
\(z_0\). By Lemma~\ref{dl:Zext} it is holomorphic in \((\epsilon,z)\) near
\((0,z_0)\). Its value tends to \(\mathcal Z(-\sqrt\psi)\ne0\) as
\(\epsilon\to0\), and its derivative is nonzero for small \(\epsilon\ne0\). For
large \(n_i\) all inputs of \(\mathsf b\) are small, and
\(\mathcal Z\circ x=\Phi_{\mathsf t}\circ\phi_\epsilon\). The function
\[
 \mathcal H^\circ(\mathsf t,\epsilon)=
 \mathcal H\bigl(\spjet_\ell(\Phi_{\mathsf t}\circ\phi_\epsilon)(z_0)\bigr)
\]
is holomorphic near the origin of \(\mathbb C^{k+1}\), since the last scaling
makes the jet small. It vanishes at the points
\((\mathbf m^{n_1},\dots,\mathbf m^{n_k},q^{k-1}Q^{|n|})\) for large \(n_i\).

Expand \(\mathcal H^\circ=\sum c_{\alpha,j}\mathsf t^\alpha\epsilon^j\). At these
points the term \((\alpha,j)\) equals \(c_{\alpha,j}q^{(k-1)j}\xi^n\) with
\(\xi=(\mathbf m^{\alpha_i}Q^j)_i\). Lemma~\ref{dl:exp} applies, and the sums
over each group with equal \(\xi\) vanish. Let \((\alpha,j)\) and
\((\alpha',j')\) lie in one group. Then
\(|\mathbf m|^{\alpha_i-\alpha_i'}=Q^{j'-j}\) for every \(i\). So
\(\alpha_i-\alpha_i'=d_0\) for all \(i\), with \(\mathbf m^{d_0}=Q^{j'-j}\). Fix \(N\) and consider the fiber
\[
 \epsilon=q^{k-1}Q^N,\qquad \mathsf t_1\cdots\mathsf t_k=\mathbf m^N .
\]
On it the ratio of the two monomials is
\(\mathbf m^{Nd_0}(q^{k-1}Q^N)^{j-j'}=q^{(k-1)(j-j')}\). So on the fiber each
group of the expansion equals a fixed monomial times the vanishing group sum.
By absolute convergence \(\mathcal H^\circ\) vanishes on the fiber near the origin,
for every large \(N\).

Choose small \(\mathsf t_1,\dots,\mathsf t_{k-1}\) at which
\(\mathrm{Ev}_\phi\) has rank \(\ell+2\) for the start
\(\phi(z)=\mathcal Z(-\sqrt\psi)+(z-z_0)\), by Lemma~\ref{dl:rank}. The last
scaling multiplies every coordinate of \(\mathrm{Ev}_\phi\) by \(\mathsf t_k\).
So the rank does not depend on \(\mathsf t_k\ne0\). A change of the source
variable changes \(\mathrm{Ev}_\phi\) by an invertible map. So at a start with
nonzero derivative the rank depends only on the value of the start, and full
rank persists for nearby values. It therefore holds for the starts
\(\phi_\epsilon\) with \(\epsilon=q^{k-1}Q^N\) and \(N\) large. Take
\(\mathsf t_k=\mathbf m^N/(\mathsf t_1\cdots\mathsf t_{k-1})\), which is small
for large \(N\). On the fiber the jet map then has rank \(\ell+1\). So its image
contains an open subset of \(J^\ell\), close to \(0\) for large \(N\). Hence
\(\mathcal H\) vanishes on an open set, and \(\mathcal H=0\).
\end{proof}

\subsection{Two scales}\label{dl:proof}

The next lemma excludes a differential equation for \(g\) along a single access
to a boundary point. Its coefficients may be holomorphic across the point.

\begin{lemma}\label{dl:noeq}
Let \(\zeta\in\partial\Omega\) be finite, let \(\Gamma:[0,1)\to\Omega\) be a
path tending to \(\zeta\), and let \(V_0\) be an open disk about \(\zeta\).
Let \(\Omega_\Gamma\) be the component of \(V_0\cap\Omega\) that contains
\(\Gamma(t)\) for all \(t\) near \(1\). Let \(P(w;Y_0,\dots,Y_\ell)\) be a
polynomial in \(Y_0,\dots,Y_\ell\) with coefficients holomorphic on \(V_0\), not
all identically zero. Then \(P(w;\spjet_\ell g(w))\) does not vanish
identically on \(\Omega_\Gamma\).
\end{lemma}

\begin{proof}
Suppose it does. Apply Lemma~\ref{dl:access} to \(\Gamma\). Conjugation preserves
\(\Omega\) and commutes with \(g\) and \(G\). If \(\mathbb H_0=\mathbb H_-\),
replace \(\Gamma\), \(V_0\), \(B_*\) and the coefficients of \(P\) by their
conjugates, and \(\phi_n\) by \(y\mapsto\overline{\phi_n(\bar y)}\). So we may
assume \(\mathbb H_0=\mathbb H_+\).

Fix an odd \(k\ge k_0\) from Lemma~\ref{dl:rank}, a closed disk
\(\Delta\subset\mathbb H_+\) with nonempty interior, and a point
\(b_0\in B_*\cap\mathbb H_+\). Lemma~\ref{dl:connected} gives a connected set
\(\mathcal C\) and an integer \(n_0\). Let \(B'\subset B_*\) be a closed disk
about \(y_*\) containing \(b_0\) and all \(y_n\) with \(n\) large. The set
\(K_1=B'\cup\overline{\mathcal C}\) is compact in \(B_*\cup\mathbb H_+\), and
\(B'\cup\mathcal C\) is connected and contained in \(\Omega\). Fix one large
\(n\) such that \(\phi_n(K_1)\subset V_0\) and \(\Gamma(t)\in\Omega_\Gamma\) for
\(t\ge t_n\). By \eqref{dl:pull} the connected set
\(\phi_n(B'\cup\mathcal C)\) lies in \(V_0\cap\Omega\) and contains
\(\phi_n(y_n)=\Gamma(t_n)\). So it lies in \(\Omega_\Gamma\).

The set \(N_1=\{y\in\Omega^+:\phi_n(y)\in\Omega_\Gamma\}\) is open and contains
\(\mathcal C\). Differentiating \eqref{dl:pull} gives on \(N_1\)
\begin{equation}\label{dl:transport}
 g^{(j)}(\phi_n(y))=q^{-n}\Bigl(\frac1{\phi_n'(y)}\frac{d}{dy}\Bigr)^jg(y)
 \qquad(0\le j\le\ell).
\end{equation}
Substitute these expressions into \(P(\phi_n(y);\cdot)\), with the derivatives
\(g^{(i)}(y)\) replaced by variables \(Y_i\). This gives a polynomial
\(P_1(y;Y_0,\dots,Y_\ell)\). Its coefficients are holomorphic on
\(\phi_n^{-1}(V_0)\cap(B_*\cup\mathbb H_+)\). This set is a neighborhood of
\(K_1\), and it contains \(x_\star\). The substitution is triangular in the
\(Y_i\), with diagonal entries \(q^{-n}\phi_n'(y)^{-j}\), and therefore
invertible. A coefficient of \(P\) that is not identically zero on \(V_0\)
stays nonzero as a germ at \(x_\star\) after composition with the open map
\(\phi_n\). So \(P(\phi_n(y);Y)\) is a nonzero polynomial over the holomorphic
germs at \(x_\star\), and so is \(P_1\). It vanishes at \((y;\spjet_\ell g(y))\) for \(y\in N_1\), in
particular at every word value \(x(z)\) with \(z\in\Delta\) and
\(n_1,\dots,n_k\ge n_0\).

At such a value \(g(x(z))=z\) by \eqref{dl:inverse}, and
\(g'(x(z))=1/x'(z)\). The higher derivatives of \(g\) at \(x(z)\) follow by
applying \((x')^{-1}d/dz\). They are polynomials in \(x''(z),\dots\) divided
by powers of \(x'(z)\). Clearing a power of \(x'(z)\) gives
\[
 F\bigl(z;x(z),x'(z),\dots,x^{(\ell)}(z)\bigr)=0 .
\]
Here \(F(z;X_0,\dots,X_\ell)\) is polynomial in \(z,X_1,\dots,X_\ell\), with
coefficients holomorphic in \(X_0\) near \(x_\star\). Exchanging the roles of
the variable and the function is an involution of the jets with nonzero first
derivative. Hence \(F\) is not identically zero.
Some Taylor coefficient of \(F\) at \((X_0,X_1,\dots,X_\ell)=(x_\star,0,\dots,0)\)
is a nonzero polynomial in \(z\). Choose \(z_0\) in the interior of \(\Delta\)
outside its zeros. Then \(F(z_0;\cdot)\) is a nonzero germ at
\((x_\star,0,\dots,0)\).

Postcomposition with \(\mathcal Z^{-1}\) defines a biholomorphic map \(\Theta\)
from a neighborhood of \(0\) in \(J^\ell\) onto a neighborhood of
\((x_\star,0,\dots,0)\), with
\(\Theta(\spjet_\ell(\mathcal Z\circ x)(z_0))=\spjet_\ell x(z_0)\). The function
\(\mathcal H=F(z_0;\Theta(\cdot))\) is not identically zero, and it vanishes at
the jets \(\spjet_\ell(\mathcal Z\circ x)(z_0)\) of all words of length \(k\) with
large \(n_i\). This contradicts Lemma~\ref{dl:jettest}.
\end{proof}

\begin{lemma}\label{dl:pair}
Let \(\kappa\in\mathbb C^\times\setminus\{\pm1\}\). Then the derivatives of
all orders of \(g(x)\) and \(g(\kappa x)\) are algebraically independent over
\(\mathbb C(x)\).
\end{lemma}

\begin{proof}
Suppose not, and take a nonzero polynomial relation
\[
 R\bigl(x;\spjet_\ell g(x),\spjet_\ell[g(\kappa x)]\bigr)=0
\]
near \(x=0\), with coefficients in \(\mathbb C[x]\) after clearing
denominators. The two domains \(\Omega\) and \(\kappa^{-1}\Omega\) differ by
\eqref{dl:sym}. If \(\kappa^{-1}\Omega\subset\Omega\), then
\(\kappa\Omega\not\subset\Omega\). In that case substitute \(x=\kappa^{-1}x'\).
This exchanges the two functions, replaces \(\kappa\) by \(\kappa^{-1}\), and
multiplies the derivatives by nonzero constants. We may therefore assume that
\(\Omega'=\kappa^{-1}\Omega\) contains a point outside \(\Omega\).

Write \(R=\sum_\beta R_\beta\bigl(x;\spjet_\ell[g(\kappa x)]\bigr)\,
(\spjet_\ell g)^\beta\) as a polynomial in the jet of \(g(x)\). Some
\(R_\beta\) is a nonzero polynomial. By Theorem~\ref{th:hyper},
\(g(\kappa x)\) is hypertranscendental. So the function
\(R_\beta(x;\spjet_\ell[g(\kappa x)])\) is not identically zero. It is
holomorphic on the connected domain \(\Omega'\).

Join zero to a point of \(\Omega'\setminus\Omega\) by a path in \(\Omega'\),
and let \(\zeta\) be its first point outside \(\Omega\). Then
\(\zeta\in\partial\Omega\cap\Omega'\). Let \(\Gamma\) be the part of the path
before \(\zeta\). It lies in the component of \(\Omega\cap\Omega'\)
containing zero, on which the relation holds by the identity theorem. Take an
open disk \(V_0\subset\Omega'\) about \(\zeta\). The component of
\(V_0\cap\Omega\) containing the end of \(\Gamma\) lies in that component of
\(\Omega\cap\Omega'\). On it the polynomial
\[
 P(w;Y)=\sum_\beta R_\beta\bigl(w;\spjet_\ell[g(\kappa w)]\bigr)\,Y^\beta
\]
vanishes at \(Y=\spjet_\ell g(w)\). Its coefficients are holomorphic on
\(V_0\), and the coefficient for \(\beta\) is not identically zero on \(V_0\).
This contradicts Lemma~\ref{dl:noeq}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:dilation}(a) for the scales \(1\) and \(c\)]
Choose \(\kappa\) with \(\kappa^2=c\). Then \(\kappa\ne0\) and
\(\kappa\ne\pm1\). Put \(z=x^2\). For \(F(z)=f(z)\) and for \(F(z)=f(cz)\) the
derivatives of \(F(x^2)\) through order \(\ell\) are triangular combinations of
the \((d^iF/dz^i)(x^2)\), with diagonal entries \((2x)^i\). This change is
invertible over \(\mathbb C(x)\). The two composed functions are \(g(x)\) and
\(g(\kappa x)\). The map \(\mathbb C(z)\to\mathbb C(x)\) given by \(z\mapsto x^2\) is injective.
So a nonzero relation over \(\mathbb C(z)\) for the derivatives of \(f(z)\) and
\(f(cz)\) would give one for \(g(x)\) and \(g(\kappa x)\) over
\(\mathbb C(x)\), contrary to Lemma~\ref{dl:pair}.
\end{proof}

\subsection{Several scales}\label{dl:several}

We now prove part (a) of Theorem~\ref{th:dilation} for any number of scales.
A relation among the derivatives of \(g(\kappa_1x),\dots,g(\kappa_nx)\) holds
on the component of the intersection of the domains \(\kappa_m^{-1}\Omega\)
that contains zero. At a boundary point of this component that lies outside
only one of the domains, Lemma~\ref{dl:noeq} applies as before. A boundary
point outside two domains, normalized to \(\Omega\) and \(\kappa^{-1}\Omega\),
is the new case. We show that it cannot occur at a boundary point chosen to
lie outside as few domains as possible. A periodic inverse branch of an
iterate of \(G\) then has an attracting fixed point on the boundary of both
domains. Inverse charts from the two domains agree up to maps that tend to the
identity and preserve membership in \(\Omega\) along paths. A rigidity
property of the basin near the tip \(x_\star\) forces two charts to coincide
(Lemma~\ref{dl:discrete} below). Properness of \(g\) then gives a power relation
between \(g(\kappa x)\) and \(g(x)\), which Lemma~\ref{dl:pair} excludes.

\begin{lemma}\label{dl:exit}
Let \(\Omega_1,\dots,\Omega_n\) be nonzero dilates of \(\Omega\), and let
\(\mathcal D\) be the component of \(\Omega_1\cap\dots\cap\Omega_n\) that
contains \(0\). There are a finite point \(\zeta\in\partial\mathcal D\), a path
\(\Gamma:[0,1)\to\mathcal D\) tending to \(\zeta\), a nonempty set
\(\mathsf S\subset\{1,\dots,n\}\) and an open disk \(\Delta_\zeta\) about
\(\zeta\) with the following properties. The point \(\zeta\) lies outside
\(\Omega_m\) for \(m\in\mathsf S\), and \(\Delta_\zeta\subset\Omega_m\) for
\(m\notin\mathsf S\). Every path in \(\Delta_\zeta\) that starts in
\(\mathcal D\) and stays in \(\Omega_m\) for one \(m\in\mathsf S\) stays in
\(\mathcal D\).
\end{lemma}

\begin{proof}
The set \(\mathcal D\) is not the plane, since \(\Omega\ne\mathbb C\). For
\(y\in\mathcal D\), a point of \(\mathbb C\setminus\mathcal D\) nearest to
\(y\) lies on \(\partial\mathcal D\), and the segment from \(y\) to it lies in
\(\mathcal D\) except for its end. We call such boundary points accessible.
They are dense in \(\partial\mathcal D\). Indeed, if \(y\in\mathcal D\) lies
within \(\epsilon\) of \(b\in\partial\mathcal D\), the nearest point lies
within \(2\epsilon\) of \(b\). Every point of \(\partial\mathcal D\) lies
outside some \(\Omega_m\). Otherwise a disk about it lies in the intersection
and meets \(\mathcal D\), so the point lies in \(\mathcal D\).

Choose an accessible point \(\zeta\) that lies outside the least possible
number of the domains. Let \(\mathsf S\) be the set of the indices of these
domains, and let \(\Gamma\) be the segment. Take \(\Delta_\zeta\) inside every
\(\Omega_m\) with \(m\notin\mathsf S\). An accessible point of
\(\partial\mathcal D\) in \(\Delta_\zeta\) lies in every \(\Omega_m\) with
\(m\notin\mathsf S\). By minimality it lies outside every \(\Omega_m\) with
\(m\in\mathsf S\). The complements of the \(\Omega_m\) are closed, and
accessible points are dense. So every point of
\(\partial\mathcal D\cap\Delta_\zeta\) lies outside every \(\Omega_m\) with
\(m\in\mathsf S\). A path in \(\Delta_\zeta\) that starts in \(\mathcal D\)
and leaves it meets \(\partial\mathcal D\cap\Delta_\zeta\). So it cannot stay
in any \(\Omega_m\) with \(m\in\mathsf S\).
\end{proof}

We need two more facts about \(\Omega\). First, \(\Omega\) is dense in
\(\mathbb C\). Buff records this fact and attributes it to McMullen
\cite[after Proposition~2 and Lemma~3]{Buff}. Second, call a holomorphic map
\(\mathcal I\) on an open set an \emph{inverse step} if
\(G\circ\mathcal I=\mathrm{id}\) and \(\mathcal I\) takes values in
\(\Omega/a\). Then \(\mathcal I(y)\in\Omega\) if and only if \(y\in\Omega\).
Indeed \(G\) maps \(\Omega\) into itself, and a point of \(\Omega/a\) that
\(G\) maps into \(\Omega\) lies in \(\Omega\) (Section~\ref{dl:domain}). The
maps \(\pm\tilde u\) are inverse steps on \(\mathbb H_+\cup\mathbb H_-\),
since \(u\) takes values in \(U_1\subset\Omega\). The maps \(\phi_n\) of
Lemma~\ref{dl:access} are compositions of \(n\) inverse steps, by their
construction. The multiplier \(\mathbf m\) of \(\tilde u^{\circ2}\) at
\(x_\star\) is \(\tilde u'(\bar x_\star)\tilde u'(x_\star)=|\tilde
u'(x_\star)|^2\), since \(\tilde u\) commutes with conjugation. So
\(0<\mathbf m<1\).

\begin{lemma}\label{dl:expand}
Let \(\mathbb H\in\{\mathbb H_+,\mathbb H_-\}\), and let
\(\mathcal Y:\mathbb H\to\mathbb H\) be univalent and a composition of
\(n_\star\ge1\) inverse steps. Suppose that \(\mathcal Y\) has a fixed point
\(\xi_0\in\mathbb H\) with multiplier \(\mathbf m_1\), where
\(0<|\mathbf m_1|<1\). Let \(\mathcal Z_1\) be the Koenigs coordinate, with
\(\mathcal Z_1(\xi_0)=0\), \(\mathcal Z_1'(\xi_0)=1\) and
\(\mathcal Z_1\circ\mathcal Y=\mathbf m_1\mathcal Z_1\). Put
\[
 \widehat\Omega_{\mathcal Y}=\bigcup_{j\ge0}\mathbf m_1^{-j}\mathcal Z_1(\mathbb H\cap\Omega).
\]
Then \(\mathcal Z_1\) extends to an injective holomorphic function on
\(\mathbb H\), and \(\xi_0\notin\Omega\). The set
\(\widehat\Omega_{\mathcal Y}\) is open, connected and dense in \(\mathbb C\),
it does not contain \(0\), and
\(\mathbf m_1\widehat\Omega_{\mathcal Y}=\widehat\Omega_{\mathcal Y}\). For
\(y\in\mathbb H\) and \(j\ge0\),
\begin{equation}\label{dl:member}
 \mathbf m_1^{-j}\mathcal Z_1(y)\in\widehat\Omega_{\mathcal Y}
 \quad\Longleftrightarrow\quad y\in\Omega .
\end{equation}
There is no \(\mathsf d\ne0\) such that \(\widehat\Omega_{\mathcal Y}\) is
invariant under the translations by \(t\mathsf d\) for all real \(t\).
\end{lemma}

\begin{proof}
By the Schwarz lemma the iterates of \(\mathcal Y\) converge to \(\xi_0\)
locally uniformly on \(\mathbb H\). So the formula
\(\mathcal Z_1=\mathbf m_1^{-j}\mathcal Z_1\circ\mathcal Y^{\circ j}\) extends
\(\mathcal Z_1\) to an injective holomorphic function on \(\mathbb H\). The
point \(\xi_0\) is nonreal and fixed by \(G^{\circ n_\star}\). The iterates of
\(G\) on \(\Omega\) converge to \(\sqrt\psi\), so \(\xi_0\notin\Omega\). The
map \(\mathcal Y\) preserves and reflects membership in \(\Omega\), as a
composition of inverse steps.

Since \(\mathbf m_1\mathcal Z_1(y)=\mathcal Z_1(\mathcal Y(y))\), the sets
\(\mathbf m_1^{-j}\mathcal Z_1(\mathbb H\cap\Omega)\) increase with \(j\).
Suppose \(\mathbf m_1^{-j}\mathcal Z_1(y)=\mathbf m_1^{-j'}\mathcal Z_1(y')\)
with \(j'\ge j\). Injectivity gives \(y'=\mathcal Y^{\circ(j'-j)}(y)\), so
\(y'\in\Omega\) exactly when \(y\in\Omega\). This proves \eqref{dl:member},
and \(\mathbf m_1\widehat\Omega_{\mathcal Y}=\widehat\Omega_{\mathcal Y}\)
follows. Each set in the union is open and connected, since
\(\mathbb H\cap\Omega\) is connected (Section~\ref{dl:domain}, and
conjugation). It is dense in \(\mathbf m_1^{-j}\mathcal Z_1(\mathbb H)\),
since \(\Omega\) is dense. These images of \(\mathbb H\) exhaust the plane,
since \(\mathcal Z_1(\mathbb H)\) contains a disk about \(0\). So
\(\widehat\Omega_{\mathcal Y}\) is open, connected and dense. It does not
contain \(0=\mathcal Z_1(\xi_0)\), by \eqref{dl:member}.

Suppose \(\widehat\Omega_{\mathcal Y}\) is invariant under all translations by
real multiples of \(\mathsf d\ne0\). Its orthogonal projection to the line
\(i\mathsf d\mathbb R\) is open, connected and dense in that line, hence equal
to it. By the invariance, \(\widehat\Omega_{\mathcal Y}=\mathbb C\). This
contradicts \(0\notin\widehat\Omega_{\mathcal Y}\).
\end{proof}

We apply the lemma first to \(\mathcal Y=\tilde u^{\circ2}\) on
\(\mathbb H_+\), with the fixed point \(x_\star\), the multiplier
\(\mathbf m\) and the coordinate \(\mathcal Z\) of Section~\ref{dl:words}.
Write \(\widehat\Omega\) for the corresponding set. For \(w\in\mathcal
Z(\mathbb H_+)\) and \(j\ge0\), \eqref{dl:member} reads
\begin{equation}\label{dl:member2}
 \mathbf m^{-j}w\in\widehat\Omega\quad\Longleftrightarrow\quad
 w\in\mathcal Z(\Omega^+)\quad\Longleftrightarrow\quad
 \mathbf m^{j}w\in\mathcal Z(\Omega^+).
\end{equation}
The map \(\mathsf b=\mathcal Z\circ(-\tilde u)\circ\mathcal Z^{-1}\) is defined
and univalent on \(\mathcal Z(\mathbb H_+)\), and \(w\in\mathcal Z(\Omega^+)\)
if and only if \(\mathsf b(w)\in\mathcal Z(\Omega^+)\), since \(-\tilde u\) is
an inverse step.

The next lemma is the rigidity property of the basin near the tip. It is the
main new step.

\begin{lemma}\label{dl:discrete}
Let \(U\subset\mathbb H_+\) be a closed disk about \(x_\star\). There is a
point \(b_*\in U\cap\Omega\) with the following property. Let \(\mathsf A_i\)
be univalent maps on a fixed neighborhood of \(U\) that converge to the
identity locally uniformly there. Suppose that for all large \(i\) and every path
\(\gamma\) in \(U\) starting at \(b_*\), the path \(\gamma\) lies in
\(\Omega\) if and only if \(\mathsf A_i\circ\gamma\) lies in \(\Omega\). Then
\(\mathsf A_i=\mathrm{id}\) for all large \(i\).
\end{lemma}

\begin{proof}
Let \(U'\subset U\) be the closed disk about \(x_\star\) of half the radius.
Fix \(R>0\) such that \(\mathcal Z(U')\) contains \(\{|w|\le R\}\), and write
\(\mathbb D_r=\{|w|<r\}\).

\emph{The anchor.} Fix \(y_b\in\Omega^+\) and put \(w_b=\mathcal Z(y_b)\). Fix
compact paths \(\Pi_1\) from \(w_b\) to \(\mathbf mw_b\) and \(\Pi_2\) from
\(w_b\) to \(\mathsf b(w_b)\) in \(\mathcal Z(\Omega^+)\). Choose \(N_0\) with
\(\mathbf m^{N_0}(\Pi_1\cup\Pi_2)\subset\mathbb D_{R/4}\), and put
\(w_*=\mathbf m^{N_0}w_b\) and \(b_*=\mathcal Z^{-1}(w_*)\). For \(n\ge N_0\)
the paths \(\mathbf m^j\Pi_1\), \(N_0\le j<n\), form a path from \(w_*\) to
\(\mathbf m^nw_b\) in \(\mathcal Z(\Omega^+)\cap\mathbb D_{R/4}\), by
\eqref{dl:member2}. We call it the chain to \(\mathbf m^nw_b\).

\emph{Inverses.} For large \(i\) the inverse \(\mathsf A_i^{-1}\) is defined
on \(U'\), and it has the property of the lemma for paths in \(U'\) starting
at \(b_*\). Indeed let \(\gamma\) be such a path and \(\sigma_i\) the segment
from \(b_*\) to \(\mathsf A_i^{-1}(b_*)\). For large \(i\), both \(\sigma_i\)
and \(\mathsf A_i\circ\sigma_i\) lie in a small disk about \(b_*\) contained
in \(\Omega\cap U\). Apply the hypothesis to \(\sigma_i\) followed by
\(\mathsf A_i^{-1}\circ\gamma\). Its image is \(\mathsf A_i\circ\sigma_i\)
followed by \(\gamma\).

Put \(\mathsf a_i=\mathcal Z\circ\mathsf A_i\circ\mathcal Z^{-1}\). For large
\(i\) the maps \(\mathsf a_i^{\pm1}\) are defined on \(\mathbb D_R\) with values
in \(\mathcal Z(\mathbb H_+)\), and they tend to the identity there. For every
path \(\gamma\) in \(\mathbb D_R\) starting at \(w_*\), the path \(\gamma\)
lies in \(\mathcal Z(\Omega^+)\) if and only if \(\mathsf a_i^{\pm1}\circ\gamma\)
does.

\emph{Normalization.} Suppose that \(\mathsf a_i\ne\mathrm{id}\) along a
subsequence, to which we pass. If \(\mathsf a_i(0)\ne0\) for infinitely many
\(i\), we pass to those and put \(\mathsf k_i=\mathsf a_i\). Otherwise
\(\mathsf a_i(0)=0\) for large \(i\). The fixed points of
\(\mathsf a_i\ne\mathrm{id}\) are isolated, and \(\mathsf b(0)\ne0\). So we can
choose \(n_i\ge i\) with \(\mathsf a_i(\mathbf m^{n_i}\mathsf b(0))\ne
\mathbf m^{n_i}\mathsf b(0)\). Put \(\mathsf G_i(w)=\mathbf m^{n_i}\mathsf b(w)\)
and \(\mathsf k_i=\mathsf G_i^{-1}\circ\mathsf a_i\circ\mathsf G_i\) near
\(0\). Since \(\mathsf a_i(0)=0\) and \(\mathsf a_i'\to1\) uniformly near \(0\),
the maps \(w\mapsto\mathbf m^{-n}\mathsf a_i(\mathbf m^nw)\) tend to the
identity on bounded sets, uniformly in \(n\). So \(\mathsf k_i\to\mathrm{id}\)
uniformly on a fixed disk \(\mathbb D_{r_1}\). In both cases
\(\mathsf k_i(0)\ne0\).

\emph{Rescaling.} Put \(\varsigma_i=\mathsf k_i(0)\), and let
\(\varepsilon_i\to0\) bound \(|\mathsf k_i'-1|\) on \(\mathbb D_{r_1}\). Put
\(\hat\varepsilon_i=\max(|\varsigma_i|,\varepsilon_i)^{1/2}\), and let \(l_i\)
be the least integer with \(\tau_i=|\varsigma_i|\mathbf m^{-l_i}\ge
\hat\varepsilon_i\). Then \(\hat\varepsilon_i\le\tau_i<\hat\varepsilon_i/
\mathbf m\). Hence \(\tau_i\to0\), \(\varepsilon_i\le\hat\varepsilon_i\tau_i=
o(\tau_i)\), and \(l_i\to\infty\), since
\(|\varsigma_i|/\hat\varepsilon_i\to0\). Pass to a subsequence with
\(\varsigma_i/|\varsigma_i|\to\mathsf d\). Put
\(\mathsf J_i(w)=\mathbf m^{-l_i}\mathsf k_i(\mathbf m^{l_i}w)\). Since
\(\mathbf m>0\), integration of \(\mathsf k_i'\) from \(0\) gives
\begin{equation}\label{dl:almosttrans}
 \mathsf J_i(w)=w+\tau_i\mathsf d+o(\tau_i),\qquad
 \mathsf J_i^{-1}(w)=w-\tau_i\mathsf d+o(\tau_i),
\end{equation}
uniformly on bounded sets.

\emph{Paths for the rescaled maps.} Fix a closed disk \(E\) about \(0\)
containing \(w_b\). We claim that for large \(i\), depending on \(E\), every
path \(\gamma\) in \(E\) starting at \(w_b\) satisfies
\(\gamma\subset\widehat\Omega\iff\mathsf J_i^{\pm1}\circ\gamma\subset
\widehat\Omega\). Consider \(\mathsf J_i\) in the first case of the
normalization. For large \(i\) we have \(\mathbf m^{l_i}E\subset
\mathbb D_{R/4}\) and \(l_i\ge N_0\). By \eqref{dl:member2}, a point \(w\in E\)
lies in \(\widehat\Omega\) if and only if \(\mathbf m^{l_i}w\in
\mathcal Z(\Omega^+)\), and \(\mathsf J_i(w)\in\widehat\Omega\) if and only if
\(\mathsf a_i(\mathbf m^{l_i}w)\in\mathcal Z(\Omega^+)\). Let \(\gamma'\) be
the chain to \(\mathbf m^{l_i}w_b\) followed by \(\mathbf m^{l_i}\gamma\). It
starts at \(w_*\). Its first part lies in \(\mathcal Z(\Omega^+)\), and so
does the image of that part under \(\mathsf a_i\), by the hypothesis applied
to the first part alone. The hypothesis applied to \(\gamma'\) now gives the
claim. In the second case \(\mathbf m^{l_i}E\) lies, for large \(i\), in a
disk about \(0\) on which \(\mathsf b\) is univalent. By \eqref{dl:member2}
and the property of \(\mathsf b\), a point \(w\in E\) lies in
\(\widehat\Omega\) if and only if \(\mathsf G_i(\mathbf m^{l_i}w)\in
\mathcal Z(\Omega^+)\). The connector is now the chain to
\(\mathbf m^{n_i}w_b\), then \(\mathbf m^{n_i}\Pi_2\), then the images under
\(\mathsf G_i\) of \(\mathbf m^j\Pi_1\) for \(j=0,1,\dots,l_i-1\). It ends at
\(\mathsf G_i(\mathbf m^{l_i}w_b)\) and lies in \(\mathcal Z(\Omega^+)\). The
union of the \(\mathbf m^j\Pi_1\) has compact closure in
\(\mathcal Z(\mathbb H_+)\), so its image under \(\mathsf b\) is bounded.
Hence the connector lies in \(\mathbb D_{R/4}\) for large \(i\). We conclude as
before, with \(\mathsf G_i(\mathbf m^{l_i}\gamma)\) in place of
\(\mathbf m^{l_i}\gamma\). The inverses \(\mathsf J_i^{-1}\) are treated in
the same way with \(\mathsf a_i^{-1}\). The choices of indices depend on \(E\)
only, and not on the distance of \(\gamma\) to the complement of
\(\widehat\Omega\).

\emph{Translation invariance.} Let \(w\in\widehat\Omega\) and \(t>0\). Choose a
closed disk \(\Delta_w\subset\widehat\Omega\) about \(w\) and a compact path in
\(\widehat\Omega\) from \(w_b\) to \(w\), and let \(E_0\) be their union. Let
\(E\) be the closed disk about \(0\) of radius \(\max_{E_0}|w'|+2t+2\). Take
\(i\) large for the claim on \(E\), with \(|\mathsf J_i(w')-w'|\le2\tau_i\) on
\(E\). Put \(E^{(0)}=E_0\) and, for \(0\le s<\lfloor t/\tau_i\rfloor\),
\[
 E^{(s+1)}=[w_b,\mathsf J_i(w_b)]\cup\mathsf J_i(E^{(s)}).
\]
Each step moves points by at most \(2\tau_i\), so all these sets lie in \(E\).
By induction every point of \(E^{(s)}\) is joined to \(w_b\) by a path in
\(E^{(s)}\cap\widehat\Omega\). Indeed, if such a path \(\gamma\) ends at
\(x\), then \(\mathsf J_i\circ\gamma\subset\widehat\Omega\) by the claim, and
the segment \([w_b,\mathsf J_i(w_b)]\) lies in \(\widehat\Omega\) for large
\(i\). By \eqref{dl:almosttrans} the iterate
\(\mathsf J_i^{\circ\lfloor t/\tau_i\rfloor}\) converges uniformly on
\(\Delta_w\) to the translation by \(t\mathsf d\), since the errors add up to
\((t/\tau_i)\,o(\tau_i)\). By Rouch\'e's theorem its image of \(\Delta_w\)
contains \(w+t\mathsf d\) for large \(i\). This image lies in
\(\widehat\Omega\). So \(w+t\mathsf d\in\widehat\Omega\). The maps
\(\mathsf J_i^{-1}\) give \(w-t\mathsf d\in\widehat\Omega\) in the same way.
Thus \(\widehat\Omega\) is invariant under all translations by real multiples
of \(\mathsf d\), contrary to Lemma~\ref{dl:expand}.
\end{proof}

The rigidity uses the geometry of \(\widehat\Omega\). For a disk in place of
\(\Omega\), all rotations about its center preserve membership, and the
conclusion fails.

\begin{proof}[Proof of Theorem~\ref{th:dilation}(a)]
Choose \(\kappa_m\) with \(\kappa_m^2=c_m\). These numbers are nonzero, and
\(\kappa_m\ne\pm\kappa_{m'}\) for \(m\ne m'\). Under \(z=x^2\) the derivatives
of \(f(c_mz)\) become triangular combinations of the derivatives of
\(g(\kappa_mx)\), as for two scales. So it suffices to show that the
derivatives of \(g(\kappa_1x),\dots,g(\kappa_nx)\) are algebraically
independent over \(\mathbb C(x)\). Suppose not. Choose a set of indices of
least size for which the derivatives of the corresponding functions are
dependent, and renumber it as \(\{1,\dots,n\}\). The derivatives of every
proper subfamily are independent. By Theorem~\ref{th:hyper}, \(n\ge2\). Clear
denominators in a relation \(R=0\) among derivatives through order \(\ell\).
Apply Lemma~\ref{dl:exit} to \(\Omega_m=\kappa_m^{-1}\Omega\). The relation
holds on \(\mathcal D\) by the identity theorem.

\emph{One domain missed.} Suppose \(\mathsf S=\{m\}\). Write
\(R=\sum_\beta R_\beta\,(\spjet_\ell[g(\kappa_mx)])^\beta\), where the
\(R_\beta\) are polynomials over \(\mathbb C[x]\) in the jets of the other
functions, and some \(R_\beta\) is nonzero. By minimality this \(R_\beta\) is
a nonzero germ at \(0\). It is holomorphic on the component of
\(\bigcap_{m'\ne m}\Omega_{m'}\) that contains the connected set
\(\mathcal D\cup\Delta_\zeta\). So it is not identically zero on
\(\Delta_\zeta\). By Lemma~\ref{dl:exit}, the component of
\(\Delta_\zeta\cap\Omega_m\) that contains \(\Gamma(t)\) for \(t\) near \(1\)
lies in \(\mathcal D\), where the relation holds. Substitute
\(x=\kappa_m^{-1}w\). The jet of \(g(\kappa_mx)\) becomes the jet of \(g(w)\)
multiplied by the invertible diagonal matrix with entries \(\kappa_m^j\). The
domain \(\Omega_m\) becomes \(\Omega\). We obtain a polynomial as in
Lemma~\ref{dl:noeq}, at the boundary point \(\kappa_m\zeta\) with the disk
\(\kappa_m\Delta_\zeta\) and the path \(\kappa_m\Gamma\), which vanishes on
the component reached by the path. This contradicts Lemma~\ref{dl:noeq}.

\emph{Two domains missed.} Suppose \(\mathsf S\) contains two indices
\(m_1\ne m_2\). Substitute \(x=\kappa_{m_1}^{-1}x'\). This multiplies all
domains by \(\kappa_{m_1}\) and preserves the conclusions of
Lemma~\ref{dl:exit}. Then \(\Omega_{m_1}=\Omega\) and
\(\Omega_{m_2}=\kappa^{-1}\Omega\) with \(\kappa=\kappa_{m_2}/\kappa_{m_1}\ne
\pm1\). We keep the notation \(\mathcal D,\zeta,\Gamma,\Delta_\zeta\) for the
rescaled objects. Thus \(\zeta\notin\Omega\), \(\kappa\zeta\notin\Omega\),
\(\mathcal D\subset\Omega\cap\kappa^{-1}\Omega\), and a path in
\(\Delta_\zeta\) that starts in \(\mathcal D\) and stays in \(\Omega\) or in
\(\kappa^{-1}\Omega\) stays in \(\mathcal D\). The point \(\zeta\) is not
real, by \eqref{sp:axes}. We shrink \(\Delta_\zeta\) into the open half-plane
\(\mathbb H_\zeta\) that contains \(\zeta\). We derive a contradiction in four
steps. This part of the proof uses no relation.

\emph{Step 1: a periodic branch.} Apply Lemma~\ref{dl:access} to \(\Gamma\),
with the notation of that lemma. Put \(\upsilon=\mathrm{id}\) if
\(\mathbb H_0=\mathbb H_\zeta\), and \(\upsilon=\tilde u\) otherwise. Then
\(\upsilon\) maps \(\mathbb H_\zeta\) into \(\mathbb H_0\), and
\(\phi_n\circ\upsilon\) is univalent on \(\mathbb H_\zeta\). Its values are
nonreal, because \(G^{\circ n}\) maps them to the nonreal values of
\(\upsilon\). Since \(\phi_n\circ\upsilon\to\zeta\) locally uniformly, its
image lies in \(\mathbb H_\zeta\) for large \(n\). Fix a closed disk
\(B_\zeta\subset\Delta_\zeta\) about \(\zeta\).

Fix \(T<1\) with \(\Gamma([T,1))\) in the interior of \(B_\zeta\). Let
\(B'\subset B_*\) be a closed disk about \(y_*\) containing \(y_n\) for all
large \(n\). Choose \(b_0\in B'\cap\mathbb H_0\) and a compact path in
\(\mathbb H_0\cap\Omega\) from \(b_0\) to \(\upsilon(\Gamma(T))\). The closure
of \(\upsilon(\Gamma([T,1)))\) is compact in \(\mathbb H_0\). Let \(K_2\) be the
union of \(B'\), this path and this closure. It is compact in
\(B_*\cup\mathbb H_0\). Fix \(n\) so large that \(t_n\ge T\), \(y_n\in B'\),
\(\phi_n(K_2)\) lies in the interior of \(B_\zeta\), and
\(\phi_n\circ\upsilon\) maps \(B_\zeta\) into its interior with derivative of
modulus at most \(1/2\) there. Put \(\mathcal Y=\phi_n\circ\upsilon\). It is a
composition of \(n_\star\in\{n,n+1\}\) inverse steps. Its fixed point
\(\xi_0\in B_\zeta\) has a multiplier \(\mathbf m_1\) with
\(0<|\mathbf m_1|\le1/2\). So Lemma~\ref{dl:expand} applies on
\(\mathbb H_\zeta\).

Put \(x_0=\Gamma(t_n)\). Follow the segment from \(y_n\) to \(b_0\), the path
to \(\upsilon(\Gamma(T))\), and \(\upsilon\circ\Gamma\) on \([T,t_n]\). This
is a path in \(K_2\cap\Omega\) from \(y_n\) to \(\upsilon(x_0)\). By
\eqref{dl:pull} its image under \(\phi_n\) is a path \(\Gamma_0\) in
\(B_\zeta\cap\Omega\) from \(x_0\) to \(\mathcal Y(x_0)\). It starts in
\(\mathcal D\), so it lies in \(\mathcal D\) by Lemma~\ref{dl:exit}. The paths
\(\mathcal Y^{\circ j}\circ\Gamma_0\) lie in \(B_\zeta\cap\Omega\), and each
starts at the end of the previous one. By induction they all lie in
\(\mathcal D\). Their concatenation \(\Gamma_1\) tends to \(\xi_0\). So
\(\xi_0\in\partial\mathcal D\cap\Delta_\zeta\), since \(\xi_0\notin\Omega\).
By Lemma~\ref{dl:exit}, \(\kappa\xi_0\notin\Omega\).

\emph{Step 2: charts from the second domain.} The path \(\kappa\Gamma_1\) lies
in \(\Omega\) and tends to \(\kappa\xi_0\in\partial\Omega\). Apply
Lemma~\ref{dl:access} to it. Write \(N_i\) for its indices,
\(\check t_i\), \(\check y_i\to\check y_*\), \(\check B_*\) and
\(\check{\mathbb H}_0\) for its other data, and \(\check\phi_i\) for its maps.
The point \(\kappa^{-1}\check\phi_i(\check y_i)=\Gamma_1(\check t_i)\) lies on
some \(\mathcal Y^{\circ j_i}\circ\Gamma_0\). Write it as
\(\mathcal Y^{\circ j_i}(x_i)\) with \(x_i\) on \(\Gamma_0\). Then
\(j_i\to\infty\). We pass to a subsequence along which \(N_i\) and \(j_i\)
increase strictly and \(x_i\to x_\infty\in\Gamma_0\).

Let \(x_\natural\) be \(x_\star\) if \(\check{\mathbb H}_0=\mathbb H_+\) and
\(\bar x_\star\) otherwise. Fix a closed disk \(U\subset\check{\mathbb H}_0\)
about \(x_\natural\), and let \(b_*\) be the point of
Lemma~\ref{dl:discrete}, conjugated in the second case. Fix a connected open
set \(Y\) with compact closure in \(\check B_*\cup\check{\mathbb H}_0\) that
contains \(\check y_*\), a neighborhood of \(U\), and a compact path in
\(\Omega\) from \(\check y_*\) to \(b_*\). Put
\(\check x_i=\kappa^{-1}\check\phi_i\). For large \(i\) it maps \(Y\) into
\(B_\zeta\). Put
\[
 \mathsf F_i=\mathbf m_1^{-j_i}\,\mathcal Z_1\circ\check x_i
\]
on \(Y\). These maps are univalent, and
\(\mathsf F_i(\check y_i)=\mathcal Z_1(x_i)\to\mathcal Z_1(x_\infty)\).

We show that \(|\mathsf F_i'(\check y_i)|\) is bounded above and below by
positive constants. Since \(\mathcal Z_1'\to1\) at \(\xi_0\), it suffices to
show that \(|\check\phi_i'(\check y_i)|\) is comparable to
\(|\mathbf m_1|^{j_i}\). Let \(\rho_i\) be the distance from
\(\check\phi_i(\check y_i)=\kappa\mathcal Y^{\circ j_i}(x_i)\) to
\(\partial\Omega\). Fix a disk about \(\check y_*\) with closure in
\(\check B_*\), and let \(r>0\) be half its radius. On it \(\check\phi_i\) is
univalent with values in \(\Omega\), by \eqref{dl:pull}. The Koebe quarter
theorem on the disk of radius \(r\) about \(\check y_i\) gives
\(|\check\phi_i'(\check y_i)|\le4\rho_i/r\). In the other direction,
\(G^{\circ N_i}\) is a holomorphic self-map of \(\Omega\) that sends
\(\check\phi_i(\check y_i)\) to \(\check y_i\), with derivative
\(1/\check\phi_i'(\check y_i)\). Let \(\varrho_\Omega\) be the density of the
hyperbolic metric of \(\Omega\). By the Schwarz--Pick lemma,
\(\varrho_\Omega(\check y_i)\le\varrho_\Omega(\check\phi_i(\check y_i))\,
|\check\phi_i'(\check y_i)|\). On a simply connected proper domain,
\(\varrho_\Omega\) times the distance to the boundary lies between two
positive constants, by the Koebe theorem. Since \(\check y_i\to\check y_*\in
\Omega\), we get \(|\check\phi_i'(\check y_i)|\ge c\rho_i\) with \(c>0\).

It remains to compare \(\rho_i\) with \(|\mathbf m_1|^{j_i}\). Since
\(\kappa\xi_0\notin\Omega\) and \(\mathcal Y^{\circ j}(x)=\mathcal
Z_1^{-1}(\mathbf m_1^j\mathcal Z_1(x))\) with \(\mathcal Z_1(\Gamma_0)\)
compact, \(\rho_i\le|\kappa||\mathcal Y^{\circ j_i}(x_i)-\xi_0|\le
C|\mathbf m_1|^{j_i}\). For the lower bound, \(\mathcal Z_1(\Gamma_0)\) has a
neighborhood of some radius \(r_0\) in the open set \(\mathcal
Z_1(\mathbb H_\zeta\cap\Omega)\). Multiplying by \(\mathbf m_1^j\), the disk of
radius \(|\mathbf m_1|^jr_0\) about \(\mathbf m_1^j\mathcal Z_1(x)\) lies in
\(\mathcal Z_1(\mathcal Y^{\circ j}(\mathbb H_\zeta\cap\Omega))\subset
\mathcal Z_1(\mathbb H_\zeta\cap\Omega)\). For large \(j\) these disks lie
near \(0\), where \(\mathcal Z_1^{-1}\) is univalent with derivative close to
\(1\). So \(\Omega\cap B_\zeta\) contains a disk of radius
\(c'|\mathbf m_1|^j\) about \(\mathcal Y^{\circ j}(x)\), with \(c'>0\). This
disk meets \(\mathcal D\), so it lies in \(\mathcal D\subset\kappa^{-1}\Omega\)
by Lemma~\ref{dl:exit}. Hence \(\rho_i\ge|\kappa|c'|\mathbf m_1|^{j_i}\).

By the Koebe distortion theorem on chains of disks in \(Y\), the maps
\(\mathsf F_i\) are uniformly bounded on compact subsets of \(Y\). By Montel's
theorem a subsequence converges locally uniformly on \(Y\) to a function
\(\mathsf F\) with \(\mathsf F'(\check y_*)\ne0\). By Hurwitz's theorem
\(\mathsf F\) is univalent. We pass to this subsequence.

\emph{Step 3: two charts coincide.} Put
\(\mathsf A_i=\mathsf F_{i+1}^{-1}\circ\mathsf F_i\). For large \(i\) these
maps are defined and univalent on a fixed neighborhood of \(U\), and they tend
to the identity there. We check the hypothesis of Lemma~\ref{dl:discrete},
conjugated if \(\check{\mathbb H}_0=\mathbb H_-\). For late indices and
\(y\in Y\), the point \(\check x_i(y)\) lies in \(B_\zeta\), and
\begin{equation}\label{dl:twotests}
 \check x_i(y)\in\Omega\iff\mathsf F_i(y)\in\widehat\Omega_{\mathcal Y},
 \qquad
 \kappa\check x_i(y)\in\Omega\iff y\in\Omega .
\end{equation}
The first equivalence is \eqref{dl:member}. The second holds because
\(\check\phi_i\) is a composition of inverse steps. The fixed path from
\(\check y_*\) to \(b_*\), preceded by the segment from \(\check y_i\), lies in
\(\Omega\). By \eqref{dl:twotests} its image under \(\check x_i\) lies in
\(\kappa^{-1}\Omega\cap B_\zeta\). It starts at
\(\mathcal Y^{\circ j_i}(x_i)\in\mathcal D\), so it lies in \(\mathcal D\) by
Lemma~\ref{dl:exit}. Thus \(\check x_i(b_*)\in\mathcal D\). In the same way
\(\check x_{i+1}(\mathsf A_i(b_*))\in\mathcal D\), using also the short
segment from \(b_*\) to \(\mathsf A_i(b_*)\) in \(\Omega\).

Now let \(\gamma\) be a path in \(U\) starting at \(b_*\), and suppose
\(\gamma\subset\Omega\). By \eqref{dl:twotests},
\(\check x_i\circ\gamma\) lies in \(\kappa^{-1}\Omega\cap B_\zeta\) and starts
in \(\mathcal D\). By Lemma~\ref{dl:exit} it lies in \(\mathcal D\subset
\Omega\). So \(\mathsf F_i\circ\gamma=\mathsf F_{i+1}\circ\mathsf A_i\circ
\gamma\) lies in \(\widehat\Omega_{\mathcal Y}\). By \eqref{dl:twotests},
\(\check x_{i+1}\circ\mathsf A_i\circ\gamma\) lies in \(\Omega\cap B_\zeta\),
and it starts in \(\mathcal D\). By Lemma~\ref{dl:exit} it lies in
\(\mathcal D\subset\kappa^{-1}\Omega\). By \eqref{dl:twotests} again,
\(\mathsf A_i\circ\gamma\subset\Omega\). The converse follows by reversing
these steps. Lemma~\ref{dl:discrete} gives \(\mathsf A_i=\mathrm{id}\) for some
\(i\). Then \(\mathsf F_i=\mathsf F_{i+1}\) on \(U\), and on \(Y\) by the
identity theorem.

\emph{Step 4: a forward identity.} Injectivity of \(\mathcal Z_1\) gives
\(\check x_{i+1}=\mathcal Y^{\circ(j_{i+1}-j_i)}\circ\check x_i\) on \(Y\).
Put \(\mathsf n_1=n_\star(j_{i+1}-j_i)\ge1\) and \(\mathsf n_2=N_{i+1}-N_i\ge1\).
Then \(G^{\circ\mathsf n_1}\circ\check x_{i+1}=\check x_i\), and
\(G^{\circ N_i}(\kappa\check x_i(y))=y=G^{\circ N_{i+1}}(\kappa
\check x_{i+1}(y))\). Hence
\begin{equation}\label{dl:forward}
 G^{\circ N_i}\bigl(\kappa G^{\circ\mathsf n_1}(x)\bigr)=
 G^{\circ N_{i+1}}(\kappa x)
\end{equation}
on the open set \(\check x_{i+1}(Y)\), which contains the point
\(\check x_{i+1}(b_*)\in\mathcal D\).

Let \(\mathcal D_\kappa\) be the component of \(\Omega\cap\kappa^{-1}\Omega\)
that contains \(0\). It contains \(\mathcal D\). We claim that
\(\kappa G^{\circ\mathsf n_1}(x)\in\Omega\) for all \(x\in\mathcal D_\kappa\).
Follow a path in \(\mathcal D_\kappa\) from \(\check x_{i+1}(b_*)\), and
suppose it reaches a first point where \(\kappa G^{\circ\mathsf n_1}(x)\)
leaves \(\Omega\). Before that point \eqref{dl:forward} holds by
continuation, and its right side stays in a compact subset of \(\Omega\). By
the argument in the proof of Lemma~\ref{dl:access}, applied \(N_i\) times, a
connected subset of \(\Omega\) whose image under \(G^{\circ N_i}\) lies in a
compact subset of \(\Omega\) has compact closure in \(\Omega\). So the limit
point lies in \(\Omega\), a contradiction. Hence \eqref{dl:forward} holds on
\(\mathcal D_\kappa\), and \(G^{\circ\mathsf n_1}(\mathcal D_\kappa)\) is a
connected subset of \(\Omega\cap\kappa^{-1}\Omega\) that meets
\(\mathcal D\). So \(G^{\circ\mathsf n_1}(\mathcal D_\kappa)\subset
\mathcal D_\kappa\). Applying \(g\) to \eqref{dl:forward} and using
\(g\circ G=qg\) on \(\Omega\) gives
\begin{equation}\label{dl:gforward}
 g\bigl(\kappa G^{\circ\mathsf n_1}(x)\bigr)=q^{\mathsf n_2}g(\kappa x)
 \qquad(x\in\mathcal D_\kappa).
\end{equation}

The fixed point \(\sqrt\psi\) lies in \(\mathcal D_\kappa\). Indeed join
\(0\) to \(G^{\circ\mathsf n_1}(0)\) by a compact path in \(\mathcal
D_\kappa\), and concatenate its images under the iterates of
\(G^{\circ\mathsf n_1}\). This path lies in \(\mathcal D_\kappa\) and tends to
\(\sqrt\psi\). Its image under multiplication by \(\kappa\) is a connected
subset of \(\Omega\) whose image under \(g\) is bounded, by
\eqref{dl:gforward}. It lies in one component of the preimage under \(g\) of
a disk whose interior contains the closure of that bounded image, and \(g\) is proper on that component. So it has compact closure in \(\Omega\), and
\(\kappa\sqrt\psi\in\Omega\). Thus \(\sqrt\psi\) lies in the open set
\(\Omega\cap\kappa^{-1}\Omega\) and is a limit of points of
\(\mathcal D_\kappa\), so it lies in \(\mathcal D_\kappa\).

Near \(\sqrt\psi\) the function \(g\) is a coordinate, since
\(g(\sqrt\psi)=0\) and \(g'(\sqrt\psi)\ne0\), and \(g\circ G=qg\). Write
\(g(\kappa x)=\sum_{t\ge0}c_tg(x)^t\) near \(\sqrt\psi\). By
\eqref{dl:gforward}, \(c_tq^{\mathsf n_1t}=q^{\mathsf n_2}c_t\) for every
\(t\). Since \(0<|q|<1\), a nonzero \(c_t\) requires \(\mathsf n_1t=
\mathsf n_2\). Not all \(c_t\) vanish. So \(g(\kappa x)=c_{m_0}g(x)^{m_0}\)
near \(\sqrt\psi\), with \(m_0=\mathsf n_2/\mathsf n_1\ge1\). The identity
continues to \(\mathcal D_\kappa\), hence holds near \(0\). This is a nonzero
algebraic relation between \(g(x)\) and \(g(\kappa x)\) over \(\mathbb C(x)\),
contrary to Lemma~\ref{dl:pair}.

So \(\mathsf S\) has exactly one element, and this case was excluded. Hence
the derivatives of \(g(\kappa_1x),\dots,g(\kappa_nx)\) are algebraically
independent over \(\mathbb C(x)\). The transcendence degree follows.
\end{proof}

\subsection{The variation}\label{dl:variation}

We now prove part (b) of Theorem~\ref{th:dilation}. Recall the function \(W\)
and the constant \(b\) of Section~\ref{sp:moving}, the variation
\(v(x)=\dot f(x^2)=W-b(xg'-g)\), and the meromorphic function
\(\Psi=-W/g'\) on \(\Omega\) of Section~\ref{sp:inverse}. The proof of
Lemma~\ref{dl:pair} needs an analogue of Lemma~\ref{dl:noeq} for the jets of
\(g\) and \(\Psi\) together (Lemma~\ref{dl:noeqvar} below). The inverse branches of
\(G\) act on the pairs \((y,\Psi(y))\) by affine maps, so the words of
Section~\ref{dl:words} act as well. A common invariant graph of these maps
would prevent their jets from filling the jet space. The expanding eigenvalue
excludes such a graph.

Let \(\mathcal I\) be an inverse step. At \(x=\mathcal I(y)\in\Omega\),
\eqref{sp:variation} gives \(W(y)+g'(y)W(q\mathcal I(y))=q\delta
W(\mathcal I(y))\). Differentiating \(g\circ G=qg\) gives
\(g'(\mathcal I(y))=g'(y)/(q\mathcal I'(y))\). Dividing, we obtain
\begin{equation}\label{dl:lift}
 \Psi(\mathcal I(y))=r\,\mathcal I'(y)\bigl(\Psi(y)-W(q\mathcal I(y))\bigr)
\end{equation}
meromorphically on the domain of \(\mathcal I\) intersected with
\(\Omega\). The term \(W(q\mathcal I(y))\) is holomorphic on the whole domain
of \(\mathcal I\), since \(q\Omega/a=\Omega\). So \(\mathcal I\) lifts to the
affine map \((y,\mathsf U)\mapsto(\mathcal I(y),r\mathcal I'(y)(\mathsf U-
W(q\mathcal I(y))))\). Compositions of inverse steps lift to the compositions
of the lifts. The linear coefficient of a composition of \(d\) steps is
\(r^d\) times its derivative.

We also need the value of \(W\) at \(0\).
\begin{equation}\label{dl:W0}
 W(0)\ne0 .
\end{equation}
Indeed write \(W(x)=W_0(x^2)\). Since \(W\) is even and holomorphic on
\(\Omega\supset\mathbb R\), the function \(W_0\) lies in the space
\(\mathcal X\) of Section~\ref{se:normal} if \(\Delta_0\) is thin enough. The
identity \(f'(\sigma)\sigma'=qf'\) gives \(2f(Qt)f'(\sigma(t))=
f'(t)/(qf'(Qt))\). With it, \eqref{sp:variation} at \(x^2=t\) becomes
\(\mathcal LW_0=\delta W_0\). By \eqref{eq:frozen},
\(T(W_0/f')=\delta W_0/f'\). By Proposition~\ref{pr:spectral} the eigenvalue
\(\delta\) of \(T\) is simple, with an eigenfunction positive on \([0,1]\). So
\(W_0/f'\) is a nonzero multiple of it, and \(W_0(0)\ne0\).

\smallskip
\noindent\emph{A normal form.} Define \(\mathsf w>1\) by
\(\mathbf m^{\mathsf w}=\mathbf mr^2\). Since \(0<\mathbf m<1\) and \(r<1\),
indeed \(\mathsf w>1\). On \(\mathbb H_+\) use the coordinates
\(w=\mathcal Z(y)\) and \(\mathsf u_1=\mathcal Z'(y)\mathsf U\). By
\eqref{dl:lift} the lift of \(\tilde u^{\circ2}\) reads
\((w,\mathsf u_1)\mapsto(\mathbf mw,\mathbf m^{\mathsf w}\mathsf u_1+
\mathsf D_2(w))\), with \(\mathsf D_2\) holomorphic on
\(\mathcal Z(\mathbb H_+)\). Write \(\mathsf D_2(w)=\sum_jd_jw^j\) near
\(0\). Put \(\mathsf H(w)=\sum_{j\ne\mathsf w}d_jw^j/(\mathbf m^j-
\mathbf m^{\mathsf w})\). It converges, since the denominators tend to
\(-\mathbf m^{\mathsf w}\ne0\). Let \(\mathsf e=d_{\mathsf w}
\mathbf m^{-\mathsf w}\) if \(\mathsf w\) is an integer, and
\(\mathsf e=0\) otherwise. When \(\mathsf e=0\), every expression containing \(\mathsf e w^{\mathsf w}\)
is read with that term omitted, and we use only \(h=0\) in
\(\widehat{\mathrm M}_{t,h}\), with the term \(hw^{\mathsf w}\) omitted. Then
\(\mathsf H(\mathbf mw)=\mathbf m^{\mathsf w}\mathsf H(w)+
\mathsf D_2(w)-\mathbf m^{\mathsf w}\mathsf ew^{\mathsf w}\). This
identity extends \(\mathsf H\) to \(\mathcal Z(\mathbb H_+)\), because
\(\mathbf m^n\mathcal Z(y)\to0\) for \(y\in\mathbb H_+\). In the coordinates
\[
 w=\mathcal Z(y),\qquad \mathsf u=\mathcal Z'(y)\,\mathsf U-
 \mathsf H(\mathcal Z(y)),
\]
the lift of \(\tilde u^{\circ2n}\) is \(\widehat{\mathrm M}_{t,h}\) with
\(t=\mathbf m^n\) and \(h=n\mathsf e\), where for \(t>0\) and \(h\in\mathbb C\)
\[
 \widehat{\mathrm M}_{t,h}(w,\mathsf u)=\bigl(tw,\
 t^{\mathsf w}(\mathsf u+hw^{\mathsf w})\bigr).
\]
The lift of \(-\tilde u\) is
\[
 \widehat{\mathsf b}(w,\mathsf u)=\bigl(\mathsf b(w),\
 r\mathsf b'(w)\mathsf u+\mathsf D(w)\bigr),
\]
with \(\mathsf D\) holomorphic on \(\mathcal Z(\mathbb H_+)\), including near
\(0\).

The map \(\tilde u^{\circ2}\) extends holomorphically from \(\mathbb H_+\)
across \(-\sqrt\psi\), with nonzero derivative and values in
\(\mathbb H_+\) (proof of Lemma~\ref{dl:Zext}). It extends in the same way
across \(0\), since \(\tilde u(0)\in(1,1/a^2)\) by \eqref{dl:twovalues}. Hence
\(\mathcal Z=\mathbf m^{-1}\mathcal Z\circ\tilde u^{\circ2}\) extends across
both points with nonzero derivative. At both points the arguments of \(W\) in
\eqref{dl:lift} for the two steps of \(\tilde u^{\circ2}\) lie on the axes,
hence in \(\Omega\) by \eqref{sp:axes}. So \(\mathsf D_2\circ\mathcal Z\)
extends across both points. Through the identity for \(\mathsf H\), so does
\(\mathsf H\circ\mathcal Z\).

\begin{lemma}\label{dl:nograph}
Suppose \(\mathsf e=0\). Let \(K\in\mathbb C\), with \(K=0\) unless
\(\mathsf w\) is an integer. Then the graph \(\mathsf u=Kw^{\mathsf w}\),
which is invariant under the lift of \(\tilde u^{\circ2}\), is not
invariant under \(\widehat{\mathsf b}\) near \(w=0\).
\end{lemma}

\begin{proof}
Suppose it is. Put
\(F(y)=(K\mathcal Z(y)^{\mathsf w}+\mathsf H(\mathcal Z(y)))/\mathcal Z'(y)\)
on \(\mathbb H_+\), omitting the first term in the numerator when \(K=0\). It is
holomorphic and extends holomorphically across \(-\sqrt\psi\) and \(0\). The
graph \(\mathsf U=F(y)\) is invariant under the lifts of \(\tilde u^{\circ2}\)
and, near \(x_\star\), of \(\mathcal I=-\tilde u\). By the identity theorem,
\(F(\mathcal I(y))=r\mathcal I'(y)(F(y)-W(q\mathcal I(y)))\) on all of
\(\mathbb H_+\). The map \(\mathcal I\) is holomorphic near \(\sqrt\psi\),
with \(\mathcal I(\sqrt\psi)=-\sqrt\psi\) and \(\mathcal I'(\sqrt\psi)\ne0\).
So the formula \(F(y)=F(\mathcal I(y))/(r\mathcal I'(y))+W(q\mathcal I(y))\)
extends \(F\) holomorphically to a neighborhood of \(\sqrt\psi\). The function
\(\Psi\) is holomorphic near \(\sqrt\psi\), since \(g'(\sqrt\psi)\ne0\). Both
\(F\) and \(\Psi\) satisfy \eqref{dl:lift} for \(\tilde u^{\circ2}\), which is
holomorphic near \(\sqrt\psi\) and fixes it. So \(F_1=F-\Psi\) satisfies
\(F_1(\tilde u^{\circ2}(y))=r^2(\tilde u^{\circ2})'(y)F_1(y)\) near \(\sqrt\psi\).
From \(g\circ\tilde u^{\circ2}=Q^{-1}g\) we get
\((\tilde u^{\circ2})'(\sqrt\psi)=1/Q\). If \(F_1\ne0\), its lowest term at
\(\sqrt\psi\), of degree \(j\ge0\), gives \(Q^{-j}=r^2/Q\). But
\(Q^{-j}\ge1\), while \(r^2/Q<1\) because \(\delta>1/a\)
(Proposition~\ref{pr:spectral}). So \(F_1=0\), and \(F=\Psi\) on the connected
set \(\Omega^+\). The function \(F\) is bounded near \(0\) on
\(\mathbb H_+\). But \(g'(x)=2xf'(x^2)\) has a simple zero at \(0\), since
\(f'(0)\ne0\). So \(\Psi=-W/g'\) is bounded near \(0\) only if \(W(0)=0\). This
contradicts \eqref{dl:W0}.
\end{proof}

\smallskip
\noindent\emph{Words in the affine maps.} Let \((w_0,\mathsf u_0)\) be germs
at a point \(z_0\) with \(w_0(z_0)\ne0\) and \(w_0'(z_0)\ne0\). For
\(\mathsf t=(\mathsf t_1,\dots,\mathsf t_k)\) with positive entries and
\(\mathsf h=(\mathsf h_1,\dots,\mathsf h_k)\in\mathbb C^k\), all
\(\mathsf h_i=0\) if \(\mathsf e=0\), put
\[
 \widehat\Phi_{\mathsf t,\mathsf h}=\widehat{\mathrm M}_{\mathsf t_k,\mathsf h_k}
 \circ\widehat{\mathsf b}\circ\widehat{\mathrm M}_{\mathsf t_{k-1},\mathsf h_{k-1}}
 \circ\cdots\circ\widehat{\mathsf b}\circ\widehat{\mathrm M}_{\mathsf t_1,\mathsf h_1},
\]
and let \((w_{\mathsf t},\mathsf u_{\mathsf t,\mathsf h})=\widehat\Phi_{\mathsf t,
\mathsf h}\circ(w_0,\mathsf u_0)\). Its first entry is
\(\Phi_{\mathsf t}\circ w_0\) in the notation of Section~\ref{dl:jets}. Call
the parameters admissible when \(\mathsf t\in(0,\epsilon_0)^k\), where
\(\epsilon_0>0\) is chosen independently of \(k\) so that every input of
\(\mathsf b\) at \(z_0\) lies in \(|w|<\rho/2\). The map
\[
 \widehat{\mathrm{Ev}}(\mathsf t,\mathsf h)=\bigl(\spjet_{\ell+1}w_{\mathsf t}(z_0),\
 \spjet_\ell\mathsf u_{\mathsf t,\mathsf h}(z_0),\
 \mathsf t_1\cdots\mathsf t_k\bigr)\in J^{\ell+1}\times J^\ell\times\mathbb C
\]
extends holomorphically to a connected complex neighborhood \(\mathcal A_k\)
of the admissible parameters, since \(t^{\mathsf w}\) is holomorphic near
positive \(t\). Rank means the rank of this extension.

\begin{lemma}\label{dl:affrank}
For every \(\ell\ge0\) there is \(k\) such that \(\widehat{\mathrm{Ev}}\) has
rank \(2\ell+4\) on a dense open subset of the admissible parameters.
\end{lemma}

\begin{proof}
The minors of the Jacobian are holomorphic on the connected set
\(\mathcal A_k\), whose real points form a set of uniqueness. So it suffices to
find one point of full rank in some \(\mathcal A_k\). Let \(r_*\) be the
largest rank over all \(k\) and all points of \(\mathcal A_k\). By uniqueness for the minors it is attained
at a point \(P^*\) with positive scales and real shear parameters, and the image of a neighborhood of \(P^*\) is a complex
submanifold \(\mathcal U\) of dimension \(r_*\). Changing the last scale
composes \(\widehat{\mathrm{Ev}}\) with an invertible map and does not change
the rank. So we may assume that the values of \(w\) at the jets in
\(\mathcal U\) lie in a disk \(D\) about \(0\) that
\(\widehat{\mathrm M}_{t,0}\circ\widehat{\mathsf b}\circ\widehat{\mathrm M}_{s,0}\)
maps into itself for all small \(s,t>0\).

\emph{Fields.} Consider holomorphic vector fields on \(D\times\mathbb C\) of
the form
\begin{equation}\label{dl:fieldform}
 V=X\,\partial_w+\bigl((X'+(\mathsf w-1)\mathsf c)\mathsf u+X^\flat\bigr)
 \partial_{\mathsf u},
\end{equation}
with \(X,X^\flat\) holomorphic on \(D\) and a constant \(\mathsf c\). Let
\(V^{[\ell]}\) be the prolongation of \(V\) to the jets: its value at the jet
of \((w(z),\mathsf u(z))\) is the jet of \(V\circ(w,\mathsf u)\), of orders
\(\ell+1\) and \(\ell\). Let \(\mathcal V=p\,\partial_p\) act on the last
coordinate, and put \(V^\natural=V^{[\ell]}+\mathsf c\,\mathcal V\). The
form \eqref{dl:fieldform} is preserved by pullback under maps
\((w,\mathsf u)\mapsto(F(w),kF'(w)\mathsf u+J(w))\) with a constant
\(k\ne0\), with the same \(\mathsf c\). Every \(\widehat{\mathrm M}_{t,h}\)
and \(\widehat{\mathsf b}\) has this shape. The bracket of two fields of the
form \eqref{dl:fieldform} has this form with \(\mathsf c=0\), and
\(V\mapsto V^\natural\) respects brackets. Call \(V\) a \emph{lift} of \(X\)
if \(\mathsf c=0\), and \emph{pure vertical} if \(X=0\) and
\(\mathsf c=0\).

\emph{Tangent fields.} An admissible suffix is a map
\(\widehat\omega=\widehat{\mathrm M}_{t',h'}\circ\widehat{\mathsf b}\circ
\widehat{\mathrm M}_{s_\iota,h_\iota}\circ\cdots\circ\widehat{\mathsf b}\circ
\widehat{\mathrm M}_{s_0,h_0}\), with \(\iota\ge0\), or
\(\widehat\omega=\widehat{\mathrm M}_{s_0,h_0}\), with small parameters near
positive reals, that maps \(D\) into itself. Appending \(\widehat\omega\) to a
word gives a word, since \(\widehat{\mathrm M}_{s,h}\circ
\widehat{\mathrm M}_{t,h''}=\widehat{\mathrm M}_{st,h+h''}\). The map
\((j,p)\mapsto(\spjet(\widehat\omega\circ j),\,a_\omega p)\), where
\(a_\omega\) is the product of the suffix scales, is a local biholomorphism.
It carries \(\mathcal U\) to an image patch of the longer words, of the
maximal rank \(r_*\). Varying the last scale of the
longer word in \(\log t'\) shows that \(\widehat E^\natural\) is tangent to
the new patch, where \(\widehat E=w\partial_w+\mathsf w\mathsf u\partial_
{\mathsf u}\), with \(\mathsf c=1\). Varying \(h'\) when \(\mathsf e\ne0\)
shows that \((w^{\mathsf w}\partial_{\mathsf u})^\natural\) is tangent to
it. Both fields are invariant under pullback by \(\widehat{\mathrm M}_{t,h}\).
Pulling back, \((\widehat\omega^*\widehat E)^\natural\) and
\((\widehat\omega^*w^{\mathsf w}\partial_{\mathsf u})^\natural\) are tangent
to \(\mathcal U\). Let \(\mathcal L_{\rm aff}\) be the set of fields \(V\) of the form
\eqref{dl:fieldform} such that \((\widehat\omega^*V)^\natural\) is tangent to
\(\mathcal U\) for every admissible suffix \(\widehat\omega\) and for the
identity. Then \(\mathcal L_{\rm aff}\) is a Lie algebra, closed under locally uniform
limits on \(D\) by Cauchy's estimates, and stable under pullback by admissible
suffixes. It contains \(\widehat E\), and \(w^{\mathsf w}\partial_{\mathsf u}\)
if \(\mathsf e\ne0\).

\emph{Weights.} For \(0<s<1\), the map \(\widehat{\mathrm M}_{s,0}\) is an
admissible suffix. For \(V\in\mathcal L_{\rm aff}\) with \(X=\sum x_jw^j\) and
\(X^\flat=\sum x^\flat_iw^i\),
\[
 \widehat{\mathrm M}_{s,0}^{\,*}V=\sum_jx_js^{j-1}\bigl(w^j\partial_w+jw^{j-1}
 \mathsf u\partial_{\mathsf u}\bigr)+\sum_ix^\flat_is^{i-\mathsf w}w^i
 \partial_{\mathsf u}+(\mathsf w-1)\mathsf c\,\mathsf u\partial_{\mathsf u}.
\]
The weights \(j-1\), \(i-\mathsf w\) and \(0\) form a discrete set bounded
below. Divide by the power of \(s\) of least weight present and let
\(s\to0^+\). The limit, the component of \(V\) of that weight, lies in
\(\mathcal L_{\rm aff}\). Subtracting it and repeating, every weight component of \(V\)
lies in \(\mathcal L_{\rm aff}\). A component of nonzero weight has \(\mathsf c=0\).

\emph{Lifts of all polynomials.} The base parts of the fields
\(\widehat\omega^*\widehat E\) are the fields \(\omega^*E_0\) of the proof of
Lemma~\ref{dl:rank}, for the base words \(\omega\). That proof shows two
things. For \(\widehat\omega=\widehat{\mathrm M}_{t',0}\circ\widehat{\mathsf b}
\circ\widehat{\mathrm M}_{s_0,0}\), the field \(\omega^*E_0\) has a nonzero
constant term. And some \(\omega^*E_0\) has a nonzero term of degree \(j\ge3\).
The parameters of our suffixes lie near the positive reals, but the fields
depend holomorphically on the parameters, so the argument there is unaffected.
Taking weight components, \(\mathcal L_{\rm aff}\) contains a lift \(L_0\) of \(1\) and
a lift of \(w^j\) with \(j\ge3\). A bracket of a lift of \(X_1\) with a lift
of \(X_2\) is a lift of \(X_1X_2'-X_2X_1'\). As in the proof of
Lemma~\ref{dl:rank}, brackets give a lift \(L_j\in\mathcal L_{\rm aff}\) of \(w^j\) for
every \(j\ge0\).

\emph{A pure vertical field.} We claim that \(\mathcal L_{\rm aff}\) contains a nonzero
pure vertical field. Suppose not. Then \(\mathsf e=0\), and a lift of a
given \(X\) in \(\mathcal L_{\rm aff}\) is unique, since the difference of two lifts is
pure vertical. So each \(L_j\) equals its component of weight \(j-1\). In
particular \(L_0=\partial_w+Kw^{\mathsf w-1}\partial_{\mathsf u}\), with
\(K=0\) unless \(\mathsf w\) is an integer. Replace \(\mathsf u\) by
\(\mathsf u-Kw^{\mathsf w}/\mathsf w\). This commutes with
\(\widehat{\mathrm M}_{s,0}\), preserves the form \eqref{dl:fieldform}, changes
only \(\mathsf D\) in \(\widehat{\mathsf b}\), and turns \(L_0\) into
\(\partial_w\). Now \(L_j=w^j\partial_w+jw^{j-1}\mathsf u\partial_{\mathsf u}
+K_jw^{j-1+\mathsf w}\partial_{\mathsf u}\). The bracket \([L_0,L_j]\) is a
lift of \(jw^{j-1}\), so it equals \(jL_{j-1}\). Its vertical term is
\(K_j(j-1+\mathsf w)w^{j-2+\mathsf w}\partial_{\mathsf u}\). By induction
\(K_{j-1}=0\), and then \(K_j=0\), since \(j-1+\mathsf w>0\). By Taylor
expansion, \(X\partial_w+X'\mathsf u\partial_{\mathsf u}\) lies in
\(\mathcal L_{\rm aff}\) for every \(X\) holomorphic on \(D\), and it is the only lift
of \(X\) in \(\mathcal L_{\rm aff}\).

For small \(s,t>0\), the admissible suffix \(\widehat{\mathrm M}_{t,0}\circ
\widehat{\mathsf b}\circ\widehat{\mathrm M}_{s,0}\) has the form
\((F(w),kF'(w)\mathsf u+J(w))\), with \(F(w)=t\mathsf b(sw)\),
\(k=r(st)^{\mathsf w-1}\) and \(J(w)=t^{\mathsf w}\mathsf D(sw)\). The
pullback of \(X\partial_w+X'\mathsf u\partial_{\mathsf u}\) lies in
\(\mathcal L_{\rm aff}\) and is a lift of \(X(F)/F'\). So it is the derivative lift of
\(X(F)/F'\), and its \(\partial_{\mathsf u}\) coefficient vanishes at
\(\mathsf u=0\). A direct computation gives this coefficient at
\(\mathsf u=0\) as \((X'(F)J-J'X(F)/F')/(kF')\). For \(X=1\) we get \(J'=0\),
and then \(X=w\) gives \(J=0\). So \(\mathsf D=0\) near \(0\), and
\(\widehat{\mathsf b}\) preserves the graph \(\mathsf u=0\). In the original
coordinate this is the graph \(\mathsf u=Kw^{\mathsf w}/\mathsf w\),
contrary to Lemma~\ref{dl:nograph}. This proves the claim.

\emph{Full rank.} A nonzero pure vertical field in \(\mathcal L_{\rm aff}\) has a
nonzero weight component \(w^i\partial_{\mathsf u}\) in \(\mathcal L_{\rm aff}\). Since
\([L_0,w^i\partial_{\mathsf u}]=iw^{i-1}\partial_{\mathsf u}\), the field
\(\partial_{\mathsf u}\) lies in \(\mathcal L_{\rm aff}\). Since
\([L_{j+1},\partial_{\mathsf u}]=-(j+1)w^j\partial_{\mathsf u}\), so does
\(w^j\partial_{\mathsf u}\) for every \(j\ge0\). The jets in \(\mathcal U\)
have \(w'(z_0)\ne0\), since \(\mathsf b\) is univalent and all scales are
nonzero. The prolongations of the \(w^j\partial_{\mathsf u}\) are
\((0,\spjet_\ell(w^j))\), and they span \(\{0\}\times J^\ell\) by
triangularity. The first components of the prolongations of the \(L_j\) are
\(\spjet_{\ell+1}(w^j)\), and they span \(J^{\ell+1}\). Finally
\(\widehat E^\natural\) has the component \(\mathcal V\). So the tangent space
of \(\mathcal U\) is everything, and \(r_*=2\ell+4\).
\end{proof}

\begin{lemma}\label{dl:noeqvar}
Let \(\zeta\), \(\Gamma\), \(V_0\) and \(\Omega_\Gamma\) be as in
Lemma~\ref{dl:noeq}. Let \(P(w;Y_0,\dots,Y_{\ell+1},Z_0,\dots,Z_\ell)\) be a
polynomial in the \(Y_i\) and \(Z_i\) with coefficients holomorphic on
\(V_0\), not all identically zero. Then the meromorphic function
\(P(w;\spjet_{\ell+1}g(w),\spjet_\ell\Psi(w))\) does not vanish identically on
\(\Omega_\Gamma\).
\end{lemma}

\begin{proof}
Suppose it does. Apply Lemma~\ref{dl:access} to \(\Gamma\). The functions \(g\) and \(W\) are real on the real axis. As
in the proof of Lemma~\ref{dl:noeq} we may assume \(\mathbb H_0=\mathbb H_+\).

\emph{The start and the words.} Choose \(y_0\in\Omega^+\) with
\(g'(y_0)\ne0\). Then \(\mathcal Z(y_0)\ne0\), since \(x_\star\notin\Omega\).
Put \(z_0=g(y_0)\), and let \(\mathsf y\) be the local inverse of \(g\) with
\(\mathsf y(z_0)=y_0\), univalent on a closed disk \(\Delta\) about \(z_0\) with
values in \(\Omega^+\) where \(g'\ne0\). The start
\(w_0=\mathcal Z\circ\mathsf y\),
\(\mathsf u_0=(\mathcal Z'\circ\mathsf y)(\Psi\circ\mathsf y)-
\mathsf H\circ\mathcal Z\circ\mathsf y\) is holomorphic on \(\Delta\), with
\(w_0(z_0)\ne0\) and \(w_0'(z_0)\ne0\). Fix \(k\) by Lemma~\ref{dl:affrank}
for this start at \(z_0\). For integers \(n_1,\dots,n_k\ge0\) put
\[
 x(z)=\tilde u^{\circ2n_k}\circ(-\tilde u)\circ\tilde u^{\circ2n_{k-1}}\circ
 \cdots\circ(-\tilde u)\circ\tilde u^{\circ2n_1}(\mathsf y(z)),
\]
with \(k-1\) factors \(-\tilde u\), and \(N=n_1+\dots+n_k\). By
\eqref{dl:step}, \(x(z)\in\Omega^+\) and \(g(x(z))=q^{-(k-1)}Q^{-N}z\). The
proof of Lemma~\ref{dl:connected}, started from the compact connected set
\(\mathsf y(\Delta)\) in place of \(A_0\), gives a connected set
\(\mathcal C\subset\Omega^+\) with closure compact in \(\mathbb H_+\),
containing a given \(b_0\in B_*\cap\mathbb H_+\) and all \(x(z)\) with
\(z\in\Delta\). By the normal form, \((\mathcal Z(x),\mathcal Z'(x)\Psi(x)-
\mathsf H(\mathcal Z(x)))\) is the image of \((w_0,\mathsf u_0)\) under the
lift of the word, which is \(\widehat\Phi_{\mathsf t,\mathsf h}\) with
\(\mathsf t_i=\mathbf m^{n_i}\) and \(\mathsf h_i=n_i\mathsf e\).

\emph{Transport.} Choose \(B'\), \(K_1\), \(n\) and \(N_1\) as in the proof of
Lemma~\ref{dl:noeq}. The map \(\phi_n\) is a composition of \(n\) inverse
steps. By \eqref{dl:pull} and \eqref{dl:lift},
\[
 g(\phi_n(y))=q^{-n}g(y),\qquad
 \Psi(\phi_n(y))=r^n\phi_n'(y)\Psi(y)+D_n(y),
\]
with \(D_n\) holomorphic on \(B_*\cup\mathbb H_+\). Differentiating with the
operator \((\phi_n')^{-1}d/dy\), we obtain a polynomial
\(P_1(y;Y,Z)\) with coefficients holomorphic near \(K_1\), which contains
\(x_\star\). It vanishes at \((y;\spjet_{\ell+1}g(y),\spjet_\ell\Psi(y))\) on
\(N_1\supset\mathcal C\). The substitution is triangular in the \(Y_i\), with
diagonal entries \(q^{-n}\phi_n'^{-i}\), and in the \(Z_i\), with diagonal
entries \(r^n\phi_n'^{1-i}\). A coefficient of \(P\) that is not identically
zero stays nonzero as a germ at \(x_\star\) after composition with the open map
\(\phi_n\). So \(P_1\) is a nonzero polynomial over the holomorphic germs at
\(x_\star\), and some coefficient of \(P_1\) is nonzero as a germ at
\(x_\star\).

\emph{Output jets.} At a word value put \(\mathsf v=Q^N\) and
\(\mathsf U(z)=\Psi(x(z))\). Substitute \(y=x(z)\),
\(g^{(i)}(x(z))=((x')^{-1}d/dz)^i(q^{-(k-1)}\mathsf v^{-1}z)\) and
\(\Psi^{(i)}(x(z))=((x')^{-1}d/dz)^i\mathsf U(z)\) into \(P_1\), and clear
powers of \(x'\) and \(\mathsf v\). Then express \(x\) and \(\mathsf U\) through
the output coordinates \(w_{\mathrm{out}}=\mathcal Z(x)\) and
\(\mathsf u_{\mathrm{out}}=\mathcal Z'(x)\mathsf U-\mathsf H(\mathcal Z(x))\).
We obtain
\[
 \mathcal H\bigl(z,\mathsf v;\spjet_{\ell+1}w_{\mathrm{out}}(z),
 \spjet_\ell\mathsf u_{\mathrm{out}}(z)\bigr)=0
\]
for all words with every \(n_i\) sufficiently large. Here \(\mathcal H(z,\mathsf v;\mathbf W,\mathbf U)\) is
polynomial in \(z\), \(\mathsf v\) and \(\mathbf U\), with coefficients
holomorphic for \(\mathbf W\) in a polydisk \(\mathcal P\) about \(0\). It is
not identically zero. Indeed, for fixed \(\mathsf v\ne0\), the map from
\(z\) and the jets of \(x\) and \(\mathsf U\) to \(x(z)\) and the jets of
\(g\) and \(\Psi\) at \(x(z)\) is invertible where \(x'\ne0\). The value of
\(g\) recovers \(z\), and the higher jets follow triangularly. So some Taylor
coefficient of \(\mathcal H\) in \((\mathsf v,\mathbf W,\mathbf U)\) at the
origin is a nonzero polynomial in \(z\).

\emph{Choice of the point.} For \(z\) in a smaller disk
\(\Delta'\subset\Delta\) about \(z_0\), the jets at \(z\) of
\(\widehat\Phi_{\mathsf t,\mathsf h}\circ(w_0,\mathsf u_0)\) are holomorphic
in independent variables \(\mathsf t_i\), \(\mathsf T_i\) and
\(\mathsf V_i\), where \(\widehat{\mathrm M}_{\mathsf t_i,\mathsf h_i}\) is
written as \((w,\mathsf u)\mapsto(\mathsf t_iw,\mathsf T_i\mathsf u+
\mathsf V_iw^{\mathsf w})\), for \(|\mathsf t_i|,|\mathsf T_i|,
|\mathsf V_i|<\epsilon_1\). The variables \(\mathsf V_i\) are omitted if
\(\mathsf e=0\). For such values the \(\mathbf W\)-jets lie in
\(\mathcal P\). By Lemma~\ref{dl:affrank} there is a point \(\mathsf t^*\in
(0,\epsilon_1/2)^k\), with some small \(\mathsf h^*\), at which
\(\widehat{\mathrm{Ev}}\) has full rank at \(z_0\). Full rank persists at
\((\mathsf t^*,\mathsf h^*)\) for the start re-centered at points \(z_1\) near
\(z_0\). Choose such a \(z_1\in\Delta'\) outside the zeros of the nonzero
coefficient above. Then \(\mathcal H(z_1,\cdot\,;\cdot)\) is not identically
zero.

\emph{Interpolation.} Let \(\mathcal F(\mathsf t,\mathsf T,\mathsf V,
\mathsf v)\) be \(\mathcal H\) at \(z_1\), evaluated at the output jets at
\(z_1\) in these variables. Expand
\(\mathcal F=\sum_\iota A_\iota\prod_i\bigl(\mathsf t_i^{a_i}
\mathsf T_i^{b_i}\mathsf V_i^{c_i}\bigr)\mathsf v^j\) over the indices
\(\iota=(\mathbf a,\mathbf b,\mathbf c,j)\), absolutely convergent
on a polydisk of radius \(\rho_0>0\). At the word values
\(\mathsf t_i=\mathbf m^{n_i}\), \(\mathsf T_i=\mathbf m^{\mathsf wn_i}\),
\(\mathsf V_i=\mathsf en_i\mathbf m^{\mathsf wn_i}\) and
\(\mathsf v=Q^N\), the function vanishes for all large \(n_i\). Put
\(\mathsf q=\log Q/\log\mathbf m>0\). The monomial of index \(\iota\) takes
the value \(A_\iota\,\mathsf e^{c_1+\dots+c_k}\prod_in_i^{c_i}
\mathbf m^{n_id_i}\), with
\[
 d_i=a_i+\mathsf w(b_i+c_i)+\mathsf qj .
\]
We claim that for each fixed weight vector \(\mathbf d\) and each fixed
shear-degree vector \(\mathbf c\), the sum of the \(A_\iota\) over the
indices \(\iota\) with those two vectors vanishes. Fix the indices
\(n_2,\dots,n_k\), large.
Group the sum by the value of \(d_1\) and the power \(c_1\le d_1/\mathsf w\)
of \(n_1\). The coefficients \(S_{d_1,c_1}\) are absolutely convergent sums
over the other indices. The values of \(d_1\) lie in the discrete set
\(\mathbb N+\mathsf w\mathbb N+\mathsf q\mathbb N\). Let \(d_{\min}\) be the
least value with some \(S_{d_{\min},c_1}\ne0\), and \(d_{\rm next}\) the next
value. Choose \(\eta>0\) with \((1-2\eta)d_{\rm next}>d_{\min}\), and split
\(\mathbf m^{n_1d_1}\) into the factors \(\mathbf m^{(1-2\eta)n_1d_1}\) and
two factors \(\mathbf m^{\eta n_1d_1}\). For large \(n_1\), one factor
absorbs \((|\mathsf e|n_1)^{c_1}\), since \(d_1\ge\mathsf wc_1\). The other
is at most \(\rho_0^{a_1+b_1+c_1+j}\). The other coordinates stay inside the
polydisk. So the terms with \(d_1\ge d_{\rm next}\) contribute
\(O(\mathbf m^{(1-2\eta)n_1d_{\rm next}})=o(\mathbf m^{n_1d_{\min}})\). Dividing
by \(\mathbf m^{n_1d_{\min}}\), the polynomial
\(\sum_{c_1}S_{d_{\min},c_1}n_1^{c_1}\) tends to \(0\), so it vanishes. This
contradicts the choice of \(d_{\min}\). So all \(S_{d_1,c_1}\) vanish, for all
large \(n_2,\dots,n_k\). Each \(S_{d_1,c_1}\) has the same form in the
remaining indices, and induction on the number of indices proves the claim.

At \(\mathsf T_i=\mathsf t_i^{\mathsf w}\), \(\mathsf V_i=\mathsf
t_i^{\mathsf w}\mathsf h_i\) and \(\mathsf v=(\mathsf t_1\cdots\mathsf
t_k)^{\mathsf q}\), with small positive \(\mathsf t_i\), the monomial of
index \(\iota\) equals
\(\prod_i\mathsf t_i^{d_i}\mathsf h_i^{c_i}\). By the claim and absolute
convergence,
\[
 \mathcal H\bigl(z_1,(\mathsf t_1\cdots\mathsf t_k)^{\mathsf q};
 \spjet_{\ell+1}w_{\mathsf t}(z_1),\spjet_\ell\mathsf u_{\mathsf t,\mathsf h}
 (z_1)\bigr)=0
\]
for all small positive \(\mathsf t_i\) and small \(\mathsf h_i\). By
analyticity this holds on a complex neighborhood of
\((\mathsf t^*,\mathsf h^*)\). The map \(p\mapsto p^{\mathsf q}\) is
biholomorphic near \(p>0\), so the map from \((\mathsf t,\mathsf h)\) to the
output jets and \((\mathsf t_1\cdots\mathsf t_k)^{\mathsf q}\) has full rank
\(2\ell+4\) at \((\mathsf t^*,\mathsf h^*)\). Its image contains an open set.
So \(\mathcal H(z_1,\cdot\,;\cdot)\) vanishes on an open subset of its
connected domain, and hence identically. This is a contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:dilation}(b)]
Choose \(\kappa\) with \(\kappa^2=c\), so \(\kappa\ne0,\pm1\). Under
\(z=x^2\) the derivatives of \(\dot f(z)\) and \(\dot f(cz)\) become
triangular combinations of those of \(v(x)\) and \(v(\kappa x)\), as in the
case of \(f\). Suppose a nonzero relation over \(\mathbb C(x)\) holds among
the derivatives of \(v(x)\) and \(v(\kappa x)\) through order \(\ell\). The
function \(v\) is holomorphic on \(\Omega\), so \(v(\kappa x)\) is holomorphic
on \(\kappa^{-1}\Omega\). By Theorem~\ref{th:four}, \(\dot f\) is
hypertranscendental, and hence so is \(v(\kappa x)\). Follow the proof of
Lemma~\ref{dl:pair} with \(v\) in place of \(g\). It gives a boundary point
\(\zeta\) of \(\Omega\), a path \(\Gamma\), a disk \(V_0\) and a polynomial
\(P(w;Y)=\sum_\beta R_\beta(w;\spjet_\ell[v(\kappa w)])Y^\beta\) with
coefficients holomorphic on \(V_0\), not all identically zero, such that
\(P(w;\spjet_\ell v(w))\) vanishes on \(\Omega_\Gamma\).

Now \(v=-g'\Psi-b(wg'-g)\). The \(j\)th derivative of \(v\) equals
\(-g'\Psi^{(j)}\) plus a polynomial in \(w\), \(\spjet_{j+1}g\) and
\(\Psi,\dots,\Psi^{(j-1)}\). So the substitution of these expressions for the
\(Y_j\) is triangular in the variables for \(\Psi^{(j)}\), with diagonal
entries the variable for \(-g'\). It is injective on polynomial rings over the
holomorphic functions on \(V_0\). It turns \(P\) into a polynomial
\(\widetilde P(w;\spjet_{\ell+1}g,\spjet_\ell\Psi)\) as in
Lemma~\ref{dl:noeqvar}, with coefficients holomorphic on \(V_0\), not all
identically zero, which vanishes on \(\Omega_\Gamma\). This contradicts
Lemma~\ref{dl:noeqvar}. So the derivatives of \(v(x)\) and \(v(\kappa x)\) are
algebraically independent over \(\mathbb C(x)\), and the substitution
\(z=x^2\) gives part (b).
\end{proof}
\section{The inverse along algebraic curves}\label{cv:sec}

Theorem~\ref{th:four} evaluates \(h\) at the dilations \(q^jz\), which the
functional equation produces, and Theorem~\ref{th:dilation} evaluates \(f\) at
finitely many arbitrary dilations. In this section we prove Theorem~\ref{th:curves}, which
evaluates \(h\) along an arbitrary algebraic curve. A relation among the
outputs may now involve many coordinates at once, and no pair of outputs need
see it. Two things are needed. The analytic continuations of a single class of
inputs \(z,qz,\dots,q^Dz\) must produce a Zariski dense set of jets, and the
other classes must be moved out of the way without disturbing that class.

For the first we use the words of Section~\ref{dl:sec}, shifted by a power of
\(q\). Their jets satisfy the uniqueness test of Lemma~\ref{dl:jettest}, and
Lemma~\ref{dl:noeq} gives the independence of the iterated inverse branches
of \(G\) on a half-plane. For the second we use the square-root points
\(q^{-m}\) of \(h\) on the real axis. They act on the continuations, and an
input whose set of such points is minimal can be held fixed while the others
are moved. We use the notation of Section~\ref{dl:sec}.

\subsection{Inverse branches on half-planes}\label{cv:branches}

By \cite[Theorem~B]{Buff}, recalled in Section~\ref{dl:domain}, the critical
values of \(g\) are real, and over every bounded disk each component of the
preimage under \(g\) is proper. Consequently a local inverse of \(g\) at a
nonreal point continues to a single-valued function on the open half-plane
containing that point. At a real boundary point it has a holomorphic or
square-root extension, and over a compact real interval it ramifies at finitely
many points. The same holds for \(G\).

For a nonreal \(y\in\Omega\) the points \(\pm\tilde u(y)\) lie in \(\Omega\)
(Section~\ref{dl:words}). Since \(g\circ G=qg\) and \(G(\pm\tilde u(y))=y\),
\begin{equation}\label{cv:gstep}
 g(\pm\tilde u(y))=q^{-1}g(y)\qquad(y\in\Omega\setminus\mathbb R).
\end{equation}
Near \(y=0\) we have \(g(G(u(y)))=qg(u(y))=qy=g(u(qy))\). Both
\(G(u(y))\) and \(u(qy)\) are close to \(\sqrt\psi\), and
\(g'(\sqrt\psi)\ne0\). Hence \(G(u(y))=u(qy)\) near \(0\).
Applying \(\tilde u\) and replacing \(y\) by \(y/q\) gives
\begin{equation}\label{cv:ushift}
 \tilde u(u(y))=u(y/q),
\end{equation}
first near \(y=0\) and then on each half-plane by continuation.

\subsection{One class of inputs}\label{cv:oneclass}

We first transfer the jet test to words shifted by a power of \(q\).

\begin{lemma}\label{cv:shift}
Fix \(\ell\ge0\), an even integer \(D\ge0\), an odd \(k\ge k_0\) with \(k_0\)
from Lemma~\ref{dl:rank}, and \(z_0\in\mathbb H_+\). For a word \(x\) of
length \(k\) as in \eqref{dl:word}, put \(x_D(z)=x(q^Dz)\). Let
\(\mathcal H\) be holomorphic on a connected neighborhood of \(0\) in
\(J^\ell\). If \(\mathcal H\) vanishes at the jets
\(\spjet_\ell(\mathcal Z\circ x_D)(z_0)\) of all words of length \(k\) with
\(n_1,\dots,n_k\) sufficiently large, then \(\mathcal H=0\).
\end{lemma}

\begin{proof}
Since \(D\) is even, \(q^Dz_0\in\mathbb H_+\). The chain rule gives
\(\spjet_\ell(\mathcal Z\circ x_D)(z_0)=\Lambda\,\spjet_\ell(\mathcal Z\circ
x)(q^Dz_0)\), where \(\Lambda\) is the diagonal linear map with entries
\(1,q^D,\dots,q^{D\ell}\). So \(\mathcal H\circ\Lambda\) is holomorphic on a
connected neighborhood of \(0\) and vanishes at the jets at \(q^Dz_0\) of all
words of length \(k\) with large \(n_i\). By Lemma~\ref{dl:jettest} at the
point \(q^Dz_0\), \(\mathcal H\circ\Lambda=0\). Hence \(\mathcal H=0\).
\end{proof}

The next lemma concerns the iterated inverse branches of \(G\) on a
half-plane.

\begin{lemma}\label{cv:iterates}
For every \(D\ge1\) the derivatives of all orders of
\(\tilde u,\tilde u^{\circ2},\dots,\tilde u^{\circ D}\) are algebraically
independent over \(\mathbb C(x)\) as functions on \(\mathbb H_+\), and also on
\(\mathbb H_-\).
\end{lemma}

\begin{proof}
The two half-planes are exchanged by conjugation. We induct on \(D\), starting
from the empty list. Suppose there is a nonzero polynomial relation over
\(\mathbb C(x)\) among finitely many derivatives of
\(\tilde u,\dots,\tilde u^{\circ D}\) on \(\mathbb H_-\). Clear denominators.
Put \(v=\tilde u(x)\in\mathbb H_+\). Then \(x=G(v)\) and
\(\tilde u^{\circ i}(x)=\tilde u^{\circ(i-1)}(v)\). Rewriting derivatives in
\(x\) as derivatives in \(v\) is a birational change of jet coordinates. The
jets of \(\tilde u\) in \(x\) correspond to those of its inverse \(G\) in
\(v\), and the others follow by the chain rule. So the relation becomes a
nonzero polynomial relation, with constant coefficients, among \(v\),
derivatives of \(G\), and derivatives of
\(\tilde u,\dots,\tilde u^{\circ(D-1)}\) at \(v\). Collect it by the
derivatives of \(G\). By the induction hypothesis some coefficient is a
nonzero holomorphic function on \(\mathbb H_+\).

The relation holds on the open set \(\tilde u(\mathbb H_-)\), hence on the
connected set \(\mathbb H_+\cap(\Omega/a)=a^{-1}\Omega^+\). Write \(v=y/a\).
Since \(G(y/a)=g(y)\), we have \(G^{(i)}(y/a)=a^ig^{(i)}(y)\). We obtain a
polynomial \(P(y;Y_0,\dots,Y_\ell)\), with coefficients holomorphic on
\(\mathbb H_+\) and not all identically zero, such that
\(P(y;\spjet_\ell g(y))=0\) on \(\Omega^+\).

Take an open disk \(V_0\subset\mathbb H_+\) about \(x_\star\). Join a point
\(w\in\Omega^+\) to \(\tilde u^{\circ2}(w)\) by a compact path \(P_0\) in
\(\Omega^+\). The images of \(P_0\) under the iterates of
\(\tilde u^{\circ2}\) form a path \(\Gamma\) in \(\Omega^+\). It tends to
\(x_\star\in\partial\Omega\), because these iterates converge to \(x_\star\)
uniformly on \(P_0\). The component of \(V_0\cap\Omega\) reached by
\(\Gamma\) lies in \(\Omega^+\), where \(P(y;\spjet_\ell g(y))\) vanishes. By
the identity theorem on \(\mathbb H_+\), the coefficients of \(P\) are not all
identically zero on \(V_0\). This contradicts Lemma~\ref{dl:noeq}.
\end{proof}

Through \eqref{cv:ushift}, Lemma~\ref{cv:iterates} is closely related to the
independence of the functions \(h(q^jz)\) in Theorem~\ref{th:four}. We
include the short proof because we need the statement for the branches
\(\tilde u^{\circ j}\) on the half-planes.

For a finite set \(I\subset\{0,1,\dots,D\}\) containing \(0\), the inputs
\(q^jz\), \(j\in I\), lie in \(V\) when \(z\) does, since \(qV\subset V\).
On either open half-plane, iterating \(G(u(y))=u(qy)\) gives
\begin{equation}\label{cv:classroots}
 h(q^jz)=\bigl(G^{\circ j}(u(z))\bigr)^2 .
\end{equation}
Continue \(u(z)\) along a path as a local inverse \(\mathbf y\) of \(g\). Then
\(G^{\circ j}(\mathbf y)\) is defined, because \(\mathbf y\) stays in
\(\Omega\), and \eqref{cv:classroots} continues as
\(h(q^jz)\mapsto G^{\circ j}(\mathbf y)^2\). At a nonreal base point \(z_0\), every local inverse \(\mathbf y\) of \(g\)
with \(\mathbf y(z_0)\in\Omega\) is obtained in this way along a loop at
\(z_0\) avoiding any prescribed countable set disjoint from \(z_0\).
Indeed one can join \(\mathbf y(z_0)\) to \(u(z_0)\) in \(\Omega\) by a path
avoiding the critical points and the preimages of the countable set, and take
its image under \(g\).

\begin{lemma}\label{cv:class}
Let \(z_0\in\mathbb H_+\). The vectors of jets
\(\bigl(\spjet_\ell(G^{\circ j}(\mathbf y)^2)(z_0)\bigr)_{j\in I}\), over all
local inverses \(\mathbf y\) of \(g\) at \(z_0\) with values in \(\Omega\),
form a Zariski dense subset of \((J^\ell)^I\).
\end{lemma}

\begin{proof}
Enlarging \(D\) does not change the statement, so we may assume that \(D\) is
even. Let \(\mathcal Q\) be a polynomial that vanishes on these vectors. Fix an
odd \(k\ge k_0\). For a word \(x\) of length \(k\) put \(x_D(z)=x(q^Dz)\), as
in Lemma~\ref{cv:shift}. By \eqref{dl:inverse}, \(g(x_D(z))=q^Dz\). By
\eqref{cv:gstep} the germ \(\mathbf y=\tilde u^{\circ D}(x_D)\) is a local
inverse of \(g\) at \(z_0\) with values in \(\Omega\), and
\(G^{\circ j}(\mathbf y)=\tilde u^{\circ(D-j)}(x_D)\). For a jet \(J\) near
\(0\) let \(\phi\) be a germ at \(z_0\) with \(\spjet_\ell\phi(z_0)=J\), and put
\[
 \mathcal H(J)
 =\mathcal Q\Bigl(\bigl(\spjet_\ell(\tilde u^{\circ(D-j)}(\mathcal Z^{-1}\circ\phi)^2)(z_0)\bigr)_{j\in I}\Bigr).
\]
This depends only on \(J\), and it is holomorphic near \(0\), because
\(\mathcal Z^{-1}\) is holomorphic near \(0\) and \(x_\star\) and its images
under \(\tilde u\) are nonreal. At \(J=\spjet_\ell(\mathcal Z\circ
x_D)(z_0)\) it vanishes. By Lemma~\ref{cv:shift}, \(\mathcal H=0\). So the
right side vanishes for every germ \(x\) at \(z_0\) with value near
\(x_\star\), and, being polynomial in the derivatives of \(x\), for arbitrary
derivatives.

Let \(\mathbf x_0,\mathbf x_1,\dots,\mathbf x_\ell\) stand for the value and
the derivatives of \(x\), and let \(\mathbf u_{i,r}\) stand for
\(\bigl(\tilde u^{\circ i}\bigr)^{(r)}(\mathbf x_0)\), \(1\le i\le D\). By
Lemma~\ref{cv:iterates} the \(\mathbf u_{i,r}\) are algebraically independent
over \(\mathbb C(\mathbf x_0)\), hence over
\(\mathbb C(\mathbf x_0,\dots,\mathbf x_\ell)\). The entries of
\(\spjet_\ell(\tilde u^{\circ i}(x)^2)\) are polynomials in these quantities.
At order zero these entries are the squares of the corresponding values.
For \(1\le r\le\ell\) they are triangular in \(\mathbf u_{i,r}\) with
leading coefficient \(2\mathbf u_{i,0}\mathbf x_1^r\) for \(i\ge1\),
and triangular in \(\mathbf x_r\) with leading coefficient
\(2\mathbf x_0\) for \(i=0\). This triangular map has generically nonzero
Jacobian, so it is injective on polynomial rings, and \(\mathcal Q=0\).
\end{proof}

Now pass to a curve. Let \(\mathsf X\) be a compact Riemann surface and \(z\)
a nonconstant meromorphic function on it. Let \(\mathsf E\subset\mathsf X\) be
a countable set containing the poles of \(z\), the branch points of \(z\), the
preimages of the critical values of \(g\) under the inputs \(q^jz\), and any
further countable set. Let \(\mathsf B\subset\mathbb C\) be the set of branch
values of \(z\) together with the finite values of \(z\) on \(\mathsf E\). It
is countable. Choose a base point \(\mathsf p_0\) with
\(z(\mathsf p_0)\in V\setminus\mathsf B\) nonreal. In particular
\(\mathsf p_0\notin\mathsf E\). We assume \(z(\mathsf p_0)\in\mathbb H_+\). The
case of \(\mathbb H_-\) is the same with the half-planes exchanged, since \(g\)
and \(h\) are real. Let \(\mathrm{Mer}_{\mathsf p_0}\) be the field of germs
of meromorphic functions at \(\mathsf p_0\), and let \(\mathbf e_0\) be the
vector of germs \(h^{(r)}(q^jz)\), \(j\in I\), \(r\le\ell\), at
\(\mathsf p_0\). For a loop \(\mathsf c\) at \(\mathsf p_0\) in
\(\mathsf X\setminus\mathsf E\) let \(\mathsf c\cdot\mathbf e_0\) be the
analytic continuation of \(\mathbf e_0\) along \(\mathsf c\).

\begin{lemma}\label{cv:tests}
No nonzero polynomial over \(\mathrm{Mer}_{\mathsf p_0}\) vanishes at all
\(\mathsf c\cdot\mathbf e_0\). Consequently, for distinct monomials
\(\mathsf m_1,\dots,\mathsf m_M\) in the entries of \(\mathbf e_0\), there are
loops \(\mathsf c_1,\dots,\mathsf c_M\) with
\(\det[\mathsf m_a(\mathsf c_b\cdot\mathbf e_0)]\ne0\) in
\(\mathrm{Mer}_{\mathsf p_0}\).
\end{lemma}

\begin{proof}
The derivatives \(h^{(r)}(q^jz)\) and the \(z\)-derivatives of \(h(q^jz)\)
differ by the factors \(q^{jr}\), and \(z\) is a local coordinate at
\(\mathsf p_0\). So we may work in the plane of \(z\), with the jets of
Lemma~\ref{cv:class}. Put \(z_0=z(\mathsf p_0)\), so that
\(z_0\notin\mathsf B\). Over \(\mathbb C\setminus\mathsf B\) the map \(z\) is a
finite covering by \(\mathsf X\setminus z^{-1}(\mathsf B\cup\{\infty\})\), and
lifts of loops in \(\mathbb C\setminus\mathsf B\) avoid \(\mathsf E\). Fix,
for each point of the fiber over \(z_0\) reached from \(\mathsf p_0\) by
lifting loops, one loop \(\mathsf o_i\) in \(\mathbb C\setminus\mathsf B\)
whose lift ends there. Every loop \(\mathsf c\) in
\(\mathbb C\setminus\mathsf B\) is homotopic to a loop \(\mathsf o\) followed
by some \(\mathsf o_i\), where the lift of \(\mathsf o\) is closed. So the full
orbit of \(\mathbf e_0\) under loops in \(\mathbb C\setminus\mathsf B\) is the
union of the finitely many sets \(\mathsf o_i\cdot O\), where \(O\) is the
orbit under the loops whose lifts are closed.

Suppose a nonzero polynomial with monomials \(\mathsf m_1,\dots,\mathsf m_M\)
vanishes on \(O\). Then every determinant \(\det[\mathsf m_a(\mathbf e_b)]\)
with \(\mathbf e_1,\dots,\mathbf e_M\in O\) vanishes. Continuing along
\(\mathsf o_i\) keeps it zero. So these determinants also vanish on
\(\mathsf o_i\cdot O\), and by linear algebra over
\(\mathrm{Mer}_{\mathsf p_0}\) some nonzero polynomial in the
\(\mathsf m_a\) vanishes on \(\mathsf o_i\cdot O\). The product of these
finitely many polynomials vanishes on the full orbit. Clear its denominators
and divide by a power of \(z-z_0\) so that its coefficients are holomorphic at
\(z_0\) and not all zero there. Its value at \(z_0\) is a nonzero polynomial
with constant coefficients that vanishes at the jets at \(z_0\) of all local
inverses of \(g\) in \(\Omega\), since all of them are reached. This
contradicts Lemma~\ref{cv:class}. The second assertion follows by choosing a
basis among the evaluation vectors
\((\mathsf m_a(\mathsf c\cdot\mathbf e_0))_a\).
\end{proof}

\subsection{High meridians}\label{cv:meridians}

A \emph{meridian} at a point is an access path, a small positive circle about
the point, and the access reversed. The square-root points of \(h\) on the
real banks are the points \(q^{-m}\), \(m\ge1\) (Section~\ref{sp:geometry}).
The following lemma describes the effect of meridians around large real points
on a fixed local inverse of \(g\).

\begin{lemma}\label{cv:meridian}
Let \(\mathbf y\) be a local inverse of \(g\), continued along a fixed compact
path to a point \(z_s\in\mathbb H_\pm\). Consider accesses that continue from
\(z_s\) inside \(\mathbb H_\pm\) to a real endpoint \(b\).
\begin{enumerate}
\item[(1)] If \(b\) is not of the form \(q^{-m}\) with \(m\ge0\), and \(|b|\)
is large enough, the meridian at \(b\) returns \(\mathbf y\) to itself.
\item[(2)] There is \(\epsilon>0\) such that for \(b=q^{-m}\) with \(m\) large
enough the meridian returns \(\mathbf y\) to a function that is holomorphic on
the disk \(|z|<\epsilon|q|^{-m}\). If this disk contains the initial compact
path, the germ of the returned function at the starting point is the
restriction of this holomorphic function.
\end{enumerate}
\end{lemma}

\begin{proof}
Put \(\mathbf y_j=G^{\circ j}(\mathbf y)\), so that \(g(\mathbf y_j)=q^jz\).
Since \(\mathbf y(z_s)\) lies in the basin of \(\sqrt\psi\), there is \(j_0\)
such that \(\mathbf y_j=u(q^jz)\) near \(z_s\) for \(j\ge j_0\). Indeed both
sides are near \(\sqrt\psi\) and have the same image under \(g\). Both sides
are holomorphic on \(\mathbb H_\pm\), so the identity holds on the whole
half-plane. A local inverse of \(G\) at a nonreal point is holomorphic, with a
nonreal value, because the critical values of \(G\) are real and \(G\) is real
on \(\mathbb R\).

(1) If \(|b|\) is large, there is \(m\ge j_0\) with \(1<q^mb<q^{-2}\). Indeed
one chooses the parity of \(m\) to make \(q^mb\) positive and then steps by
two. The endpoints \(q^mb=1\) or \(q^{-2}\) would make \(b\) of the excluded
form. Near \(q^mb\) the root \(u\) has a holomorphic determination with
nonzero imaginary value, so \(\mathbf y_m\) is holomorphic in a disk about
\(b\) and nonreal there. Then \(\mathbf y_{m-1},\dots,\mathbf y_0\) are
obtained by local inverses of \(G\) at nonreal values. A small circle about
\(b\) returns all of them.

(2) Let \(m\ge j_0+2\) and \(\xi=q^mz\). Then \(\mathbf y_m=u(\xi)\), and by
\eqref{cv:ushift} \(\mathbf y_{m-1}=\tilde u(\mathbf y_m)\) and
\(\mathbf y_{m-2}=\tilde u(\mathbf y_{m-1})\) along the access. At \(\xi=1\)
the root \(u\) has a square-root point with value \(0\), so the circle changes
the sign of \(\mathbf y_m\). The function \(\tilde u\) is holomorphic at
\(0\), so after the circle \(\mathbf y_{m-1}=\tilde u(-u(\xi))\). Its value at
\(\xi=1\) is \(\tilde u(0)\in(1,q^{-2})\). There the determination of
\(\tilde u\) used for \(\mathbf y_{m-2}\) is the one of the outgoing access,
continued holomorphically across the real axis. It stays holomorphic on the
whole interval \([\tilde u(0),\tilde u(-\sqrt\psi)]\subset(1,q^{-2})\) of
\eqref{dl:twovalues}, where \(h\) is holomorphic and negative, and its values
there are nonzero and purely imaginary. As \(\xi\) runs from \(1\) back to
\(0\) along the real axis, \(\tilde u(-u(\xi))\) stays in this interval. Hence
\(\mathbf y_{m-1}\) and \(\mathbf y_{m-2}\) are given by these formulas on a
disk \(|\xi|<\epsilon\), with \(\mathbf y_{m-2}\) in one open half-plane, and
\(\epsilon\) does not depend on \(m\). The remaining
\(\mathbf y_{m-3},\dots,\mathbf y_0\) are obtained from single-valued inverses
of \(G\) over half-planes, with nonreal values. So they are holomorphic on the
same disk. In the variable \(z\) this disk is \(|z|<\epsilon|q|^{-m}\).

It remains to identify the returned germ. The reversed access runs inside the
half-plane back to \(z_s\), where \(|q^mz_s|<\epsilon\) for large \(m\).
Inside the scaled half-plane we may deform this path to follow the real
segment from \(1\) towards \(0\) and then enter the small disk. The returned
functions are single-valued on the half-plane, so the continuation is the
same. The initial compact path lies in the disk, so continuing back to the
starting point stays within the holomorphic function.
\end{proof}

\subsection{Separation of the classes and the proof}\label{cv:separation}

Let \(\mathsf X\) be the smooth projective model of the curve, and let the
distinct nonconstant coordinates be the meromorphic functions
\(z_1,\dots,z_s\) on \(\mathsf X\). Call two of them \emph{equivalent} if their
ratio is an integral power of \(q\). For a nonconstant meromorphic function
\(w\) on \(\mathsf X\) put
\[
 \mathsf N(w)=\bigcup_{m\ge0}w^{-1}(q^{-m})\subset\mathsf X .
\]

\begin{lemma}\label{cv:marks}
Modulo finite sets, \(\mathsf N(w)=\mathsf N(w')\) if and only if \(w\) and
\(w'\) are equivalent.
\end{lemma}

\begin{proof}
If \(w'=q^jw\), then \(\mathsf N(w')\) and \(\mathsf N(w)\) differ by finitely
many fibers. Conversely, the accumulation points of \(\mathsf N(w)\) are
exactly the poles of \(w\), so \(w\) and \(w'\) have the same poles. At a
common pole choose a local parameter \(t\) with \(w=t^{-e}\), and write
\(w'=c_1t^{-e'}(1+O(t))\) with \(c_1\ne0\). Fix \(t_1\) with \(t_1^e=q\) and
put \(t_m=t_1^m\). Then \(w(t_m)=q^{-m}\), and for large \(m\) also
\(w'(t_m)=q^{-k_m}\) with integers \(k_m\). The ratios
\(|w'(t_{m+1})/w'(t_m)|\) tend to \(a^{-e'/e}\), so \(k_{m+1}-k_m\) is
eventually equal to \(e'/e\), which is therefore an integer. Exchanging the
roles gives \(e'=e\). Then \(w'(t_m)/w(t_m)\) is eventually a fixed power of
\(q\), and the identity theorem applied to \(w'/w\) at the pole finishes the
proof.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:curves}]
Constant coordinates contribute constants, and repeated coordinates repeat
germs. So it suffices to prove the following. Let \(z_1,\dots,z_s\) be
distinct nonconstant meromorphic functions on \(\mathsf X\) and let
\(\mathsf p_1\) be a point near which all \(z_i\) are holomorphic with values
in \(V\). Then the germs \(h^{(r)}(z_i)\) at \(\mathsf p_1\), \(r\le\ell\),
\(1\le i\le s\), are algebraically independent over \(\mathbb C(\mathsf X)\).
A relation at \(\mathsf p_1\) persists on a neighborhood, so we may work at a
base point \(\mathsf p_0\) near \(\mathsf p_1\), chosen below. We induct on the
number of equivalence classes among \(z_1,\dots,z_s\), on the same surface
\(\mathsf X\). The case of no class is trivial.

By Lemma~\ref{cv:marks} we can choose a class, represented by \(z\), whose set
\(\mathsf N(z)\) is minimal for inclusion modulo finite sets. For every other
class, represented by \(w\), the set \(\mathsf N(w)\setminus\mathsf N(z)\) is
infinite. Write the members of the chosen class as \(q^jz\), \(j\in I\), with
\(0\in I\subset\{0,\dots,D\}\). Let \(\mathsf E\) be the countable set of the
poles of all \(z_i\), the branch points of \(z\), and the preimages under all
\(z_i\) of the critical values of \(g\). Let \(\mathsf B\) be the set of branch
values of \(z\) together with the finite values of \(z\) on \(\mathsf E\), as
before Lemma~\ref{cv:tests}. The set \(z^{-1}(\mathsf B)\) is countable.

Suppose a nonzero polynomial relation over \(\mathbb C(\mathsf X)\) holds at
\(\mathsf p_1\). It holds on a connected neighborhood \(\mathsf U\) of
\(\mathsf p_1\) on which all \(z_i\) are holomorphic with values in \(V\). The
sets \(z_i^{-1}(\mathbb R)\cap\mathsf U\) are closed and nowhere dense, since
the \(z_i\) are nonconstant. Choose \(\mathsf p_0\in\mathsf U\) outside
\(z^{-1}(\mathsf B)\) and outside these sets. Then
\(z(\mathsf p_0)\in V\setminus\mathsf B\) and all \(z_i(\mathsf p_0)\) are
nonreal, so Lemma~\ref{cv:tests} applies at \(\mathsf p_0\). Group the relation
by the distinct monomials \(\mathsf m_1,\dots,\mathsf m_M\) in the jets of the
chosen class: \(\sum_a\mathsf K_a\mathsf m_a=0\), where the \(\mathsf K_a\) are
polynomials over \(\mathbb C(\mathsf X)\) in the jets of the other classes, not
all zero. By the induction hypothesis every nonzero \(\mathsf K_a\) is a
nonzero germ. Choose test loops \(\mathsf c_1,\dots,\mathsf c_M\) for
\(\mathsf m_1,\dots,\mathsf m_M\) by Lemma~\ref{cv:tests}. The inputs are
bounded along these finitely many loops.

\emph{Meridians at a pole.} Fix another class, represented by \(w\).
Infinitely many points of \(\mathsf N(w)\setminus\mathsf N(z)\) accumulate at
one pole \(\mathsf P\) of \(w\). In a local parameter \(t\) at \(\mathsf P\)
with \(w=t^{-e}\), these points lie on finitely many rays, and we pick a ray
containing infinitely many of them. Along the ray each coordinate \(z_i\) is
eventually either strictly nonreal, in one half-plane, or real and strictly
monotone. This follows from the first nonzero coefficient of its expansion in
the radial variable, applied to the imaginary part or to the derivative.
Approaching the chosen points through a narrow region on one side of the ray,
we can keep every \(z_i\) in a fixed open half-plane up to the endpoint. Where
the value at the endpoint is nonreal, the sheet of that coordinate is
holomorphic there, because the critical values of \(g\) are real, and a small
circle returns it. We take a fixed compact access from \(\mathsf p_0\) to a
starting point near \(\mathsf P\), avoiding \(\mathsf E\), and the circles
avoid \(\mathsf E\) as well.

Consider the meridians at these endpoints \(\mathsf p\). For a coordinate with
a pole at \(\mathsf P\), the map is unramified near \(\mathsf p\), and
Lemma~\ref{cv:meridian} applies to its sheet. For a coordinate holomorphic at
\(\mathsf P\), the sheet reached along the fixed access has finitely many
singular points near the limit value, and the coordinate avoids them at all
late endpoints. So the meridian returns that sheet. All members of a class with
a pole at \(\mathsf P\) are at a point of the form \(q^{-m}\) together, for
late endpoints. Hence, along the sequence of endpoints, the chosen class is
returned to itself, since the endpoints lie outside \(\mathsf N(z)\). The class
of \(w\) is moved, and each of its members returns holomorphic on disks whose
radii tend to infinity. Any other class is either returned or behaves in the
same way.

\emph{Preparation.} Order the other classes \(w_1,\dots,w_p\). Choose one
meridian \(\mathsf M^{(i)}\) from the sequence for \(w_i\), in the order
\(i=p,p-1,\dots,1\). When choosing \(\mathsf M^{(i)}\), require that every disk
promised by Lemma~\ref{cv:meridian} for a coordinate moved by
\(\mathsf M^{(i)}\) contains the input paths of
\(\mathsf M^{(i+1)},\dots,\mathsf M^{(p)}\) and of the test loops, with room to
spare. This is possible because the radii tend to infinity. Now execute
\(\mathsf M^{(1)},\dots,\mathsf M^{(p)}\) in this order. At each stage every
other class is either still original or holomorphic on disks that contain all
later paths, and then it is returned by them. The meridian \(\mathsf M^{(i)}\)
moves the class of \(w_i\) onto such disks if it is still original. The chosen
class is returned by every meridian. After the preparation, every other class
is returned by all test loops, and the chosen class is unchanged.

\emph{Conclusion.} Continue the relation along the preparation. The
coefficients from \(\mathbb C(\mathsf X)\) are single-valued, and the
\(\mathsf K_a\) become germs \(\mathsf K_a'\), not all zero, since continuation
preserves nonzero germs. Continuing the prepared relation along
\(\mathsf c_b\) fixes the \(\mathsf K_a'\) and replaces the jets of the chosen
class by \(\mathsf c_b\cdot\mathbf e_0\). So
\(\sum_a\mathsf K_a'\mathsf m_a(\mathsf c_b\cdot\mathbf e_0)=0\) for
\(b=1,\dots,M\). The matrix is invertible, so all \(\mathsf K_a'\) vanish. This
contradiction proves the independence.

Finally, \(\mathbb C(\mathsf X)\) is generated by the coordinates and has
transcendence degree one. Independence over \(\mathbb C(\mathsf X)\) gives the
two transcendence degrees, and the Zariski closure of the image is the affine
subspace cut out by the constant outputs and the equalities for repeated
coordinates.
\end{proof}

The choice of a class with minimal \(\mathsf N\) matters. Consider the five
inputs \(t^2\), \(\pm t\) and \(\pm q^{-1/2}t\), with a fixed square root.
Every point of \(\mathsf N(t^2)\) is also a point of the set \(\mathsf N\) of
one of the linear inputs. So the quadratic input has no point of its own. The
set \(\mathsf N\) of each linear input is contained in \(\mathsf N(t^2)\)
modulo finite sets. For each input \(\pm q^{-1/2}t\) the sole extra point
occurs at \(t^2=q\). The set \(\mathsf N\) of each linear input is minimal
modulo finite sets among the five inputs. The quadratic set is the union of the
four linear sets after removal of those two extra points, and the argument
starts with one of the linear inputs.

\begin{corollary}\label{cv:plane}
Let \(\mathsf C\subset\mathbb C^2\) be an irreducible algebraic curve with
coordinates \(z,w\), and take a branch of \(\mathsf C\) at a point of \(V^2\).
Unless \(\mathsf C\) is the diagonal or a horizontal or vertical line,
\[
 \operatorname{trdeg}_{\mathbb C}\mathbb C(z,w,h(z),h(w))=3,\qquad
 \operatorname{trdeg}_{\mathbb C}\mathbb C(h(z),h(w))=2 ,
\]
and the image of the branch under \((h,h)\) is Zariski dense in
\(\mathbb C^2\). On the diagonal the degrees are \(2\) and \(1\) and the output
closure is the diagonal. On a horizontal or vertical line with constant
coordinate \(c_0\in V\), the degrees are \(2\) and \(1\) and the closure is the
corresponding coordinate line with constant coordinate \(h(c_0)\). The generic
case holds for \(w=qz\). For \(c\in\mathbb C^\times\) and \(b\in V\), the
germs at \(z=0\) satisfy
\(\operatorname{trdeg}_{\mathbb C}\mathbb C(h(z),h(cz+b))=2\) if \((c,b)\)
differs from \((1,0)\), and the degree is \(1\) at \((1,0)\).
\end{corollary}

\begin{proof}
On \(\mathsf C\) the number of distinct nonconstant coordinates is \(1\)
exactly when \(z=w\) on \(\mathsf C\) or one coordinate is constant, that is,
for the diagonal and the horizontal and vertical lines. Otherwise it is \(2\),
and Theorem~\ref{th:curves} applies. In the exceptional cases
Theorem~\ref{th:curves} applies with one nonconstant coordinate. It gives the
degrees \(2\) and \(1\), and the output closure is cut out by the equality of
the outputs on the diagonal and by the constant output \(h(c_0)\) on a
coordinate line. For the line \(w=cz+b\) the coordinates coincide only if
\((c,b)=(1,0)\).
\end{proof}

The curve \(w=qz\) is not exceptional, although \(h(z)\) and \(h(qz)\) are
linked through the fixed-point equation. Indeed
\(f(Qh(z))=g(au(z))=G(u(z))=u(qz)\), so \(h(u(qz))=Qh(z)\) near \(z=0\). This
relation feeds an output back into an input, so it is not an algebraic relation
between \(h(z)\) and \(h(qz)\). Theorem~\ref{th:four} already gives the
independence of \(h(z)\) and \(h(qz)\) with all their derivatives.
\section{Remarks}\label{se:end}

\subsection{Values at a point}
Differential independence concerns germs and not values.
The functions \(h(z)\) and \(h(qz)\) are differentially independent
over \(\mathbb C(z)\) by Theorem~\ref{th:four}. At \(z=1\)
they take the values \(0\) and \(1\), respectively.
The orbit identity \(g^{\circ 2^m}(0)=q^m\) follows by induction
from \eqref{eq:feig}. It gives exact values of an iterate at the
critical point. Neither example says anything about the arithmetic
nature of \(q\) or \(\delta\). The coefficient field \(\mathbb C(z)\)
already contains both numbers, and our conclusions concern functions only.
The same applies to Theorems~\ref{th:freejoint}--\ref{th:relative}. They
concern germs in \(a\) and \(d\), and say nothing about the values of
the scale at a point such as \((d,a)=(2,-q)\). The identity
\(E(2,-q)=-q\) of Proposition~\ref{fs:real} is of the same kind as the
orbit identity: it gives the value of a function at a point, and no
arithmetic information about \(q\).

\subsection{Other renormalization fixed points}
The proof uses three features of the quadratic fixed point.
The first is the tower identity \eqref{sp:tower}, which turns
iterates into rescalings of \(g\).
The second is a correspondence with a simple critical point after
continuation, which exists because \(g\) has a quadratic critical point whose
orbit never returns to it.
The third is a branch of a correspondence that moves under the
unstable variation.
We have not examined which of these survive for other critical orders
or for other combinatorial types of renormalization. This is a natural
direction. Theorems~\ref{th:freejoint}--\ref{th:relative} do treat other
critical orders, but through the parameters of the free-scale family
and with different methods.

\subsection{Dilations}
Theorems~\ref{th:four} and \ref{th:dilation} use different mechanisms.
The proof of Theorem~\ref{th:four} needs, for every dilation used, a family
of correspondences relating \(g\) to \(g\) at that scale. The tower
identity supplies this only for the powers of \(q\), and then for
arbitrarily many dilations at once. The proof of Theorem~\ref{th:dilation}
instead compares the domains \(\kappa_m^{-1}\Omega\) of the dilated
functions. It needs no correspondence at the given scales, and it covers
every finite set of scales. The two theorems overlap
for the forward families at scales in \(Q^{\mathbb Z}\). Theorem~\ref{th:four}
treats the four families jointly, and Theorem~\ref{th:dilation} treats
\(\dot f\) only at two scales.

\section*{Use of AI}
The author posed the problem, directed the work and is responsible
for the results. The project used Claude Opus 5.5, Claude Sonnet 5.5,
Claude Haiku 5.5 and Claude Fable 5.2 from Anthropic in Claude Code.
It also used GPT-6.2 Sol and GPT-6.3 Astra from OpenAI
in Codex.

\clearpage
\raggedright
\makeatletter
\let\@biblabel\@defaultbiblabelstyle
\def\bibsetup{}
\makeatother
\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}

\end{document}